\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=1.02in]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Automorphic descent from GL8 to quasi-split groups of type A2},pdfsubject={Automorphic forms and exceptional descent}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\A}{\mathbb A}
\newcommand{\GG}{\mathfrak g}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\U}{\mathrm{U}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\cD}{\mathcal D}
\newcommand{\fD}{\mathfrak D}
\newcommand{\cC}{\mathcal C}
\newcommand{\cW}{\mathcal W}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\AI}{\operatorname{AI}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\LH}{{}^L\!H}

\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
 {.75\baselineskip\@plus .2\baselineskip}%
 {.35\baselineskip}{\normalfont\bfseries}}
\makeatother
\newcommand{\cR}{\mathcal R}
\newcommand{\rk}{\operatorname{rank}}

\title[Automorphic descent from $\GL_8$ to groups of type $A_2$]{Automorphic descent from $\GL_8$ to quasi-split groups of type $A_2$}
\author{Yuxuan Ge}
\address{School of Mathematics, University of Minnesota, Minneapolis, MN 55455, USA}
\email{ge005678@umn.edu}
\date{}
\begin{document}
\begin{abstract}
Let $H$ be a quasi-split simply connected group of type $A_2$ over a
number field $F$, and let $\eta$ be the associated quadratic character
(trivial in the split case). We show that a unitary isobaric automorphic
representation $\Pi=\boxplus_i m_i\Pi_i$ of $\GL_8(\A_F)$, with pairwise
inequivalent cuspidal constituents $\Pi_i$, is a weak adjoint lift of a
cuspidal representation of $H(\A_F)$ if and only if $\Pi^\vee\simeq\Pi$,
$\omega_\Pi=\eta$, and its partial exterior cube $L$-function has a pole
at $s=1$ of order $\sum_i m_i^2$, the largest possible order.
For every global Whittaker datum, such a preimage can be chosen to be
globally generic with respect to that datum. The descent is constructed
by taking Fourier coefficients attached to the nilpotent orbit
$E_6(a_1)$ of a square-integrable Laurent coefficient of an Eisenstein
series on split $E_8$.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\raggedbottom
\section{Introduction}

Langlands' principle of functoriality \cite{Lan} predicts a transfer
of automorphic representations for each homomorphism of $L$-groups.
Given such a homomorphism, one may ask for a characterization of the
image of the lifting in terms of $L$-functions. The descent method of
Ginzburg, Rallis and Soudry \cite[Chapter~11]{GRS} answers this question
for standard liftings from globally generic cuspidal representations
of classical groups. For example, a unitary cuspidal representation
of $\GL_{2n}$ is a weak lift from a globally generic cuspidal
representation of $\mathrm{SO}_{2n+1}$ if and only if its partial
exterior square $L$-function has a pole at $s=1$
(see \cite[Theorem~11.1 and (11.9)]{GRS}). The descent is obtained
by taking a Fourier coefficient of an Eisenstein residue.

For the standard lifting $G_2(\C)\longrightarrow\GL_7(\C)$,
Hundley and Liu \cite{HL} construct a descent using an Eisenstein
residue on the similitude group of type $E_7$. Their Theorem~1.0.2
gives a globally generic cuspidal weak preimage of a cuspidal
representation of $\GL_7$ when the partial exterior cube
$L$-function has a pole at $s=1$ and almost all Satake parameters
lie in the image of $G_2(\C)$.

For the adjoint lifting from $\GL_3$ we refer to Gan
\cite[Theorem~7.2 and \S7.4]{Gan}, Gan, Shin and Takanashi
\cite[Corollary~3.11]{GST}, and Takanashi \cite[Theorem~B]{Tak}.
Gan \cite[\S10.1]{Gan} asks for a characterization of the discrete
orthogonal representations in the image of the adjoint lifting by the
pole of their exterior cube $L$-function, and suggests a descent on
$E_8$. Repeated cuspidal summands can already occur in the split
adjoint lifting, as in \cite[Theorem~8.2(a)]{Gan}, and are not covered
by that discrete inverse-image question. In the cuspidal case, Takanashi \cite[Conjecture~5.11]{Tak}
conjectures that a cuspidal representation of $\GL_8$ whose Satake
parameters lie almost everywhere in the adjoint image of
$\PGL_3(\C)$ is a weak adjoint lift of a cuspidal representation
of $\SL_3$. He establishes the necessity of the exterior cube pole
in Lemma~5.12 of loc.~cit. and proposes a construction involving the
$E_6(a_1)$ Fourier coefficient of an Eisenstein series associated
with the maximal parabolic of type $A_7$ in $E_8$.
Jaswal's recent preprint \cite{Jas} treats this conjecture using
the proposed descent.

For both quasi-split forms of type $A_2$, we characterize the weak
adjoint image of the cuspidal spectrum in the unitary isobaric
spectrum of $\GL_8(\A_F)$ by self-duality, the prescribed central
character and the order of the exterior cube pole. The criterion
allows repeated cuspidal summands: the required pole order is the
sum of the squares of their multiplicities. In both cases this image
coincides with that of the globally generic cuspidal spectrum.

\subsection{The main theorem}
Let $F$ be a number field with adele ring $\A=\A_F$, and let $E$ be a
quadratic \'etale $F$-algebra with associated character $\eta$ of
$F^\times\backslash\A^\times$; thus $\eta=1$ if $E=F\times F$. Let
$H=H_E$ be $\SL_3$ in the split case and the quasi-split special
unitary group $\SU_3$ associated to $E/F$ if $E$ is a field. The connected dual
group of $H$ is $\PGL_3(\C)$. We use the $L$-group
\[
 \LH=\PGL_3(\C)\rtimes\operatorname{Gal}(E/F),\qquad
 \theta(g)=J\,{}^{\mathsf t}g^{-1}J^{-1},\quad
 J=\operatorname{antidiag}(1,-1,1),
\]
where the nontrivial element of the Galois group of a field $E$ acts by
the pinned automorphism $\theta$, and $\LH=\PGL_3(\C)$ in the split
case. Here $\LH$ denotes the finite Galois form of the $L$-group;
the full Weil form is $\PGL_3(\C)\rtimes W_F$, with action through
the diagram character. The adjoint representation of $\PGL_3(\C)$ on $\mathfrak{sl}_3(\C)$
extends to
\[
 r:\LH\longrightarrow\GL(\mathfrak{sl}_3(\C))\simeq\GL_8(\C),\qquad
 r(\theta)X=-JX^{\mathsf t}J^{-1},
\]
the differential of the action of $\LH$ on its identity component. We
call $r$ the natural adjoint representation. On the full Weil form
the lifting homomorphism to the $L$-group of $\GL_8$ pairs the pullback of $r$
with the projection to $W_F$. For a finite place $v$ of
$F$ unramified in $E$ let $\cC_v\subset\LH$ be the connected component
of the image of Frobenius: $\cC_v=\PGL_3(\C)$ if $v$ splits in $E$ or
$E=F\times F$, and $\cC_v=\PGL_3(\C)\theta$ if $v$ is inert. For each such $v$ choose a hyperspecial subgroup of $H(F_v)$, compatible
at almost all places with an integral model of $H$. The irreducible
representations $\pi_v$ spherical for that subgroup correspond to the
semisimple $\PGL_3(\C)$-conjugacy classes $c(\pi_v)$ in $\cC_v$.
For an unramified irreducible representation $\Pi_v$ of $\GL_8(F_v)$ we
write $c(\Pi_v)$ for its Satake class in $\GL_8(\C)$. We use normalized
induction and geometric Frobenius elements throughout.

Let $\Pi=\boxplus_i m_i\Pi_i$ be a unitary isobaric automorphic
representation of $\GL_8(\A)$: the $\Pi_i$ are pairwise inequivalent
unitary cuspidal automorphic representations of $\GL_{d_i}(\A)$,
including unitary characters when $d_i=1$, and $\sum_i m_id_i=8$. Put
\[
 N(\Pi)=\sum_i m_i^2,\qquad
 m_\xi(\Pi)=\text{the multiplicity of the unitary character $\xi$ in $\Pi$},
\]
and write $\mathbf 1$ for the trivial character of $F^\times\backslash\A^\times$.
A finite set $S$ of places of $F$ is \emph{admissible} if it contains
the archimedean places and the finite places at which $E$ or some
$\Pi_i$ is ramified; $S_0$ denotes the smallest admissible set. For
admissible $S$ the partial $L$-function
\[
 L^S(s,\Pi,\wedge^3)=\prod_{v\notin S}
     \det\bigl(1-q_v^{-s}\wedge^3c(\Pi_v)\bigr)^{-1}
\]
converges absolutely for $\Re s$ large and continues meromorphically to
the half-plane $\Re s>64/65$ (Lemma~\ref{res:shift}). We set
\[
 p_3^S(\Pi)=-\ord_{s=1}L^S(s,\Pi,\wedge^3),
\]
the order of the pole at $s=1$, negative in the case of a zero.

All unipotent adelic quotients $[V]=V(F)\backslash V(\A)$ carry the
measure of total mass one. An automorphic form is smooth, of uniform
moderate growth, right finite under a maximal compact subgroup and
finite under the centre of the universal enveloping algebra.

A cuspidal automorphic representation of $H(\A)$ is an irreducible
subrepresentation $\pi$ of the space of cusp forms
$L^2_{\rm cusp}(H(F)\backslash H(\A))$. It is \emph{globally generic} if
for some maximal unipotent subgroup $U_H$ of $H$ defined over $F$ and
some generic character $\psi_H$ of $U_H(F)\backslash U_H(\A)$ the
Whittaker integral
$\int_{U_H(F)\backslash U_H(\A)}f(n)\psi_H(n)^{-1}\,dn$ is nonzero
for a smooth vector $f$ of $\pi$, that is, a vector fixed by an open
subgroup of $H(\A_f)$ and smooth under $H(F\otimes\R)$; such a vector
is a smooth function. A global Whittaker datum is an $H(F)$-conjugacy
class of pairs $(U_H,\psi_H)$ as above. We call $\pi$ a \emph{weak
preimage} of $\Pi$ if
\begin{equation}\label{match}
 r(c(\pi_v))=c(\Pi_v)\qquad\text{for almost all }v.
\end{equation}

\begin{theorem}\label{main}
Let $\Pi$ be a unitary isobaric automorphic representation of
$\GL_8(\A)$. The following conditions are equivalent.
\begin{enumerate}
\item $\Pi^\vee\simeq\Pi$, $\omega_\Pi=\eta$, and
$p_3^S(\Pi)=N(\Pi)$ for some admissible $S$.
\item $m_{\mathbf 1}(\Pi)=0$, and $c(\Pi_v)\in r(\cC_v)$ for almost
all finite places $v$.
\item $\Pi$ has a cuspidal weak preimage on $H$.
\item For every global Whittaker datum of $H$, $\Pi$ has a cuspidal
weak preimage that is globally generic with respect to that datum.
\end{enumerate}
If they hold, then $p_3^S(\Pi)=N(\Pi)$ for every admissible $S$, and
$c(\Pi_v)\in r(\cC_v)$ for every finite place $v\notin S_0$.
\end{theorem}

For every unitary isobaric $\Pi$ and every admissible $S$ one has
$p_3^S(\Pi)\le N(\Pi)$ (Proposition~\ref{sym:bound}), so that (1)
requires the largest possible order. When $\Pi$ is cuspidal, (1) asks
for a pole of $L^S(s,\Pi,\wedge^3)$. The role of the trivial character
in (2) is illustrated by the isobaric sum of the eight characters of
the Galois group of a triquadratic extension of $F$: all its unramified
Satake classes lie in $r(\PGL_3(\C))$, but $p_3^S=N-1$ and it has no
cuspidal weak preimage on $\SL_3$ (Example~\ref{ex:triquad}).

The implication from (2) to (1) is a computation with Rankin--Selberg
$L$-functions resting on the identity
$r\otimes r\simeq r\oplus\wedge^3r$ of representations of $\LH$
(Proposition~\ref{analytic:nec}). The descent establishes (1) $\Rightarrow$
(4), and (4) implies (3). For (3) $\Rightarrow$ (2),
Proposition~\ref{main:src} excludes the trivial character from the
cuspidal summands of $\Pi$. In the split case its proof uses extension
from $\SL_3$ to $\GL_3$ \cite{LS} and Rankin--Selberg theory \cite{JS}.
In the field case we use Rogawski's classification of the discrete
spectrum of the quasi-split unitary group in three variables \cite{Rog},
the existence of globally generic cuspidal members of the stable
cuspidal and endoscopic packets \cite{GJR}, and the adjoint
$L$-function theorem of Hundley and Zhang \cite{HZ}. The Satake bound
for $\Pi$ excludes the exceptional $A$-packets.

\subsection{The construction}
Let $G$ be the split group of type $E_8$ over $F$ and $P=MN$ its
maximal parabolic subgroup with Levi factor $M\simeq\GL_8/\mu_3$ of
type $A_7$. The representation of $M^\vee$ on the first layer of the
dual nilradical is the exterior cube. Listing the cuspidal summands of
$\Pi$ with repetition as $\tau_1,\ldots,\tau_b$ determines a parabolic
subgroup $Q=LU\subset P$ with $L=(\prod_i\GL_{d_i})/\mu_3$, a cuspidal
datum $\tau_L$ on $L$, and Eisenstein series $E_Q(g,z,\varphi)$,
$z\in\C^b$. The line $z=sz_*$ corresponds to induction from $P$ and the
representation $\Pi\,|\det|^{-s/3}$ of $M(\A)$
(Section~\ref{sec:residues}). The exterior cube of $\Pi$ controls the
poles of $E_Q$ along hyperplanes through $z_*$.

\begin{theorem}\label{main:des}
Assume condition {\rm(1)} of Theorem~\ref{main} for the admissible set
$S$. Let $P_1$ be the product of the $N(\Pi)$ linear forms vanishing on
the polar hyperplanes through $z_*$ and $\Delta_0$ the Vandermonde
product of the pairs of equal summands (Section~\ref{sec:sym}). Then
the following assertions hold.
\begin{enumerate}
\item The function $P_1E_Q(\cdot,z,\varphi)/\Delta_0$ is holomorphic at
$z_*$. Its value $u_\varphi$ there is a square-integrable automorphic form
on $G(F)\backslash G(\A)$ for every section $\varphi$, and it is nonzero
for a suitable $\varphi$ that is spherical outside $S$.
\item For a suitable such $\varphi$ there is an $\mathfrak{sl}_2$-triple
$(e,h,f)$ in $\Lie G$, defined over $F$, of type $E_6(a_1)$, whose
centralizer has identity component $H_f\simeq H$, such that the Fourier
coefficients
\[
 D_g(y)=\int_{U_e(F)\backslash U_e(\A)}u_\varphi(vyg)\psi_f(v)^{-1}\,dv,
 \qquad y\in H_f(\A),\ g\in G(\A),
\]
span a nonzero space $\cD_f(u_\varphi)$ of functions on
$H(F)\backslash H(\A)$ that are smooth, cuspidal and rapidly
decreasing. There is a generic character $\psi_H$ of
$U_H(F)\backslash U_H(\A)$, for a maximal unipotent subgroup $U_H$ of $H$
defined over $F$, such that the corresponding Whittaker integral does not
vanish identically on this space.
\item Every irreducible summand of the closure of $\cD_f(u_\varphi)$ in
$L^2_{\rm cusp}(H(F)\backslash H(\A))$ is a weak preimage of $\Pi$, and at
least one summand is globally generic with respect to $\psi_H$. If
$E=F\times F$, every irreducible summand is globally generic, possibly
with respect to a different Whittaker datum.
\end{enumerate}
\end{theorem}

Here $U_e$ and $\psi_f$ are the unipotent group and character attached
to the triple (Theorem~\ref{fou:des}).

\subsection{Outline of the proof}
The construction follows the exceptional Fourier descent method.
For isobaric $\Pi$ the analysis of the Eisenstein series requires
two additional steps.

First, the pole of the exterior cube is distributed over the
intertwining operators of the maximal parabolic subgroups containing
$L$, one for each ray of projected roots, and several polar hyperplanes
pass through $z_*$. A pole on a ray forces the corresponding reflection
to stabilize the inducing datum $\tau_L$ (Lemma~\ref{res:rank}). The
normals of these reflections form a root system $R$, graded by the
fundamental weight of $P$, and the polar hyperplanes correspond to
roots of degree one. Vinberg's theorem on graded Lie algebras bounds
their number by the dimension $N(\Pi)$ of the degree-zero part of the
Lie algebra with root system $R$ (Proposition~\ref{sym:bound}). Under condition (1)
equality holds: every candidate hyperplane carries a simple pole, and
at the places of $S$ the local intertwining operators attached to the
roots of $N$ are holomorphic and nonzero at $z_*$
(Lemma~\ref{res:saturation}).

Second, when a summand is repeated the Eisenstein series vanishes on
the hyperplanes $z_p=z_q$ of equal blocks, and after division by
$\Delta_0$ the constant terms of $u_\varphi$ contain derivatives of the
individual intertwining operators. Exponents that are not negative
could survive. For each of them the corresponding term is divisible by
a product of polar linear forms which lies in the ideal generated by
the invariants of positive degree of the group $W_0$ permuting equal
blocks (Lemma~\ref{sym:chern}), and it is annihilated by the
alternation over $W_0$ (Theorem~\ref{sym:l2}). This use of characteristic classes to
control cancellations in Eisenstein series is related to the work of
Kazhdan and Okounkov \cite{KO} and Hegde \cite[Theorem~6]{Heg} on
spherical Borel Eisenstein series. Here the flag variety comes from
the root system of the stabilizer of the cuspidal datum, and the
constant terms involve operator-valued intertwining operators. For
pairwise distinct summands Lemma~\ref{sym:chern} reduces to the
statement that the fundamental weight lies in the interior of the
cone generated by the polar normals.

The square-integrable form $u_\varphi$ generates a unitary spherical
representation of $G(F_v)$ at every $v\notin S$. By Theorems~\ref{thm:split-restriction} and~\ref{thm:restriction} this
places $c(\Pi_v)$ in $r(\cC_v)$ for all such $v$, and
Proposition~\ref{analytic:nec} then gives $m_{\mathbf 1}(\Pi)=0$. The
vanishing of this multiplicity is what makes the descent cuspidal
(Proposition~\ref{glob:ct}).

The generic coefficient of the constant term of $u_\varphi$ along
$P$ is nonzero (Proposition~\ref{fou:ct}). Raising from the orbit
$A_7$ to $E_8(b_6)$ and comparing rational triples identifies a
nonzero coefficient with a Whittaker coefficient of an $E_6(a_1)$
descent (Sections~\ref{sec:raise-A} and~\ref{sec:forms}). The local
descent calculation determines both the quadratic algebra $E_f$ of the
stabilizer and the spherical Hecke characters: at an unramified place,
the Jacquet module vanishes for the wrong quadratic algebra, and for
the correct one its spherical constituents have the prescribed
adjoint parameter (Theorem~\ref{thm:local-both}). Together with
cuspidality, this yields the existence of the weak preimage.

\subsection{Organization}
Part I (\S\S\ref{sec:param}--\ref{sec:sym}) develops the analytic criterion
and constructs the square-integrable Laurent coefficient of the Eisenstein
series. Part II (\S\S\ref{fou:sec}--\ref{sec:examples}) develops the global
descent, proves the main theorems in Section~\ref{sec:global} and
Proposition~\ref{main:src} in Section~\ref{sec:sources}, and discusses
consequences and examples. Part III (\S\S\ref{mod:sec}--\ref{sec:survival} and Appendix~\ref{app:matrices})
contains the local descent calculations at split and inert places.
The five accompanying programs, listed in \texttt{anc/README.md},
reproduce the finite root, signature, commutator and Bruhat calculations.
The Lean~4 supplement verifies selected finite calculations and, using
Mathlib, parts of the arguments in Sections~5 and~6. These include the
order estimates in Lemma~\ref{res:shift}, analytic division by the
Vandermonde product in Lemma~\ref{sym:alt}, and the vanishing of the
contribution in \eqref{sym:coset} for a nonnegative simple-root coefficient,
under the hypotheses specified in the supplement. The files
\texttt{PAPER.tsv}, \texttt{R4\_PAPER\_ALIGNMENT.tsv} and \texttt{COVERAGE.md}
record the correspondence with the manuscript and the scope of the
formalization.

\subsection*{Acknowledgments}
The author used ChatGPT and Claude in developing the arguments,
preparing the computational verifications, and drafting and revising the
manuscript. The author takes responsibility for the mathematical content
of the paper.

\part{The analytic criterion and Eisenstein residues}

\section{Adjoint parameters and the exterior cube}\label{sec:param}\label{sec:analytic}

We first describe the unramified local parameters of the adjoint
lifting. We then prove the implication {\rm(2)} $\Rightarrow$
{\rm(1)} of Theorem~\ref{main} by a character identity for the
adjoint representation.

\subsection{Unramified local parameters}

Recall the representation $r$ and the involution $\theta$ from
the introduction. The differential of $\theta$ interchanges the
simple root vectors $E_{12}$ and $E_{23}$, so $\theta$ preserves
the standard pinning. The adjoint representation of $\PGL_3(\C)$
is faithful and irreducible. If $E$ is a field, Schur's lemma and
the relation $\theta^2=1$ show that this representation has precisely
two extensions to $\LH$, namely
$r$ and $r'=r\otimes\eta$. In the split case $r'=r$.

At a split place the eigenvalues of the image of an unramified
parameter under $r$ are
\[
                      1,1,a^{\pm1},b^{\pm1},(ab)^{\pm1},
\]
where $a,b$ are the successive diagonal ratios. Suppose now that
$v$ is inert and unramified. Write $k=F_v$, $K=E_v$, and
$q=|\mathcal O_k/\varpi\mathcal O_k|$. The torus of the upper Borel
subgroup $B_H$ is isomorphic to $\operatorname{Res}_{K/k}\mathbb G_m$
via
\[
 a\longmapsto\operatorname{diag}(a,\bar a/a,\bar a^{-1}),
 \qquad a\in K^\times .
\]
The absolute cocharacter lattice consists of the integral triples
of sum zero, on which Frobenius acts by negative reversal. Its
invariant lattice is generated by $(1,0,-1)$; the value of this
cocharacter at $\varpi$ generates the torus modulo its maximal
compact subgroup. The relative positive roots have multiplicities
two and one, the second root being twice the first. Conjugation
by the displayed torus element acts by $a^2/\bar a$ on the simple
root coordinate and by $a\bar a$ on the center of the unipotent
radical. Consequently,
\[
                     \delta_{B_H}^{1/2}(a)=|a|_K=|N_{K/k}a|_k .
\]

By the twisted torus parametrization \cite[Proposition 5.1 and
Corollary 5.2, Proposition 6.1, Definition 6.2 and Theorem 7.1]{Ha},
the unramified parameters on the nonidentity component are
represented by $t(x)\theta$, where
$t(x)=[\operatorname{diag}(x,1,x^{-1})]$ and $x\in\C^\times$.
After making the middle entry one, twisted diagonal conjugation
multiplies the first and third entries by a common arbitrary
scalar. Their ratio $t=x^2$ evaluates the invariant cocharacter
and hence equals the normalized torus character at $\varpi$, up
to inversion. Thus $x$ is determined up to sign and inversion.

On the traceless diagonal subspace, $r(t(x)\theta)$ has eigenvalues
$1,-1$. The two pairs of adjacent matrix units are interchanged
with products of the multipliers $t,t^{-1}$, while the extreme
matrix units have multipliers $-t,-t^{-1}$. It follows that
$r(t(x)\theta)$ is conjugate in $\GL_8(\C)$ to
\begin{equation}\label{outer}
 \operatorname{diag}(1,-1,x,-x,x^{-1},-x^{-1},-x^2,-x^{-2}).
\end{equation}
Put $P_r(z)=\det(1-zr(t(x)\theta))$. Then
\[
 P_r(z)=(1-z^2)(1+tz)(1+t^{-1}z)(1-tz^2)(1-t^{-1}z^2),
 \qquad P_{r'}(z)=P_r(-z).
\]

For stable base change in dimension three, the restrictions of
$\operatorname{Asai}^+$ and $\operatorname{Asai}^-$ are
$r'\oplus1$ and $r\oplus\eta$, respectively, in the notation of
Hundley--Zhang \cite[\S6.4.2]{HZ}: the scalar subgroup acts
trivially in $g\otimes\theta(g)$, and on the endomorphism space
identified via $J$ the positive interchange is
$X\mapsto J X^{\mathsf t}J^{-1}$, fixing the scalars.

The two extensions have the same square on the outer component.
Writing $T=t+t^{-1}$, the first two nonconstant coefficients of
$P_r/(1-z^2)$ and $P_{r'}/(1-z^2)$ are $(T,1-T)$ and $(-T,1-T)$.
Their polynomials can coincide, even at different parameters,
only when both satisfy $T=0$ (equivalently $x^4=-1$), in which
case they coincide. At $x=i$ the multiplicities of $1,-1$ are
$(3,1)$ for $r$ and $(1,3)$ for $r'$.

\subsection{The exterior cube identity}
\begin{lemma}\label{cube:id}
\begin{enumerate}
\item For $g=[\operatorname{diag}(t_1,t_2,t_3)]\in\PGL_3(\C)$, with
$a=t_1/t_2$ and $b=t_2/t_3$, the eigenvalues of $r(g)$ are
\begin{equation}\label{cube:split}
 1,\ 1,\ a^{\pm1},\ b^{\pm1},\ (ab)^{\pm1}.
\end{equation}
The eigenvalues of $r(t(x)\theta)$ are
\begin{equation}\label{cube:inert}
 1,\ -1,\ x,\ -x,\ x^{-1},\ -x^{-1},\ -x^2,\ -x^{-2}.
\end{equation}
\item The representation $r$ preserves the nondegenerate symmetric
form $\tr(XY)$. Its determinant is trivial on $\PGL_3(\C)$ and equal to
$-1$ on $\PGL_3(\C)\theta$.
\item As representations of $\LH$,
\begin{equation}\label{cube:tensor}
 r\otimes r\simeq r\oplus\wedge^3r .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The first assertion was established in the preceding subsection. The trace form is
invariant under conjugation and under $X\mapsto-JX^{\mathsf t}J^{-1}$,
and the determinants are read off from the two lists.

For (3), the restriction of \eqref{cube:tensor} to the connected
component is Gan's identity \cite[Corollary~2.3]{Gan}. It remains to
compare the characters on the outer component when $E$ is a field.
Let $e_1,e_3$ be the first and third elementary symmetric functions
of the eigenvalues in \eqref{cube:inert}, and put $T=x^2+x^{-2}$. Then
\[
 \prod_j(1+t_jz)=(1-z^2)(1-Tz+z^2)(1-Tz^2+z^4),
\]
so that $e_1=-T$ and $e_3=T^2+T=e_1^2-e_1$. Hence
$\tr\wedge^3r(s)=(\tr r(s))^2-\tr r(s)$ for every semisimple
$s\in\LH$. Semisimple elements are dense in each component of the
reductive group $\LH$ and its finite-dimensional representations are
completely reducible, which proves \eqref{cube:tensor}.
\end{proof}

For a finite place $v$ of $F$ unramified in $E$, the Satake class of an
unramified representation of $H(F_v)$ is the class of
$[\operatorname{diag}(t_1,t_2,t_3)]$ if $\cC_v=\PGL_3(\C)$, and the class
of $t(x)\theta$ if $v$ is inert, where $x^2$ is the value at a
uniformizer of the unramified character of $E_v^\times$ from which the
representation is induced, as above. Lemma~\ref{cube:id} therefore
describes $r(\cC_v)$: a semisimple class in $\GL_8(\C)$ belongs to
$r(\cC_v)$ if and only if its eigenvalues have the form
\eqref{cube:split}, respectively \eqref{cube:inert}.

\subsection{Rankin--Selberg \texorpdfstring{$L$}{L}-functions}
For unitary cuspidal automorphic representations $\sigma,\sigma'$ of
$\GL_a(\A)$, $\GL_{a'}(\A)$ and a finite set $S$ of places containing
the archimedean places and the places where $\sigma$ or $\sigma'$ is
ramified, let $L^S(s,\sigma\times\sigma')$ be the partial
Rankin--Selberg $L$-function. For $a'=1$ and $\sigma'=\mathbf 1$ it is
the standard $L$-function $L^S(s,\sigma)$.

\begin{lemma}\label{cube:rs}
The Euler product $L^S(s,\sigma\times\sigma'^\vee)$ converges absolutely
for $\Re s>1$ and continues to a meromorphic function on $\C$. Its
order at $s=1$ is $-1$ if $\sigma\simeq\sigma'$ and $0$ otherwise.
Consequently, for a unitary isobaric representation
$\Pi=\boxplus_im_i\Pi_i$ of $\GL_8(\A)$ and every admissible $S$,
\[
 -\ord_{s=1}L^S(s,\Pi\times\Pi^\vee)=N(\Pi),\qquad
 -\ord_{s=1}L^S(s,\Pi)=m_{\mathbf 1}(\Pi).
\]
\end{lemma}

\begin{proof}
Absolute convergence for $\Re s>1$ is recalled in \cite[(3.2)]{JS}.
The completed $L$-function is meromorphic on $\C$
\cite[\S1.5]{Cog}, and the inverses of the local factors at the places
of $S$ are entire, so that $L^S$ is meromorphic. By
\cite[Propositions (3.3) and (3.6)]{JS}, if $\sigma\not\simeq\sigma'$
the function $L^S(s,\sigma\times\sigma'^\vee)$ extends continuously to
the points of the closed half-plane $\Re s\ge1$ near $s=1$, and
$(s-1)L^S(s,\sigma\times\sigma^\vee)$ has a finite nonzero limit at
$s=1$. By \cite[Theorem (3.7)]{JS} there is no zero at $s=1$ in the
first case. The assertions on $\Pi$ follow by multiplicativity; compare
\cite[(4.5)]{JS}.
\end{proof}

\subsection{The order of the exterior cube pole}
\begin{proposition}\label{analytic:nec}
Let $\Pi$ be a unitary isobaric automorphic representation of
$\GL_8(\A)$ such that $c(\Pi_v)\in r(\cC_v)$ for almost all $v$. Then
$\Pi^\vee\simeq\Pi$ and $\omega_\Pi=\eta$. If $S$ is an admissible set
such that $c(\Pi_v)\in r(\cC_v)$ for all $v\notin S$, then
\begin{equation}\label{cube:euler}
 L^S(s,\Pi\times\Pi^\vee)=L^S(s,\Pi)\,L^S(s,\Pi,\wedge^3),
\end{equation}
the function $L^S(s,\Pi,\wedge^3)$ is meromorphic on $\C$, and
\begin{equation}\label{cube:order}
 p_3^S(\Pi)=N(\Pi)-m_{\mathbf 1}(\Pi).
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{cube:id}(2), for almost all $v$ the class $c(\Pi_v)$ is
conjugate to its inverse and has determinant $\eta_v(\varpi_v)$, since
$\cC_v$ is the nonidentity component exactly when $v$ is inert. The
isobaric representations $\Pi$ and $\Pi^\vee$ thus have the same Satake
classes almost everywhere, and $\Pi^\vee\simeq\Pi$ by
\cite[Theorem (4.4)]{JS}. The idele class characters $\omega_\Pi$ and
$\eta$ agree at almost all places, hence are equal.

By Lemma~\ref{cube:id}, $r^\vee\simeq r$ and
$r\otimes r^\vee\simeq r\oplus\wedge^3 r$. Taking Euler factors at
$v\notin S$ gives \eqref{cube:euler} for $\Re s$ large; in the split
case this is the identity in \cite[(9.3)]{Gan}. The quotient
$L^S(s,\Pi\times\Pi^\vee)/L^S(s,\Pi)$ is meromorphic on $\C$, and
\eqref{cube:order} follows from Lemma~\ref{cube:rs}.
\end{proof}

\begin{corollary}\label{cube:cor}
Condition {\rm(2)} of Theorem~\ref{main} implies condition {\rm(1)}.
More precisely, if $m_{\mathbf 1}(\Pi)=0$ and $c(\Pi_v)\in r(\cC_v)$ for
all $v$ outside an admissible set $S$, then $p_3^S(\Pi)=N(\Pi)$.
\end{corollary}

\begin{remark}\label{cube:signed}
Suppose that $E$ is a field. Besides $r$ the adjoint representation of
$\PGL_3(\C)$ has exactly one other extension to $\LH$, namely
$r'=r\otimes\eta$, where $\eta$ is regarded as the nontrivial character
of $\operatorname{Gal}(E/F)$. Since $r'(s)=\eta_v(\varpi_v)r(s)$ for
$s\in\cC_v$, the weak lifts with respect to $r'$ are the twists
$\Pi\otimes\eta$ of the weak lifts with respect to $r$, and
Theorem~\ref{main} applies to them after this twist. In the
corresponding criterion the exterior cube $L$-function is replaced by
$L^S(s,\Pi',\wedge^3\otimes\eta)$ and the excluded summand is the
character $\eta$. The eigenvalues of $r'(t(x)\theta)$ are the negatives
of \eqref{cube:inert}. Squaring a Frobenius class does not distinguish
$r$ from $r'$.
\end{remark}

\section{Spherical unitarity for \texorpdfstring{$E_8$}{E8}}
\label{sec:unitary-restriction}

Let $k$ be a nonarchimedean local field of characteristic zero,
with residue cardinality $q$. Let $G$ be split of type $E_8$ and let
$M$ be the Levi of type $A_7$ obtained by deleting the second node.
For $t=\operatorname{diag}(t_1,\ldots,t_8)\in\GL_8(\mathbb C)$ write
$[t]\in\widehat M=\GL_8(\mathbb C)/\mu_3$ for its class.
Denote by $J_s(t)$ the irreducible spherical representation of $G(k)$
with Satake parameter
\[
                         q^{s\omega_2}[t].
\]
Here $\omega_2$ is the second fundamental coweight of $\widehat G$.
Inversion takes this parameter to $q^{-s\omega_2}[t^{-1}]$ in
the same Weyl orbit, since $-1\in W(E_8)$.

In this section and the next we assume that
\begin{equation}\label{eq:unitary-range}
 \{t_1,\ldots,t_8\}=\{t_1^{-1},\ldots,t_8^{-1}\},\qquad
 q^{-1/2}<|t_i|<q^{1/2}.
\end{equation}
The equality in \eqref{eq:unitary-range} is an equality of multisets.
The determinant $D$ of $t$ is $1$ or $-1$ and determines the lift
from $[t]$, since $\zeta\mapsto\zeta^8$ is an automorphism of $\mu_3$.
We shall show that $J_2(t)$ is never unitarizable, and that
unitarizability of $J_1(t)$ puts $t$ in the adjoint image on the
component prescribed by $D$. The assertion for $J_1(t)$ will be used in Proposition~\ref{glob:unit}.

\subsection{Roots and parameters}

We number the vertices of the Dynkin diagram so that its edges
are $13,24,34,45,56,67,78$. In the character lattice of the dual torus take the simple roots on
the chain $1,3,4,5,6,7,8$ to be the successive differences
$\epsilon_i-\epsilon_{i+1}$ of the coordinate characters on the
covering torus. Put $\alpha_2=-\epsilon_1-\epsilon_2-\epsilon_3$.
These roots span
\[
 \Lambda=\{y\in\mathbb Z^8:\textstyle\sum y_i\equiv0\pmod3\},
 \qquad (y,z)=y\cdot z-\tfrac19(\textstyle\sum y_i)(\textstyle\sum z_i).
\]
Their Gram matrix is the Cartan matrix of $E_8$. The level of $y$
is $y(\omega_2)=-\sum y_i/3$. Write
\[
 t_i=u_i q^{x_i},\qquad |u_i|=1,\quad x_i\in\mathbb R,\quad
 \sum x_i=0,\qquad \lambda=s\omega_2+x.
\]
On the three positive levels we obtain the following roots.
\begin{equation}\label{eq:root-levels}
\begin{array}{c|c|r|c|c}
 &\rho &\# & \rho([t]) & \rho(\lambda)\\ \hline
 1 & -\sum_{j\in J}\epsilon_j,\ |J|=3 &56
   &(\prod_{j\in J}t_j)^{-1} & s-\sum_{j\in J}x_j\\
 2 & -\sum_{j\notin I}\epsilon_j,\ |I|=2 &28
   &(\prod_{i\in I}t_i)/D & 2s+\sum_{i\in I}x_i\\
 3 & -\sum_j\epsilon_j-\epsilon_i &8
   &(Dt_i)^{-1} & 3s-x_i
\end{array}
\end{equation}
In fact a root of positive level $j$ has squared Euclidean length
$2+j^2$. Cauchy--Schwarz implies $j\le4$, with equality requiring
every entry to be $-3/2$. For $j=1,2,3$ we have
$\sum y_i(y_i+1)=(j-1)(j-2)$. Hence for $j=1,2$ all entries are $0$
or $-1$, and for $j=3$ one entry is $-2$ and the others $-1$.
The alternative of one $+1$ would contradict the sum $-9$.
Together with their negatives and the $56$ differences, the listed
vectors account for the $240$ roots. Consequently, for
$V=\mathbb C^8$, the three graded pieces of the dual nilradical
pulled back to $\GL(V)$ are
\[
 \bigwedge^3 V^*,\qquad \bigwedge^6 V^*,\qquad
 \det^{-1}\otimes V^*.
\]

\subsection{Reduction to real infinitesimal character}

Put $u=[\operatorname{diag}(u_i)]$ and
\[
 C=Z_{\widehat G}(u),\qquad \mathfrak c=\Lie C,\qquad
 \mathfrak c_j(\lambda)=\{X\in\mathfrak c:[\lambda,X]=jX\}.
\]
We recall the homogeneous completion of a nilpotent element.
Let $\mathfrak m$ be a complex reductive Lie algebra with semisimple
element $\lambda'$, and let $e\in\mathfrak m$ satisfy
$[\lambda',e]=e$.
If $e\ne0$, it is nilpotent since it has degree one. Start with any
Jacobson--Morozov triple $(e,h_0,f_0)$ in $\mathfrak m$.
Let $f_1$ be the component of $f_0$ of degree $-1$ and put $h=[e,f_1]$.
Then $[h,e]=2e$ by projection to degree one. The difference $h-h_0$
lies in $\ker(\operatorname{ad}e)\cap\operatorname{im}(\operatorname{ad}e)$,
a sum of highest weight spaces of strictly positive $h_0$-weight.
If its lowest term is $Y_j$ of weight $j$, conjugation by
$\exp(\operatorname{ad}(Y_j/j))$ fixes $e$ and eliminates that term.
Iteration conjugates $h$ to $h_0$ and proves that $(e,h)$ extends
to a triple. Its third entry $f$ is unique because
$\ker(\operatorname{ad}e)$ has no $h$-weight $-2$.
As $[\lambda',h]=0$, projection of $f$ to degree $-1$ preserves
the triple relations, hence fixes $f$. This proves compatibility.
For $e=0$ use the zero triple.

Taking $\mathfrak m=\mathfrak c$ and $\lambda'=\lambda$ gives the
completion used in the following bound for arbitrary elliptic $u$
and real $\lambda$ in the dual torus and its Lie algebra, respectively.

\begin{lemma}\label{lem:centralizer-bound}
Suppose the spherical representation of parameter $u q^\lambda$ is
unitarizable. Take $e$ in the open $Z_C(\lambda)^\circ$-orbit
on $\mathfrak c_1(\lambda)$ and complete $e$ to a triple $(e,h,f)$
in $\mathfrak c$ with $[\lambda,h]=0$, $[\lambda,f]=-f$.
For $e=0$ take the zero triple. Then every eigenvalue of
$\operatorname{ad}(\lambda-h/2)$ on
$\mathfrak z_{\mathfrak c}(e,h,f)$ has absolute value less than $2$.
\end{lemma}

\begin{proof}
Since $\widehat G$ is simply connected, $C$ is connected by
Steinberg's centralizer theorem. Its roots are those with
$\alpha(u)=1$ and its simple factors have type $A$, $D$ or $E$.
The stabilizer of $u$ in $W$ is $W(C)$, so no extension by diagram
automorphisms occurs in the reduction at $u$
\cite[Theorem~2.4.1 and Remarks~2.4.2(1)]{BC3}.

Choose an Iwahori subgroup inside the hyperspecial subgroup.
For the following Hecke algebra calculation take Iwahori volume
one. The finite generators $T_i$ satisfy
$(T_i-q)(T_i+1)=0$, and the hyperspecial vectors are their simultaneous
$q$-eigenvectors. The Iwahori module is irreducible and unitary.
Indeed, a nonzero Iwahori fixed vector generates the representation,
and averaging translates back to the fixed space amounts to acting
by the Iwahori algebra. The adjoint on that algebra comes from
inversion and complex conjugation.

Apply the isomorphism $\Phi$ of the central reductions in
\cite[Proposition~4.1 and Theorem~4.3]{BM}, or
\cite[Proposition~2.5.2 and Theorem~2.5.3]{BC3}.
The graded algebra on $Wu$ has idempotents $E_\sigma$,
$\sigma\in Wu$, permuted by its Weyl group elements $t_w$.
Set $r=\log\sqrt q$. For a simple root $\alpha$ put $a=\alpha$ as
a linear function on the logarithm space and $b=\alpha(\sigma)$.
Since the coroots are primitive, $s_\alpha\sigma=\sigma$ holds
precisely when $b=1$. By \cite[(4.5), pp.~619--621]{BM},
\[
 \Phi(T_\alpha+1)=(t_{s_\alpha}+1)F_\alpha,\qquad
 F_\alpha=\sum_{\sigma\in Wu} E_\sigma
 \begin{cases}
 \dfrac{be^{a+2r}-1}{be^a-1},& b\ne1,\\[4pt]
 \dfrac{e^{a+2r}-1}{a+2r}\dfrac{a}{e^a-1},& b=1 .
 \end{cases}
\]
Indeed the graded denominator in the reduction is $1$ off the
fixed points of $s_\alpha$ and $1+2r/a$ on the fixed points.
Its equality at $\sigma$ and $s_\alpha\sigma$ allows us to take
$t_{s_\alpha}+1$ out on the left. When $b\ne1$, $b e^y$ cannot
equal one for real $y$. When $b=1$, the apparent singularities
at $a=0,-2r$ are removable with nonzero values. Thus
$(t_{s_\alpha}-1)\Phi(T_\alpha+1)=0$ on the central reduction,
even at singular characters. Since $(T_\alpha+1)v=(q+1)v$, a nonzero hyperspecial
vector $v$ is $W$-invariant in the graded module. Consequently $E_u v\ne0$
by transitivity, and $E_uv$ is fixed by $W(C)$.

To see the effect of the reduction on invariant forms, recall
\cite[Proposition~2.6.1 and Corollary~2.6.2]{BC3}.
The central character is Hermitian since the Iwahori module is
unitary. Thus the involutions descend to the
central reductions. The transported involution is $A\mapsto m A^*m^{-1}$ with
$m=m^*$ invertible, by \cite[Theorem~5.7 and Corollary~5.8]{BM}.
One can see preservation of positivity directly. In the fixed graded
module scale both the polynomial generators and $r$ by $d\in[0,1]$.
This substitution commutes with the graded involution by \cite[(2.6.3)]{BC3}.
Write $m_d$ for the action of
\[
 m=\Phi(T_{w_0})\Big(\prod_{\alpha>0}F_\alpha\Big)^{-1}t_{w_0}
\]
at scale $d$, with $F_\alpha$ defined by the same ratios.
Since the ratios are analytic units, also on generalized weight
spaces, these operators are continuous and invertible through $d=0$.
At $d=0$ all factors $F_\alpha$ equal one and the finite generators
act by the simple reflections, so $m_0=1$.
If $P$ is the original positive form,
$B(v,w)=P(v,m_1w)$ is nondegenerate and Hermitian, since
$m_1$ is fixed by the transported involution. For every $A$ in
the graded algebra,
\[
 B(Av,w)=P(v,m_1 A^*m_1^{-1}m_1 w)=B(v,A^*w).
\]
By \cite[Corollary~5.8]{BM} at the scaled parameter, each $m_d$
is therefore $B$-self-adjoint. The forms
$B(v,m_d^{-1}w)$ have constant signature and equal $P$ at $d=1$.
Hence $B$ is positive.

The corner $E_u$ is self-adjoint. By the matrix decomposition
of \cite[Theorem~2.4.1]{BC3} it carries an irreducible unitary
spherical module for the graded algebra of $C$. In this corner the
correction terms of the graded involution run over the positive roots
of $C$ alone. Every nonzero coefficient in the graded cross relations
is $2r=\log q$ by \cite[(2.3.4)--(2.3.8)]{BC3}. Dividing logarithms by
$\log q$ gives parameter one and real central character $W(C)\lambda$.
The central polynomial algebra acts by scalars and the remaining
algebra separates over the simple factors. Irreducibles at the fixed
central character are tensor products, as is seen by passing to the
finite-dimensional semisimple quotients. Each factor is spherical
and unitary.

We now use the classification for the graded spherical module.
By \cite{BCP} the open orbit exists and its saturation is
the nilpotent orbit attached to $\lambda$. The real semisimple element
$\nu=\lambda-h/2$ centralizes the triple. It is hyperbolic since
$\lambda$ and $h$ are commuting hyperbolic elements. Conjugating the
triple and then $\nu$ in its centralizer puts this decomposition in
the form used in \cite{BCP}. In particular, the orbit is
recomputed at each parameter on a wall. The spherical formulation
in \cite{BCP} incorporates the Iwahori--Matsumoto involution
relating the spherical and generic statements.

On each simple factor $\nu$ lies in the zero complementary series of
the Lie algebra of the triple centralizer, except for a possible
enlargement for $4A_1$ in $E_8$. This is the necessary inclusion in
\cite{BCP},
\cite[Theorem~3.2]{Bar} and \cite[\S\S5.1, 5.8--5.9]{BC}. For $A_2+3A_1$ in $E_7$ and for $A_4+A_2+A_1$,
$A_4+A_2$, $D_4(a_1)+A_2$, $A_3+2A_1$ and $A_2+2A_1$ in $E_8$
the exceptional series are smaller. The assertion concerns roots of the
connected centralizer of the triple, irrespective of its component
group. The center of its Lie algebra contributes only zero to the adjoint
spectrum.
In \cite[\S\S1.3, 5.1]{BC} the zero complementary series is that of
the graded Hecke algebra constructed from the root system of
$\mathfrak z_{\mathfrak c}(e,h,f)$, and the regions of
\cite[\S\S3.3--3.4]{BC} are written in the roots of this complex
Lie algebra. Their values on $\nu$ are the eigenvalues of
$\operatorname{ad}(\lambda-h/2)$ in the statement. For the
non-simply-laced factors we use roots of this Lie algebra, equivalently coroots on
the group side. For example, in the $G_2$ coordinates of
\cite[\S3.4]{BC} we have
\[
 (\tfrac23,-\tfrac13,-\tfrac13)
 \cdot(\nu_1,\nu_1+\nu_2,-2\nu_1-\nu_2)=\nu_1,
\]
where the vector on the left is the short simple root.
Its coroot would take the value $3\nu_1$.

We record the bounds for the zero complementary series. In the coordinates of
\cite[\S\S3.3--3.4]{BC}, the absolute coordinates for $A$ up to
translation and for $C$ are less than $1/2$, and those for $B,D$
are less than $1$. All root values therefore have absolute value
less than $2$. For $G_2$ the highest value $3\nu_1+2\nu_2$ is less
than $1$ or is at most $2(2\nu_1+\nu_2)<2$. For $F_4$ the highest
value $2\nu_1$ is less than $1$ or satisfies
$\nu_1\le\nu_1+\nu_2+\nu_3-\nu_4<1$.

For type $E$ use the positive roots numbered in \cite[\S7.2.4]{BC}.
For each region in the order of \cite[\S\S7.2.1--7.2.3]{BC}, the
following entries specify $\beta,\gamma$ of value less than $1$.
A single root is taken twice.
\[
\begin{array}{c|l}
 E_6&36,\ 34\\
 E_7&63,\ 61,\ 58,\ 54,\ (47,48),\ 59,\ 54,\ (47,48)\\
 E_8&120,\ 113,\ 109,\ (91,92),\ (91,92),\ (91,92),\ 104,\ 104,\\
    &118,\ 110,\ 105,\ 116,\ 106,\ 99,\ 99,\ 114
\end{array}
\]
In each entry $\beta+\gamma-\theta$ has nonnegative simple
coordinates, where $\theta$ is the highest root. This follows by
substitution from \cite[\S7.2.4]{BC}. In the same order, the
highest roots have simple coordinates
\[
 (1,2,2,3,2,1),\qquad (2,2,3,4,3,2,1),\qquad (2,3,4,6,5,4,3,2).
\]
For both pairs of distinct roots the sum is $\theta+\alpha_7$.
Dominance proves the strict bound also where some simple roots
vanish on the parameter.

Finally in the $4A_1$ case \cite[\S6.4.1]{BC} writes the residual part as
\[
  (0,0,a,a,b,b,d-c,d+c),\qquad 0\le a\le b\le c\le d,
  \qquad a+d<1,\quad b+c<1
\]
where we retain only necessary inequalities common to both regions.
Roots supported on two coordinates have absolute value at most
$\max(2d,b+c+d)<2$, and half-integral roots at most $a+b+d<2$ since $a+d<1$ and $b<1$.
This bounds even the ambient eigenvalues in this exceptional case.
\end{proof}

\subsection{A commuting root subgroup}

\begin{lemma}\label{lem:commuting-root}
Suppose a root $\rho$ of $C$ satisfies $|\rho(\lambda)|\ge2$.
If its root $\mathfrak{sl}_2$ commutes with a member $e$ of the open
orbit in $\mathfrak c_1(\lambda)$, then the spherical representation
with parameter $u q^\lambda$ is not unitarizable.
\end{lemma}

\begin{proof}
Work in the reductive centralizer $\mathfrak m$ of the root
$\mathfrak{sl}_2$, with grading element
$\lambda'=\lambda-\rho(\lambda)\rho^\vee/2$. Its action on
$\mathfrak m$ agrees with that of $\lambda$.

Complete $e$ to a homogeneous triple in $\mathfrak m$ by the
construction above.

In the presence of $\rho$ the triple centralizer now contains both
root spaces of $\pm\rho$, with residual eigenvalues
$\pm\rho(\lambda)$. Apply Lemma~\ref{lem:centralizer-bound}.
\end{proof}

We apply the lemma to \eqref{eq:unitary-range}. For $s=1$, the Levi
roots have absolute values on $\lambda$ less than
one. The first positive level has values greater than $-1/2$ and
the other two have values greater than one. Thus by \eqref{eq:root-levels}
\begin{equation}\label{eq:c1-full}
 \mathfrak c_1(\omega_2+x)
    =\left(\bigwedge\nolimits^3 V^*\right)^t .
\end{equation}
The two conditions on a triple are $\prod_{j\in J}u_j=1$ and
$\sum_{j\in J}x_j=0$. Changes of basis within a $t$-eigenspace commute
with $u$ and $x$. If the two entries indexed by $I$ have product $D$, the level-two
root omitting $I$
belongs to $C$ and has value $2$ on $\lambda$.
Write $\rho_I$ for this root and $\rho_J$ for a level-one root.
Then
\[
                (\rho_I,\rho_J)=|J\setminus I|-6\cdot3/9=1-|I\cap J|.
\]
Consequently, if every triple supporting $e$ meets $I$ exactly once,
the root $\mathfrak{sl}_2$ commutes with $e$. In fact orthogonal roots
in this simply laced system have neither sum nor difference a root.

\subsection{The split case}

For $D=1$ the multiplicities of $1$ and $-1$ are even, so
the eight entries form four reciprocal pairs. We write $ijk$ for
the exterior product of the covectors with these indices in an
eigenbasis.

\begin{theorem}\label{thm:split-restriction}
Suppose \eqref{eq:unitary-range} holds and $D=1$. If $J_1(t)$ is
unitarizable, the multiset of entries of $t$ is
\begin{equation}\label{eq:split-spectrum}
  \{1,1,a,a^{-1},b,b^{-1},ab,(ab)^{-1}\}
\end{equation}
for some $a,b\in\mathbb C^\times$.
\end{theorem}

\begin{lemma}\label{lem:one-index}
Unless \eqref{eq:split-spectrum} holds, for $e$ in a dense open
subset of $(\bigwedge^3 V^*)^t$ there are an eigenbasis and a
reciprocal pair of indices meeting every nonzero coordinate of $e$
exactly once.
\end{lemma}

\begin{proof}
Let $m$ denote the multiplicity of $1$. If $m=2$, a supporting
triple outside the two fixed indices would take one member of
each remaining pair. The product condition would then imply
\eqref{eq:split-spectrum}. The two fixed indices cannot occur together in
one triple, so together they form the desired pair.

For $m=4$ let $U$ be the space of fixed covectors, with the other
pairs indexed by $56,78$. If these two pairs coincide up to inversion,
take $b=1$ in \eqref{eq:split-spectrum}. Otherwise every invariant form
is $d+p\wedge56+r\wedge78$, with $d\in\bigwedge^3 U$ and $p,r\in U$.
This includes a pair of minus ones. The support $U_0$ of a general $d$
is a three-space. For general $p,r$ the plane they span meets $U_0$
in a line. Take that line as the third coordinate and $p$ as the
fourth, completing the first three coordinates inside $U_0$.
The support is contained in $123,456,378,478$, each meeting $34$
once.

For $m=6$ the form is $d+p\wedge78$ with $\dim U=6$.
A general $d$ can be written $123+456$. The differential of the
orbit map there fills the two mixed exterior summands by the two
off-diagonal blocks, and the two pure lines by the traces.
Choose the first and fourth coordinates along the projections of
$p$ to these two three-spaces. The only possible triples are then
$123,456,178,478$, each meeting $14$ once. The case $m=8$
is already in \eqref{eq:split-spectrum}.

Suppose $m=0$. A supporting triple must come from distinct reciprocal
pairs. If no pair meets every allowed triple, each set of three pairs
admits a choice of representatives with product one. Write the
multiplicative group additively and call the four representatives
$a,b,c,d$, considered up to independent changes of sign. None is zero.
If two coincide up to sign, say $c=d=z$, the relations using both
of them force
$a,b=\pm2z$. Then a relation using $a,b,z$ forces $z=\pm4z$,
so $z$ has order three or five. If all four classes modulo sign are
distinct, the relations using $a,b$ allow $c=a+b$, $d=a-b$.
Since $c+d=2a$ and $c-d=2b$, the two remaining relations require
\[
 (3a=0\ \text{or}\ a=\pm2b),\qquad
 (3b=0\ \text{or}\ b=\pm2a).
\]
If either has order three then both belong to the group of third roots of
unity. Otherwise $a=\pm4a$ and all four lie in a
cyclic group of order three or five. Neither group has four nonzero
classes modulo sign.

For order three the two eigenspaces have dimension four. The
invariant form is a sum of two three-forms, one on each, and has
general form $123+567$. Take $15$. For order five assign to
$12,34,56,78$ the eigenvalues $z,z^{-1},z^2,z^{-2}$ with $z$
a primitive fifth root. Each triple uses an equal-entry pair and
one index from another block. Each of the four possible volume
lines is multiplied by a vector in a different two-space.
A basis adapted to these vectors leaves only $127,345,561,783$.
The pair $13$ meets each of these triples once.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:split-restriction}]
If \eqref{eq:split-spectrum} fails, take $e$ in the intersection of
the open orbit in \eqref{eq:c1-full} with the dense open set of
Lemma~\ref{lem:one-index}. In the corresponding eigenbasis the
level-two root omitting the indicated pair has value $2$ on
$\lambda$ and its root $\mathfrak{sl}_2$ commutes with $e$. This
contradicts Lemma~\ref{lem:commuting-root}.
\end{proof}

\begin{corollary}\label{cor:shift-two}
Under \eqref{eq:unitary-range} with $D=1$, $J_2(t)$ is
not unitarizable.
\end{corollary}

\begin{proof}
For $s=2$, by \eqref{eq:root-levels} the only possible contributors
to $\mathfrak c_1(\lambda)$ are triples with
\[
             \sum_{j\in J}x_j=1,\qquad \prod_{j\in J}u_j=1.
\]
All three $x_j$ are positive since any two sum to less than one.
There are at most four positive indices. If the family of triples
is nonempty and has at most three members, they share an index.
Its reciprocal mate occurs in none of the triples. If all four
triples occur, comparison of their products, each equal to $q$,
forces equality of the four eigenvalues. Any nonzero three-form
in dimension four is decomposable, so we may choose an eigenbasis
in which a member of the open orbit has a single nonzero coordinate.
We can again use one index of this triple and its reciprocal mate.
If $\mathfrak c_1(\lambda)=0$, take any reciprocal pair. In all
cases the level-two root omitting the pair has value $4$ and its
root $\mathfrak{sl}_2$ commutes with an open orbit representative.
The assertion follows from Lemma~\ref{lem:commuting-root}.
\end{proof}

\section{Spherical unitarity at inert places}\label{sec:inert}

We now consider the case $D=-1$. The argument with commuting
root subgroups also applies to roots of level three. Together with
a calculation of the Hermitian form on the spherical module for
the remaining multiplicities of $1$ and $-1$, it proves the
following analogue of Theorem~\ref{thm:split-restriction}.

\begin{theorem}\label{thm:restriction}
Suppose \eqref{eq:unitary-range} holds and $D=-1$.
If $J_1(t)$ is unitarizable, the multiset of entries of $t$ is
\begin{equation}\label{eq:natural}
 \{1,-1,a,a^{-1},-a,-a^{-1},-a^2,-a^{-2}\}
\end{equation}
for some $a\in\mathbb C^\times$. Under the same size, determinant
and inversion hypotheses, $J_2(t)$ is not unitarizable.
\end{theorem}

\subsection{Invariant forms and multiplicities}

Write $p,n$ for the respective multiplicities of $1,-1$, and
$P_+,P_-$ for the corresponding spaces of covectors. Both
multiplicities are odd. For a level-three root $\rho_i$ and a
level-one root $\rho_J$ as in \eqref{eq:root-levels}, we have
\[
 \rho_i=-\sum_j\epsilon_j-\epsilon_i,\qquad
 (\rho_i,\rho_J)=3+\mathbf 1_{i\in J}-9\cdot3/9=\mathbf 1_{i\in J}.
\]
If $t_i=-1$, then $\rho_i$ belongs to $C$ and
$\rho_i(\lambda)=3s$. Hence if for $s=1$ or $2$ an open orbit
representative has no coordinate involving $i$,
Lemma~\ref{lem:commuting-root} excludes unitarity at that $s$. At $s=2$, every index of a
degree-one triple has positive exponent, by the calculation in
Corollary~\ref{cor:shift-two}. Thus all these triples avoid any
chosen index of eigenvalue $-1$, proving the last assertion of
Theorem~\ref{thm:restriction}.

\begin{lemma}\label{lem:remaining}
If $J_1(t)$ is unitarizable, then either \eqref{eq:natural} holds,
or the list is one of
\begin{align}
 &\{1^p,(-1)^n,a,a^{-1},-a,-a^{-1}\},
   \quad (p,n)=(3,1),(1,3),\quad a\ne\pm1,
     \label{eq:paired}\\
 &\{1^5,(-1)^3\}.\label{eq:signs}
\end{align}
Here powers of the two signs indicate multiplicities.
\end{lemma}

\begin{proof}
By \eqref{eq:c1-full} we may work with general invariant
three-forms. The open conditions imposed below have nonempty
intersection with the open orbit, since the ambient space is a
vector space. All changes of basis are within eigenspaces of $t$.

First let $p=n=1$. Write the remaining six entries in three
reciprocal pairs. If no two of the six have product $-1$, then
no invariant triple uses the negative sign. Lemma~\ref{lem:commuting-root} applies at level three. If no invariant triple avoids both signs,
each supporting triple uses exactly one of the two, since it
cannot use both. The level-two root omitting the two signs
contradicts Lemma~\ref{lem:commuting-root}.

Suppose then that two entries outside the signs have product
$-1$, and a triple outside the signs has product one. The two
entries necessarily lie in distinct reciprocal pairs. The two reciprocal pairs
are $a,a^{-1}$ and $-a,-a^{-1}$. The triple uses one member of
each of the three pairs, as otherwise the remaining member is
$1$. The product of its first two members is one of
$-1,-a^2,-a^{-2}$. The third member is not $-1$. Hence the
last pair is $-a^2,-a^{-2}$. This argument includes coincident
pairs and torsion.

Suppose $p=1$, $n\ge3$. Among the remaining entries there are at
most two reciprocal pairs. If two entries there have product $-1$, both pairs occur and
the list has the form \eqref{eq:paired}. Otherwise the dependence on
$P_-$ is entirely through $p_1\wedge\beta$, with $p_1$ a generator
of $P_+$ and $\beta\in\bigwedge^2P_-$. An alternating tensor in
odd dimension is supported on a proper subspace, so some negative
index is missed. For $n=1$, $p\ge3$, either two entries outside the
signs have product $-1$, which implies \eqref{eq:paired}, or the
negative index is missed outright.

For $p=n=3$ write $u_1,u_2,u_3$ and $v_1,v_2,v_3$ for bases of
$P_+,P_-$, and $w,w'$ for the two remaining covectors.
The invariant space is
\[
 \bigwedge^3 P_+\ \oplus
 (P_+\otimes\bigwedge^2 P_-)\ \oplus
 (P_+\wedge w\wedge w').
\]
For a general form take $u_1$ along the coefficient of $ww'$.
The $P_+\otimes\bigwedge^2P_-$ component has full rank, so the
coefficients in $\bigwedge^2P_-$ of $u_1,u_2,u_3$ are a basis.
They can be taken to be $v_2v_3,v_3v_1,v_1v_2$ since
$g\mapsto\det(g)g^{-\mathsf t}$ is onto $\GL_3(\mathbb C)$.
Here juxtaposition denotes exterior product. Every resulting
triple meets $\{u_1,v_1\}$ once. The eigenvalues on these two indices have product $-1$ and the
level-two obstruction applies. Finally $(3,5)$ is
\eqref{eq:natural} with $a=1$, and $(5,3)$ is \eqref{eq:signs}.
\end{proof}

\subsection{The spherical Hermitian form}

We recall the signature criterion in the normalization needed here.
On the graded algebra of $C$, choose a positive system for which
$\lambda$ is dominant. On its semisimple part, let $w_0$ be the
longest element. A necessary condition for unitarity is that
$w_0\lambda=-\lambda$, and any real central component must vanish.
When this condition holds, the long intertwining operator on the
principal series of parameter $\lambda$, normalized to be one on
the trivial Weyl type, represents the Hermitian form. Its image is
the spherical quotient and its kernel is the radical of the form.
In particular, at singular as well as regular parameters the
operator must be positive semidefinite on each Weyl type
\cite{BCP}. By
\cite{BCP} and \cite[(3.1.3)]{BC}, the factor
for a simple reflection $S_j$ at current simple root value $h$
is
\[
                         \frac{1+h S_j}{1+h}.
\]
We may therefore test positivity on the permutation representation
on the root system $R$ of $C$. With the coordinate vectors
orthonormal this is an orthogonal sum of Weyl types, and the above
product acts on every summand by the same group algebra element.

In \eqref{eq:paired}, write $a=U q^d$, $|U|=1$, choosing $0\le d<1/2$ by inversion.
The change $a\mapsto-a$ leaves the list unchanged.
The three possibilities for the phase are
\[
 *:\ U^2\ne\pm1,\qquad i:\ U^2=-1,\qquad 1:\ U^2=1.
\]
In the last two cases we can take $U=i,1$, respectively.
For the endpoint $d=0$ we allow $a=\pm1$ in the paired lists.
For $U=1,d=0$ the list corresponding to $(3,1)$
is $\{1^5,(-1)^3\}$, which is \eqref{eq:signs}, and for $(1,3)$ it
is $\{1^3,(-1)^5\}$, which is \eqref{eq:natural} with $a=1$. For $(3,1)$,
$U=i,d=0$ is already \eqref{eq:natural} with $a=i$.
For $(1,3)$ we must exclude $U=i,d=0$ as well.

With $s=1$ and the ordering of \eqref{eq:paired} put
\[
 \delta=(0^p,1^n,0,0,1,1),\qquad v=(0^{p+n},1,-1,1,-1).
\]
In \eqref{eq:signs} take $\delta=(0^5,1^3)$ and $v=0$.
For any root $r$ of the ambient group set
$b_r=-\sum r_j/3$, $c_r=r\cdot v$. The roots of $C$ and their
evaluations are
\begin{equation}\label{eq:subsyst}
 R=\{r:(-1)^{r\cdot\delta}U^{c_r}=1\},\qquad r(\lambda)=b_r+c_r d .
\end{equation}
By \eqref{eq:root-levels}, $|c_r|\le2$. In case $*$ precisely the roots with $c_r=0$ and
$r\cdot\delta$ even occur. Thus no other phase, of finite order or
otherwise, changes this calculation. In case $*$, $v$ annihilates all roots of $C$. For $d>0$,
$\lambda$ then has a nonzero central component, since $v$ is
orthogonal to $\omega_2$. We include the calculation on the
semisimple part in this case, since it also applies at $d=0$.

\subsection{Signature calculations}

Order $R$ by its eight integer coordinates lexicographically, with
indices starting at zero. Take as positive roots those for which
$(b_r,c_r,r)>0$ in lexicographic order. This system refines the
order by evaluation at $\lambda$ for $0<d<1/2$ and is compatible
with dominance at zero. For $0<d<1/2$ the vanishing roots are
precisely those with $(b_r,c_r)=(0,0)$. Any other positive
system compatible with $\lambda$ is conjugate to this one by
the Weyl group of the vanishing roots. Conjugation permutes
the indices in our calculation.

List the indecomposable positive roots $\alpha_j$ in lexicographic
order and let $S_j$ permute $R$ by reflection in $\alpha_j$.
Start with $a_j=(b_{\alpha_j},c_{\alpha_j})$ and $M=1$ on
$\mathbb R^R$. As long as some $a_j>(0,0)$, take the first such
$j$, put $(b,c)=a_j$, and perform
\begin{equation}\label{eq:rec}
 \begin{aligned}
 M&\longleftarrow
  \begin{cases}
    (1+b S_j)M,& c=0,\\
    \big(2(1+z)+(2b+(2b+c)z)S_j\big)M,& c\ne0,
  \end{cases}\\
 a_k&\longleftarrow a_k-(\alpha_k,\alpha_j)(b,c)\quad\text{for all }k.
 \end{aligned}
\end{equation}
We put $d=z/(2(1+z))$, so $0\le z<\infty$. Each step increases length, since the simple
root pulled back through the preceding reflections is positive.
At the antidominant endpoint the omitted reflections forming the
longest element of the stabilizer have evaluation zero. This
follows also by counting positive roots of strictly positive
evaluation, each crossed once. The normalized factor is
$(1+(b+cd)S_j)/(1+b+cd)$. Thus \eqref{eq:rec} multiplies the
normalized product by a positive scalar for every $z\ge0$.
At zero the same full word for the Weyl group is valid, with
any further zero evaluations contributing the identity after
normalization. 

Write $M_Q$ for a principal submatrix with indices in the
displayed order. In all rows except the sixth set
$F(z)=\det M_Q$. Write $l$ for the number of steps in \eqref{eq:rec}
and $m$ for the number with $c\ne0$. The last column lists the
degrees of the strictly negative coefficients of $F$, all
remaining coefficients being zero.
\begingroup
\setlength{\arraycolsep}{3.6pt}
\[
\begin{array}{ccc|crrr|l|r}
 p&n& U& R&|R| & l & m & Q & [i_{\min},i_{\max}]\\\hline
 3&1& * &A_3+D_4&36 &15 &0&4,13,22 &[0,0]\\
 3&1& i &A_3+D_5&52 &23 &8&8,7,10,41 &[2,30]\\
 3&1& 1 &D_8&112&53 &38&2,0,16,29 &[4,152]\\
 1&3& * &2A_1+D_5&44 &19 &0&0,28,33 &[0,0]\\
 1&3& i &A_3+D_5&52 &23 &4&0,20,31 &[0,12]\\
 1&3& 1 &A_1+E_7&128&61 &42&Q_0 &[2,44]\\
 5&3& - &D_8&112&43 &0&0,8,12 &[0,0]
\end{array}
\]
\endgroup
For the sixth row put
\[
 Q_0=(24,4,123,26,6,121,69,65,62,86,7,120,1),
 \qquad M_{Q_0}=A+zB+\cdots .
\]
Write $I$ for the first twelve positions. With $H=A_{I,I}$,
solve
\[
 y_{13}=1,\quad H y_I=-A_{I,13},\qquad
 w_{13}=0,\quad H w_I=-(By)_I .
\]
Then $H$ is invertible and $Ay=0$. Take
$F(z)=Y^{\mathsf t} M_{Q_0}Y$ with $Y=(1+z)y+zw$.
The choice of $w$ cancels the first variation of $M_{Q_0}Y$ on
$I$. The least common denominator of $y,w$ is
$61090255200994394112$.

The selected columns suffice to verify the table.
Initialize each column at its coordinate vector. At a step
$(j,b,c)$ put $r'=r-(r,\alpha_j)\alpha_j$ for each $r\in R$.
If $c=0$ replace the row polynomial $f_r$ by $f_r+b f_{r'}$.
Otherwise the new coefficient of degree $h$ is
\[
 2 f_{r,h}+2b f_{r',h}+2 f_{r,h-1}+(2b+c) f_{r',h-1},
\]
with missing entries zero. All updates use the old column.
Retain rows $Q$ after the last step, expand determinants by the
first row, or apply the two linear solves above. For example, the
first row of the table has determinant $-12524124635136$.
An alternative exact calculation is to evaluate the product at
consecutive integers starting at zero. Since the entries have
degree at most $m$, a bound for $\deg F$ is $m|Q|$ for the minors
and $m+2$ for the quadratic form. With $N$ equal to the applicable
bound and $\Delta f(z)=f(z+1)-f(z)$, use
\[
                   F(z)=\sum_{j=0}^N \Delta^j F(0)\binom zj.
\]
The ancillary program \texttt{verify.py} uses this formula, clearing
the denominators of $y,w$ before evaluation. It chooses at each
step a simple root of largest positive value at $d=1/7$. This
changes the reduced expression but leaves the normalized product
unchanged. The omitted scalar also agrees, since the same positive
roots of nonzero evaluation occur exactly once.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:restriction}]
A positive semidefinite matrix has nonnegative principal minors
and nonnegative quadratic form on every subspace. For $z>0$ all
seven rows contradict this condition, since $F(z)<0$. Where $d=0$ is to
be excluded the constant coefficient is strictly negative as well. These are the two rows with $U=*$, the row $(1,3,i)$ and the row of
\eqref{eq:signs}. In the three remaining rows, $F(0)=0$. At $d=0$ the
second and sixth rows belong to \eqref{eq:natural}, while the
third becomes the last row after permuting the entries.
Every surviving list in Lemma~\ref{lem:remaining} outside
\eqref{eq:natural} therefore contradicts positive semidefiniteness.
\end{proof}

\section{Eisenstein series induced from the cuspidal summands}
\label{sec:residues}\label{res:section}

We start with the cuspidal summands of an isobaric representation
and analyze all the polar hyperplanes through the point of induction.

\subsection{The group and the parabolic subgroup}
Let $G$ be the split group of type $E_8$ over $F$ with a fixed pinning,
maximal torus $T$ and simple roots $\alpha_1,\ldots,\alpha_8$ numbered
so that the edges of the Dynkin diagram are $13,34,45,56,67,78,24$. We
use the realization
\[
 X^*(T)=\{x\in\Z^8:\ |x|_1\in3\Z\},\qquad
 (x,y)=x\cdot y-\tfrac19|x|_1|y|_1,\qquad |x|_1=\sum_ix_i,
\]
in which the simple roots on the chain $1,3,4,5,6,7,8$ are
$e_i-e_{i+1}$, $1\le i\le7$, in this order, and
$\alpha_2=-e_1-e_2-e_3$. Write $\mathbf 1=(1,\ldots,1)$. The roots are
$\pm(e_i-e_j)$, the vectors $\pm\sum_{i\in I}e_i$ with $|I|=3$ or $6$,
and $\pm(\mathbf 1+e_i)$; all have norm $2$. Let $P=MN$ be the standard
maximal parabolic subgroup whose Levi factor $M$ has simple roots
$\alpha_i$, $i\ne2$. The fundamental weight of $P$ is
$\varpi=-3\cdot\mathbf 1$. A root $y$ of $N$ has \emph{level}
$j=(\varpi,y)=-|y|_1/3\in\{1,2,3\}$: the roots of $N$ are
\[
 -\sum_{i\in I}e_i\ \ (|I|=3,\ \text{level }1),\qquad
 -\sum_{i\in I}e_i\ \ (|I|=6,\ \text{level }2),\qquad
 -\mathbf 1-e_i\ \ (\text{level }3),
\]
in number $56$, $28$ and $8$. The group $M$ is identified with
$\GL_8/\mu_3$ in such a way that $x\in X^*(T)$ is the character
$\operatorname{diag}(t_1,\ldots,t_8)\mapsto\prod_it_i^{x_i}$, and we
use the homomorphism
\[
 \ell:M\longrightarrow\GL_8,\qquad[g]\longmapsto(\det g)\,g .
\]
It has finite central kernel, and $\GL_8=Z\cdot\ell(M)$ on points over
$F$, over each $F_v$, over $\A$ and over the integers of each $F_v$,
where $Z$ is the group of scalar matrices; in fact
$g=(\det g)^{-1}\ell([g])$. If $\mu=y-\frac19|y|_1\mathbf 1$ is the
coroot of a root $y$, then $\ell\circ\mu$ is the cocharacter $y$ of the
diagonal torus of $\GL_8$. Hence, for an unramified character $\chi_a$
of that torus with Satake parameter
$a=(a_1,\ldots,a_8)$,
\begin{equation}\label{res:coroot}
 (\chi_a\circ\ell)(\mu(\varpi_v))=a^y:=\prod_ia_i^{y_i}.
\end{equation}

\subsection{The cuspidal datum}
Let $\Pi$ be a unitary isobaric automorphic representation of
$\GL_8(\A)$. We list its cuspidal summands with repetition as
$\tau_1,\ldots,\tau_b$, with $\tau_i$ a unitary cuspidal automorphic
representation of $\GL_{d_i}(\A)$, realized on a space of cusp forms,
and $\sum_id_i=8$; equivalent summands are realized on the same space
and are listed consecutively. Let $Q=LU\subset P$ be the standard parabolic
subgroup with Levi factor
\[
 L=\Bigl(\prod_{i=1}^b\GL_{d_i}\Bigr)/\mu_3\subset M,
\]
and let $\tau_L$ be the representation of $L(\A)$ on the space of
functions $\varphi\circ\ell$, where $\varphi$ runs over the cusp forms
in the space of $\boxtimes_i\tau_i$. Since $\ell$ maps the unipotent
radicals of the parabolic subgroups of $L$ isomorphically onto those of
$\prod_i\GL_{d_i}$, and $\prod_i\GL_{d_i}=Z\cdot\ell(L)$, the
representation $\tau_L$ is an irreducible unitary cuspidal automorphic
representation of $L(\A)$. Two such pullbacks, of data with the same
central character on $Z(\A)$, are equivalent only if the data are
equivalent.

The space $\mathfrak a_L^*=X^*(L)\otimes\R$ consists of the vectors of
$\R^8$ that are constant on the blocks, and the orthogonal projection
of $\R^8$ onto $\mathfrak a_L^*$ replaces the entries in each block by
their average. For $z\in\C^b$ let $\widetilde z\in\C^8$ be the vector
with $z_i$ repeated $d_i$ times, and put
\[
 \lambda(z)=-\widetilde z-\Bigl(\sum_id_iz_i\Bigr)\mathbf 1
 \in\mathfrak a_{L,\C}^*,\qquad
 z_*=(\tfrac13,\ldots,\tfrac13),\qquad\lambda(sz_*)=s\varpi .
\]
For a standard Levi subgroup $L'$ of $G$ let
$H_{L'}:L'(\A)\to\mathfrak a_{L'}=\operatorname{Hom}(X^*(L'),\R)$ be the
homomorphism with $e^{\langle\chi,H_{L'}(m)\rangle}=|\chi(m)|$ for
$\chi\in X^*(L')$. The character $e^{\langle\lambda(z),H_L(\cdot)\rangle}$
of $L(\A)$ is the pullback under $\ell$ of $\prod_i|\det g_i|^{-z_i}$,
and $z\mapsto\lambda(z)$ is an isomorphism of $\C^b$ onto
$\mathfrak a_{L,\C}^*$.

Fix a maximal compact subgroup $K=\prod_vK_v$ of $G(\A)$ in good
position, with $K_v$ the hyperspecial subgroup defined by the pinning
at every finite $v$. At an archimedean place we take for $K_v$ the
group of fixed points of the Cartan involution attached to the pinning.
The identification of $M$ with $\GL_8/\mu_3$ is chosen compatibly with
the pinnings, so that this involution induces
$[g]\mapsto[{}^{\mathsf t}\bar g^{-1}]$ on $M(F_v)$; then
$K_v\cap M(F_v)$ is the image of the orthogonal or unitary group, and
$\ell$ maps it onto the standard maximal compact subgroup of
$\GL_8(F_v)$. For a standard parabolic subgroup $Q'=L'U'$
put $H_{Q'}(umk)=H_{L'}(m)$ for $u\in U'(\A)$, $m\in L'(\A)$ and
$k\in K$. Let $\mathcal A_Q(\tau_L)$ be the space of smooth
$K$-finite functions $\varphi$ on $U(\A)L(F)\backslash G(\A)$ such that
$m\mapsto\delta_Q^{-1/2}(m)\varphi(mk)$ lies in the space of $\tau_L$ for
every $k\in K$, and put
$\varphi_z(g)=\varphi(g)e^{\langle\lambda(z),H_Q(g)\rangle}$. The
Eisenstein series
\[
 E_Q(g,z,\varphi)=\sum_{\gamma\in Q(F)\backslash G(F)}\varphi_z(\gamma g)
\]
converges absolutely when $\Re\lambda(z)$ is sufficiently positive on
the roots of $U$. By \cite[Theorem 2.3 and the corollary in
\S8.6]{BL} it continues to a meromorphic function of $z\in\C^b$ whose
singularities lie on a locally finite set of hyperplanes
$(\lambda(z),\beta)=c$, $\beta$ a root of $U$; in a neighbourhood of
any point a finite product of the corresponding linear forms times
$E_Q(\cdot,z,\varphi)$ is holomorphic with values in a Fr\'echet space of
smooth functions of uniform moderate growth on
$G(F)\backslash G(\A)$. By induction in stages $E_Q(g,z,\varphi)$ is an
Eisenstein series induced from $P$ and an Eisenstein series on $M(\A)$,
and the line $z=sz_*$ corresponds to the representation of $M(\A)$
obtained from $\Pi|\det|^{-s/3}$ by pullback under $\ell$. When a
summand of $\Pi$ is repeated, $E_Q$ vanishes identically on this line
(Lemma~\ref{sym:sign}); this is the reason for the division performed
in Section~\ref{sec:sym}.

\subsection{Constant terms and rays}
Let $W$ be the Weyl group of $G$, and for a Levi subgroup $L'\supset T$
let $W_{L'}\subset W$ be its Weyl group. For a standard Levi subgroup
$L'$ let $W(L,L')$ be the set of $w\in W$ such that $wLw^{-1}=L'$ and
$w$ maps the positive roots of $L$ to positive roots. For
$w\in W(L,L')$, with
$Q'=L'U'$ the standard parabolic subgroup, the intertwining operator
$M(w,z):\mathcal A_Q(\tau_L)\to\mathcal A_{Q'}(w\tau_L)$ is defined for
$\Re\lambda(z)$ sufficiently positive by
\[
 (M(w,z)\varphi)_{w\lambda(z)}(g)=
 \int_{(U'\cap wUw^{-1})(\A)\backslash U'(\A)}\varphi_z(w^{-1}ug)\,du,
\]
and continues meromorphically \cite[Theorem 2.3]{BL}. The cuspidal
component of the constant term of $E_Q(\cdot,z,\varphi)$ along $Q'$ is
\begin{equation}\label{res:ct}
 \sum_{w\in W(L,L')}(M(w,z)\varphi)_{w\lambda(z)},
\end{equation}
and the cuspidal components along the other standard parabolic
subgroups vanish \cite[(6.17)--(6.18)]{BL}.

\begin{lemma}\label{res:detect}
Let $h$ be a holomorphic function near $z_0\in\C^b$ such that
$h(z)M(w,z)\varphi$ is holomorphic near $z_0$ for every standard Levi
subgroup $L'$ and every $w\in W(L,L')$. Then $h(z)E_Q(\cdot,z,\varphi)$
is holomorphic near $z_0$, with values in a Fr\'echet space of smooth
functions of uniform moderate growth.
\end{lemma}

\begin{proof}
By \eqref{res:ct} all cuspidal components of the constant terms of
$hE_Q$ are holomorphic. The leading Laurent coefficient at a generic
point of any polar hyperplane would therefore have zero cuspidal
components and vanish by \cite[\S6.2]{BL}. Thus all polar divisors
are removable, including at their intersections.
\end{proof}

The \emph{projection} of a root $\beta$ of $G$ outside $L$ is its
orthogonal projection on $\mathfrak a_L^*$; it is not zero. A
\emph{ray} is a half-line $\R_{>0}\operatorname{pr}(\beta)$ with $\beta$
a root of $U$. Since $\varpi\in\mathfrak a_L^*$, the level
$(\varpi,\beta)$ of $\beta$ depends only on its projection, and it is
zero or positive on a whole ray. A ray is \emph{internal} if its roots
are roots of $M$; the other rays are the rays \emph{of $N$}. For a root
$y$ of $N$ of level $j$ let $n_i$ be
the number of indices in the $i$-th block occurring in $y$, counted with
multiplicity, so that $\sum_in_i=3j$. We call $n=(n_i)\in\Z^b$ the
\emph{row} of $y$. Let $\varepsilon_1,\ldots,\varepsilon_b$ be the
standard basis of $\Z^b$. For $j=1,2$ the indices occurring in $y$ are
distinct and $0\le n_i\le d_i$; for $j=3$ and $y=-\mathbf 1-e_p$, with
$p$ in the $i$-th block, $n=(d_1,\ldots,d_b)+\varepsilon_i$. Every
$n\in\Z^b$ with $0\le n_i\le d_i$ and $\sum_in_i=3$ is the row of a root
of level one. The projection of $y$ is
\begin{equation}\label{res:un}
 u_n=(-n_i/d_i)_i\quad\text{(the $i$-th entry repeated $d_i$ times)},
 \qquad(\lambda(z),u_n)=n\cdot z .
\end{equation}
The rays $D_n=\R_{>0}u_n$ of distinct rows $n$ of level one are distinct
and are not internal. The ray $D_n$ of a level-one row contains the
projection of a root of level $2$ or $3$ exactly when $2n$ or $3n$ is
the row of such a root. The sign of $w\beta$, for $w\in W(L,L')$ and
$\beta$ a root of $U$, depends only on the ray of $\beta$; we say that
$w$ \emph{inverts} the ray if $w\beta<0$.

By \cite[I.1.7--I.1.8]{MW}, $w\in W(L,L')$ admits a factorization
$w=s_k\cdots s_1$ into elementary symmetries between standard Levi
subgroups $L_0=L,\ldots,L_k=L'$, indexed by the rays inverted by $w$
(the separating walls in a minimal gallery). Put $w_j=s_j\cdots s_1$.
The cocycle relation \cite[Theorem 2.3(5)]{BL} gives
\begin{equation}\label{res:factor}
 M(w,z)=M_k(z)\circ\cdots\circ M_1(z),\qquad
 M_j(z)=M(s_j,w_{j-1}\lambda(z)) .
\end{equation}
The operator $M_j$ is induced from a maximal parabolic in the Levi
generated by $L_{j-1}$ and the root groups of the corresponding simple
relative root. For the datum $w_{j-1}\tau_L$ it depends on $z$ only through
$(\lambda(z),u)$, where $u$ spans the ray obtained by transporting that
root by $w_{j-1}^{-1}$ \cite[\S8.6]{BL}. We call it an
\emph{elementary operator} of that ray.

For a ray $D$, denote by $L_D$ the Levi subgroup with roots whose
projections lie in $\R D$ (including the roots of $L$).
The roots with projection in $D$ generate the unipotent radical $U_D$
of the maximal parabolic $LU_D$ in $L_D$; write $\overline U_D$ for the
opposite radical. Call $D$ \emph{reflective} if
$N_{W_{L_D}}(L)\ne W_L$. The quotient acts faithfully on
$\mathfrak a_L^*$, fixing $D^\perp=\mathfrak a_{L_D}^*$ pointwise, and
hence has order at most two. Its nontrivial class, when it exists, has a
unique representative $s_D$ preserving the positive roots of $L$.
It acts by reflection in $D^\perp$ and permutes the projected roots
with their multiplicities.

\begin{lemma}\label{res:rank}
\begin{enumerate}
\item The elementary operators of an internal ray are holomorphic and
invertible near $z_*$.
\item Let $D$ be a ray that is not internal, spanned by $u$, and put
$t=(\lambda(z),u)$, $t_*=(\varpi,u)>0$. An elementary operator of $D$
has at most a simple pole along $t=t_*$ near $z_*$. It is holomorphic
near $z_*$ unless $D$ is reflective and $s_D\tau_L\simeq\tau_L$.
\end{enumerate}
\end{lemma}

\begin{proof}
By induction in stages it suffices to consider the maximal-parabolic
operator $J(t)$ on a Levi $L''$, induced from a unitary cuspidal
representation $\sigma$ of its maximal Levi $L'$. Denote the elementary
symmetry by $s$; the transverse parameter $t$ is positive in the inducing
chamber. Twists by characters of $L''(\A)$ may be suppressed.

(1) For an internal ray the point in question is $t=0$. If $J'$ is the
operator for $s^{-1}$ and $s\sigma$, in the positive parameter on the
target, the adjoint and cocycle identities are
$J(t)^*=J'(\bar t)$ and $J'(-t)J(t)=1$
\cite[Theorem 2.3(5)]{BL} (the adjoint identity follows by change of
variables). Thus $J(t)$ is unitary at regular points on the imaginary
axis. On each finite-dimensional $K$-isotypic subspace the meromorphic
matrix and its inverse are bounded there, so both are holomorphic at
$t=0$.

(2) Write the restriction of $\sigma$ to the connected split real centre
$A^+$ of $L'$ as $e^{i\mu}$, and let $\vartheta$ be the transverse
component of $\mu$. Up to a character twist of $L''$, the operator at
$t$ is the operator $J^0(T)$ for a datum $\sigma^0$ trivial on $A^+$,
with $T=t+i\vartheta$. Use the corresponding Eisenstein series $E^0(h,T)$
and inner products on $L''(F)A''^+\backslash L''(\A)$, where $A''^+$ is
the connected split real centre of $L''$. The rank-one Maass--Selberg
relation \cite[proof of Proposition~2.5]{Lap} (on this quotient the same
formula holds) gives, for $\Re T>0$ and large truncation parameter $X$,
\begin{multline}\label{res:ms}
 \|\Lambda^XE^0(h,T)\|^2=
 \frac{e^{2X\Re T}}{2\Re T}\|h\|^2
 -\frac{e^{-2X\Re T}}{2\Re T}\|J^0(T)h\|^2\\
 +\frac{1}{\operatorname{Im}T}\operatorname{Im}
   \bigl(e^{2iX\operatorname{Im}T}\langle h,J^0(T)h\rangle_s\bigr),
\end{multline}
up to a positive constant depending on the measures. The last term is
present only if $sL's^{-1}=L'$, and the pairing
$\langle\ ,\ \rangle_s$ of the induced spaces of $\sigma^0$ and
$s\sigma^0$ vanishes if these two spaces of cusp forms on
$L'(F)A^+\backslash L'(\A)$ are orthogonal, in particular if
$s\sigma^0\not\simeq\sigma^0$. For $\operatorname{Im}T=0$ the last term
is understood as a limit.

Suppose that $J^0(T)h$ has a pole of order $a\ge1$ at $T_0$,
$\Re T_0>0$, for some $h$. The left side of \eqref{res:ms} is
nonnegative, the first term on the right is bounded near $T_0$, and the
second is $\le-c|T-T_0|^{-2a}$ with $c>0$ on a suitable sector. If the
last term is absent this is impossible. If $\operatorname{Im}T_0\ne0$
the last term is $O(|T-T_0|^{-a})$, which is again impossible. If
$\operatorname{Im}T_0=0$, on the line
$\operatorname{Im}T=\Re(T-T_0)$ the last term is
$O(|T-T_0|^{-a-1})$, so that $a\le1$. The elementary operator at $z_*$
corresponds to $T_0=t_*+i\vartheta$ with $t_*>0$. A pole therefore
requires $sL's^{-1}=L'$, $s\sigma^0\simeq\sigma^0$ and $\vartheta=0$,
and it is simple. Since $s$ fixes $\mathfrak a_{L''}^*$ pointwise and
$L'(\A)=A^+\times L'(\A)^1$, the last two conditions say that
$s\sigma\simeq\sigma$. Transporting back to $L$, the condition is that
$D$ is reflective and $s_D\tau_L\simeq\tau_L$.
\end{proof}

By Lemma~\ref{res:rank} and \eqref{res:factor}, a pole of the
elementary operators through $z_*$ on a ray $D$ requires the reflection
in $D^\perp$ to permute the projections of the roots of $G$ with
multiplicities. This is a finite test on the block sizes
$(d_i)$.

\subsection{Unramified factors}
Let $S$ be an admissible set. For $v\notin S$ let
$a_v=(a_{v,1},\ldots,a_{v,8})$ be the concatenation of the Satake
parameters of the $\tau_{i,v}$. Let $\kappa=63/130$. By
\cite[Theorem 2]{LRS}, and trivially for $d_i=1$,
\begin{equation}\label{res:kappa}
 q_v^{-\kappa}\le|a_{v,p}|\le q_v^{\kappa}\qquad(v\notin S,\ 1\le p\le8),
\end{equation}
since $\frac12-\frac1{d^2+1}\le\kappa$ for $d\le8$. At every place $v$
the representation $\tau_{i,v}$ is irreducible, unitary and generic,
hence fully induced from a representation
$\otimes_k\sigma_{ik}|\det|^{\rho_{ik}}$ of a Levi subgroup
$\prod_k\GL_{m_{ik}}(F_v)$ of $\GL_{d_i}(F_v)$, with $\sigma_{ik}$
tempered and real exponents $\rho_{ik}$ satisfying
\begin{equation}\label{res:js}
 |\rho_{ik}|<\tfrac12,\qquad\sum_km_{ik}\rho_{ik}=0
\end{equation}
\cite[pp.~581--582]{BB}, \cite[(9)]{BB2}; the second relation holds
because a unitary representation is equivalent to its Hermitian
contragredient.

For $a\in(\C^\times)^8$ let $[a]$ be the element of the dual torus
$T^\vee=\operatorname{Hom}(X_*(T),\C^\times)$ attached to the unramified
character $\chi_a\circ\ell$ of $T(F_v)$ of \eqref{res:coroot}, and for
$\lambda\in X^*(T)\otimes\R$ let $q_v^{\lambda}\in T^\vee$ be the
element $\mu\mapsto q_v^{\langle\lambda,\mu\rangle}$. For $v\notin S$
the representation of $G(F_v)$ induced from
$\tau_{L,v}e^{\lambda(z_*)}$ is the unramified principal series with
Satake parameter $q_v^{-\varpi}[a_v]$, because $\lambda(z_*)=\varpi$.
The class of $[a_v]$ under the Weyl group of $M$ depends only on
$c(\Pi_v)$, and we write $[c(\Pi_v)]$ for it.

Let $\Phi(N)$ be the set of roots of $N$. For a ray $D$ that is not
internal put
\begin{equation}\label{res:cd}
 c_D^S(z)=\prod_{v\notin S}\ \prod_{\substack{y\in\Phi(N)\\
   \operatorname{pr}(y)\in D}}
   \frac{1-q_v^{-1-(\lambda(z),y)}a_v^y}{1-q_v^{-(\lambda(z),y)}a_v^y},
\end{equation}
a function of the variable $t$ of Lemma~\ref{res:rank}, absolutely
convergent for $\Re t$ large. On the line $z=sz_*$ one has
$(\lambda(z),y)=js$ for $y$ of level $j$. For a row $n$ of level one let
\[
 L_n^S(s)=L^S\Bigl(s,\bigotimes_i\wedge^{n_i}\tau_i^\vee\Bigr)
 =\prod_{v\notin S}\ \prod_{y\ \text{of row }n}(1-q_v^{-s}a_v^y)^{-1},
\]
so that $L^S(s,\Pi^\vee,\wedge^3)=\prod_nL_n^S(s)$, the product over all
rows of level one. Then
\begin{equation}\label{res:cdn}
 c_{D_n}^S(sz_*)=\frac{L_n^S(s)}{L_n^S(s+1)}\,\Theta_{D_n}(s),
\end{equation}
where, for any ray $D$ of $N$, $\Theta_D(s)$ denotes the product of the
factors of \eqref{res:cd}, at $z=sz_*$, with $y$ of level $2$ or $3$. By \eqref{res:kappa},
$|a_v^y|\le q_v^{3\kappa}$, $q_v^{2\kappa}$, $q_v^{\kappa}$ for $y$ of
level $1,2,3$ respectively, because $\prod_pa_{v,p}$ has absolute value
one. Hence $L_n^S(s)$ converges absolutely for $\Re s>1+3\kappa$, and
\begin{equation}\label{res:ud}
 \Theta_D(s)\ \text{is holomorphic and nonzero for }
 \Re s>\tfrac12(1+2\kappa)=\tfrac{64}{65}.
\end{equation}
The element $w_P=w_0^Gw_0^M$ belongs to $W(L,w_PLw_P^{-1})$, normalizes
$M$, and inverts exactly the rays of $N$. The product of the functions
\eqref{res:cd} over these rays is
\begin{equation}\label{res:gk}
 c^S(s)=
 \frac{L^S(s,\Pi^\vee,\wedge^3)}{L^S(s+1,\Pi^\vee,\wedge^3)}\,
 \frac{L^S(2s,\Pi,\wedge^2\otimes\omega_\Pi^{-1})}
      {L^S(2s+1,\Pi,\wedge^2\otimes\omega_\Pi^{-1})}\,
 \frac{L^S(3s,\Pi^\vee\otimes\omega_\Pi^{-1})}
      {L^S(3s+1,\Pi^\vee\otimes\omega_\Pi^{-1})}
\end{equation}
at $z=sz_*$.

\subsection{Local operators}
For an elementary operator $M_j(z)$ of \eqref{res:factor} and a place
$v$ let $J_{j,v}(z)$ be the local intertwining operator defined by the
same integral over $F_v$, on the representation of $G(F_v)$ induced
from the component at $v$ of $w_{j-1}\tau_L$. The Haar measure on the
adelic group of integration, for which the quotient by the rational
points has mass one, is written as a product of local Haar measures
giving the integral points volume one at every finite place outside
$S$. Suppose that the ray $D$ of $M_j(z)$ is not internal, and let
$\varphi=\otimes_v\varphi_v$ be a factorizable element of the source of
$M_j(z)$ with $\varphi_v=\varphi_v^\circ$ the normalized $K_v$-fixed
vector for $v\notin S$. Then
\begin{equation}\label{res:tensor}
 M_j(z)\varphi=c_D^S(z)\ \bigotimes_{v\in S}J_{j,v}(z)\varphi_v
 \otimes\bigotimes_{v\notin S}\varphi_v^{\circ},
\end{equation}
where the spherical vector on the right is that of the target. Indeed,
in the domain of absolute convergence the Gindikin--Karpelevich formula
\cite{HKP}, with integral root subgroups of volume one, gives the scalar
\[
 \prod_{\alpha>0,\ w'\alpha<0}
 \frac{1-q_v^{-1}\chi(\alpha^\vee(\varpi_v))}
      {1-\chi(\alpha^\vee(\varpi_v))}
\]
for the spherical intertwiner of $w'$; the integral converges absolutely
when $|\chi(\alpha^\vee(\varpi_v))|<1$ for all these roots.
For $v\notin S$, induction in stages identifies the source with the
principal series of $w_{j-1}\chi_{v,z}$, where
$\chi_{v,z}=(\chi_{a_v}\circ\ell)e^{\langle\lambda(z),H(\cdot)\rangle}$.
Transport by $w_{j-1}^{-1}$ identifies the inverted roots of $s_j$ with
the roots projecting to $D$, and \eqref{res:coroot} gives
$\chi_{v,z}(\mu_y(\varpi_v))=q_v^{-(\lambda(z),y)}a_v^y$.
Thus the unramified scalars multiply to \eqref{res:cd}, independently
of the elementary symmetry representing $D$.

The operators $J_{j,v}(z)$ are meromorphic functions of the variable
$t$ of their ray on $K_v$-finite vectors: at finite places they are
rational functions of
$q_v^{-t}$ \cite[Th\'eor\`eme IV.1.1]{Wald}; at archimedean places see
\cite[Corollary 2.4]{BS}, which also bounds the continuation by
continuous seminorms on smooth vectors, locally uniformly in $t$ after
multiplication by a polynomial. The operator $J_{j,v}(z)$ is the
induction to $G(F_v)$ of the intertwining operator of the maximal
parabolic subgroup $LU_D$ of $L_D$ and its opposite, transported by
$w_{j-1}$; its order of pole along $t=t_*$, on $K_v$-finite vectors, is
therefore independent of $j$ and of $w$. For a ray $D$ that is not
internal we denote by $p_v(D)$ the
largest order of pole of $J_{j,v}(z)\varphi_v$ along $t=t_*$, a signed
integer. For $w\in W(L,L')$ we write
$J_v(w,z)=J_{k,v}(z)\circ\cdots\circ J_{1,v}(z)$, with the factors of
\eqref{res:factor}; for $\Re\lambda(z)$ sufficiently positive it is the
operator defined by the integral of $M(w,z)$ over $F_v$.

\begin{lemma}\label{res:local}
For every place $v$ and every ray $D$ that is not internal,
$p_v(D)\ge0$. More generally, if $w\in W(L,L')$ and the local operator
$J_v(w,z)$ is holomorphic at a point $z_0$, then $J_v(w,z_0)\ne0$ on
$K_v$-finite vectors.
\end{lemma}

\begin{proof}
Write $U_w=U'\cap w\overline Uw^{-1}$ and
$U_w^-=\overline U'\cap w\overline Uw^{-1}$. Their product is
$w\overline Uw^{-1}$, and $Qw^{-1}U_wU_w^-$ is open in $G$.
Fix a nonzero smooth inducing vector $\xi$, and choose
$h\in C_c^\infty(U_w(F_v))$ of integral one and
$h^-\in C_c^\infty(U_w^-(F_v))$ with $h^-(1)=1$. Extend
$\varphi_{v,z}(w^{-1}uu^-)=h(u)h^-(u^-)\xi$ by the inducing law and
by zero off the open cell. This defines a holomorphic smooth section,
and continuation of its absolutely convergent integral gives
\[
 \bigl(J_v(w,z)\varphi_{v,z}\bigr)(1)=\xi .
\]
At finite $v$ the section is fixed by a common open subgroup of $K_v$,
so is a finite holomorphic combination of $K_v$-finite flat sections.
At archimedean $v$ the Laurent coefficients are continuous on smooth
vectors by the seminorm bounds above and Cauchy's formula, and
$K_v$-finite vectors are dense. Hence $J_v(w,z)$ does not vanish
identically on a hyperplane, and its value at any point of holomorphy
is nonzero on $K_v$-finite vectors. Applied to $s_j$ and its inducing
datum this gives $p_v(D)\ge0$.
\end{proof}

Since $M_j(z)\varphi$ is meromorphic and the local factors in
\eqref{res:tensor} can be chosen not identically zero, the function
$c_D^S$ continues to a meromorphic function of $t\in\C$, and
\eqref{res:tensor} holds identically. For a meromorphic function $h$ of
$t$ write $p(h)=-\ord_{t=t_*}h$ for its signed order of pole; on the line
$z=sz_*$ this is the order of pole at $s=1$. Choosing the vectors
$\varphi_v$, $v\in S$, independently, we see that the largest order of
pole along $t=t_*$ of $M_j(z)\varphi$, for $\varphi$ unramified outside
$S$, is
\begin{equation}\label{res:orders}
 p(c_D^S)+\sum_{v\in S}p_v(D).
\end{equation}
By Lemmas~\ref{res:rank} and \ref{res:local},
\begin{equation}\label{res:upper}
 p(c_D^S)\le1-\sum_{v\in S}p_v(D)\le1,\qquad\text{and}\qquad
 p(c_D^S)\le-\sum_{v\in S}p_v(D)\le0
\end{equation}
unless $D$ is reflective and $s_D\tau_L\simeq\tau_L$.

\begin{lemma}\label{res:positive}
Let $D$ be a ray of $N$ containing no projection of a root of level
one, and let $v$ be a place of $F$. The local elementary operators of
$D$ at $v$ are given by absolutely convergent integrals for $z$ near
$z_*$. In particular they are holomorphic there, and $p_v(D)=0$.
\end{lemma}

\begin{proof}
Let $L_0\subset L$ have blocks of sizes $m_{ik}$ as in \eqref{res:js},
and let $Q_0\subset Q$ be its standard parabolic. Write $\sigma_v$ for
the pullback of $\boxtimes_{i,k}\sigma_{ik}$ to $L_0(F_v)$; it is
tempered since the derived group is unchanged and the central
character is unitary. Let $\widetilde\rho$ repeat $\rho_{ik}$
on the corresponding blocks, so $|\widetilde\rho|_1=0$.
Induction in stages identifies the operator on $L_D$ attached to $D$
with the intertwiner from $(Q_0\cap L)U_D$ to
$(Q_0\cap L)\overline U_D$ for the datum
$\sigma_ve^{\lambda(z)+\widetilde\rho}$: evaluating the inducing
functions at the identity gives the same integral over
$\overline U_D(F_v)$. For a root $y$ of level $j$,
\[
 (\lambda(sz_*)+\widetilde\rho,y)=js+\widetilde\rho\cdot y .
\]
If $j=2$ and $y=-\sum_{p\in I}e_p$, then
$\widetilde\rho\cdot y=\sum_{p\notin I}\widetilde\rho_p>-1$;
if $j=3$ and $y=-\mathbf 1-e_p$, then
$\widetilde\rho\cdot y=-\widetilde\rho_p>-\frac12$.
Thus the real pairings with all roots on $D$ are positive near $z_*$,
and at finite $v$ absolute convergence follows from
\cite[Proposition IV.2.1]{Wald}.

At archimedean $v$, put $\nu=\Re(\lambda(z)+\widetilde\rho)$ and let
$F_\nu$ be the positive spherical section of the minimal principal
series of $L_D$ with parameter $\nu$, for a minimal parabolic contained
in $(Q_0\cap L)U_D$. For a $(K_v\cap L_D)$-finite inducing section
$\varphi_v$ and a $(K_v\cap L_0)$-finite dual vector $\xi$,
\cite[Theorem 2]{CHH} bounds
$|\langle\sigma_v(m)\varphi_v(k),\xi\rangle|$ by a constant times
$\Xi_{L_0}(m)$ uniformly in $k\in K_v\cap L_D$.
With $\delta$ the modulus of $(Q_0\cap L)U_D$, one has
\[
 \delta^{1/2}(m)e^{\langle\nu,H(m)\rangle}\Xi_{L_0}(m)
 =\int_{K_v\cap L_0}F_\nu(k'm)\,dk'.
\]
Since $K_v\cap L_0$ normalizes $\overline U_D$ and preserves its Haar
measure, integration bounds the absolute matrix-coefficient integral
by a constant times $\int_{\overline U_D(F_v)}F_\nu(u)\,du$.
The latter is the scalar Gindikin--Karpelevich integral, convergent
locally uniformly for $(\nu,y)>0$ on the roots of $U_D$ by its rank-one
factorization. Finite multiplicities of the compact types give the
assertion for $K_v$-finite sections.
\end{proof}

\subsection{The partial \texorpdfstring{$L$}{L}-functions}
\begin{lemma}\label{res:shift}
Let $S$ be admissible and let $n$ be a row of level one.
\begin{enumerate}
\item The function $c_{D_n}^S$ is meromorphic on $\C$, and $L_n^S(s)$
continues to a meromorphic function on the half-plane
$\Re s>\frac{64}{65}$.
\item $L_n^S(s)$ is holomorphic and nonzero at $s=2$.
\item $L^S(s,\Pi,\wedge^3)$ is meromorphic for $\Re s>\frac{64}{65}$, and
\[
 p(c^S)=\sum_np(c_{D_n}^S)=\sum_np(L_n^S)=p_3^S(\Pi^\vee)=p_3^S(\Pi),
\]
while $p(c_D^S)=0$ for every ray $D$ of $N$ containing no projection of
a root of level one.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Using meromorphy of $c_{D_n}^S$ and \eqref{res:cdn}, we have
\[
 L_n^S(s)=c_{D_n}^S(sz_*)\,\Theta_{D_n}(s)^{-1}L_n^S(s+1).
\]
Starting in the half-plane of absolute convergence and iterating twice,
using \eqref{res:ud}, gives continuation first to
$\Re s>\max(3\kappa,\frac{64}{65})$ and then to
$\Re s>\frac{64}{65}$.

(2) Let $c_i=c(\tau^\vee_{i,v})$ and $p_{i,m}=\tr(c_i^m)$, so that
$|p_{i,m}|\le d_iq_v^{m\kappa}$. For $\sigma>1$ the series
\begin{equation}\label{res:rsq}
 \sum_{v\notin S}\sum_{m\ge1}\frac{|p_{i,m}|^2}{m}q_v^{-m\sigma}
 =\log L^S(\sigma,\tau_i\times\tau_i^\vee)
\end{equation}
converges, by Lemma~\ref{cube:rs}. The coefficient of $q_v^{-ms}/m$ in
$\log L_n^S(s)$ is $\prod_ie_{n_i}(c_i^m)$, where $e_k(c^m)$ is the
$k$-th elementary symmetric function of the eigenvalues of $c^m$.
Suppose first that $n_i=1$ for some $i$. Then this coefficient is
bounded by $C|p_{i,m}|q_v^{2m\kappa}$, and by the Cauchy--Schwarz
inequality and \eqref{res:rsq} the logarithm converges absolutely for
$\Re s>1+2\kappa$; since $1+2\kappa<2$ this proves (2) for $n$. In the
remaining case $n_i=3$ for one index $i$ and the other entries of $n$
are zero. Put $p_m=p_{i,m}$. The coefficient is
$\frac16(p_m^3-3p_mp_{2m}+2p_{3m})$. The first two terms are bounded
by $C|p_m|q_v^{2m\kappa}$ and are treated in the same way. For the
third, and $\sigma>1$,
\begin{align*}
 \sum_{v\notin S}\sum_{m\ge1}\frac{|p_{3m}|}{3m}q_v^{-2m\sigma}
 &\le\Bigl(\sum_{v\notin S}\sum_{m\ge1}
       \frac{|p_{3m}|^2}{3m}q_v^{-3m\sigma}\Bigr)^{1/2}
   \Bigl(\sum_{v\notin S}\sum_{m\ge1}\frac{q_v^{-m\sigma}}{3m}\Bigr)^{1/2}\\
 &\le3^{-1/2}\bigl(\log L^S(\sigma,\tau_i\times\tau_i^\vee)\,
       \log\zeta_F^S(\sigma)\bigr)^{1/2},
\end{align*}
where the first factor was enlarged to the full series
\eqref{res:rsq}. Hence the Euler product of $L_n^S$ converges absolutely
for $\Re s>2$, and since both $L$-functions on the right have simple
poles at $\sigma=1$,
\[
 \bigl|\log|L_n^S(2\sigma)|\bigr|\le3^{-1/2}\log\frac1{\sigma-1}+O(1)
 \qquad(\sigma\downarrow1).
\]
By (1) the function $L_n^S$ is meromorphic at $s=2$. A nonzero order
$k$ there would make $\log|L_n^S(2\sigma)|=k\log(\sigma-1)+O(1)$, which
is incompatible with the bound because $3^{-1/2}<1$.

(3) The first assertion follows from (1) and
$L^S(s,\Pi^\vee,\wedge^3)=\prod_nL_n^S(s)$, the Satake parameters of
$\Pi^\vee_v$ being the complex conjugates of those of $\Pi_v$; this also
shows $p_3^S(\Pi^\vee)=p_3^S(\Pi)$. By \eqref{res:cdn}, \eqref{res:ud}
and (2), $p(c_{D_n}^S)=p(L_n^S)$, and $p(c_D^S)=0$ for the remaining rays
by \eqref{res:ud}.
\end{proof}

\subsection{Equality in the pole-order bound}
Let $\fD=\fD(\tau_L)$ be the set of rows $n$ of level one such that the
ray $D_n$ is reflective and $s_{D_n}\tau_L\simeq\tau_L$.

\begin{lemma}\label{res:saturation}
Let $S$ be admissible. Then $p_3^S(\Pi)\le|\fD|$, and assertion
{\rm(3)} below holds. If $p_3^S(\Pi)=|\fD|$, then {\rm(1)} and {\rm(2)}
hold as well.
\begin{enumerate}
\item For $n\in\fD$ the function $c_{D_n}^S(sz_*)$ has a simple pole at
$s=1$; for every other ray $D$ of $N$ the function $c_D^S(sz_*)$ is
holomorphic and nonzero at $s=1$. In particular
\[
 c_*=\lim_{s\to1}(s-1)^{|\fD|}c^S(s)\in\C^\times .
\]
\item For every $v\in S$ and every ray $D$ of $N$, $p_v(D)=0$. If $w$
inverts no internal ray, the local operators $J_v(w,z)$, $v\in S$, are
holomorphic near $z_*$ and nonzero at $z_*$.
\item For every standard Levi subgroup $L'$, every $w\in W(L,L')$ and
every $\varphi\in\mathcal A_Q(\tau_L)$ the function
\[
 \prod_{n\in\fD,\ w\ \mathrm{inverts}\ D_n}(n\cdot z-1)\ M(w,z)\varphi
\]
is holomorphic near $z_*$, and so is
$\prod_{n\in\fD}(n\cdot z-1)\,E_Q(\cdot,z,\varphi)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \eqref{res:upper}, $p(c_{D_n}^S)\le1$ for $n\in\fD$ and
$p(c_{D_n}^S)\le0$ otherwise. Summing and using
Lemma~\ref{res:shift}(3) gives the bound on $p_3^S(\Pi)$.
Equality forces equality for every row, proving (1); it also forces
$p_v(D_n)=0$ for all $v\in S$ by \eqref{res:upper} and
Lemma~\ref{res:local}. The remaining rays of $N$ have $p_v(D)=0$ by
Lemma~\ref{res:positive}. Composing the holomorphic elementary
operators and using Lemma~\ref{res:local} proves (2).

For (3) use \eqref{res:factor} without the equality hypothesis.
Internal operators are holomorphic by Lemma~\ref{res:rank}; among
the level-one rays, only those with $n\in\fD$ can have poles, all
simple along $n\cdot z=1$. On a ray with no level-one root, enlarge $S$ to an
admissible $S'$ outside which $\varphi$ is unramified. Then
$p(c_D^{S'})=0$ by \eqref{res:ud} and $p_v(D)=0$ for $v\in S'$
by Lemma~\ref{res:positive}. Equation~\eqref{res:orders} gives
holomorphy on this ray. The first assertion of (3) follows by
multiplication, the second by Lemma~\ref{res:detect}.
\end{proof}

On the line $z=sz_*$ each factor $n\cdot z-1$ equals $s-1$. Under the
hypothesis $p_3^S(\Pi)=|\fD|$, for
$\varphi=\otimes_v\varphi_v$ unramified outside $S$ we obtain from
\eqref{res:tensor} and Lemma~\ref{res:saturation}
\begin{equation}\label{res:extreme}
 \Bigl[\prod_{n\in\fD}(n\cdot z-1)\,M(w_P,z)\varphi\Bigr]_{z=z_*}
 =c_*\bigotimes_{v\in S}J_v(w_P,z_*)\varphi_v\otimes
   \bigotimes_{v\notin S}\varphi_v^\circ .
\end{equation}

\subsection{The central isogeny in the cuspidal case}

Use the root realization of Section~\ref{sec:unitary-restriction}.
Write \({\bf 1}=(1,\ldots,1)\) and \(s(x)=\sum x_i\).
The root lattice and its dual are
\[
 \Lambda=\{x\in\mathbb Z^8:s(x)\in3\mathbb Z\},\qquad
 \Lambda^\vee=\mathbb Z^8+\mathbb Z{\bf 1}/3 .
\]
The bilinear form of Section~\ref{sec:unitary-restriction}
identifies the lattices by
\(D(x)=x-s(x){\bf 1}/9\), with \(D^{-1}(y)=y+s(y){\bf 1}\).
The \(E_8\) root lattice is unimodular. Therefore these are
the character and cocharacter lattices of \(T\), with
\(D(\alpha_i)=\alpha_i^\vee\).
The root datum on the chain identifies
\(M=\mathrm{GL}_8/\mu_3\) and, via \(D\),
\(\widehat M=\mathrm{GL}_8(\mathbb C)/\mu_3\).
The character \(\varpi=-3{\bf 1}\) pulls back to \(\det^{-3}\).
Put \(\Delta=\varpi^{-1}\) in multiplicative notation.

\begin{proposition}\label{res:levi}
Assume in this proposition that $\Pi$ is a unitary self-dual cuspidal
representation of $\GL_8(\A)$ with central character $\eta$.
The central isogeny $\ell$ of this section, written in the following proof as $\lambda$,
\[
 \lambda:M\longrightarrow\mathrm{GL}_8,\qquad [g]\longmapsto(\det g)g
\]
has kernel \(\mu_3\). Its dual in the above coordinates is the
scalar quotient. For \(R=F,F_v,\mathbb A\), its image consists of
the matrices with determinant in \((R^\times)^3\).
Pullback realizes \(\Pi_M=\Pi\circ\lambda\) as an irreducible unitary
globally generic cuspidal representation. Its local representations
are the full pullbacks \(\Pi_v\circ\lambda\). The relative Weyl
involution preserves the cuspidal model.
\end{proposition}

\begin{proof}
On the covering \(\mathrm{GL}_8\) the kernel is \(\mu_9\).
On the derived group \(\lambda\) is the identity and
\(\det\lambda=\Delta^3\). The cocharacter
\(3\epsilon_1-{\bf 1}/3\) is a section of \(\Delta\); lifting a cube
root of the determinant along this section reduces surjectivity onto
the claimed image to that on \(\mathrm{SL}_8\). The argument also holds
over \(\mathcal O_v\) for the split integral models (the maps are
integral on tori and derived groups), hence adelically since the cube
roots are units almost everywhere. On character lattices
\[
 \lambda^*(\epsilon_i)=\epsilon_i+{\bf 1},\qquad
 D\lambda^*(\epsilon_i)=\epsilon_i.
\]
Thus \(\lambda_*D:\Lambda\to\mathbb Z^8\) is inclusion.

On \(Z_M\) use the coordinate \(z=t^3\), with \(t\) scalar on the
cover. Then \(\lambda(z)=z^3\) and the pulled back central character
is \(\eta(z^3)=\eta(z)\). By the scalar factorization in the first
subsection, invariant subspaces for \(\lambda(M(R))\) are invariant
under \(\mathrm{GL}_8(R)\). The local image is open by the invertible
differential; at finite places its index is finite since
\(F_v^\times/(F_v^\times)^3\) is finite (also above three, by the
logarithm on deep units). At infinity the image is the whole group;
smoothness and finiteness under compatible maximal compacts are
unchanged.

For a cusp form \(\phi\) put \(\phi_M=\phi\circ\lambda\).
The scalar factorization gives injectivity and the quotient measures
may be matched so that
\[
 \int_{Z_M(\mathbb A)M(F)\backslash M(\mathbb A)}|\phi_M|^2
 =
 \int_{Z_{\mathrm{GL}_8}(\mathbb A)\mathrm{GL}_8(F)
              \backslash\mathrm{GL}_8(\mathbb A)}|\phi|^2 .
\]
Indeed both integrands descend to the same automorphic quotient of
\(\mathrm{PGL}_8\), by surjectivity of the maps with split torus kernel
(also integrally, since \(\operatorname{Pic}(\mathcal O_v)=0\)).
The isomorphisms of unipotent radicals preserve their constant terms
and Whittaker integrals with probability measures. The Whittaker
expansion on \(\mathrm{GL}_8\) \cite[\S1.1.2]{Cog} and the scalar
factorization therefore give cuspidality and genericity of the
pullback. Pulling back the restricted tensor product identifies the
local factors and, by the integral scalar factorization, the spherical
lines; the identifications hold on finite vectors and on the unitary
completion.

The Weyl involution \(w=w_0^G w_0^M\) acts by negative reversal (since
\(w_0^G=-1\)) and exchanges \(N\) with \(\bar N\). Conjugation by a
rational pinned representative, transported under \(\lambda\), is
inverse transpose followed by a rational inner automorphism: the torus
actions agree after reversal, and remaining root scalars are realized
by a rational diagonal element. The transported cuspidal model has
inverse Satake classes almost everywhere, hence equals the original
one by self-duality, strong multiplicity one and multiplicity one on
\(\mathrm{GL}_8\). The inner automorphism is realized by right
translation on automorphic functions.
\end{proof}

\subsection{Spherical quotients for adjoint parameters}

\begin{proposition}\label{res:good}
Let $k$ be a nonarchimedean local field of characteristic zero and
let $t=(a_i)_{i=1}^8$ have the form \eqref{cube:split} or
\eqref{cube:inert}, with $m=\max_i|\log_q|a_i||<1/2$. Let
$\Pi_t$ be the irreducible unramified principal series with parameter
$t$ on $\GL_8(k)$, let $I_v(1)=i_P^G((\Pi_t\circ\ell)|\varpi|)$,
and let $A_v(1)$ be the usual intertwining operator to the opposite
induction, followed by Weyl transport. Its image is the unique
irreducible spherical Langlands quotient of $I_v(1)$. The simple coroot
values of the inducing character at a uniformizer are
\[
 (a_i/a_{i+1})_{i=1}^7\quad\text{along the chain},\qquad
 q^{-1}(a_1a_2a_3)^{-1}\quad\text{at node }2.
\]
The coordinate formula holds for arbitrary $t$.
\end{proposition}

\begin{proof}
The values follow from \eqref{res:coroot} and
$\langle\varpi,\alpha_i^\vee\rangle=\delta_{2i}$.
The spread of the real exponents is at most $2m<1$, so $\Pi_t$
is indeed irreducible by \cite[Theorem~4.2]{BZ}.
Write the characters as \(\chi_i|\cdot|^{b_i}\) with
\(\chi_i\) unitary and \(b_i=-\log_q|a_i|\) in decreasing order.
Let \(L\subset M\) be the block Levi of equal exponents,
and \(Q_0\subset P\) the associated standard parabolic of \(G\).
The block unitary principal series are irreducible by
Bernstein--Zelevinsky \cite[Theorem~4.2]{BZ}. Their product pulls back to
an irreducible representation \(\sigma_0\) of \(L\) since the
same scalar argument works for block diagonal matrices of total
size eight. It is tempered by normalized induction from the
unitary torus (\cite[Lemma~III.2.3]{Wald}).
Since \(\sum b_i=0\), the real exponent is unchanged by
\(\lambda^*\), and
\[
 I_v(1)=i_{Q_0}^G(\sigma_\nu),\qquad
 \sigma_\nu=\sigma_0|\cdot|^\nu,\qquad \nu=b+\varpi.
\]
On the positive coroots of $M$ off $L$ the exponent is strictly
positive. In either adjoint list the three largest real exponents
sum to $2m$, the total sum is zero, and the smallest three sum to
$-2m$. For a root \(\gamma\) of \(N\) the level table and
the absolute bounds imply
\(\langle\nu,\gamma^\vee\rangle\ge j-2m>0\).

Set \(Q_1=(Q_0\cap M)\bar N\). The roots separating \(Q_0\)
from \(Q_1\) are those of \(N\), and the next step to
\(\bar Q_0\) crosses only the positive roots of \(M\) off \(L\).
By Waldspurger, IV.1, (12), (14), and Proposition IV.2.1,
the convergent intertwiners with compatible measures satisfy
\[
 J_{\bar Q_0\mid Q_0}
   =J_{\bar Q_0\mid Q_1}J_{Q_1\mid Q_0}.
\]
Under induction in stages the first map applied, integrating over
\(\bar N\), is \(A_v(1)\) before Weyl transport. Indeed evaluation
at \(m'\in M\) conjugates the integration variable by \(m'\),
and its Jacobian changes \(\delta_P^{1/2}\) to
\(\delta_{\bar P}^{1/2}\) in the target. One can make this
identification first for \(\Re s\gg0\) and continue.
The last map is induced from the opposite integral in \(M\).
That integral is nonzero by testing on its open cell, and is an
isomorphism since both \(M\)-principal series are irreducible by
the spread \(<1\).

The inducing representation $\sigma_0$ is tempered and $\nu$ is
strictly dominant for $Q_0$, as checked above. By the Langlands quotient theorem
\cite[Theorem~2.3(2)]{Ciu18}, the image of
$J_{\bar Q_0\mid Q_0}$ is the unique irreducible quotient of
$I_v(1)$. Since the last map in the factorization is an isomorphism,
the same holds for $A_v(1)$. The spherical vector survives by
\eqref{res:cd}: all its factors on the crossed roots are finite and
nonzero by strict positivity. This identifies the quotient as spherical.
\end{proof}

\begin{corollary}\label{res:cusp-factors}
Suppose that $\Pi$ is unitary cuspidal on $\GL_8(\A)$ and satisfies
condition {\rm(1)} of Theorem~\ref{main}. The Eisenstein operator
on the line $z=sz_*$ has a simple pole at $s=1$. The resulting space
of residues is isomorphic, as a representation of $G(\A)$, to the
restricted tensor product of the local intertwining images
$\operatorname{im} A_v(1)$. At every finite $v\notin S_0$ the local
image is the irreducible spherical Langlands quotient described in
Proposition~\ref{res:good}.
\end{corollary}
\begin{proof}
Here $b=N(\Pi)=1$ and $\Delta_0=1$. Theorem~\ref{main:des}(1) and
Lemma~\ref{res:saturation} give a nonzero square-integrable simple
residue and holomorphy of all the local operators at one.
In the $P$-constant term, only the term of $w_P$ contributes to the
residue, leaving the tensor of the local intertwiners with the nonzero
scalar residue of \eqref{res:gk}; all other proper standard constant
terms vanish by \eqref{res:ct}. The residues are orthogonal to cusp
forms, by unfolding the pairing in the domain of convergence and
continuation using rapid decay and uniform moderate growth.
A residue with zero $P$-constant term is thus cuspidal and zero.
The constant term identifies the residual space with the restricted
tensor product of the local images: every finite tensor occurs, since
the partial scalar residue remains nonzero upon enlarging $S$.
At the good places the adjoint parameter from Theorem~\ref{main} and
the bound \eqref{res:js} allow application of Proposition~\ref{res:good}.
\end{proof}

\section{The root system of the inducing datum}\label{sec:sym}

We keep the notation of Section~\ref{sec:residues}. For the study of
residual representations and spherical unitarity using Eisenstein
series induced from the trivial character, see also \cite{Mil,HM}.
Here the polar hyperplanes depend on the arbitrary cuspidal datum
$\tau_L$. Let
$m_1,m_2,\ldots$ be the multiplicities of the distinct cuspidal
summands of $\Pi$, so that $b=\sum_im_i$, and put
\[
 d_0=\sum_i\binom{m_i}2,\qquad N_0=b+2d_0=\sum_im_i^2=N(\Pi).
\]
Let $V=\mathfrak a_L^*$ with the metric of
Section~\ref{sec:residues}; we identify $V$ with its dual. Put
$\lambda_*=\varpi$ and $x=\lambda(z)-\lambda_*$, so that
$(u_n,x)=n\cdot z-1$ for a row $n$ of level one, by \eqref{res:un}.

\subsection{The bound on the order of the pole}
The group $W(L)=N_W(L)/W_L$ acts faithfully on $V$ by isometries, and
it preserves the lattice
\[
 \Lambda_L=\{u_n:\ n\in\Z^b,\ \textstyle\sum_in_i\in3\Z\},
 \qquad u_n=(-n_i/d_i)_i,
\]
which is the projection of $X^*(T)$ on $V$. Let $W_\tau\subset W(L)$ be
the stabilizer of the equivalence class of $\tau_L$. Let $R$ be the set
of primitive vectors $\alpha\in\Lambda_L$ such that the orthogonal
reflection $s_\alpha$ of $V$ belongs to $W_\tau$.

\begin{lemma}\label{sym:root}
\begin{enumerate}
\item $R$ is a reduced root system in the subspace of $V$ that it
spans, and $j(\alpha)=(\lambda_*,\alpha)$ is an integer for
$\alpha\in R$.
\item The set $R_0$ of roots with $j(\alpha)=0$ consists of the vectors
$\pm u_{\varepsilon_p-\varepsilon_q}$ with $p<q$ and
$\tau_p\simeq\tau_q$. The stabilizer
$W_0$ of $\lambda_*$ in $W_\tau$ is the group $\prod_iS_{m_i}$ of
permutations of the equal summands, and it is the Weyl group of $R_0$.
\item The set $R_1$ of roots with $j(\alpha)=1$ is
$\{u_n:\ n\in\fD\}$, with $\fD$ as in Lemma~\ref{res:saturation}.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The set $R$ is finite and stable under $W_\tau$, because $W(L)$
preserves $\Lambda_L$ and $ws_\alpha w^{-1}=s_{w\alpha}$. For
$\alpha,\beta\in R$ the vector $s_\alpha\beta-\beta$ lies in
$\Lambda_L\cap\R\alpha=\Z\alpha$, so that
$2(\alpha,\beta)/(\alpha,\alpha)\in\Z$. Only $\pm\alpha$ are primitive
on the line $\R\alpha$. Finally $(\lambda_*,u_n)=\frac13\sum_in_i$.

(2) The stabilizer of $\varpi$ in $W$ is $W_M$, the symmetric group on
the eight coordinates, and $N_{W_M}(L)/W_L$ is the group of
permutations of the blocks of equal size. Such a permutation carries
$\tau_L$ to the pullback of the permuted tensor product, which has the
same central character on $Z(\A)$. It preserves the class of $\tau_L$
if and only if it permutes equivalent summands. Hence
$W_0=\prod_iS_{m_i}$. A reflection $s_\alpha\in W_\tau$ fixes
$\lambda_*$ exactly when $j(\alpha)=0$, the reflections in
$\prod_iS_{m_i}$ are the transpositions of two equivalent summands
$\tau_p,\tau_q$, and the primitive normals of such a transposition are
$\pm u_{\varepsilon_p-\varepsilon_q}$.

(3) If $n\in\fD$, then $s_{D_n}\in W_\tau$ is the reflection with
normal $u_n$, and $u_n$ is primitive: if $u_n=k\,u_{n'}$ with
$u_{n'}\in\Lambda_L$ and an integer $k\ge2$, then $3=k\sum_in'_i$ with
$\sum_in'_i\in3\Z$, which is absurd. Conversely let $\alpha\in R_1$ and
let $\dot s\in N_W(L)$ represent $s_\alpha$. A point $x_0$ of
$\alpha^\perp$ in general position is fixed by $\dot s$, and its
stabilizer in $W$ is generated by the reflections in the roots $\beta$
of $G$ with $(\beta,x_0)=0$; these are the roots of $L$ and the roots
whose projection lies on the line $\R\alpha$. Since $\dot s\notin W_L$
there is such a root $\beta$ outside $L$, and after replacing $\beta$
by $-\beta$ its projection is a positive multiple of $\alpha$. Then
$(\varpi,\beta)$ is a positive multiple of $j(\alpha)=1$, so that
$\beta$ is a root of $N$ and $D=\R_{>0}\alpha$ is a ray of $N$. The
stabilizer of $x_0$ is $W_{L_D}$; hence $\dot s\in N_{W_{L_D}}(L)$, the
ray $D$ is reflective, and $s_D=s_\alpha$. Write $\alpha=u_n$ with
$n\in\Z^b$, so that $\sum_in_i=3j(\alpha)=3$. If $\beta$ has level $j'$
and row $n'$, then $n'=j'n$, and the description of the rows of levels
$1$, $2$ and $3$ in Section~\ref{sec:residues} shows in each case that
$0\le n_i\le d_i$. Hence $n$ is the row of a root of level one,
$D=D_n$, and $n\in\fD$ because $s_{D_n}=s_\alpha$ lies in $W_\tau$.
\end{proof}

Let $\mathfrak l'$ be a complex reductive Lie algebra with Cartan
subalgebra $V_\C$ and root system $R$, where $\alpha\in R$ is the
linear form $Y\mapsto(\alpha,Y)$; its centre is the orthogonal
complement of $R$ in $V_\C$. The element $\lambda_*\in V$ defines a
grading $\mathfrak l'=\bigoplus_j\mathfrak l'_j$ with
\[
 \mathfrak l'_0=V_\C\oplus\bigoplus_{\alpha\in R_0}\mathfrak l'_\alpha,
 \qquad
 \mathfrak l'_1=\bigoplus_{\alpha\in R_1}\mathfrak l'_\alpha,\qquad
 \dim\mathfrak l'_0=b+2d_0=N_0 .
\]
Let $G'$ be the adjoint group of $\mathfrak l'$, the connected subgroup
of $\GL(\mathfrak l')$ with Lie algebra $\operatorname{ad}(\mathfrak l')$,
and let $H_0\subset G'$ be the connected subgroup with Lie algebra
$\operatorname{ad}(\mathfrak l'_0)$; it preserves the grading. The root system $R$ defines $\mathfrak l'$ independently of $\Lie G$.

\begin{proposition}\label{sym:bound}
\begin{enumerate}
\item The group $H_0$ has an open orbit in $\mathfrak l'_1$, and
$|\fD|=|R_1|\le N_0$. Consequently
\[
 p_3^S(\Pi)\le N(\Pi)
\]
for every unitary isobaric automorphic representation $\Pi$ of
$\GL_8(\A)$ and every admissible $S$.
\item Suppose that $p_3^S(\Pi)\ge N(\Pi)$ for some admissible $S$. Then
$p_3^S(\Pi)=|R_1|=N(\Pi)$, the conclusions of
Lemma~\ref{res:saturation} hold for $S$, the root system $R$ spans
$V$, and for every $e$ in the open $H_0$-orbit the map
$\operatorname{ad}(e):\mathfrak l'_0\to\mathfrak l'_1$ is an
isomorphism.
\end{enumerate}
\end{proposition}

\begin{proof}
The space $\mathfrak l'_1$ lies in the derived algebra of
$\mathfrak l'$. By Vinberg's theorem \cite[Theorem~10.19]{Knapp},
applied to this graded semisimple algebra, $H_0$ has an open orbit
in $\mathfrak l'_1$. For $e$ in the open orbit we have
\[
 |R_1|=\dim\mathfrak l'_1=N_0-\dim\{X\in\mathfrak l'_0:[X,e]=0\}\le N_0 .
\]
The inequality for $p_3^S$ follows from Lemma~\ref{res:saturation} and
Lemma~\ref{sym:root}(3). Under the hypothesis of (2) all these
inequalities are equalities. In particular the centralizer of $e$ in
$\mathfrak l'_0$ is zero. It contains the centre of $\mathfrak l'$, so
that $R$ spans $V$.
\end{proof}

\subsection{A vanishing statement in the coinvariant algebra}
In this subsection we assume that $|R_1|=N_0$; by
Proposition~\ref{sym:bound}(2) this is the case if
$p_3^S(\Pi)\ge N(\Pi)$ for some admissible $S$. By the proof of
Proposition~\ref{sym:bound}, an element $e$ of the open $H_0$-orbit in
$\mathfrak l'_1$ then has zero centralizer in $\mathfrak l'_0$, the
root system $R$ spans $V$, and $\mathfrak l'$ is semisimple. The
metric of $V$ is invariant under the Weyl group of
$R$; it is therefore the restriction of an invariant symmetric bilinear
form $B$ on $\mathfrak l'$, a positive multiple of the Killing form on
each simple ideal. In the coordinates $\zeta=z-z_*$ on $V_\C$ the roots
of $R_0$ are the linear forms $\pm(\zeta_p-\zeta_q)$,
$\tau_p\simeq\tau_q$, and the roots $u_n\in R_1$ are the forms
$n\cdot\zeta$. Thus $\mathfrak l'_0\simeq\bigoplus_i\mathfrak{gl}_{m_i}$
with $V_\C$ the diagonal matrices, and $W_0$ permutes the coordinates
$\zeta_p$ within each group of equal summands. Let $I_+$ be the ideal of
$\C[V_\C]$ generated by the homogeneous $W_0$-invariant polynomials of
positive degree, that is, by the elementary symmetric polynomials in
the variables of each group.

The following half-space vanishing adapts the Euler-class argument of
Hegde \cite[Theorem~6]{Heg} (cf.~\cite{KO}) to the flag variety of
the degree-zero subgroup for $R$.

\begin{lemma}\label{sym:chern}
Let $Y\in V$, $Y\ne0$, with $(\lambda_*,Y)\ge0$. Then
\[
 \prod_{\alpha\in R_1,\ (\alpha,Y)>0}(\alpha,x)\in I_+ .
\]
\end{lemma}

\begin{proof}
Let $e$ be in the open orbit of $H_0$ in $\mathfrak l'_1$. Complete $e$
to an $\mathfrak{sl}_2$-triple $(e,h',f')$ and let $f$ be the component
of $f'$ in $\mathfrak l'_{-1}$. Taking components of degree $0$ and $1$
in $[e,f']=h'$ and $[h',e]=2e$ shows that $[[e,f],e]=2e$. Since also
$[2\lambda_*,e]=2e$ and the centralizer of $e$ in $\mathfrak l'_0$ is
zero, $[e,f]=2\lambda_*$, and $(e,2\lambda_*,f)$ is an
$\mathfrak{sl}_2$-triple.

Fix a compact real form of $\mathfrak l'$ whose conjugation
$X\mapsto\overline X$ preserves $V_\C$ and acts by $-1$ on $V$, and put
$X^\dagger=-\overline X$. Then $Y^\dagger=Y$ for $Y\in V$,
$(\mathfrak l'_\alpha)^\dagger=\mathfrak l'_{-\alpha}$, and
$\|X\|^2=B(X,X^\dagger)$ is a positive definite Hermitian norm. Let
$K'$ be the corresponding maximal compact subgroup of $G'$. We claim
that $e$ can be chosen with $f=e^\dagger$. The compact form of the
subalgebra spanned by the triple generates a compact subgroup of $G'$,
which is conjugate into $K'$; this produces a conjugate triple of the
form $(e_1,h_1,e_1^\dagger)$ with $h_1^\dagger=h_1$. A further
conjugation by an element of $K'$ moves $h_1$ into $V$, and a
representative in $K'$ of an element of the Weyl group of $R$ moves it
to $2\lambda_*$, because two elements of $V_\C$ conjugate under $G'$
are conjugate under that Weyl group. The resulting triple is
$(ge,2\lambda_*,(ge)^\dagger)$ with $g\in G'$ centralizing $\lambda_*$.
The centralizer of $\lambda_*$ in $G'$ is connected, with Lie algebra
$\operatorname{ad}(\mathfrak l'_0)$; hence $g\in H_0$. Replace $e$ by
$ge$.

Let $K_0=K'\cap H_0$, a maximal compact subgroup of $H_0$. For
$k\in K_0$ we have $[ke,(ke)^\dagger]=2\lambda_*$. Writing
$ke=\sum_{\alpha\in R_1}(ke)_\alpha$ and taking the component of this
identity in $V_\C$ we obtain
$2\lambda_*=\sum_{\alpha\in R_1}\|(ke)_\alpha\|^2\alpha$, hence
\begin{equation}\label{sym:moment}
 2(\lambda_*,Y)=\sum_{\alpha\in R_1}(\alpha,Y)\,\|(ke)_\alpha\|^2 .
\end{equation}
Put $\mathcal V=\mathfrak l'_1$ and
$\mathcal V_{\le0}=\bigoplus_{\alpha\in R_1,\,(\alpha,Y)\le0}
\mathfrak l'_\alpha$. If $ke\in\mathcal V_{\le0}$ for some $k\in K_0$,
then the right side of \eqref{sym:moment} is $\le0$ and the left side
is $\ge0$; hence $(ke)_\alpha=0$ unless $(\alpha,Y)=0$, and
$[Y,ke]=0$. This contradicts the vanishing of the centralizer of $ke$ in
$\mathfrak l'_0$, since $Y\ne0$. Let $P_Y\subset H_0$ be the parabolic
subgroup whose Lie algebra is spanned by $V_\C$ and the
$\mathfrak l'_\gamma$, $\gamma\in R_0$, $(\gamma,Y)\le0$. It preserves
$\mathcal V_{\le0}$, and $H_0=P_YK_0$. Therefore
\begin{equation}\label{sym:miss}
 H_0e\cap\mathcal V_{\le0}=\emptyset .
\end{equation}
In particular $\mathcal V_{\le0}\ne\mathcal V$.

Let $B'\subset P_Y$ be a Borel subgroup of $H_0$ containing the maximal
torus with Lie algebra $V_\C$, and let $\mathcal E$ be the homogeneous
vector bundle on the flag variety $\mathcal B=H_0/B'$ with fibre
$\mathcal V/\mathcal V_{\le0}$; its rank is positive. By
\eqref{sym:miss}, $gB'\mapsto(g,\,g^{-1}e\bmod\mathcal V_{\le0})$ is a
nowhere vanishing section of $\mathcal E$, so the top Chern class of
$\mathcal E$ vanishes. A $B'$-stable filtration of the fibre with
one-dimensional quotients shows that this class is the product of the
first Chern classes of the line bundles $\mathcal L_\alpha$ attached to
the weights $\alpha\in R_1$ with $(\alpha,Y)>0$.

The variety $\mathcal B$ and the bundles $\mathcal L_\alpha$ depend
only on the Lie algebra $\mathfrak l'_0\simeq\bigoplus_i\mathfrak{gl}_{m_i}$,
its Borel subalgebra and the weights $\alpha$. The linear forms
$n\cdot\zeta$, $n\in\Z^b$, are characters of the diagonal torus of
$\prod_i\GL_{m_i}(\C)$; we may therefore replace $H_0$ by this group,
and $\mathcal B$ is the product of the varieties of complete flags in
$\C^{m_i}$. Borel's presentation of the cohomology of flag varieties \cite{Bor}
identifies $H^*(\mathcal B,\C)$ with $\C[V_\C]/I_+$, via
$\zeta_p\mapsto\xi_p$, the first Chern class of the corresponding
tautological line bundle. The linear form $(\alpha,x)=n\cdot\zeta$
is mapped to $\pm c_1(\mathcal L_\alpha)$, with a sign independent of
$\alpha$. The vanishing of the top Chern class proves the lemma.
\end{proof}

\begin{remark}\label{sym:distinct}
If the summands of $\Pi$ are pairwise inequivalent, then $R_0$ is
empty, $I_+$ is the ideal of polynomials vanishing at the origin, and
Lemma~\ref{sym:chern} says that every half-space $(\cdot,Y)\ge0$
containing $\lambda_*$ contains an element of $R_1$ in its interior.
Equivalently, $\lambda_*$ lies in the interior of the cone generated by
$R_1$. In this case two distinct elements of $R_1$ have nonpositive
inner product, since their difference would otherwise be a root of
degree zero, and $R_1$ is a basis of $V$.
\end{remark}

\subsection{Division by the Vandermonde product}
Put
\[
 P_1(x)=\prod_{\alpha\in R_1}(\alpha,x)=\prod_{n\in\fD}(n\cdot z-1),
 \qquad
 \Delta_0(z)=\prod_{p<q,\ \tau_p\simeq\tau_q}(z_p-z_q).
\]
The polynomial $P_1$ is invariant under $W_0$, since $W_0$ fixes
$\lambda_*$ and permutes $R_1$; the polynomial $\Delta_0$, of degree
$d_0$, is alternating, and $\Delta_0(z)=\Delta_0(z-z_*)$. Let
$\partial_0$ be the differential operator with constant coefficients
obtained from $\Delta_0$ by replacing each $z_p$ by
$\partial/\partial z_p$. Then $c_0=\partial_0\Delta_0$ is a nonzero
constant, and for a holomorphic function $A$ near $z_*$ with values in
a Fr\'echet space,
\begin{equation}\label{sym:diff}
 \partial_0(\Delta_0A)(z_*)=c_0\,A(z_*),
\end{equation}
because the derivatives of order less than $d_0$ of $\Delta_0$ vanish
at $z_*$.

An element $r\in W_0$ is represented in $G(F)$ by the image of a
permutation matrix in $\GL_8(F)$ which permutes blocks of equal size
and preserves the order inside each block. Since equivalent summands
are realized on the same space, the spaces of $r\tau_L$ and $\tau_L$
coincide, and $M(r,z)$ is an endomorphism of $\mathcal A_Q(\tau_L)$.
We write $rz$ for the permuted parameter, so that
$r\lambda(z)=\lambda(rz)$. The operators $M(w,z)$ commute with the
action of $K$, and the $K$-isotypic subspaces of the spaces
$\mathcal A_{Q'}(w\tau_L)$ are finite-dimensional; thus
$z\mapsto M(w,z)\varphi$ takes its values in a finite-dimensional
space.

\begin{lemma}\label{sym:sign}
\begin{enumerate}
\item For $r\in W_0$ the operator $M(r,z)$ is holomorphic near $z_*$,
and $M(r,z_*)=\operatorname{sgn}(r)$. If $r$ is the transposition of
two adjacent equivalent summands $\tau_p,\tau_{p+1}$, then $M(r,z)=-1$
for $z_p=z_{p+1}$.
\item For every $\varphi\in\mathcal A_Q(\tau_L)$ the function
$P_1(x)E_Q(\cdot,z,\varphi)$ is holomorphic near $z_*$, vanishes on the
hyperplanes $z_p=z_q$, $\tau_p\simeq\tau_q$, and is divisible by
$\Delta_0(z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The operator $M(r,z)$ is a product of elementary operators of
internal rays, holomorphic near $z_*$ by Lemma~\ref{res:rank}(1). Let
$r$ be the transposition of the adjacent summands $\tau_p=\tau_{p+1}$,
of degree $d$. It inverts a single ray $D$, which is internal, and
$M(r,z)$ is the elementary operator of $D$, induced from the
intertwining operator of the maximal parabolic subgroup $LU_D$ of
$L_D$. Put $L_D^\sharp=\GL_{2d}\times\prod_{i\ne p,p+1}\GL_{d_i}$, a
Levi subgroup of $\GL_8$. Then $L_D^\sharp=Z\cdot\ell(L_D)$, and
$\ell$ maps $U_D$ isomorphically onto the unipotent radical of the
standard parabolic subgroup of type $(d,d)$ of the factor $\GL_{2d}$.
Composition with $\ell$ is therefore an isomorphism of the
representation of $L_D^\sharp(\A)$ induced from
$\boxtimes_i\tau_i|\det|^{-z_i}$ onto the representation of $L_D(\A)$
induced from $\tau_Le^{\lambda(z)}$, and it carries to the operator in
question the intertwining operator $J(t)$, $t=z_{p+1}-z_p$, of the
representations of $\GL_{2d}(\A)$ induced from
$\tau_p|\det|^{t_1}\otimes\tau_p|\det|^{t_2}$, $t=t_1-t_2$, extended
by the identity on the other factors. At $t=0$ the operator $J(0)$ is
an endomorphism of the representation of $\GL_{2d}(\A)$ induced from
$\tau_p\otimes\tau_p$. Each local component of this representation is
irreducible, being induced from an irreducible unitary representation
\cite[\S7.2, $U(0)$]{BR}; hence $J(0)$ is a scalar $\epsilon$, and
$\epsilon^2=1$ by the functional equation $J(-t)J(t)=1$. Let
$\mathcal W_t$ be the Whittaker coefficient of the Eisenstein series at
the identity, a linear form on the induced space in the compact
picture. By the functional equation of the Eisenstein series,
$\mathcal W_{-t}\circ J(t)=\mathcal W_t$. By the formula
\eqref{fou:ls} of Lemma~\ref{fou:whit}, whose proof does not depend on
the present section, $\mathcal W_t=t\,\mathcal W'+O(t^2)$ with
$\mathcal W'\ne0$, because $L^S(1+t,\tau_p\times\tau_p^\vee)$ has a
simple pole at $t=0$. Comparing the coefficients of $t$ we find
$-\epsilon\,\mathcal W'=\mathcal W'$, so that $\epsilon=-1$. For
general $r$ write $r$ as a product of transpositions of adjacent
equivalent summands; equivalent summands are consecutive. The cocycle
relation and the fact that $z_*$ is fixed by $W_0$ give
$M(r,z_*)=\operatorname{sgn}(r)$.

(2) The holomorphy is Lemma~\ref{res:saturation}(3). Let $r$ be the
transposition of $\tau_p=\tau_{p+1}$. By the functional equation
\cite[Theorem 2.3(4)]{BL},
\[
 E_Q(\cdot,z,\varphi)=E_Q(\cdot,rz,M(r,z)\varphi)
\]
as meromorphic functions of $z$, where on the right the Eisenstein
series of the element $M(r,z)\varphi$ of a finite-dimensional subspace
of $\mathcal A_Q(\tau_L)$ is evaluated at $rz$. None of the affine
forms $n\cdot z-1$ vanishes identically on the hyperplane
$z_p=z_{p+1}$; hence the points $z^0$ of this hyperplane with
$P_1\ne0$ are dense in it near $z_*$. At such a point the Eisenstein
series $E_Q(\cdot,z,\psi)$ is holomorphic for every
$\psi\in\mathcal A_Q(\tau_L)$, $rz^0=z^0$ and $M(r,z^0)=-1$, so that
$E_Q(\cdot,z^0,\varphi)=-E_Q(\cdot,z^0,\varphi)=0$. By continuity
$P_1E_Q(\cdot,z,\varphi)$ vanishes on the hyperplane $z_p=z_{p+1}$ near
$z_*$. For two equivalent summands $\tau_p,\tau_q$ which are not
adjacent choose $r'\in W_0$ mapping the hyperplane $z_p=z_q$ to a
hyperplane $z_{p'}=z_{p'+1}$ of the kind just considered. Then
$P_1E_Q(\cdot,z,\varphi)=P_1(x)E_Q(\cdot,r'z,M(r',z)\varphi)$ vanishes
on $z_p=z_q$, since $P_1$ is invariant under $W_0$ and $M(r',z)\varphi$
is holomorphic near $z_*$ with values in a finite-dimensional space. A
holomorphic function with values in a Fr\'echet space which vanishes on
finitely many distinct hyperplanes is divisible by the product of their
equations.
\end{proof}

\begin{definition}\label{sym:lead}
For $\varphi\in\mathcal A_Q(\tau_L)$ put
\[
 u_\varphi=\left.\frac{P_1(x)\,E_Q(\cdot,z,\varphi)}{\Delta_0(z)}
 \right|_{z=z_*}
 =c_0^{-1}\,\partial_0\bigl(P_1(x)E_Q(\cdot,z,\varphi)\bigr)
 \Big|_{z=z_*}.
\]
\end{definition}

The quotient is holomorphic near $z_*$ by Lemma~\ref{sym:sign}(2), and
the two expressions agree by \eqref{sym:diff}. On the line $z=sz_*$
the polynomial $P_1$ equals $(s-1)^{|R_1|}$. When the summands of $\Pi$
are pairwise inequivalent, $\Delta_0=1$ and
$u_\varphi=\lim_{s\to1}(s-1)^{|R_1|}E_Q(\cdot,sz_*,\varphi)$. When a
summand is repeated, both $\Delta_0$ and $E_Q(\cdot,z,\varphi)$ vanish
identically on this line, and $u_\varphi$ is obtained from $P_1E_Q$ by
the differentiation $\partial_0$, of order $d_0$, in directions
transverse to it.

\begin{lemma}\label{sym:equiv}
\begin{enumerate}
\item The map $\varphi\mapsto u_\varphi$ is linear, and $u_\varphi$ is
an automorphic form on $G(\A)$.
\item Let $z\mapsto f_z$ be a holomorphic function near $z_*$ with
values in a finite-dimensional subspace of $\mathcal A_Q(\tau_L)$, and
write $E_Q(\cdot,z,f_z)$ for the value at $z$ of the Eisenstein series
of the element $f_z$. Then $P_1(x)E_Q(\cdot,z,f_z)/\Delta_0(z)$ is
holomorphic near $z_*$, and its value at $z_*$ is $u_\varphi$ with
$\varphi=f_{z_*}$.
\item The map $\varphi\mapsto u_\varphi$ intertwines the action of
$G(\A_f)$, of $K_\infty=\prod_{v\mid\infty}K_v$ and of the Lie algebra
of $G(F\otimes\R)$ on the representation induced from
$\tau_Le^{\lambda(z_*)}$ with right translation.
\item If $v$ is a finite place at which $\Pi$ is unramified, $\varphi$
is $K_v$-invariant and $u_\varphi\ne0$, then $u_\varphi$ is an
eigenfunction of the spherical Hecke algebra of $G(F_v)$ with Satake
parameter $q_v^{-\varpi}[c(\Pi_v)]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Linearity is clear. The function $u_\varphi$ is smooth, left
invariant under $G(F)$ and of uniform moderate growth, because
$P_1E_Q$ is holomorphic with values in a Fr\'echet space of such
functions. The projections onto the $K$-isotypic subspaces are
continuous on that space, so that $u_\varphi$ is $K$-finite. The
centre of the enveloping algebra of the Lie algebra of $G(F\otimes\R)$
acts on $E_Q(\cdot,z,\varphi)$ through the infinitesimal character of
the representation induced from $\tau_Le^{\lambda(z)}$, which is a
polynomial function of $z$. Differentiating in $z$ we see that the
derivatives of order at most $d_0$ of $P_1E_Q$ at $z_*$ span a
finite-dimensional space stable under this centre.

(2) Write $f_z=\sum_jc_j(z)\varphi_j$ with $(\varphi_j)$ a basis of
the subspace and $c_j$ holomorphic near $z_*$. Then
\[
 \frac{P_1(x)E_Q(\cdot,z,f_z)}{\Delta_0(z)}
 =\sum_jc_j(z)\,\frac{P_1(x)E_Q(\cdot,z,\varphi_j)}{\Delta_0(z)}
\]
is holomorphic near $z_*$ by Lemma~\ref{sym:sign}(2), and its value at
$z_*$ is $\sum_jc_j(z_*)u_{\varphi_j}=u_\varphi$.

(3) Let $g\in G(\A_f)$. In the domain of convergence, and then
identically, the right translate of $E_Q(\cdot,z,\varphi)$ by $g$ is
$E_Q(\cdot,z,f_z)$, where $f_z\in\mathcal A_Q(\tau_L)$ is defined by
$(f_z)_z(g')=\varphi_z(g'g)$. The function $k\mapsto H_Q(kg)$ on $K$ is
locally constant, hence takes finitely many values $H_1,\ldots,H_m$,
and $f_z=\sum_ie^{\langle\lambda(z),H_i\rangle}\varphi^{(i)}$ with
$\varphi^{(i)}\in\mathcal A_Q(\tau_L)$ independent of $z$. For an
element $X$ of the Lie algebra the corresponding family is
$f_z=R(X)\varphi+\langle\lambda(z),R(X)H_Q\rangle\,\varphi$, where
$R(X)$ is the right derivative; it is an affine function of $z$ with
values in a finite-dimensional subspace of $\mathcal A_Q(\tau_L)$. The
group $K_\infty$ acts on $\mathcal A_Q(\tau_L)$ independently of $z$.
In each case $f_{z_*}$ is the image of $\varphi$ under the
representation induced from $\tau_Le^{\lambda(z_*)}$, right translation
is continuous on the Fr\'echet space, and (3) follows from (2).

(4) The spherical Hecke algebra of $G(F_v)$ acts on
$E_Q(\cdot,z,\varphi)$ through the character attached to the
unramified principal series induced from $\tau_{L,v}e^{\lambda(z)}$,
which depends holomorphically on $z$. Hence it acts on $u_\varphi$
through the character at $z_*$, whose Satake parameter is
$q_v^{-\varpi}[c(\Pi_v)]$ (Section~\ref{sec:residues}).
\end{proof}

\subsection{Square-integrability}
\begin{theorem}\label{sym:l2}
Suppose that $|R_1|=N_0$; by Proposition~\ref{sym:bound}(2) this is the
case if $p_3^S(\Pi)\ge N(\Pi)$ for some admissible $S$. Then
$u_\varphi\in L^2(G(F)\backslash G(\A))$ for every
$\varphi\in\mathcal A_Q(\tau_L)$.
\end{theorem}

We use a criterion of Langlands \cite[I.4.11]{MW}, in the following
form. Let $u$ be an automorphic form on $G(\A)$. Suppose that for
every standard parabolic subgroup $Q'=L'U'$ the cuspidal component of
$u$ along $Q'$ is a finite sum of functions
\[
 g\longmapsto e^{\langle\mu,H_{Q'}(g)\rangle}\,p(H_{Q'}(g))\,\psi(g),
\]
with $\mu\in\mathfrak a_{L',\C}^*$, $p$ a polynomial on
$\mathfrak a_{L'}$ and $\psi\in\mathcal A_{Q'}(\sigma)$ for a unitary
cuspidal automorphic representation $\sigma$ of $L'(\A)$, and that the
real part of every \emph{exponent} $\mu$ occurring is a linear
combination with strictly negative coefficients of the simple roots of
$\mathfrak a_{L'}$, that is, of the restrictions to $\mathfrak a_{L'}$
of the simple roots of $G$ outside $L'$. Then $u$ is
square-integrable. In this normalization
$(M(w,z)\varphi)_{w\lambda(z)}$ has exponent $w\lambda(z)$.

\begin{lemma}\label{sym:alt}
For a holomorphic function $A$ of $\zeta\in V_\C$ near $0$, with values
in a complex vector space of functions, put
$\operatorname{alt}(A)(\zeta)=\sum_{r\in W_0}\operatorname{sgn}(r)A(r\zeta)$.
Then $\operatorname{alt}(A)$ is divisible by $\Delta_0$, and the value
of $\operatorname{alt}(A)/\Delta_0$ at $0$ depends only on the
homogeneous part of $A$ of degree $d_0$. If $A=\Phi_0A'$ with
$\Phi_0\in I_+$ a homogeneous polynomial and $A'$ holomorphic, this
value is zero.
\end{lemma}

\begin{proof}
The function $\operatorname{alt}(A)$ is alternating, so it vanishes on
the hyperplanes $\zeta_p=\zeta_q$ and is divisible by $\Delta_0$. Its
homogeneous part of degree $k$ is the alternation of that of $A$; it
vanishes for $k<d_0$, and for $k>d_0$ its quotient by $\Delta_0$
vanishes at $0$. If $A=\Phi_0A'$, the part of degree $d_0$ of $A$ is
$\Phi_0$ times a homogeneous part $A'_k$ of $A'$. Writing
$\Phi_0=\sum_iJ_iG_i$ with $J_i$ invariant, homogeneous of positive
degree, and $G_i$ homogeneous, the alternation of $J_iG_iA'_k$ is $J_i$
times an alternating polynomial of degree less than $d_0$, hence zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sym:l2}]
Put
\[
 f_z=|W_0|^{-1}\sum_{r\in W_0}\operatorname{sgn}(r)\,
       M(r,r^{-1}z)\varphi .
\]
By Lemma~\ref{sym:sign}(1) this is a holomorphic function of $z$ near
$z_*$ with $f_{z_*}=\varphi$, and it takes its values in a
finite-dimensional subspace of $\mathcal A_Q(\tau_L)$. By
Lemma~\ref{sym:equiv}(2) and \eqref{sym:diff},
\[
 u_\varphi
 =c_0^{-1}\,\partial_0\bigl(P_1(x)E_Q(\cdot,z,f_z)\bigr)\Big|_{z=z_*}.
\]
The cocycle relation
$M(r'r,r^{-1}z)=M(r',z)M(r,r^{-1}z)$ shows that
\begin{equation}\label{sym:fz}
 M(r,z)f_z=\operatorname{sgn}(r)\,f_{rz}\qquad(r\in W_0).
\end{equation}
Let $Q'=L'U'$ be a standard parabolic subgroup. The cuspidal component
along $Q'$ is a continuous linear map on the Fr\'echet space of
Section~\ref{sec:residues}, as in the proof of Lemma~\ref{res:detect};
it commutes with $\partial_0$ and with the evaluation at $z_*$. By
\eqref{res:ct} the cuspidal component of $u_\varphi$ along $Q'$
vanishes if $W(L,L')$ is empty, and otherwise it is
\[
 c_0^{-1}\,\partial_0\Bigl(\sum_{w\in W(L,L')}A_w(z)\Bigr)\Big|_{z=z_*},
 \qquad
 A_w(z)=P_1(x)\,(M(w,z)f_z)_{w\lambda(z)} .
\]
Each $A_w$ is a function on $G(\A)$ depending holomorphically on $z$
near $z_*$, by Lemma~\ref{res:saturation}(3) applied to the elements of
a basis of a finite-dimensional space containing the $f_z$. The set
$W(L,L')$ is stable under right multiplication by $W_0$. By the cocycle
relation, \eqref{sym:fz} and the invariance of $P_1$,
\[
 A_{wr}(z)
 =\operatorname{sgn}(r)\,P_1(x)\,(M(w,rz)f_{rz})_{w\lambda(rz)}
 =\operatorname{sgn}(r)\,A_w(rz)\qquad(r\in W_0).
\]
Hence the sum of the functions $A_{w'}$ over the coset $w'\in wW_0$ is
$\operatorname{alt}(A_w)$, in the notation of Lemma~\ref{sym:alt} with
$\zeta=z-z_*$. By that lemma it is divisible by $\Delta_0$, although
the single terms need not be, and by \eqref{sym:diff} the coset
contributes
\begin{equation}\label{sym:coset}
 \left.\frac{\operatorname{alt}(A_w)}{\Delta_0}\right|_{z=z_*}
\end{equation}
to the cuspidal component of $u_\varphi$ along $Q'$. Since
$e^{\langle w\lambda(z),H\rangle}=e^{\langle w\lambda_*,H\rangle}
e^{\langle wx,H\rangle}$ and $W_0$ fixes $\lambda_*$, the function
\eqref{sym:coset} is the product of
$e^{\langle w\lambda_*,H_{Q'}(g)\rangle}$ and a polynomial in
$H_{Q'}(g)$ with coefficients in $\mathcal A_{Q'}(w\tau_L)$; its only
exponent is $w\lambda_*$, which is real.

It remains to prove that \eqref{sym:coset} vanishes identically
whenever $w\lambda_*$ is not a linear combination with strictly
negative coefficients of the simple roots of $\mathfrak a_{L'}$.
Suppose that this is the case, and let $\beta_0$ be a simple root of
$G$ outside $L'$ at which the coefficient of $w\lambda_*$ is
nonnegative. Let $Y'\in\mathfrak a_{L'}^*$ be the vector such that
$(\gamma,Y')$ is the coefficient of $\beta_0$ in $\gamma$ for every
$\gamma$ in the root lattice; it corresponds to a fundamental coweight
under the metric. Then $Y'\ne0$, $(w\lambda_*,Y')\ge0$, and a root
$\gamma$ of $G$ with $(\gamma,Y')>0$ is positive. Put
$Y=w^{-1}Y'\in V$; then $Y\ne0$ and $(\lambda_*,Y)\ge0$. Let
$\alpha=u_n\in R_1$ with $(\alpha,Y)>0$, and let $\beta$ be a root of
$G$ whose projection lies on the ray $D_n$. Then
$(w\beta,Y')=(\beta,Y)$ is a positive multiple of $(\alpha,Y)$, so
that the root $w\beta$ is positive. Thus $w$ does not invert $D_n$. By
Lemma~\ref{res:saturation}(3), applied as above, the function
\[
 A'_w(z)=\prod_{n\in\fD,\ (u_n,Y)\le0}(n\cdot z-1)\,
   (M(w,z)f_z)_{w\lambda(z)}
\]
is holomorphic near $z_*$, and
\[
 A_w(z)=\Phi_0(\zeta)\,A'_w(z),\qquad
 \Phi_0=\prod_{\alpha\in R_1,\ (\alpha,Y)>0}(\alpha,x).
\]
The polynomial $\Phi_0$ is homogeneous in $\zeta$, and it belongs to
$I_+$ by Lemma~\ref{sym:chern}. By Lemma~\ref{sym:alt}, applied to the
values at each point of $G(\A)$, the function \eqref{sym:coset}
vanishes identically. Consequently the criterion applies to
$u_\varphi$, which is square-integrable.
\end{proof}

\part{The global descent}

\section{The generic constant term and the Fourier coefficient}\label{fou:sec}

Fix a nontrivial character $\psi$ of $F\backslash\A$. Let $U_M$ be the
unipotent radical of the standard Borel subgroup of $M$ and $\psi_M$
the character of $[U_M]$ equal to $\psi$ on each simple root subgroup
of $M$, in the coordinates of the pinning. For a continuous function
$u$ on $G(F)\backslash G(\A)$ put
\[
 \cW_P(u)(g)=\int_{[U_M]}\int_{[N]}u(nvg)\,dn\,\psi_M(v)^{-1}\,dv,
 \qquad g\in G(\A).
\]
The simple roots of $G$ form a basis of $X^*(T)$, so every generic
character of $[U_M]$ is conjugate to $\psi_M$ under $T(F)$, and the
vanishing of the function $\cW_P(u)$ does not depend on $\psi$ or on the
pinning.

\subsection{Whittaker coefficients on general linear groups}
Let $C_1,\ldots,C_b$ be unitary cuspidal automorphic representations of
$\GL_{a_1}(\A),\ldots,\GL_{a_b}(\A)$, realized on spaces of cusp forms
and not necessarily distinct, and put $a=\sum_ja_j$. Let $P'=M'N'$ be
the standard parabolic subgroup of $\GL_a$ with $M'=\prod_j\GL_{a_j}$,
let $V$ be the group of upper triangular unipotent matrices and
$\psi_V$ a generic character of $[V]$. Let $I$ be the space of smooth
functions $\Phi$ on $N'(\A)M'(F)\backslash\GL_a(\A)$, right finite under
the standard maximal compact subgroup $K'=\prod_vK'_v$, such that
$m\mapsto\delta_{P'}^{-1/2}(m)\Phi(mk)$ lies in the space of
$\boxtimes_jC_j$ for every $k\in K'$. For $t\in\C^b$ put
$\Phi_t(nmk)=\Phi(mk)\prod_j|\det m_j|^{t_j}$ and
\[
 E(g,t,\Phi)=\sum_{\gamma\in P'(F)\backslash\GL_a(F)}\Phi_t(\gamma g),
 \qquad
 \cW_t(\Phi)=\int_{[V]}E(n,t,\Phi)\,\psi_V(n)^{-1}\,dn .
\]
The Eisenstein series is meromorphic in $t$. Its intertwining operators
are products of operators of rank one in the variables $t_i-t_j$, and
the proofs of Lemma~\ref{res:rank}(1) and Lemma~\ref{res:detect} apply:
$E(\cdot,t,\Phi)$ and $\cW_t(\Phi)$ are holomorphic in a neighbourhood
of the set where all $t_i-t_j$ are imaginary, in particular near the
line $\C\mathbf 1$. Replacing $t$ by $t+c\mathbf 1$ multiplies
$E(g,t,\Phi)$ by $|\det g|^c$ and does not change $\cW_t(\Phi)$.

Fix an isomorphism of $\boxtimes_jC_j$ with a restricted tensor product
$\otimes_v\sigma_v$ of irreducible unitary generic representations of
the groups $M'(F_v)$, $\sigma_v=\otimes_jC_{j,v}$. The description
\eqref{res:js} applies to the local components of every unitary
cuspidal automorphic representation of a general linear group, with the
same references, and we use it for the $C_{j,v}$. The isomorphism
induces an isomorphism $I\simeq\otimes_vI_v$,
where $I_v$ is the space of $K'_v$-finite vectors of the representation
of $\GL_a(F_v)$ induced from $\sigma_v$, realized by functions with
values in the space of $\sigma_v$, and the restricted tensor product is
taken with respect to $K'_v$-fixed vectors $\Phi_v^\circ$. Let
$I_v^\infty\supset I_v$ be the space of smooth vectors. For each $t$ the
group $\GL_a(F_v)$ acts on $I_v^\infty$ by $\rho_{v,t}$, where
$(\rho_{v,t}(g)\Phi)_t=\Phi_t(\,\cdot\,g)$. We say that $\psi_V$ is
unramified at a finite place $v$ if its restriction to each simple root
subgroup, identified with $F_v$, has conductor $\mathfrak o_v$. Put
\[
 D_C(t)=\prod_{i<j,\ C_i\simeq C_j}(t_i-t_j).
\]

\begin{lemma}\label{fou:whit}
\begin{enumerate}
\item For every place $v$ there are linear forms $\mathcal J_{v,t}$ on
$I_v$, $t\in\C^b$, such that $t\mapsto\mathcal J_{v,t}(\Phi_v)$ is entire
and depends only on $t$ modulo $\C\mathbf 1$, for every
$\Phi_v\in I_v$. For every $t$ the form $\mathcal J_{v,t}$ is nonzero. If
$v$ is finite, then
$\mathcal J_{v,t}\circ\rho_{v,t}(n)=\psi_{V,v}(n)\mathcal J_{v,t}$ for
$n\in V(F_v)$. If $v$ is archimedean, $\mathcal J_{v,t}$ extends to a
continuous linear form on $I_v^\infty$ with the same property.
\item Let $S$ be a finite set of places containing the archimedean
places and the places at which some $C_j$ or $\psi_V$ is ramified. For
$\Phi=\otimes_v\Phi_v\in I$ with $\Phi_v=\Phi_v^\circ$ for $v\notin S$,
\begin{equation}\label{fou:ls}
 \cW_t(\Phi)=\prod_{i<j}L^S(1+t_i-t_j,C_i\times C_j^\vee)^{-1}\,
   \prod_{v\in S}\mathcal J_{v,t}(\Phi_v)
\end{equation}
as meromorphic functions of $t$.
\item Near the line $\C\mathbf 1$ one has $\cW_t=D_C(t)\,\cW_t^\natural$,
where $\cW_t^\natural(\Phi)$ is holomorphic in $t$ for every $\Phi\in I$.
For $\Phi$ as in {\rm(2)},
\[
 \cW^\natural_{0}(\Phi)=\gamma_S\prod_{v\in S}\mathcal J_{v,0}(\Phi_v),
 \qquad\gamma_S\in\C^\times .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Let $w_0$ be the longest element of the Weyl group of $\GL_a$,
$w_{M'}$ that of $M'$, and $w'=w_0w_{M'}$, represented by permutation
matrices. Then $M''=w'M'w'^{-1}$ is the standard Levi subgroup with the
blocks in the reverse order; let $P''=M''N''$ be the corresponding
standard parabolic subgroup. Conjugation by $w'$ maps $V\cap M'$ onto
$V\cap M''$ and $N'$ onto the opposite of $N''$, and
$\psi'(n_1)=\psi_V(w'n_1w'^{-1})$ is a generic character of
$[V\cap M']$.

In the domain of absolute convergence unfold along
$P'(F)\backslash\GL_a(F)/V(F)$. In the Bruhat sum, a simple root of $V$
mapped into $N'$ forces vanishing by genericity of $\psi_V$;
if a simple root of $M'$ pulls back to a nonsimple root, the character
on $V\cap M'$ is degenerate and cuspidality gives vanishing.
For a surviving minimal representative, the simple roots of $M'$
pull back to simple roots and the other simple roots map to negative
roots outside $M'$. Hence it is negative on all positive roots outside
$x^{-1}M'x$, giving $x=w_{M'}w_0=w'^{-1}$.
Since $V\cap w'P'w'^{-1}=V\cap M''$,
\[
 \cW_t(\Phi)=\int_{N''(\A)}W\bigl(\Phi_t(\,\cdot\,w'^{-1}n)\bigr)
 \psi_V(n)^{-1}\,dn,\qquad
 W(\xi)=\int_{[V\cap M']}\xi(n_1)\psi'(n_1)^{-1}\,dn_1,
\]
for $\xi$ in the space of $\boxtimes_jC_j|\det|^{t_j}$; here $N''(\A)$
carries the probability quotient measure. By genericity of the cuspidal
data and local Whittaker uniqueness \cite[\S1.1.2]{Cog},
$W=\otimes_v\lambda_v$ with nonzero $\psi'_v$-Whittaker forms
$\lambda_v$, normalized to one on $\xi_v^\circ=\Phi_v^\circ(1)$ at
places where the datum and character are unramified. With the
compatible product measure (integral points of volume one at finite
places), we obtain $\cW_t(\Phi)=\prod_v\mathcal J_{v,t}(\Phi_v)$, where
\[
 \mathcal J_{v,t}(\Phi_v)=\int_{N''(F_v)}
 \lambda_v\bigl(\Phi_{v,t}(w'^{-1}n)\bigr)\psi_{V,v}(n)^{-1}\,dn .
\]
The integral is unchanged under $t\mapsto t+c\mathbf 1$.

(1) If $v$ is finite, the integral $\mathcal J_{v,t}(\Phi_v)$ continues
to an entire function of $t$, and for every $t$ it defines a nonzero
Whittaker functional on the induced representation
\cite[Proposition 3.1]{Sh81}.

At archimedean $v$ use smooth representations and continuous
Whittaker forms. By \eqref{res:js} and \cite[Theorem~3.1]{BR}, refine
$P'$ to a standard parabolic $P^\flat=M^\flat N^\flat$, with
$M^\flat=\prod_{j,k}\GL_{m_{jk}}$ and $\sum_km_{jk}=a_j$, so that
$\sigma_v$ is induced from $\sigma^\flat|\cdot|^\varrho$ on $M^\flat$,
where $\sigma^\flat$ is irreducible unitary square-integrable modulo
centre, $\varrho_{jk}\in\R$, and
$|m|^\mu=\prod_{j,k}|\det m_{jk}|^{\mu_{jk}}$.
These identifications hold on the smooth completions by
Casselman--Wallach \cite[Theorem 11.6.7]{Wal}.

For $\mu$ as above let $\mathcal I^\flat(\mu)$ be the representation of
$\GL_a(F_v)$ induced from $\sigma^\flat|\cdot|^\mu$, realized on the
space $\mathcal I^\flat$ of the restrictions of its elements to $K'_v$,
which does not depend on $\mu$; for $f\in\mathcal I^\flat$ let $f_\mu$
be the corresponding function on $\GL_a(F_v)$. Put
$w^\flat=w_0w_{M^\flat}$, let $N^\sharp$ be the unipotent radical of the
standard parabolic subgroup with Levi subgroup
$w^\flat M^\flat w^{\flat-1}$, and let $\lambda^\flat$ be a nonzero
Whittaker functional on $\sigma^\flat$ for the character
$n\mapsto\psi_{V,v}(w^\flat nw^{\flat-1})$ of $(V\cap M^\flat)(F_v)$.
It exists because the blocks are of size one, or of size two over
$\R$, and the square-integrable data are generic
\cite[\S\S8,9.1,9.2]{BR}. The Jacquet integral
\[
 \Lambda_\mu(f)=\int_{N^\sharp(F_v)}
 \lambda^\flat\bigl(f_\mu(w^{\flat-1}n)\bigr)\psi_{V,v}(n)^{-1}\,dn
\]
converges for sufficiently large real parts of the ordered differences
of $\mu$. Wallach's theorem \cite[Theorems 40 and 41]{WalWP}
gives its entire continuation, continuity on smooth vectors and an
isomorphism of Whittaker spaces for every parameter. In particular,
each $\Lambda_\mu$ is nonzero and spans the Whittaker space.
Apply the same theorem in $M'$ to $P^\flat\cap M'$ and denote the
resulting Jacquet functional by $\Lambda'_\varrho$. By Whittaker
uniqueness, $\lambda_v=c_1\Lambda'_\varrho$ for some $c_1\ne0$.
Under induction in stages a section $\Phi$ corresponds to
$f\in\mathcal I^\flat$ with $\Phi_t(g)(1)=f_{\varrho+\tilde t}(g)$,
where $\tilde t_{jk}=t_j$. Writing $w_1=w_{M'}w_{M^\flat}$, we have
$w'w_1=w^\flat$ and $N^\sharp=(w'N_1w'^{-1})N''$, where $N_1$ is
the integration group for $\Lambda'_\varrho$. Fubini on compactly
supported sections in the open Bruhat cell gives
\begin{equation}\label{fou:arch}
 \mathcal J_{v,t}(\Phi_v)=c_1\Lambda_{\varrho+\tilde t}(f).
\end{equation}
In the convergence chamber both sides are continuous Whittaker
forms; uniqueness and their nonzero restrictions to open-cell
sections give the equality for all smooth sections there.
Wallach's theorem gives the entire continuation of the right side,
which is nonzero at every parameter and hence on the dense subspace
$I_v$. Invariance under common shifts follows by continuation.

(2) At $v\notin S$ write $\sigma_v$ as the unramified principal series
of $M'$ with character $\chi$. By induction in stages $\rho_{v,t}$ is
the principal series of $\GL_a$ with character $\chi_t$. Denote the
Jacquet-integral Whittaker functionals of these two principal series
(for $w_{M'}$ and $w_0$, respectively) by $\lambda_\chi$ and
$\Lambda_{\chi_t}$. Casselman--Shalika
\cite[Proposition 2.1 and Theorem 5.4]{CS} gives
\[
 \Lambda_{\chi_t}(\widetilde\Phi^\circ)=\prod_{\alpha>0}
   (1-q_v^{-1}\chi_t(\alpha^\vee(\varpi_v))),\qquad
 \lambda_\chi(\xi^\circ)=\prod_{\alpha>0,\ \alpha\in M'}
   (1-q_v^{-1}\chi(\alpha^\vee(\varpi_v))).
\]
The second scalar is nonzero by \eqref{res:js}, and
$\lambda_v=\lambda_\chi/\lambda_\chi(\xi^\circ)$.
The decompositions $w_0=w_{M'}w'^{-1}$ and $V=(V\cap M'')N''$
give $\Lambda_{\chi_t}=\lambda_\chi(\xi^\circ)\mathcal J_{v,t}$:
the integrals agree by Fubini on compactly supported open-cell sections,
and Whittaker uniqueness \cite[\S9.7]{ShK} extends the identity.
Consequently
\[
 \mathcal J_{v,t}(\Phi_v^\circ)=\prod_{\alpha>0,\ \alpha\notin M'}
   (1-q_v^{-1}\chi_t(\alpha^\vee(\varpi_v)))
 =\prod_{i<j}L_v(1+t_i-t_j,C_{i,v}\times C_{j,v}^\vee)^{-1}.
\]
Taking the product in the convergence chamber and continuing
meromorphically proves \eqref{fou:ls}.

(3) By Lemma~\ref{cube:rs} the function
$L^S(1+s,C_i\times C_j^\vee)$ is holomorphic and nonzero at $s=0$ if
$C_i\not\simeq C_j$, and has a simple pole there if $C_i\simeq C_j$.
The product of the inverse $L$-functions in \eqref{fou:ls} is
therefore $D_C(t)$ times a holomorphic function without zeros near
$\C\mathbf 1$, whose value at $t=0$ we denote by $\gamma_S$. Every
element of $I$ is a finite sum of vectors as in (2), for suitable $S$.
\end{proof}

\subsection{The constant term along \texorpdfstring{$P$}{P}}
We return to the notation of Sections~\ref{sec:residues} and
\ref{sec:sym}.

\begin{proposition}\label{fou:ct}
Suppose that $p_3^S(\Pi)=N(\Pi)$ for an admissible set $S$. Then there
is $\varphi=\otimes_v\varphi_v\in\mathcal A_Q(\tau_L)$, with
$\varphi_v=\varphi_v^\circ$ for all $v\notin S$, such that
$\cW_P(u_\varphi)\ne0$. In particular $u_\varphi\ne0$.
\end{proposition}

\begin{proof}
Let $W(L;M)$ be the set of $w\in W$ such that $wLw^{-1}\subset M$, $w$
maps the positive roots of $L$ to positive roots, and $w^{-1}$ maps the
positive roots of $M$ to positive roots. For such $w$ the simple roots
of $L$ are mapped to simple roots of $M$, so that $L_w=wLw^{-1}$ is a
standard Levi subgroup and $w\in W(L,L_w)$; let $Q_w=L_wU_w\subset P$ be
the standard parabolic subgroup. For
$\phi\in\mathcal A_{Q_w}(w\tau_L)$ and $\mu\in\mathfrak a_{L_w,\C}^*$
let
\[
 E^P(g,\mu,\phi)=\sum_{\gamma\in(Q_w\cap M)(F)\backslash M(F)}
 \phi_\mu(\gamma g)
\]
be the Eisenstein series on $M$. The constant term of $E_Q$ along $P$
is
\begin{equation}\label{fou:ctp}
 \int_{[N]}E_Q(ng,z,\varphi)\,dn=\sum_{w\in W(L;M)}
   E^P\bigl(g,w\lambda(z),M(w,z)\varphi\bigr)
\end{equation}
\cite[(6.17)]{BL}, first in the domain of convergence and then as an
identity of meromorphic functions of $z$.

The element $w_P$ lies in $W(L;M)$ and satisfies $w_P\varpi=-\varpi$.
If another $w$ has this property, then $w=w_Pr$ with $r$ in the Weyl
group of $M$, and positivity of $w^{-1}w_P$ on the positive roots of $M$
forces $r=1$. Thus $(w\varpi,\varpi)>-(\varpi,\varpi)$ for $w\ne w_P$.
Let $\mathsf c:\mathbb G_m\to T$ have
$\langle\alpha_i,\mathsf c\rangle=\delta_{i2}$, so its image is the
connected centre of $M$ and $\langle\mu,\mathsf c\rangle=(\mu,\varpi)$.
Fix $y\in\A^\times$ with $|y|\ne1$, put $a=\mathsf c(y)$ and write
$l_ah(g)=h(ag)$. Each term of \eqref{fou:ctp} is an eigenfunction of
$l_a$:
\[
 l_a E^P(\cdot,w\lambda(z),\phi)=\epsilon_w(z)
     E^P(\cdot,w\lambda(z),\phi),\qquad
 |\epsilon_w(z)|=\delta_P^{1/2}(a)|y|^{\Re(w\lambda(z),\varpi)}.
\]
The $\epsilon_w$ are entire and nonvanishing, and at $z_*$ their
absolute values separate the term of $w_P$ from the others. The
spectral projector
\[
 \mathcal P_z=\prod_{w\in W(L;M),\ w\ne w_P}
 \frac{l_a-\epsilon_w(z)}{\epsilon_{w_P}(z)-\epsilon_w(z)}
\]
is therefore holomorphic near $z_*$. Since $a$ commutes with $U_M$,
this projector commutes with the Whittaker integration. For $z$ in
general position near $z_*$ and $m\in M(\A)$, we obtain
\begin{equation}\label{fou:proj}
 \bigl(\mathcal P_z\,\cW_P(E_Q(\cdot,z,\varphi))\bigr)(m)
 =\int_{[U_M]}E^P\bigl(vm,w_P\lambda(z),M(w_P,z)\varphi\bigr)
   \psi_M(v)^{-1}\,dv .
\end{equation}

We apply Lemma~\ref{fou:whit} to the right side.
The action of $w_P$ on $M$ descends under $\ell$ to an automorphism
$\iota$ of $\GL_8$, the composite of inverse transpose and a rational
inner automorphism (the action on the torus is negative reversal).
Thus $L^*=w_PLw_P^{-1}$ is the preimage of the block Levi $M'$ of sizes
$d_b,\ldots,d_1$ and the transported cuspidal datum is the pullback of
$\boxtimes_j C_j$ with $C_j\simeq\tau_{b+1-j}^\vee$ (the transported
spaces consist of $\xi'\circ\iota^{-1}$).
The transported twist is the pullback of $\prod_j|\det g_j|^{t_j}$, with
\[
 t=t(z),\qquad t_j=z_{b+1-j},\qquad
 D_C(t(z))=(-1)^{d_0}\Delta_0(z).
\]
Write $Q^*=Q_{w_P}$ and use $I,P'$ of Lemma~\ref{fou:whit} for this
datum. For $\phi\in\mathcal A_{Q^*}(w_P\tau_L)$ define
$\Phi[\phi]\in I$ by
$\Phi[\phi](\ell(m))=\delta_P^{-1/2}(m)\phi(m)$;
existence and uniqueness follow from the scalar factorization
$\GL_8(\A)=Z(\A)\ell(M(\A))$ and the compatible compact subgroups.
Since $\ell$ identifies the rational parabolic coset spaces and
carries $(U_M,\psi_M)$ isomorphically to $(V,\psi_V)$,
\[
 E^P(m,w_P\lambda(z),\phi)=\delta_P^{1/2}(m)\,
 E\bigl(\ell(m),t(z),\Phi[\phi]\bigr)\qquad(m\in M(\A)).
\]
For $m_0\in M(\A_f)$ and $\Phi\in I$ let $\rho_t(\ell(m_0))\Phi\in I$ be
the element with
$(\rho_t(\ell(m_0))\Phi)_t=\Phi_t(\,\cdot\,\ell(m_0))$; it depends
holomorphically on $t$, in a finite-dimensional subspace of $I$. The
right side of \eqref{fou:proj} at $m=m_0$ is
\[
 \delta_P^{1/2}(m_0)\,
 \cW_{t(z)}\bigl(\rho_{t(z)}(\ell(m_0))\,\Phi[M(w_P,z)\varphi]\bigr).
\]

By Proposition~\ref{sym:bound}(2) the conclusions of
Lemma~\ref{res:saturation} hold, and $P_1(x)M(w_P,z)\varphi$ is
holomorphic near $z_*$, with values in a finite-dimensional space. Put
\[
 F(z)=\Bigl(\mathcal P_z\,\cW_P\Bigl[
 \frac{P_1(x)}{\Delta_0(z)}E_Q(\cdot,z,\varphi)\Bigr]\Bigr)(m_0).
\]
This function is holomorphic near $z_*$ by Lemma~\ref{sym:sign}(2), and
$F(z_*)=(\mathcal P_{z_*}\cW_P(u_\varphi))(m_0)$. By \eqref{fou:proj}
and Lemma~\ref{fou:whit}(3), for $z$ in general position
\[
 F(z)=(-1)^{d_0}\delta_P^{1/2}(m_0)\,
 \cW^\natural_{t(z)}\bigl(\rho_{t(z)}(\ell(m_0))\,
   \Phi[P_1(x)M(w_P,z)\varphi]\bigr),
\]
and both sides are holomorphic near $z_*$. Let
$\varphi=\otimes_v\varphi_v$ be unramified outside $S$. By
\eqref{res:extreme} the value at $z_*$ of $P_1(x)M(w_P,z)\varphi$ is
$c_*\otimes_{v\in S}J_v(w_P,z_*)\varphi_v\otimes
\otimes_{v\notin S}\varphi_v^\circ$. Let $S'\supset S$ be a finite set
containing the places at which $\psi_V$ is ramified, and let
$m_0=(m_v)_{v\in S'\smallsetminus S}$. Since $\cW_t^\natural$ and the
forms $\mathcal J_{v,t}$ depend only on $t$ modulo $\C\mathbf 1$,
Lemma~\ref{fou:whit}(3) gives, with
$\mathcal J_v=\mathcal J_{v,0}$ and $\rho_v=\rho_{v,t(z_*)}$,
\begin{equation}\label{fou:value}
 F(z_*)=\pm\,\delta_P^{1/2}(m_0)\,\gamma_{S'}\,c_*
 \prod_{v\in S}\mathcal J_v\bigl(\Phi_v[J_v(w_P,z_*)\varphi_v]\bigr)
 \prod_{v\in S'\smallsetminus S}
   \mathcal J_v\bigl(\rho_v(\ell(m_v))\Phi_v^\circ\bigr),
\end{equation}
where $\Phi_v[\,\cdot\,]$ is the local analogue of $\Phi[\,\cdot\,]$ and
$\gamma_{S'}c_*\ne0$.

Let $v\in S'\smallsetminus S$. The representation $\rho_v$ of
$\GL_8(F_v)$ is induced from unramified characters whose exponents are
smaller than $\frac12$ in absolute value, up to a common twist. No two
of these characters differ by $|\cdot|^{\pm1}$, and $\rho_v$ is
irreducible \cite[Theorem 4.2]{BZ}. The form $\mathcal J_v$ is nonzero,
so it does not vanish on all translates of $\Phi_v^\circ$; as
$\GL_8(F_v)=Z(F_v)\ell(M(F_v))$, there is $m_v\in M(F_v)$ for which the
corresponding factor of \eqref{fou:value} is nonzero.

Let $v\in S$, and let $\sigma^*_v$ be the representation of $M(F_v)$
induced from the component at $v$ of
$w_P\tau_L\,e^{w_P\lambda(z_*)}$. Since $t(z_*)\in\C\mathbf 1$, we have
$\mathcal J_v=\mathcal J_{v,t(z_*)}$, a Whittaker functional on the
representation $\rho_v$, and
$\Phi_v[\phi_v]_{t(z_*)}\circ\ell=\delta_P^{-1/2}\phi_{v,w_P\lambda(z_*)}$
on $M(F_v)$. The map $\phi_v\mapsto\mathcal J_v(\Phi_v[\phi_v])$ is
therefore the composite of
$\phi_v\mapsto\delta_P^{-1/2}\phi_{v,w_P\lambda(z_*)}|_{M(F_v)}$, with
values in the space of $\sigma^*_v$, and a nonzero Whittaker functional
$\Lambda_v$ on $\sigma^*_v$, continuous on smooth vectors. Choose a
smooth vector $\beta^*$ of $\sigma^*_v$ with $\Lambda_v(\beta^*)\ne0$.
We realize the representation of $G(F_v)$ induced from
$\tau_{L,v}e^{\lambda(z)}$ as induced from $P(F_v)$ and the
representation $\sigma_{v,z}$ of $M(F_v)$ induced from
$\tau_{L,v}e^{\lambda(z)}$; then $\beta=\beta^*\circ
\operatorname{Int}(w_P)$ is a smooth vector of $\sigma_{v,z_*}$. Let
$h\in C_c^\infty(N(F_v))$ have integral one, and let $\varphi_{v,z}$
be the section supported in the open set $P(F_v)w_P^{-1}N(F_v)$ whose
value at $pw_P^{-1}n$ is $h(n)\,\delta_P^{1/2}(p)\,\sigma_{v,z}(p)\beta$,
with $\beta$ extended to a flat section in $z$. The integral
\[
 (J_v(w_P,z)\varphi_{v,z})(m)=\int_{N(F_v)}\varphi_{v,z}(w_P^{-1}nm)\,dn
\]
converges for all $z$, and a change of variables shows that its
restriction to $M(F_v)$ is $\delta_P^{1/2}$ times the transport of
$\beta$ by $\operatorname{Int}(w_P^{-1})$; at $z=z_*$ this is
$\delta_P^{1/2}\beta^*$. The element $w_P$ inverts no internal ray, so
that the operators $J_v(w_P,z)$ are holomorphic near $z_*$ on
$K_v$-finite vectors, by Lemma~\ref{res:saturation}(2).

At finite $v$ the sections are finite holomorphic combinations of
$K_v$-finite flat sections, as in Lemma~\ref{res:local}. By continuation
the local factor of \eqref{fou:value} on $\varphi_{v,z_*}$ equals
$\Lambda_v(\beta^*)\ne0$. At archimedean $v$, the elementary operators
extend continuously to smooth vectors and holomorphically near $z_*$
by \cite[Corollary 2.4]{BS} and Cauchy's formula as in the same lemma.
The operator on the open-cell section is given by its integral by
continuation. Thus the continuous functional
$\varphi_v\mapsto\mathcal J_v(\Phi_v[J_v(w_P,z_*)\varphi_v])$
takes the nonzero value $\Lambda_v(\beta^*)$ on the chosen smooth
section and cannot vanish on the dense subspace of $K_v$-finite vectors.

With these choices $F(z_*)\ne0$. Since $\mathcal P_{z_*}$ is a
polynomial in the translation $l_a$, the function $\cW_P(u_\varphi)$ is
not identically zero.
\end{proof}

\section{The descent integral}\label{sec:geo}

The descent attached to the nilpotent orbit $E_6(a_1)$ in $E_8$ was
proposed by Takanashi \cite{Tak} and studied by Jaswal
\cite[\S\S2--6 and Appendices~A--B]{Jas} in the split case with cuspidal
input. Here we apply it to the Laurent
coefficients constructed in Part~I for general unitary isobaric data,
treating both quasi-split forms of type $A_2$.

We begin with a split triple of type $E_6(a_1)$ and compute
the connected stabilizer of its descent character. In the next
three sections $H$ denotes such a connected stabilizer; $H_E$
is the group defined in the introduction.

Use the numbering of the simple roots in
Section~\ref{sec:unitary-restriction}, and denote the pinned simple
generators of $G$ by $E_i,F_i,H_i=[E_i,F_i]$.
On $\GG=\Lie G$ normalize the invariant
symmetric form $B$ by $B(E_i,F_i)=1$. For a grading element $s$ put
\[
 \GG^s_i=\{X\in\GG:[s,X]=iX\},\qquad
 \GG^s_{\ge j}=\bigoplus_{i\ge j}\GG^s_i.
\]
Fix a nontrivial additive character $\psi$ of $F\backslash\A$.
For a unipotent $F$-group $V$, including an additive space, give
$[V]=V(F)\backslash V(\A)$ the measure of mass one induced by a
product of local Haar measures, with integral points of volume one
almost everywhere.

\subsection{A rational triple of type \texorpdfstring{$E_6(a_1)$}{E6(a1)}}
In the subalgebra of type $E_6$ on nodes $1$ through $6$ put
\begin{align*}
 e&=E_1+E_2+E_3+E_5+E_6+[E_4,E_3]-[E_4,E_5],\\
 h&=12H_1+16H_2+22H_3+30H_4+22H_5+12H_6,\\
 f&=12F_1+16F_2+7F_3+7F_5+12F_6
                   +15[F_3,F_4]-15[F_5,F_4].
\end{align*}
In simple root coordinates let
\[
 \beta_1=\alpha_8,\qquad \beta_2=(2,3,4,6,5,4,3,1).
\]

\begin{lemma}\label{lem:descent-triple}
The elements $(e,h,f)$ form a rational $\mathfrak{sl}_2$-triple
of geometric type $E_6(a_1)$. The identity component
$H=Z_G(e,h,f)^\circ$ is the split $\SL_3$ generated by the root
groups for $\pm\beta_1,\pm\beta_2$.
\end{lemma}

\begin{proof}
The simple root values of $h$ are $(2,2,2,0,2,2,-12,0)$.
In particular $[h,e]=2e$ and $[h,f]=-2f$. For $i=3,5$ we have
\[
 \begin{aligned}
 [[E_4,E_i],[F_i,F_4]]&=H_i+H_4,\\
 [[E_4,E_i],F_i]&=E_4,\qquad [E_i,[F_i,F_4]]=F_4 .
 \end{aligned}
\]
The only degree-zero roots of this $E_6$ are $\pm\alpha_4$.
The mixed terms in $[e,f]$ therefore cancel in pairs, with
coefficients $7,-7$ at $E_4$ and $15,-15$ at $F_4$. The remaining
terms sum to $h$.

For the dimension calculations we use the Euclidean realization
with roots $\pm e_i\pm e_j$ for $i<j$ and
$(\pm1,\ldots,\pm1)/2$ with an even number of minus signs.
The simple roots, in node order, are
\[
 \tfrac12(e_1-e_2-e_3-e_4-e_5-e_6-e_7+e_8),\quad
 e_1+e_2,\quad e_{i+1}-e_i\quad(1\le i\le6).
\]
For a neutral element $s$ set $d_i=\dim\GG^s_i$. The dimensions
of the geometric nilpotent orbit $\mathcal O$ and of the triple
centralizer $C$ are
\[
 \dim\mathcal O=248-d_0-d_1,\qquad \dim C=d_0-d_2.
\]
Each irreducible triple module contains exactly one line
of weight zero or one, and only the trivial modules contribute to
the second difference.

Counting the root evaluations on $h$, including the Cartan subalgebra
in degree zero, we obtain $d_0=34$, $d_1=0$ and $d_2=26$. Within
$\mathfrak e_6$ the corresponding dimensions are $8,0,8$, so the
orbit there has dimension $78-8=70$ and is subregular. In $G$ the
dominant diagram is $20000202$, of type $E_6(a_1)$
\cite{CDT}.

The type $A_2$ of the reductive centralizer also appears in the
classification of Elashvili, Kac and Vinberg \cite[Table~5.3]{EKV}.
To identify the rational group and its isogeny type, note that the
roots perpendicular to $\mathfrak e_6$ are exactly
$\pm\beta_1,\pm\beta_2,\pm(\beta_1+\beta_2)$. By the root string rule
their root groups centralize the subgroup of type $E_6$. They generate
a split group of type $A_2$ whose coroot lattice is saturated, since
two maximal minors of the pair of coroots are $2$ and $3$ up to sign.
Thus this group is $\SL_3$. Its dimension is $8=d_0-d_2$, proving
the assertion about $H$.
\end{proof}

\subsection{Fourier coefficients}
For any rational triple $(e,h,f)$ of this geometric type put
\[
 H_f=Z_G(e,h,f)^\circ,\qquad U_e=\exp\GG^h_{\ge2},
 \qquad \psi_f(u)=\psi(B(f,\log u)).
\]
Only degree two contributes to the character. In particular, it is
trivial on commutators and on rational points. The group $H_f$
centralizes $f$ and preserves the measure on $U_e$ since it has
no nontrivial algebraic characters. For the split triple above,
the $107$ roots of $U_e$ are those $r=\sum_i r_i\alpha_i$ satisfying
\[
 r_1+r_2+r_3+r_5+r_6-6r_7\ge1.
\]
In root coordinates with generators
$E_1,E_2,E_3,E_5,E_6,[E_4,E_3],[E_4,E_5]$
the coefficients of $B(f,\cdot)$ are $12,16,7,7,12,15,-15$,
respectively, and the other coefficients vanish.

\begin{definition}\label{def:descent}
For a smooth automorphic function $\varphi$ of finite level on
$G(\A)$ define
\begin{equation}\label{eq:descent}
 D_\varphi(x)=\int_{[U_e]}\varphi(ux)\psi_f(u)^{-1}\,du,
       \qquad x\in H_f(\A).
\end{equation}
For a space $\cR$ of such functions of uniform moderate growth
let
\[
 \cD_f=\operatorname{span}_{\mathbb C}
 \{D_{R(g)\varphi}:g\in G(\A),\ \varphi\in\cR\},
 \qquad R(g)\varphi(y)=\varphi(yg).
\]
\end{definition}

Rational conjugation shows that $D_\varphi$ is left
$H_f(F)$-invariant. The space $\cD_f$ is stable under right
translation by $H_f(\A)$. Compactness of $[U_e]$ permits
differentiation and passage to residues under the integral.
The functions in $\cD_f$ are smooth, of finite level and of
uniform moderate growth, since restriction along the algebraic
embedding of $H_f$ bounds heights by a fixed power. 

If $\gamma\in G(F)$ conjugates the triple to $(e',h',f')$, then
\[
 D^{f'}_\varphi(\gamma x\gamma^{-1})=
 D^f_{R(\gamma^{-1})\varphi}(x).
\]
Here the superscript indicates the triple in \eqref{eq:descent}.
In particular, rational conjugacy identifies the descent spaces
with their right group actions.

\section{Raising nilpotent orbits}
\label{sec:raise-A}\label{sec:rr}

The generic Whittaker coefficient of the $P$-constant term is attached
to the orbit $A_7$, of dimension $218$. The orbit needed for the
Whittaker coefficient of the descent has dimension $220$.
We first produce a nonzero Fourier coefficient for the larger orbit.
We formulate the raising argument for an arbitrary smooth
automorphic function satisfying the stated
Whittaker nonvanishing condition. We then relate the raised coefficient
to an iterated integral on the connected stabilizer of a triple of
type $E_6(a_1)$.

For a fixed automorphic function we say that a coefficient occurs
if it is nonzero at some right argument. On a space of functions
we require that it occur for at least one member of the space.
For a rational $\mathfrak{sl}_2$-triple with neutral element $s$
and negative element $u$, set
\[
 \mathcal F_{s,u}(\varphi)(g)=
 \int_{[\exp\GG^s_{\ge2}]}\varphi(vg)\psi(-B(u,\log v))\,dv .
\]
This is the generalized Whittaker coefficient of the neutral pair
$(s,u)$, including the case $\GG^s_1\ne0$ (cf.~\cite[\S3.1]{HL}).

\subsection{The two commuting triples}
Let $(e_A,h_A,f_A)$ be the principal triple in the derived group
of $M$ for which $f_A$ is the sum of the negative simple generators
on the $A_7$ chain. Put $Z=\varpi_2^\vee$. In the simple coroot basis,
\[
 h_A=(7,0,12,15,16,15,12,7),\qquad Z=(5,8,10,15,12,9,6,3).
\]

With $h,\beta_1,\beta_2$ as in Section~\ref{sec:geo}, put
$h_H=2(\beta_1^\vee+\beta_2^\vee)$. The dimension calculation of
that section applies to the following gradings. The geometric orbit labels obtained by adding nilpotents in the
$A_2$ centralizer of $E_6(a_1)$ appear in \cite[Table~5.3]{EKV}; we give the gradings used in the rational
Fourier coefficient calculation. The dominant labels
are obtained by reflecting successively at negative simple root
values. They are listed in node order, so the horizontal chain
in \cite{CDT} is read from right to left.
\[
 \setlength{\arraycolsep}{4pt}
 \begin{array}{l|c|c|rrr|rr}
 s&\text{labels}&\mathcal O&d_0&d_1&d_2&\dim\mathcal O&\dim C\\ \hline
 h&20000202&E_6(a_1)&34&0&26&214&8\\
 h+\beta_1^\vee&10010102&E_6(a_1)+A_1&16&14&15&218&1\\
 h_A&10010110&A_7&16&14&13&218&3\\
 h+h_H,\ h_A+Z&00020002&E_8(b_6)&28&0&28&220&0
 \end{array}
\]

Denote the joint eigenspaces for $(h_A,Z)$ by $\GG_{a,b}$.
The $h_A$-eigenvalues on the standard eight-dimensional module
are $7,5,\ldots,-7$. Summing the weights in each of
the three levels of Section~\ref{res:section}, we obtain $|b|\le3$, $a+b\in2\mathbb Z$
and the following dimensions.
\[
\begin{array}{c|rrrrrrr}
 a\backslash b&-3&-2&-1&0&1&2&3\\ \hline
 0&0&4&0&8&0&4&0\\
 1&1&0&6&0&6&0&1\\
 2&0&3&0&7&0&3&0\\
 3&1&0&6&0&6&0&1
\end{array}
\]
The difference of rows $0$ and $2$ is the multiplicity of the
trivial triple module at each $Z$-weight. Hence the Lie algebra of
the triple centralizer has three lines, of weights $0,\pm2$, with
zero line $FZ$. By reductivity it is a split $\mathfrak{sl}_2$.
Fix the rational triple $(E_Z,Z,F_Z)$ in it with root vectors
as in
Appendix~\ref{app:matrices}. The corresponding
group $S_Z$ is isomorphic to $\SL_2$, since the coroot $Z$ is primitive. Invariance
of $B$ implies $2B(E_Z,F_Z)=B(Z,Z)=8$. Reading off the $S_Z$-module
from the row for $a=1$, we find
\[
 W:=\GG^{h_A}_1\simeq5\,\mathrm{Std}\oplus
                       \operatorname{Sym}^3\mathrm{Std}.
\]
This agrees with \cite[\S17.20]{JLS}. The cubic summand
has highest weight three and violates the weight bound and
decomposition in conditions (1) and (2) of \cite[\S6]{JLS}.

\begin{theorem}\label{thm:raise-A}
Let $\varphi$ be a smooth automorphic function of finite level
on $G(\A)$ whose $P$-constant term admits a nonzero generic
Whittaker coefficient on $M$. Then
$\mathcal F_{h_A+Z,\,f_A+tF_Z}$ occurs for $\varphi$ for some
$t\in F^\times$.
\end{theorem}

We shall expand a polarized coefficient for $(h_A,f_A)$ along the
upper unipotent subgroup of $S_Z$. If only the constant term occurred,
a family of Schwartz functions would transform under the two opposite
unipotent subgroups by prescribed operators. We compute a relation
between these operators at one finite place. The sign in this relation
forces a nonzero global frequency, which determines $t$.

\subsection{Raising from \texorpdfstring{$A_7$ to $E_8(b_6)$}{A7 to E8(b6)}}
\begin{proof}[Proof of Theorem~\ref{thm:raise-A}]
Put $\ell=B(f_A,\cdot)$. Since the simple roots of the chain extend
to a basis of $X^*(T)$, conjugation by $T(F)$ puts the given generic
character in the form $\psi\circ\ell\circ\log$ on the maximal
unipotent of $M$. Its extension trivial on $N$ corresponds to the
Whittaker pair $(2\rho^\vee,\ell)$, where $\rho^\vee$ is the half-sum
of the positive coroots of $G$. Here $2\rho^\vee=h_A+17Z$,
and the coefficient of this pair occurs for $\varphi$ by rational
conjugation.

The neutral pair $(h_A,\ell)$ dominates $(2\rho^\vee,\ell)$ in
the sense of \cite[Definition~2.2.2]{GGKPS}. In fact the two
gradings commute, and lowering in each irreducible triple module
shows that
\[
 \ker(\operatorname{ad} f_A)\cap\GG^{h_A}_{\ge1}
       =0\ \subset\ \GG^{2\rho^\vee-h_A}_{\ge0}.
\]
Changing from the Killing form to $B$ rescales the two nilpotent
members of a triple by reciprocal constants. By the contrapositive
of \cite[Proposition~2.2.4]{GGKPS}, the neutral coefficient is
nonzero as a function of the right argument for this same $\varphi$.
For the corresponding assertion on automorphic representations
see also \cite[Theorem~C]{GGS}.

Let $D=\exp\GG^{h_A}_{\ge2}$. The alternating form
$\langle x,y\rangle=\ell([x,y])$ has radical $\Lie D$ on
$\GG^{h_A}_{\ge1}$, since
$\operatorname{ad} f_A:W\to\GG^{h_A}_{-1}$ is an isomorphism.
Consequently the neutral integral is over $[D]$. The positive
and negative $Z$-weights in $W$ are complementary rational
Lagrangians,
\[
 X=\GG_{1,1}\oplus\GG_{1,3},\qquad
 Y=\GG_{1,-1}\oplus\GG_{1,-3}.
\]
Put $L_+=D\exp X$, $n(s)=\exp(sE_Z)$ and $N_Z=\exp FE_Z$.
By isotropy, $\ell([\Lie L_+,\Lie L_+])=0$. The group $N_Z$ preserves
$D$ and $X$ and centralizes $f_A$. Hence, for $c\in F$,
\begin{equation}\label{eq:raise-character}
 l n(s)\longmapsto\psi\bigl(\ell(\log l)+cs\bigr)
 \qquad (l\in L_+(\A),\ s\in\A)
\end{equation}
is a character of $(L_+N_Z)(\A)$ trivial on rational points.
In particular, if
\[
 P_\varphi(g)=\int_{[L_+]}\varphi(lg)\psi(-\ell(\log l))\,dl ,
\]
then $P_\varphi(n(s)g)$ is periodic in $s$ modulo $F$.
We claim that for some $c\in F^\times$ and $g\in G(\A)$,
\begin{equation}\label{eq:rrmode}
 \int_{F\backslash\A}P_\varphi(n(s)g)\psi(-cs)\,ds\ne0 .
\end{equation}

\smallskip
\noindent\emph{Change of grading.}
For use also over a local field, we describe the exchanges underlying
the passage to the neutral pair. Suppose two unipotent groups
extend a common normal subgroup $C$ by additive quotients
$X_0,Y_0$ with rational exponential sections inside a common
unipotent group. Suppose that
$\chi=\psi\circ\ell_0\circ\log$ on $C$ extends to both groups,
trivially on the sections, that their cross brackets lie in
$\Lie C$, and that $(x,y)\mapsto\ell_0([x,y])$ pairs $X_0,Y_0$
perfectly. Then either extended period occurs if and only if
the $C$-period occurs (cf.~\cite[Lemma~7.1.1]{HL}).
In fact, set
\[
 P_C(g)=\int_{[C]}\varphi(vg)\chi(v)^{-1}\,dv .
\]
Both groups preserve $\chi$, so $\ell_0$ kills all higher brackets
in the commutator. The left $(C(\A),\chi)$-equivariance of
$P_C$ and its left invariance under the rational section of $Y_0$
imply
\[
 P_C(\exp x\exp y\,g)=
 \psi(\ell_0([x,y]))P_C(\exp x\,g),\qquad
 x\in X_0(\A),\quad y\in Y_0(F).
\]
Integration over $[X_0]$ on the left, as $y$ varies, recovers
all Fourier coefficients of $x\mapsto P_C(\exp x\,g)$. On
interchanging $X_0$ and $Y_0$ one obtains the other equivalence.

Consider the groups of weights $>1$ for $h_A+sZ$, $0\le s\le17$.
At a positive value of $s$ for which weight one occurs,
the solutions of $a+sb=1$ have $b\ne0$, since the Levi weights
are even. Let $C$ be the group of weights $>1$ at this value.
The groups just before and after it extend $C$ respectively
by the negative and positive $b$-parts of weight one. In either
extension, brackets with $\Lie C$ have weight $>2$, and brackets
within the added part have nonzero $b$, so $\ell$ defines the
required characters. The cross brackets have weight two.
On the negative $b$-part one has $a>0$, hence lowering by $f_A$
is injective. Invariance of $B$ then pairs this part perfectly
with a complement to the radical in the positive $b$-part.
Occurrence after the change implies occurrence on the extension
by the complement alone, by integrating last over the radical.
The preceding exchange implies occurrence before the change.
There are only finitely many changes, and none at $17$.
Just to the right of zero the group is $L_+$. In particular
the $L_+$-period occurs, and so does the $D$-period.

\smallskip
\noindent\emph{The Schr\"odinger model.}
The subgroup $\exp(\ker\ell\cap\Lie D)$ is normal in
$\exp\GG^{h_A}_{\ge1}$ by the grading. The quotient is the
Heisenberg group $\mathcal H$ with law
\[
 (v,z)(v',z')=(v+v',z+z'+\tfrac12\langle v,v'\rangle),
 \qquad v,v'\in W,\quad z,z'\in\mathbb G_a .
\]
The central coordinate on $D$ is $\ell\circ\log$. Rational points
lift in exponential coordinates. For $h'\in\mathcal H(\A)$ use the
same letter for a lift, and put
\[
 K_g(h')=\int_{[D]}\varphi(dh'g)\psi(-\ell(\log d))\,dd .
\]
Translation in $[D]$ shows that this is independent of the lift
and has central character $\psi$. Conjugation by a rational lift
preserves $[D]$ and its character, so $K_g$ is left
$\mathcal H(F)$-invariant.

On $\mathcal S(Y(\A))$ take the representation with central
character $\psi$ and action
\[
 (\rho_\psi(\exp(x+y))\Phi)(z)
   =\psi\bigl(-\langle x,z\rangle-\tfrac12\langle x,y\rangle\bigr)
          \Phi(z+y),
\]
where $x\in X(\A)$ and $y,z\in Y(\A)$. Since $L_+/D\simeq X$,
integration first over $[D]$ shows that
\[
 \Phi_g(y):=P_\varphi(\exp(y)g)
          =\int_{[X]}K_g(\exp x\exp y)\,dx .
\]
We have
\begin{equation}\label{eq:raise-theta}
 K_g(h')=\Theta(\rho_\psi(h')\Phi_g),\qquad
 \Theta(\Phi)=\sum_{\xi\in Y(F)}\Phi(\xi).
\end{equation}
Indeed, for $\xi\in Y(F)$, commuting $\exp\xi$ past $\exp x$
introduces the central coordinate $-\langle x,\xi\rangle$. Thus
\[
 \begin{aligned}
 \int_{[X]}K_g(\exp x\exp y)\psi(\langle x,\xi\rangle)\,dx
 &=\int_{[X]} K_g(\exp x\exp(y+\xi))\,dx\\
 &=\Phi_g(y+\xi).
 \end{aligned}
\]
Fourier expansion in $x$ proves \eqref{eq:raise-theta} with the
indicated signs. To see the convergence, take $y$ in a compact set
of representatives for $[Y]$, enlarged in the finite directions
to a compact open set there. By finite level and compactness,
the integrand $K_g(\exp x\exp y)$ has common open compact periods
in $x_f$ and $y_f$ on this set. Thus
$\xi_f$ ranges in a fixed compact set for all nonzero coefficients.
Integration by parts in $x_\infty$ gives rapid decay in $\xi_\infty$,
uniformly with all $y_\infty$-derivatives. Since every point of
$Y(\A)$ has the form $y+\xi$, $\Phi_g$ has compact support and
common periods at the finite places and is Schwartz at infinity.
The sum converges absolutely.

The zero mode in $x$ recovers $\Phi_g(y)$ uniquely. Since
$K_{h'g}(h'')=K_g(h''h')$, this proves
$\Phi_{h'g}=\rho_\psi(h')\Phi_g$. Moreover $K_g(1)\ne0$ for some
$g$ by the neutral coefficient, so the family $\{\Phi_g\}$ is nonzero.

\smallskip
\noindent\emph{The action of the two unipotent subgroups.}
In $S_Z(F)$ let $w=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
It interchanges $X$ and $Y$, with $w^2=-1$ on $W$. Relative to
$X\oplus Y$ write
\[
 n(s)=\begin{pmatrix}A_s&B_s\\0&D_s\end{pmatrix},
 \qquad q_s(z)=\tfrac12\langle B_sD_s^{-1}z,z\rangle .
\]
The pairing $(z,y)\mapsto\langle wz,y\rangle$ is symmetric and
nondegenerate, since $w$ is symplectic with inverse $-w$ on $W$.
Use the self-dual measure for this pairing and $\psi$ in
\[
 \begin{aligned}
 (\mathcal F\Phi)(z)&=\int_{Y(\A)}\Phi(y)\psi(\langle wz,y\rangle)\,dy,\\
 (U_s\Phi)(z)&=\psi(q_s(z))\Phi(D_s^{-1}z).
 \end{aligned}
\]
For $(R,m)=(\mathcal F,w)$ or $(U_s,n(s))$ one has
\begin{equation}\label{eq:raise-covariance}
 R\rho_\psi(h')R^{-1}=\rho_\psi(mh'm^{-1}).
\end{equation}
In fact $\mathcal F$ takes translation by $y$ to multiplication by
$\psi(-\langle wy,z\rangle)$ and multiplication by
$\psi(-\langle x,z\rangle)$ to translation by $wx$. For $U_s$
the corresponding relations follow from
\[
 \begin{aligned}
 \langle x,D_s^{-1}z\rangle&=\langle A_sx,z\rangle,\\
 q_s(z+D_sy)-q_s(z)
   &=\langle B_sy,z\rangle+\tfrac12\langle B_sy,D_sy\rangle .
 \end{aligned}
\]
Here the symmetry of $(z,y)\mapsto\langle B_sD_s^{-1}z,y\rangle$
follows from symplecticity of $n(s)$.

The rational lattice $Y(F)$ is its own annihilator and has covolume
one. Hence $\Theta\mathcal F=\Theta$ by Poisson summation. Rational
conjugation, \eqref{eq:raise-covariance} and \eqref{eq:raise-theta}
imply
\[
 K_{wg}(h')=K_g(w^{-1}h'w)
      =\Theta(\rho_\psi(h')\mathcal F\Phi_g).
\]
By uniqueness, $\Phi_{wg}=\mathcal F\Phi_g$.

Suppose now that \eqref{eq:rrmode} fails for every $c\ne0$
and every $g$. Fourier uniqueness on $F\backslash\A$ implies
$P_\varphi(ng)=P_\varphi(g)$ for all $n=n(s)$ and $g$.
Apply this equality at $(n^{-1}\exp(y)n)g$. Since $U_s^{-1}$
preserves evaluation at zero,
\[
 \begin{aligned}
 \Phi_{ng}(y)
 &=P_\varphi((n^{-1}\exp(y)n)g)\\
 &=\bigl(U_s^{-1}\rho_\psi(\exp y)U_s\Phi_g\bigr)(0)
   =(U_s\Phi_g)(y).
 \end{aligned}
\]
Conjugation by $w$ now prescribes the action of the opposite
unipotent subgroup on this family as well.

\smallskip
\noindent\emph{The quadratic form on the cubic summand.}
The two isotypic summands of $W$ are orthogonal for
$\langle\cdot,\cdot\rangle$. On the five standard copies the form
is the tensor product of the standard alternating form and a
nondegenerate symmetric multiplicity form. Diagonalizing the latter
over $F$, we obtain five terms $b_i s z_i^2$ in $q_s$, with
$b_i\in F^\times$. On the cubic take the ordered bases
$(e_1^2e_2,e_1^3)$ in $X$ and $(e_1e_2^2,e_2^3)$ in $Y$, where
$n(s)e_2=e_2+se_1$. The weights force the pairing matrix to be
diagonal. Invariance under $E_Z$ implies
\[
 \langle e_1^3,e_2^3\rangle
       +3\langle e_1^2e_2,e_1e_2^2\rangle=0,
\]
so the matrix is $a\operatorname{diag}(1,-3)$ for some $a\in F^\times$.
Expanding the monomials, we find on this summand
\[
 B_s=\begin{pmatrix}2s&3s^2\\s^2&s^3\end{pmatrix},
 \qquad D_s=\begin{pmatrix}1&3s\\0&1\end{pmatrix}.
\]
The polar matrix of the cubic contribution to $q_s$ is therefore
\begin{equation}\label{eq:raise-cubic}
 a\begin{pmatrix}2s&-3s^2\\-3s^2&6s^3\end{pmatrix}
 \ \sim\ a\operatorname{diag}(2s,3s^3/2)
\end{equation}
under the shear $(z_1,z_2)\mapsto(z_1+3sz_2/2,z_2)$.

\smallskip
\noindent\emph{A relation at a finite place.}
Choose $v$ such that $2,3,a,b_i$ are units, $\psi_v$ has conductor
$\mathcal O_v$, and the coordinate lattice in $Y(F_v)$ is self-dual
for $\mathcal F_v$. These conditions hold outside a finite set.
In particular the lattice has volume one. When $s$ is supported
at $v$, the operator $\mathcal F U_s\mathcal F^{-1}$ acts only
in the $v$-variable by factorization of the measure and the
Schwartz space. For $r\in F_v^\times$ extend the two additive
parameters $r,1/r$ by zero away from $v$. Then
\[
 \begin{aligned}
 w_v(r)&=n(r)w n(1/r)w^{-1}n(r)
       =\begin{pmatrix}0&r\\-1/r&0\end{pmatrix}_{\!v},\\
 T_r&=U_r\mathcal F_v U_{1/r}\mathcal F_v^{-1}U_r,\qquad
       \Phi_{w_v(r)g}=T_r\Phi_g .
 \end{aligned}
\]
The group element is the identity away from $v$. The last equality
follows by applying the preceding two transformation laws successively
at the corresponding right arguments.

Locally $w_v(r)$ takes $Y$ onto $X$. Since modulation by $X(F_v)$
fixes evaluation at zero, \eqref{eq:raise-covariance} implies that
$\mathrm{ev}_0T_r$ is translation invariant on $\mathcal S(Y(F_v))$.
Thus it is a multiple of integration. We claim that, with all other
variables fixed,
\begin{equation}\label{eq:raise-stable}
 (T_r\Phi)(0)=C(r)\int_{Y(F_v)}\Phi(y)\,dy,\qquad
 C(r)=\int_{Y(F_v)}^{\mathrm{st}}\psi_v(q_{1/r}(z))\,dz .
\end{equation}
To compute the multiple, take $\Phi=\mathbf1_M/\operatorname{vol}(M)$
for a sufficiently small lattice $M$. Since $\det D_r=1$ and the
phase is trivial on $D_r M$, the image under $U_r$ is the normalized
indicator of $D_rM$. Its inverse Fourier transform is
$\mathbf1_{(D_rM)^\perp}$. As $\mathrm{ev}_0 U_r=\mathrm{ev}_0$,
we obtain
\[
 (T_r\Phi)(0)=
 \int_{D_{1/r}((D_rM)^\perp)}\psi_v(q_{1/r}(z))\,dz .
\]
These lattices exhaust $Y(F_v)$ as $M$ shrinks. To see stabilization,
choose a fixed small lattice $M_0$ on which the phase is trivial.
Writing $p$ for the polar form of $q_{1/r}$, we have
\[
 \int_{z+M_0}\psi_v(q_{1/r}(y))\,dy
   =\psi_v(q_{1/r}(z))\int_{M_0}\psi_v(p(z,y))\,dy .
\]
The right hand side vanishes outside the dual of $M_0$ for $p$,
which is compact by nondegeneracy. Thus the integral is constant
on all sufficiently large lattices. This proves \eqref{eq:raise-stable}
and permits the shear in \eqref{eq:raise-cubic} even when it is
nonintegral.

Let $\pi$ be a uniformizer, $k$ the residue field of cardinality $Q$,
and $u$ a unit of nonsquare residue. For $b\in F_v^\times$, with $\mathcal O_v$
of volume one, put
\[
 I(b)=\int_{F_v}^{\mathrm{st}}\psi_v(bx^2)\,dx,\qquad
 \bar\psi(\bar x)=\psi_v(x/\pi)\quad(x\in\mathcal O_v).
\]
Taking product lattices after the shear, we find
\[
 C(r)=\left(\prod_{i=1}^5 I(b_i/r)\right)
             I(a/r)\,I(3a/(4r^3)).
\]
For $d\in\mathcal O_v^\times$ one has
\[
 I(d)=1,\qquad I(d/\pi)=Q^{-1}\sum_{x\in k}\bar\psi(\bar d x^2),
 \qquad I(d/\pi^3)=Q^{-1}I(d/\pi).
\]
Indeed, for $I(d/\pi^j)$ with $j=0,1,3$ integrate over cosets of
$\pi^m\mathcal O_v$ with $m=0,1,2$, respectively. Since $2m\ge j$,
only the linear term of the translated phase contributes to the
integral over the lattice. Orthogonality restricts the coset
representatives to $\pi^{j-m}\mathcal O_v$. In the third case
the substitution $x=\pi y$ proves the assertion.
The unnormalized sum changes sign under $d\mapsto ud$ by counting
square roots in $k$. Its absolute square is $Q$ by the bijection
$(x,y)\mapsto(x-y,x+y)$ in the double sum. At $r=\pi$ the five
standard terms have valuation $-1$ and the cubic terms have
valuations $-1,-3$. At $u\pi$ the respective unit parts acquire
a factor $u^{-1}$ or $u^{-3}$. Hence all seven signs reverse and
\[
 C(u)=C(1)=1,\qquad C(u\pi)=-C(\pi)\ne0 .
\]

The corresponding group elements satisfy
\[
 w_v(u)w_v(1)^{-1}w_v(\pi)
   =\operatorname{diag}(u,u^{-1})_v\,w_v(\pi)=w_v(u\pi).
\]
The identities
$\Phi_{w_v(1)^{-1}g}=T_1^{-1}\Phi_g$ and
$\mathrm{ev}_0 T_u=\mathrm{ev}_0 T_1$ imply
\[
 (T_{u\pi}\Phi_g)(0)
   =(T_u T_1^{-1}T_\pi\Phi_g)(0)=(T_\pi\Phi_g)(0).
\]
Comparison with \eqref{eq:raise-stable} shows that the integral of
every local slice of every $\Phi_g$ vanishes. Replacing $g$ by
$\exp(x)g$ for $x\in X(F_v)$, we obtain, for all
$y^v\in Y(\A^v)$,
\[
 \int_{Y(F_v)}\Phi_g(y_v,y^v)\psi_v(-\langle x,y_v\rangle)\,dy_v=0 .
\]
Fourier inversion contradicts the nonvanishing of the family. This
proves \eqref{eq:rrmode}.

\smallskip
\noindent\emph{The exchange for the raised orbit.}
Fix $c\in F^\times$ as in \eqref{eq:rrmode} and put
\[
 t=\frac{c}{B(F_Z,E_Z)}=\frac c4,\qquad
 \ell_t=B(f_A+tF_Z,\cdot).
\]
The integral in \eqref{eq:rrmode} is the coefficient on $L_+N_Z$
for $\ell_t$. In fact $F_Z$ is orthogonal to $\Lie L_+$ and
$\ell([E_Z,\GG_{2,-2}])=0$ since $[f_A,E_Z]=0$. Thus the character
in \eqref{eq:raise-character} is exactly $\psi\circ\ell_t\circ\log$.

Let $V=\exp\GG^{h_A+Z}_{\ge2}$ and $C=L_+N_Z\cap V$. Comparing the
two gradings, we obtain
\[
 \begin{aligned}
 L_+N_Z&=C\exp\mathfrak x,&
 \mathfrak x&=\GG_{2,-2}\oplus\GG_{3,-3},\\
 V&=C\exp\mathfrak y,&
 \mathfrak y&=(\GG_{0,2}\cap F_Z^\perp)\oplus\GG_{-1,3}.
 \end{aligned}
\]
The two added spaces are abelian, of dimension $3+1$ each.
All the groups lie in the positive part for $h_A+Z/2$.
The bidegrees $(2,-2),(3,-3)$ cannot occur in brackets in
$\Lie(L_+N_Z)$, whereas $[\Lie V,\Lie V]$ has total degree at least
four. Thus $C$ is normal on both sides. Its character
$\chi=\psi\circ\ell_t\circ\log$ extends by the same formula to
each side, trivially on the added spaces. On $V$ this follows
from total degree.

The cross brackets have bidegrees
\[
 \begin{pmatrix}(2,0)&(1,1)\\(3,-1)&(2,0)\end{pmatrix}
\]
in the displayed order of summands. They lie in $\Lie C$, and only
the diagonal blocks contribute to $\ell_t([x,y])$.
On these blocks the pairing is $B([f_A,x],y)$. Lowering induces
isomorphisms
\[
 \begin{aligned}
 \operatorname{ad}f_A:\GG_{2,-2}&\xrightarrow{\sim}
                    \GG_{0,-2}\cap E_Z^\perp,\\
 \operatorname{ad}f_A:\GG_{3,-3}&\xrightarrow{\sim}\GG_{1,-3}.
 \end{aligned}
\]
It is injective in positive degree, its first image is
orthogonal to $E_Z$, and the dimensions agree. Since
$B(E_Z,F_Z)=4$, the indicated complements in bidegrees $(0,\pm2)$
pair perfectly. Thus the whole commutator pairing is perfect over $F$.
In the bases of Appendix~\ref{app:matrices} its determinant is $4$.

It follows from the compact Fourier argument above that the
period on $V$ occurs. This is the coefficient for the rational triple
\[
 (e_A+t^{-1}E_Z,\ h_A+Z,\ f_A+tF_Z).
\]
Its diagram is $00020002$ by the table in Section~\ref{sec:raise-A}.
\end{proof}

\subsection{The Whittaker coefficient of the descent}
We next start with the integral \eqref{eq:descent} and compose it
with a Whittaker coefficient. The resulting coefficient belongs to
the same geometric orbit as in Theorem~\ref{thm:raise-A}.
Section~\ref{sec:forms} will compare the rational triples.

\begin{lemma}\label{lem:raise-H}
Let $(e,h,f)$ be a rational triple of geometric type $E_6(a_1)$.
Suppose that $H=Z_G(e,h,f)^\circ$ admits a rational principal triple
$(e_H,h_H,f_H)$. Let $N_H$ be the positive maximal unipotent defined
by $h_H$ in $H$. The iterated coefficient
\[
 \int_{[N_H]}\int_{[U_e]}
 \varphi(un g)\psi\bigl(-B(f,\log u)-B(f_H,\log n)\bigr)\,du\,dn
\]
occurs if and only if $\mathcal F_{h+h_H,\,f+f_H}$ occurs.
\end{lemma}

\begin{proof}
Use bidegrees for $(h,h_H)$.
The first weights are even, and the only second weights on
$(\Lie H)^\perp$ are $0,\pm2$. Indeed over $\overline F$ we may
use the roots of Section~\ref{sec:geo} with
$h_H=2(\beta_1^\vee+\beta_2^\vee)$. The same count gives
$\dim\GG_{2,-2}=6$ and $\dim\GG_{0,2}=8$, of which two dimensions
in bidegree $(0,2)$ belong to $\Lie H$.

Put $V=\exp\GG^{h+h_H}_{\ge2}$ and $C=U_eN_H\cap V$. Then
\[
 \begin{aligned}
 U_eN_H&=C\exp\mathfrak x,& \mathfrak x&=\GG_{2,-2},\\
 V&=C\exp\mathfrak y,&
 \mathfrak y&=\GG_{0,2}\cap(\Lie H)^\perp .
 \end{aligned}
\]
These are product decompositions as varieties, with
$\dim\mathfrak x=\dim\mathfrak y=6$. The group $N_H$
centralizes $f$, so $B(f+f_H,\cdot)$ defines the composite character
on $U_eN_H$. It defines a character on $V$ by total degree.
The characters agree on $C$ and are trivial on the respective
added spaces. The bidegree $(2,-2)$ cannot occur in brackets on
the first side, and $\mathfrak y$ has total degree two on the second.
Hence $C$ is normal and its character is preserved on both sides.
All groups have positive weights for $h+h_H/2$.

The group $\exp\mathfrak x$ is abelian since $\GG_{4,-4}=0$.
On the second side the exchanging subgroup is
$\exp(\mathfrak y\oplus\GG_{0,4})$. In fact
\[
 [\mathfrak y,\mathfrak y]\subset\GG_{0,4}\subset\Lie C,\qquad
 [\mathfrak y,\GG_{0,4}]=0.
\]
The character is trivial on the intersection $\exp\GG_{0,4}$ with
$C$, so the period along this subgroup modulo the intersection
is an integral over the additive quotient $[\mathfrak y]$.
The cross brackets lie in $\GG_{2,0}\oplus\GG_{2,2}\subset\Lie C$.
The induced pairing of $\mathfrak x$ with $\mathfrak y$ is perfect
by invariance of $B$ and the isomorphism
\[
 \operatorname{ad}f:\GG_{2,-2}\xrightarrow{\sim}
                      \GG_{0,-2}\cap(\Lie H)^\perp .
\]
Here $\Lie H$ is the sum of the trivial modules for $(e,h,f)$,
and on every nontrivial even summand lowering identifies weight
two with weight zero. The compact Fourier argument in the proof of
Theorem~\ref{thm:raise-A} applies on these two additive quotients. The gradings
and perfect pairing are defined over $F$, also for nonsplit $H$.
For the split pair, Appendix~\ref{app:matrices} lists the six rows
and columns and the brackets in $\GG_{0,4}$.
\end{proof}

\section{Rational orbits and global nonvanishing}\label{sec:forms}

We determine the rational decomposition of the triple of type
$E_8(b_6)$ in Theorem~\ref{thm:raise-A} into its two commuting
summands, as required in Lemma~\ref{lem:raise-H}. We determine the
quadratic algebra by the
raising frequency and give rational orbit representatives, which
will be needed for the unitary case.

The algebraic arguments in this section hold over any field
$k$ of characteristic zero. Write $\chi_a$ for the quadratic
character of $\operatorname{Gal}(\bar k/k)$ attached to
$a\in k^\times/k^{\times2}$. We use the quadratic \'etale algebra
$k[z]/(z^2-a)$, including the split algebra for $a$ a square.
Let $\mathfrak s=(e,h,f)$ be the split triple of
Lemma~\ref{lem:descent-triple}, $H=Z_G(\mathfrak s)^\circ$, and
choose a principal triple $\mathfrak p$ in $\Lie H$ over $k$.
Sums of commuting triples are taken term by term.

\begin{proposition}\label{prop:decompose}
Let $\mathfrak t$ be a rational triple in $G$ of geometric type $E_8(b_6)$.
There is a decomposition over $k$
\[
                    \mathfrak t=\mathfrak s'+\mathfrak p'
\]
into commuting triples, geometrically conjugate as a pair to
$(\mathfrak s,\mathfrak p)$. In particular
$H'=Z_G(\mathfrak s')^\circ$ is a quasi-split form of $\SL_3$.
If $H'$ is split, there exists $g\in G(k)$ with
$\Ad(g)\mathfrak s'=\mathfrak s$.
\end{proposition}

\begin{proof}
By the table in Section~\ref{sec:raise-A}, $\mathfrak t$ and
$\mathfrak s+\mathfrak p$ have conjugate neutral elements.
For a given neutral element the negative member of a triple is in
the open orbit of the grading Levi by surjectivity of lowering
from degree zero to degree $-2$. The positive member is unique
by injectivity of lowering in degree two. Thus the two triples
are conjugate over $\bar k$. Put
\[
 D=Z_G(\mathfrak s+\mathfrak p),\qquad C=Z_G(\mathfrak s).
\]
We first compute $D$ over $\bar k$. Its unique subgroup of order three
will distinguish the two summands over $k$.

\smallskip
\noindent\emph{The centralizer of the sum.}
Move the grading of $\mathfrak s+\mathfrak p$ to $00020002$.
Its degree-zero Levi has dimension
$28$, with derived group of type $A_2+A_1+A_3$. In the three factors
let $U,V,W$ be the standard modules of dimensions $3,2,4$, choosing
orientations so that degree $-2$ is
\[
                 (U\otimes V\otimes W)\ \oplus\ W^* .
\]
The two highest weights are the restrictions of $-\alpha_4$ and
$-\alpha_8$. The connected center acts by independent scalars on the
two summands, since the omitted roots are independent modulo the
span of the Levi roots. The representation is faithful. In fact
each simple factor acts nontrivially, so the kernel is central, and a
central element in the kernel is trivial on all eight simple roots.

Write a point in general position as $(T,z)$, where
$T\colon W^*\hookrightarrow U\otimes V$ and $0\ne z\in W^*$. Its
stabilizer projects isomorphically onto
\[
 \operatorname{Stab}_{\PGL(U)\times\PGL(V)}
             \bigl(\operatorname{im}T,[Tz]\bigr).
\]
For a pair preserving the four-space and the line, the restriction
to the four-space determines the projectivity on $W^*$ through $T$.
Lift the three projectivities to the derived group. The two scalars
needed to fix $T$ and $z$ can be prescribed independently in the
connected center, and faithfulness makes the resulting lift unique.

Take $U=\operatorname{Sym}^2 V$ and
$\operatorname{im}T=\operatorname{Sym}^3 V\subset U\otimes V$.
The decomposable points of this four-space are exactly $[v^2\otimes v]$,
by symmetry of the three tensor indices. Its stabilizer is the diagonal
$\PGL(V)$ acting through the symmetric square on $U$, since the action
on the Veronese conic determines a projectivity of $\mathbb P(U)$.
A line corresponding to a binary cubic with three distinct roots has
stabilizer $S_3$ in this group, since a projectivity on a line is
uniquely specified by the images of three distinct points. Since the Levi and the degree $-2$ space both have dimension $28$,
the orbit of this element is open.
The negative member of the triple also lies in the open orbit by
$\mathfrak{sl}_2$-theory, and its stabilizer in the grading Levi is
the triple centralizer. Consequently $D_{\bar k}\simeq S_3$.

\smallskip
\noindent\emph{The two projections.}
The center of $H$ centralizes the sum, hence is the unique
order-three subgroup of $D$. Its fixed Lie algebra is
\begin{equation}\label{eq:c3}
            \GG^{Z(H)}=\mathfrak e_6\oplus\Lie H.
\end{equation}
To see this, the center is generated geometrically by
$(\beta_1^\vee-\beta_2^\vee)(\zeta_3)$ with $\zeta_3$ a primitive cube
root. The condition on a root $r$ is
$(r,\beta_1)\equiv(r,\beta_2)\pmod3$. The root list of
Section~\ref{sec:geo} selects the $72$ roots on the first six nodes and
the six perpendicular roots. Their ranks add to eight.

Now take the characteristic subgroup of order three in
$Z_G(\mathfrak t)_{\bar k}$. Since the centralizer is finite \'etale, the characteristic
subgroup descends to $k$ as a subgroup scheme. Its fixed Lie algebra has two geometrically simple
ideals of distinct dimensions, hence both are defined over $k$.
Project the entries of $\mathfrak t$ to the two ideals. These projections
are the required triples by \eqref{eq:c3}. The principal triple in
$\Lie H'$ defines a $k$-Borel by its nonnegative grading, so $H'$ is
quasi-split. The restriction of $B$ to $\Lie H'$ is nondegenerate,
and the principal negative element pairs nontrivially with both
geometric simple root spaces. Thus it defines a $k$-rational
nondegenerate linear form on the abelianization of the corresponding
maximal unipotent.

\smallskip
\noindent\emph{The component group and rational conjugacy.}
The group $D$ preserves the two ideals of \eqref{eq:c3}, hence fixes
both projections. Thus $D\subset C$ and
$D\cap H=Z_H(\mathfrak p)=Z(H)$. Conversely, any $c\in C$ normalizes
$H$ and takes $\mathfrak p$ to a principal triple in its Lie algebra.
All such triples are $H$-conjugate geometrically. Multiplying $c$ on
the left by a suitable element of $H$ puts it in $D$. Hence $C=HD$
and $C/H\simeq D/Z(H)\simeq S_2$. This is also the component group
of the nilpotent centralizer, since its unipotent radical is connected
and the triple centralizer is a Levi factor. Compare the rows for
$E_6(a_1)$ and $E_8(b_6)$ in \cite{CDT}. A transposition inverts $Z(H)$, so the
induced map $C/H\to\operatorname{Out}(H)$ is an isomorphism.
The two simply connected commuting subgroups of types $E_6,A_2$
intersect in their common center of order three. Indeed the six
simple coroots of $E_6$ and the two $\beta_i^\vee$ span a sublattice
of index three in the full cocharacter lattice.

Suppose $\mathfrak s'=\Ad(x)\mathfrak s$ over $\bar k$. The cocycle
$x^{-1}\sigma(x)\in C$ describing its rational class induces the
diagram action for $H'$. For split $H'$ its image in $C/H$ is trivial.
The cocycle therefore takes values in $H=\SL_3$ and is a coboundary
since
\[
 H^1(k,\SL_3)=1
\]
by Hilbert 90 and surjectivity of the determinant. If
$x^{-1}\sigma(x)=b^{-1}\sigma(b)$ with $b\in H(\bar k)$,
then $xb^{-1}\in G(k)$ takes $\mathfrak s$ to $\mathfrak s'$.
Its inverse has the required property.
\end{proof}

\subsection{The diagram character of the stabilizer}
We compute the diagram character of the stabilizer in terms of
the Fourier frequencies, using the vectors $E_Z,F_Z$ of
Appendix~\ref{app:matrices}. The local vanishing argument will use
this character to restrict the Fourier frequencies.

\begin{proposition}\label{prop:frequency-form}\label{prop:rrcubic}
For $t\in k^\times$ let $H'_t$ be the connected stabilizer of the first triple in
Proposition~\ref{prop:decompose} for the raised triple
$(e_A+t^{-1}E_Z,h_A+Z,f_A+tF_Z)$. Its diagram character is
$\chi_t$. In particular, for the mode $c=4t$, the group is split
if $c$ is a square, and otherwise it is the quasi-split special
unitary group in three variables for $k(\sqrt c)/k$.
\end{proposition}

\begin{proof}
Transport $h_A+Z$ to the diagram $00020002$ by applying the pinned
reflections from left to right in
\[
                  \mathtt{243154234565423147654231487654234}.
\]
In the tensor model $(U\otimes V\otimes W)\oplus W^*$ of the
proof of Proposition~\ref{prop:decompose} the negative member becomes
\[
 T_t=\begin{pmatrix}
 0&0&0&-1\\
 0&0&-1&0\\
 0&0&-1&0\\
 0&-1&0&-t\\
 0&-1&0&t\\
 -1&0&-t&0
 \end{pmatrix},\qquad z_t=(t,0,1,0)^{\mathsf t}.
\]
Here the six rows are in lexicographic order in $U,V$, with $V$
varying fastest. To verify the entries, start with $X_{-\alpha_4}$
and lower by the $F_i$ along the chains $(3,1),(2),(5,6,7)$ in
the three tensor positions. For $W^*$ start at $X_{-\alpha_8}$
and lower along $(7,6,5)$, in reverse dual basis order with
alternating signs. On a root of pairing $\pm1$ with
$\alpha_i^\vee$, the representative
$\exp(E_i)\exp(-F_i)\exp(E_i)$ sends $X_r$ to
$\epsilon(\alpha_i,r)X_{s_i r}$ by the two-dimensional root string.
It fixes orthogonal root vectors and interchanges $X_{\pm\alpha_i}$.
These rules compute the displayed pair from $f_A+tF_Z$.

For $p=(p_1,p_2,p_3)$ the two linear relations defining
$\operatorname{im}T_t$ impose on $p\otimes(u,v)$ the equations
\[
 p_1v=p_2u,\qquad p_2v=(p_3+2tp_1)u .
\]
For $(u,v)\ne0$ they make $p$ proportional to
$(u^2,uv,v^2-2tu^2)$. Thus the matrix
\[
 L_t=\begin{pmatrix}1&0&0\\0&1/2&0\\-2t&0&1\end{pmatrix}
\]
in the monomial basis identifies $\operatorname{Sym}^2 V$ with $U$
so that $\operatorname{im} T_t$ is the symmetric cube. In fact
the indicated pure tensors span this four-space. Under multiplication
of symmetric powers, $(L_t^{-1}\otimes 1)T_tz_t$ is the binary cubic
\[
          -3u^2v-4tv^3,\qquad \operatorname{disc}=-432t .
\]
The identification of the triple centralizer with the permutations
of the three roots is Galois equivariant. Conjugation acts on the
order-three subgroup through the sign, which is $\chi_{-3t}$.
On the other hand this subgroup is $Z(H'_t)$. The Galois action
on the center of a simply connected form of type $A_2$ is the action
on $\mu_3$ multiplied by the diagram character, since the outer
involution acts by inversion. The cyclotomic character modulo three
is $\chi_{-3}$. The diagram character is therefore $\chi_t$. The
description of the group follows by quasi-splitness.
\end{proof}

\subsection{Rational orbits and hermitian coordinates}
Over a field $k$ of characteristic zero let $d$ be the dominant conjugate
of $h/2$ for the split triple, with labels $10000101$. Set $L=Z_G(d)$. The derived group
is $\mathrm{Spin}_8\times\mathrm{SL}_2$ on nodes $2,3,4,5$ and $7$.
The summands in degree $-1$ have highest weights obtained by
restricting $-\alpha_1$, $-\alpha_6$ and $-\alpha_8$. They are
\[
 X_8\oplus(Y_8\otimes E_2)\oplus E_2 .
\]
Use triality to take $Y_8$ as the split quadratic vector space,
$X_8$ a half-spin space and $E_2$ the standard two-space.
Fix split quadratic forms $Q_X,Q_Y$ on these two orthogonal modules,
with polar forms $(\ ,\ )_X,(\ ,\ )_Y$. For a weight basis
$e_0,e_1$ of $E_2$, with $e_0$ highest, put
\[
 f=(x,y_0\otimes e_0+y_1\otimes e_1,c_0e_0+c_1e_1),\qquad
 A=\langle y_0,y_1\rangle\subset Y_8 .
\]

\begin{proposition}\label{prop:rrorbits}
The open geometric $L$-orbit in $\GG^d_{-1}$ is given by
\begin{equation}\label{eq:openform}
 Q_X(x)\ne0,\qquad \det((y_i,y_j)_Y)\ne0,\qquad
 Q_Y(c_0y_1-c_1y_0)\ne0 .
\end{equation}
Its $L(k)$-orbits correspond bijectively to $k^\times/k^{\times2}$
via the signed discriminant $-\det((y_i,y_j)_Y)$.
The connected stabilizer is the quasi-split simply connected $A_2$
of the corresponding diagram character. The full stabilizer has geometric
component group of order two and acts through the diagram involution.
\end{proposition}

\begin{proof}
The three polynomials in \eqref{eq:openform} are relative invariants.
Indeed $c_0y_1-c_1y_0$ is obtained by contracting the two $E_2$
coordinates with the determinant form. Over the algebraic closure
the connected center supplies independent scalars, since the three
omitted roots are independent modulo Levi roots. Using $\SL(E_2)$ and a scalar on the middle summand, fix the
ordered Gram matrix. Orthogonal changes of basis for this matrix
and a scalar on the last summand then normalize the nonisotropic
contraction. Extend the isometry taking the ordered pair $y_0,y_1$
to a prescribed pair by Witt's theorem. A reflection on $A^\perp$
corrects the determinant if necessary. Lift to the spin group.

The pointwise spin stabilizer of the pair is
$\operatorname{Spin}(A^\perp)\simeq\SL_4$. In the exterior
model $X_8$ restricts to $4\oplus 4^*$, with the form proportional
to the natural pairing. Up to a scalar the two entries have fixed
nonzero pairing. The group $\SL_4$ is transitive on such pairs, since
one can adjust the determinant on the kernel of the covector.
Their stabilizer $\SL_3$ has dimension $34-26=8$ and is therefore
the full connected stabilizer.

The negative member in this open orbit determines its triple
when the grading is fixed. Its stabilizer in $L$ is therefore
the full triple centralizer. The calculation $C=HD$ in the proof
of Proposition~\ref{prop:decompose} identifies the component
group, including its action on the connected stabilizer.

For a hyperbolic plane $A$ over $k$, Witt cancellation shows that
$A^\perp$ is split. In the split $4\oplus 4^*$ model choose
a vector and a covector paired to one. With a hyperbolic basis
of $A$ and $c_0=1$, $c_1=-1$, we obtain a rational representative
with connected stabilizer $\SL_3$. For a field
$K=k(\sqrt b)$, write $N=N_{K/k}$ and put
\[
 V=K^3,\quad h_V(v,v)=\operatorname{Tr}_{K/k}(v_1\bar v_3)+N(v_2),
 \qquad Y_8=(K,N)\perp(V,-h_V).
\]
Changing $v_3$ to $-v_3$ carries $h_V$ to the negative
of the form with matrix $J$ in the introduction. In the quadratic
space the two copies of $N$ with opposite signs cancel and the trace
pairing is hyperbolic. Thus $Y_8$ is split and $A=K$ has signed
discriminant $b$. Take
$(y_0,y_1)=(1,\sqrt b)$ in $A$, $(c_0,c_1)=(1,0)$.
The group $\mathrm{SU}(h_V)$ fixes $A$ pointwise and lifts to
$\mathrm{Spin}(Y_8)$ by simple connectivity. Its invariant space
in $X_8$ is a nondegenerate plane. Indeed, over $K$, polarize
$Y_8$ by the two conjugate four-spaces. In the exterior model the
invariant lines in even parity are $1$ and the volume element, and
in odd parity the fixed one-space and the volume of the three-space.
They pair perfectly. Choose $x$ of nonzero norm in this rational plane. The lifted
unitary group acts faithfully, since its action on $V$ is faithful.
Dimension now identifies it with the connected stabilizer.

It remains to prove rational transitivity for fixed diagram character.
For any point of the open orbit put $H_f=L_f^\circ$. This agrees
with our earlier notation by uniqueness of the positive member.
For any rational point $f$ choose the representative $f_0$ above
having the diagram character of $H_f$. Take $l\in L(\bar k)$
with $lf_0=f$. The difference of the two diagram actions is the
outer action of $l^{-1}\gamma(l)\in L_{f_0}$ for
$\gamma\in\operatorname{Gal}(\bar k/k)$. Since these actions
agree, the cocycle takes values in $H_{f_0}$. For the split
representative use $H^1(k,\mathrm{SL}_3)=1$. In the nonsplit case
compare with the representative just constructed, so the cocycle
takes values in $\mathrm{SU}(h_V)$. It twists $V$ to a hermitian
space $V'$ and $Y_8$ to $(K,N)\perp(V',-h_{V'})$. This quadratic
space is split. Indeed the projective vector action extends to
$L\to\mathrm{PGO}(Y_8)$ by passage to the adjoint $D_4$ factor.
To see the effect on quadratic spaces, lift the projectivity of
$l$ to $g\in\operatorname{GO}(Y_8)(\bar k)$. With $a_\gamma$
the isometry defined by the unitary cocycle, one has
\[
 g^{-1}\gamma(g)=z_\gamma a_\gamma,
 \qquad z_\gamma\in\bar k^\times .
\]
The scalars form a cocycle. By Hilbert 90 we can rescale $g$ to
remove it, whereupon the similitude factor is in $k^\times$.
The twisted quadratic form is therefore similar to a hyperbolic
form, hence itself hyperbolic.

Witt cancellation now identifies the two underlying quadratic
forms of $V,V'$. This identifies their hermitian forms as well.
Choose vectors of a common nonzero value, split off their $K$-lines,
and cancel their equal norm planes over $k$, proceeding by induction.
The determinant on $\mathrm U(h_V)(k)$ surjects onto
$K^1=\ker N_{K/k}$ by scaling a nondegenerate line. Hence a
special unitary cocycle trivial in the unitary group is itself
trivial by the cohomology sequence. This proves transitivity. The signed discriminant is unchanged by $L(k)$. The projective
actions on $Y_8$ and $E_2$ lift over $k$ to a similitude and a
linear map, respectively, by Hilbert 90 for the scalar kernels.
On $Y_8\otimes E_2$ their product agrees with the given action
up to a $k$-scalar, so the Gram determinant changes by a square. Thus the
diagram character of each point is the character of its signed
discriminant, as it is for the chosen representative.
\end{proof}

The grading of a rational triple is conjugate over $k$ to the
dominant one by conjugacy of maximal split tori and the rational
Weyl representatives. Every rational point of the open orbit
has a rational positive member by uniqueness. Thus
Proposition~\ref{prop:rrorbits} classifies the triples up to
$G(k)$-conjugacy as well. Scaling the additive character by
$a\in k^\times$ replaces $f$ by $af$, conjugate by $d(a^{-1})$.

For the local calculation we describe the isotropic planes. In the field case extend scalars to $K$ and identify
$A^\perp$ with $V\oplus V^*$, with conjugation interchanging
the summands by the hermitian form. On $\bigwedge^\bullet V^*$
use $\gamma(v+\lambda)=\iota_v+\lambda\wedge$.
Restricted to $\operatorname{Spin}(A^\perp)$, the two half-spin
summands of $X_8$ are the even and odd exterior powers in this
model. The invariant spinor is $x=s+t'\mathrm{vol}$ with
$st'\ne0$.
For a totally isotropic plane $W$ with basis $v_i+\lambda_i$
($i=1,2$), consider
\[
             \gamma(\textstyle\bigwedge^2 W)x=0.
\]
In degrees one and two this requires
$\iota_{v_1}\iota_{v_2}\mathrm{vol}=0$ and
$\lambda_1\wedge\lambda_2=0$. Both projections therefore have
rank one, and $W=\ell\oplus m$ with $m(\ell)=0$. Conversely
these conditions annihilate the spinor, including the mixed
terms. For descent to $k$ the second line must be the conjugate
$h_V(\cdot,\ell)$ of the first. Thus $\ell$ is a hermitian
isotropic line. In the field case $A$ is anisotropic over $k$.

\subsection{Global nonvanishing of the descent}

\begin{corollary}\label{cor:form}\label{thm:rr}
Suppose that some $\varphi\in\cR$ has a $P$-constant term
admitting a nonzero generic Whittaker coefficient on $M$.
Then there exists
a rational triple $(e,h,f)$ of type $E_6(a_1)$ for which the
space $\cD_f$ has a nonzero Whittaker coefficient. Write
$c\in F^\times/F^{\times2}$ for its signed discriminant. The Whittaker character can be taken to be
$\psi_H(n)=\psi(B(f_H,\log n))$ for a rational principal triple
in $\Lie H_f$. The diagram character of $H_f$ is $\chi_c$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:raise-A} to this $\varphi$.

Take the nonzero frequency $c=4t$ in \eqref{eq:rrmode}.
Propositions~\ref{prop:decompose} and~\ref{prop:rrcubic} separate
the two triples over $F$, with diagram character $\chi_t=\chi_c$
on the first stabilizer. By Proposition~\ref{prop:rrorbits} its
signed discriminant is the class of $c$. Lemma~\ref{lem:raise-H}
now implies
\[
 \int_{[N_H]}D_{R(g)\varphi}(n)\psi_H(n)^{-1}\,dn\ne0
       \qquad\text{for some }g\in G(\A).
\]
Both integrations are over compact unipotent quotients, with
$N_H$ preserving the inner character. The rational principal
triple makes $\psi_H$ generic over $F$. In particular one and the
same rational triple works before passing to any completion.
\end{proof}

\section{The local descent theorem}\label{loc:both}

The following local result determines the possible rational forms
and the unramified parameters of the descent.

Let $k$ be a finite extension of $\mathbb Q_p$, $p\ne2$. Let $E_k$
be an unramified quadratic \'etale algebra over $k$, allowing $k\times k$.
Let $t$ be a diagonal matrix satisfying \eqref{eq:unitary-range}
with determinant $\eta_k(\varpi)$, where $\eta_k$ corresponds to
$E_k$. Conjugate the grading of Section~\ref{sec:geo} into the dominant
chamber. In simple root values,
\[
 d=h/2=(1,0,0,0,0,1,0,1),\qquad L=Z_G(d),\qquad
 U=\exp\GG^d_{>0}.
\]
Let $f$ be a $k$-point of the open geometric $L$-orbit in
$\GG^d_{-1}$ and $E_f$ the quadratic algebra of its signed
discriminant (Proposition~\ref{prop:rrorbits}). For a nontrivial
additive character $\psi$ of $k$, put
\[
 \psi_f(u)=\psi(B(f,\log u)),\qquad H_f=L_f^\circ .
\]
The perfect pairing between degrees $-1$ and $1$ identifies
$L_f$ with the stabilizer of $\psi_f$ in $L$. For a smooth
representation $V$ write
\[
 J_{U,\psi_f}(V)=V/\langle uv-\psi_f(u)v:u\in U,\ v\in V\rangle
\]
for its ordinary twisted Jacquet module.

\begin{theorem}\label{thm:local-both}
Suppose that $J_1(t)$ is unitarizable. Write
$\mathcal J_f=J_{U,\psi_f}(J_1(t))$ for its ordinary twisted
Jacquet module. If $E_f\not\simeq E_k$, then $\mathcal J_f=0$.
If $E_f\simeq E_k$, every spherical irreducible subquotient $\rho$
of $\mathcal J_f$ satisfies
\[
                        r(c(\rho))=[t]_{\GL_8}.
\]
More precisely, the fixed space for the standard hyperspecial
subgroup is a subquotient, as a spherical Hecke module, of the
following sum of eigenlines.
\begin{itemize}
\item For $E_k=k\times k$, write $t$ in the form \eqref{eq:split-spectrum}.
The two lines correspond to the simple coroot values $(a,b)$
and $(b,a)$.
\item For $E_k$ a field, write $t$ as in \eqref{outer}. There is
one line, with normalized torus value $x^2$ at $\varpi$.
\end{itemize}
\end{theorem}

The proof is given in Part III: the quadratic field case is treated
in Sections~\ref{mod:sec}--\ref{sec:geometry} and the split case
in Section~\ref{sec:splitcalc}.

\section{Global descent and unramified parameters}\label{fou:exceptional}
For a smooth automorphic function $u$ of uniform moderate growth
and $g\in G(\A)$ put $D_g(y)=D_{R(g)u}(y)$, and write $\cD_f(u)$
for the space of Definition~\ref{def:descent} with $\cR=\C u$.
We recall from Sections~\ref{sec:geo} and~\ref{sec:forms} the facts on the nilpotent orbit
of type $E_6(a_1)$ in $\GG$ that are used below. Its weighted Dynkin
diagram is $20000202$, in the numbering of the simple roots fixed in
Section~\ref{sec:residues}; in particular all eigenvalues of
$\operatorname{ad}h$ are even for a triple $(e,h,f)$ in this orbit. Let
$d$ be the dominant coweight with labels $10000101$. Over a field
$k\supset F$ every triple of this type is conjugate under $G(k)$ to one
with $h=2d$; then $U_e=\exp\GG^d_{>0}$, and $f$ lies in the open orbit
of $Z_G(d)$ in $\GG^d_{-1}$. The $G(k)$-conjugacy classes of these
triples correspond bijectively to $k^\times/k^{\times2}$ through the
signed discriminant $c$ of $f$, and $H_f$ is the quasi-split simply
connected group of type $A_2$ over $k$ attached to the quadratic
algebra $E_c=k[X]/(X^2-c)$: it is isomorphic to $H_{E_c}$
(Proposition~\ref{prop:rrorbits}). We write $E_f=E_c$.

We use the notation $[a]$ and $q_v^{\lambda}$ for elements of the dual
torus introduced after \eqref{res:js}. For a finite place $v$ and a
diagonal matrix $\mathsf t\in\GL_8(\C)$ the irreducible spherical
representation of $G(F_v)$ with Satake parameter
$q_v^{\varpi}[\mathsf t]$ is denoted $J_1(\mathsf t)$ in
Section~\ref{sec:unitary-restriction}.

\begin{lemma}\label{fou:unit}
Let $v$ be a finite place and $\mathsf t\in\GL_8(\C)$ a diagonal matrix
whose multiset of entries is stable under inversion. Let $u\ne0$ be a
smooth square-integrable function on $G(F)\backslash G(\A)$ that is
right invariant under $K_v$ and an eigenfunction of the spherical Hecke
algebra of $G(F_v)$ with Satake parameter $q_v^{-\varpi}[\mathsf t]$.
Then the span $\mathcal V$ of the right translates of $u$ under
$G(F_v)$ is an irreducible representation of $G(F_v)$ isomorphic to
$J_1(\mathsf t)$, and $J_1(\mathsf t)$ is unitarizable.
\end{lemma}

\begin{proof}
The parameters $q_v^{-\varpi}[\mathsf t]$ and $q_v^{\varpi}[\mathsf t]$
are conjugate under the Weyl group of $G$, which contains $-1$ and the
permutations of the entries of $\mathsf t$. Let $e_{K_v}$ be the
projection onto the $K_v$-invariants. The space $\mathcal V^{K_v}$ is
the line through $u$, because $e_{K_v}R(x)u$ lies in the image of $u$
under the Hecke algebra for every $x\in G(F_v)$. The inner product of
$L^2(G(F)\backslash G(\A))$ is positive definite and invariant on
$\mathcal V$. Let $\mathcal V'\subset\mathcal V$ be a nonzero invariant
subspace and $0\ne w\in\mathcal V'$. Then
$\langle R(x)w,u\rangle\ne0$ for some $x\in G(F_v)$, and
$e_{K_v}R(x)w$ is a nonzero vector of $\mathcal V'\cap\mathcal V^{K_v}$.
Thus $\mathcal V'=\mathcal V$, and $\mathcal V$ is an irreducible
spherical representation with a positive definite invariant Hermitian
form.
\end{proof}

\begin{theorem}\label{fou:des}
Let $\Pi$ be a unitary isobaric automorphic representation of
$\GL_8(\A)$ with $\Pi^\vee\simeq\Pi$ and $\omega_\Pi=\eta$, and let $S$
be an admissible set. Let $u$ be an automorphic form on $G(\A)$ with
the following properties: $u$ is square-integrable on
$G(F)\backslash G(\A)$; for every finite place $v\notin S$ it is right
invariant under $K_v$ and an eigenfunction of the spherical Hecke
algebra of $G(F_v)$ with Satake parameter $q_v^{-\varpi}[c(\Pi_v)]$;
and $\cW_P(u)\ne0$.
\begin{enumerate}
\item There are an $\mathfrak{sl}_2$-triple $(e,h,f)$ in $\GG(F)$ of
type $E_6(a_1)$ with $E_f\simeq E$, so that $H_f\simeq H$ over $F$, and
a principal $\mathfrak{sl}_2$-triple $(e_H,h_H,f_H)$ in
$\Lie H_f(F)$, such that
\[
 \int_{[N_H]}D_g(n)\,\psi_H(n)^{-1}\,dn\ne0\qquad
 \text{for some }g\in G(\A).
\]
Here $N_H$ is the maximal unipotent subgroup of $H_f$ whose Lie
algebra is the sum of the positive eigenspaces of
$\operatorname{ad}h_H$, and $\psi_H(n)=\psi(B(f_H,\log n))$ is a
generic character of $[N_H]$.
\item Every function in $\cD_f(u)$ is smooth, of uniform moderate
growth, and right invariant under an open subgroup of $H_f(\A_f)$.
\item For every $g\in G(\A)$ there is a finite set $S_g\supset S$ of
places such that for $v\notin S_g$ the group
$K_{H,v}=H_f(F_v)\cap K_v$ is a hyperspecial maximal compact subgroup
of $H_f(F_v)$, the function $D_g$ is right invariant under $K_{H,v}$,
and $D_g$ is a sum of at most two eigenfunctions of the Hecke algebra
of $(H_f(F_v),K_{H,v})$, of at most one if $v$ is inert in $E$. The
Satake class $s\in\cC_v$ of each of these eigenfunctions satisfies
$r(s)=c(\Pi_v)$.
\end{enumerate}
\end{theorem}

\begin{proof}
The function $u$ is smooth, of uniform moderate growth and right
invariant under an open subgroup of $G(\A_f)$, and for some
$g_0\in G(\A)$ the constant term along $P$ of $R(g_0)u=u(\,\cdot\,g_0)$
has a nonzero generic Whittaker coefficient on $M$. These are the
hypotheses of Theorem~\ref{thm:raise-A} and Corollary~\ref{cor:form}, which we apply
to the line spanned by $R(g_0)u$: there are a triple $(e,h,f)$ of type
$E_6(a_1)$ in $\GG(F)$ and a principal triple $(e_H,h_H,f_H)$ in
$\Lie H_f(F)$ for which the integral in (1) is nonzero for some $g$.
Assertion (2) is established in Section~\ref{sec:geo}: the integration is
over a compact set, and the restriction to $H_f(\A)$ changes heights by
a bounded power. It remains to prove that $E_f\simeq E$, and (3).

Let $g\in G(\A)$ with $D_g\ne0$. If $\gamma\in G(F)$ conjugates the
triple to $(e',h',f')$, then
$D_g(y)=D'_{\gamma g}(\gamma y\gamma^{-1})$, where $D'$ is formed with
the new triple, and $\gamma K_v\gamma^{-1}=K_v$ for almost all $v$. We
may therefore assume that $h=2d$. Let $S_g$ be the finite set
consisting of the places of $S$, the finite places of even residue
characteristic, the places ramified in $E_f$, the finite places $v$
with $g_v\notin K_v$, and the finite places $v$ at which
$H_f(F_v)\cap K_v$ is not a hyperspecial maximal compact subgroup of
$H_f(F_v)$. The last set is finite: for almost all $v$ the schematic
closure of $H_f$ in the Chevalley model of $G$ over $\mathfrak o_v$ is
a reductive group scheme, and its group of $\mathfrak o_v$-points is
$H_f(F_v)\cap K_v$. Let $v\notin S_g$, and let $\mathsf t$ be a diagonal matrix
in the class $c(\Pi_v)$. Since $\Pi^\vee\simeq\Pi$, the multiset of the
eigenvalues $\mathsf t_i$ of $\mathsf t$ is stable under inversion; by
\eqref{res:js}, $q_v^{-1/2}<|\mathsf t_i|<q_v^{1/2}$; and
$\det\mathsf t=\omega_{\Pi,v}(\varpi_v)=\eta_v(\varpi_v)$. These are the
conditions imposed on the parameter in \eqref{eq:unitary-range} and Section~\ref{loc:both}.

Since $g_v\in K_v$, the function $R(g)u$ is right invariant under
$K_v$ and has the same Hecke eigenvalues at $v$ as $u$. Let
$\mathcal V$ be the span of its right translates under $G(F_v)$. By
Lemma~\ref{fou:unit} the representation $\mathcal V$ is isomorphic to
$J_1(\mathsf t)$, which is therefore unitarizable.

For $\beta\in\mathcal V$ put
$D^\beta(y)=\int_{[U_e]}\beta(vy)\psi_f(v)^{-1}dv$, $y\in H_f(\A)$. The
map $\beta\mapsto D^\beta$ intertwines the right translations by
$H_f(F_v)$, and for $v_0\in U_e(F_v)$ the change of variables
$v\mapsto v\,(yv_0y^{-1})^{-1}$ shows that
$D^{R(v_0)\beta}=\psi_{f,v}(v_0)D^\beta$, since $H_f$ fixes $\psi_f$.
The map therefore factors through the twisted Jacquet module
$\mathcal J_f=J_{U_e,\psi_f}(J_1(\mathsf t))$, and its value at
$R(g)u$ is $D_g\ne0$. The hypotheses of Theorem~\ref{thm:local-both} are
satisfied: $F_v$ has odd residue characteristic, $E_v$ is unramified,
$\mathsf t$ has the properties just listed, $J_1(\mathsf t)$ is
unitarizable, and $f$ is a point over $F_v$ of the open orbit in
$\GG^d_{-1}$. By that theorem $\mathcal J_f=0$ unless
$E_f\otimes F_v\simeq E_v$. Hence the quadratic characters attached to
$E_f$ and to $E$ have the same local components at almost all places,
and $E_f\simeq E$.

Finally, let $v\notin S_g$. The image of $R(g)u$ in $\mathcal J_f$ is
fixed by $K_{H,v}$, and the representation of $H_f(F_v)$ generated by
$D_g$ is a quotient of the subrepresentation of $\mathcal J_f$
generated by this image. By Theorems~\ref{mod:van} and~\ref{thm:localdes}, from
which the second assertion of Theorem~\ref{thm:local-both} is deduced, the
representation $\mathcal J_f$ of $H_f(F_v)$ is a subquotient of the
sum of two unramified principal series if $v$ splits in $E$, and of
one unramified principal series if $v$ is inert, and the Satake classes
$s\in\cC_v$ of these principal series satisfy $r(s)=c(\Pi_v)$. A
hyperspecial subgroup of $H_f(F_v)$ is the stabilizer of a hyperspecial
point in the apartment of a maximal split torus, the Iwasawa
decomposition holds for it and every Borel subgroup containing this
torus, and all pairs formed by a maximal split torus and a Borel
subgroup containing it are conjugate under $H_f(F_v)$. Hence an
unramified principal series has a line of vectors fixed by the
hyperspecial subgroup $K_{H,v}$, on which the Hecke algebra of
$(H_f(F_v),K_{H,v})$ acts by the character attached to $s$. The functor
of $K_{H,v}$-invariants is exact. Hence the Hecke module generated by $D_g$ is annihilated by the
intersection of the corresponding maximal ideals, at most two in
number and one if $v$ is inert. This proves (3).
\end{proof}

\section{Cuspidality and the proofs of the main theorems}\label{sec:global}

To prove cuspidality, we use spherical Hecke operators and constant
terms, together with the absence of the trivial isobaric summand. The
argument applies to both forms of $H$ and to noncuspidal isobaric targets.

\subsection{Hecke algebras on \texorpdfstring{$H$}{H}}
Fix a Borel subgroup $B_H=T_HN_H$ of $H$ defined over $F$; a parabolic
subgroup of $H$ is \emph{standard} if it contains $B_H$. In the split
case $T_H$ is a split torus of rank two with simple coroots
$\alpha_1^\vee,\alpha_2^\vee$, and the proper standard parabolic
subgroups are $B_H$ and two maximal ones, with Levi factors isomorphic
to $\GL_2$. If $E$ is a field, $B_H$ is the only proper standard
parabolic subgroup, and
\[
 T_H=\{\operatorname{diag}(a,\bar a/a,\bar a^{-1})\}\simeq
 \operatorname{Res}_{E/F}\mathbb G_m
\]
in a Witt basis of the Hermitian space.

Fix for almost all finite places $v$ a hyperspecial maximal compact
subgroup $K_{H,v}$ of $H(F_v)$, so that the product of these groups
with a compact open subgroup at the remaining finite places is open in
$H(\A_f)$; two such families agree at almost all places. For almost
all $v$ and every standard parabolic subgroup $R'=L'V'$ we have
$H(F_v)=L'(F_v)V'(F_v)K_{H,v}=K_{H,v}T_H(F_v)K_{H,v}$, the group
$K_{L',v}=L'(F_v)\cap K_{H,v}$ is hyperspecial in $L'(F_v)$, and
$K_{H,v}\cap R'(F_v)=K_{L',v}\,(K_{H,v}\cap V'(F_v))$. We give
$K_{H,v}$, $K_{L',v}$ and $K_{H,v}\cap V'(F_v)$ volume one. Let
$\mathcal H_v$ be the algebra of compactly supported
$K_{H,v}$-biinvariant functions on $H(F_v)$. It acts on right
$K_{H,v}$-invariant functions on $H(\A)$ by
$R(T)D(x)=\int_{H(F_v)}T(h)D(xh)\,dh$. The line of $K_{H,v}$-fixed
vectors of the unramified principal series with Satake class
$s\in\cC_v$ affords a character $\chi_s$ of $\mathcal H_v$, and by the
Satake isomorphism every character of $\mathcal H_v$ is of this form
for a unique semisimple class $s$ (\cite{HKP} in the split
case; see Section~\ref{sec:param} for the unitary group). The algebra $\mathcal H_{L',v}$ of $(L'(F_v),K_{L',v})$ is
defined in the same way, and for $T\in\mathcal H_v$ we put
\[
 T^{L'}(m)=\delta_{R'}^{1/2}(m)\int_{V'(F_v)}T(mv)\,dv\qquad
 (m\in L'(F_v)).
\]
If $\sigma'_v$ is an irreducible unramified representation of
$L'(F_v)$ with a $K_{L',v}$-fixed vector $\xi'$, the function
$\Phi(mvk)=\delta_{R'}^{1/2}(m)\sigma'_v(m)\xi'$ is the
$K_{H,v}$-fixed vector of the normalized induced representation, and
integration in the coordinates $h=mvk$ gives
$(R(T)\Phi)(1)=\sigma'_v(T^{L'})\xi'$. Hence
\begin{equation}\label{glob:sat}
 \chi_{\sigma'_v}\bigl(T^{L'}\bigr)=\chi_{s}(T)\qquad(T\in\mathcal H_v),
\end{equation}
where $\chi_{\sigma'_v}$ is the character of $\mathcal H_{L',v}$ on
$\xi'$ and $s\in\cC_v$ is the Satake class of the unramified
subquotient of the representation induced from $\sigma'_v$.

Let $\Pi$ be a unitary isobaric automorphic representation of
$\GL_8(\A)$. For a finite place $v$ at which $\Pi$ and $E$ are
unramified let
\[
 X_v=\{s\in\cC_v\ \text{semisimple}:\ r(s)=c(\Pi_v)\},\qquad
 I_v=\bigcap_{s\in X_v}\ker\chi_s\subset\mathcal H_v .
\]
The set $X_v$ is finite: the semisimple classes in $\cC_v$ are
represented by the elements $[\operatorname{diag}(t_1,t_2,t_3)]$,
respectively $t(x)\theta$, and by Lemma~\ref{cube:id} the eigenvalues
of $r(s)$ determine $t_1/t_2$ and $t_2/t_3$, respectively $x$, up to
finitely many choices. The quotient $\mathcal H_v/I_v$ is the algebra
of functions on $X_v$, and its characters are the $\chi_s$, $s\in X_v$.
We consider spaces $\mathcal Y$ of smooth functions of uniform moderate growth
on $H(F)\backslash H(\A)$, each right invariant under an open subgroup
of $H(\A_f)$, with the following two properties.
\begin{enumerate}
\item[(Y1)] $\mathcal Y$ is stable under right translation by $H(\A)$.
\item[(Y2)] For every $D\in\mathcal Y$ and almost all $v$, the function $D$
is right invariant under $K_{H,v}$ and $R(T)D=0$ for $T\in I_v$.
\end{enumerate}
If $u$ is as in Theorem~\ref{fou:des}, the space $\cD_f(u)$ has these
properties after an identification of $H_f$ with $H$ over $F$:
(Y1) holds by construction, and (Y2) for the functions $D_g$ is
Theorem~\ref{fou:des}(3), since an isomorphism $H\simeq H_f$ over $F$
carries $K_{H,v}$ to $H_f(F_v)\cap K_v$ for almost all $v$.

\subsection{Cuspidal data on proper Levi subgroups}
A \emph{cuspidal automorphic representation with arbitrary central
character} of a connected reductive group $L'$ over $F$ is a
representation $\sigma\otimes\chi$, where $\sigma$ is an irreducible
subrepresentation of the space of cusp forms on
$L'(F)\backslash L'(\A)$ with a unitary central character and $\chi$
is a continuous homomorphism $L'(F)\backslash L'(\A)\to\C^\times$.

\begin{lemma}\label{glob:lists}
Let $R'=L'V'$ be a proper standard parabolic subgroup of $H$ and
$\sigma'$ a cuspidal automorphic representation of $L'(\A)$ with
arbitrary central character. For almost all $v$ let $s_v\in\cC_v$ be
the Satake class of the unramified subquotient of the representation
of $H(F_v)$ induced from $\sigma'_v$. Then there are cuspidal
automorphic representations $\rho_1,\ldots,\rho_k$ of groups
$\GL_{n_i}(\A)$ with arbitrary central characters, $\sum_in_i=8$, such
that $\rho_1$ is the trivial character of $\GL_1(\A)$ and, for almost
all $v$, the class $r(s_v)$ is the union of the Satake classes of the
$\rho_{i,v}$.
\end{lemma}

\begin{proof}
Suppose first that $E=F\times F$ and $L'=T_H$, so that $\sigma'=\omega$
is a character of $T_H(F)\backslash T_H(\A)$. Put
$\chi_i=\omega\circ\alpha_i^\vee$, $i=1,2$. The class $s_v$ is
represented by the element of the dual torus of $T_H$ on which the
simple roots take the values $\chi_{i,v}(\varpi_v)$, and by
\eqref{cube:split} the
representations
\begin{equation}\label{lev:t}
 \mathbf 1,\ \mathbf 1,\ \chi_1^{\pm1},\ \chi_2^{\pm1},\
 (\chi_1\chi_2)^{\pm1}
\end{equation}
have the required property.

Suppose that $E=F\times F$ and $L'\simeq\GL_2$. We choose the
isomorphism so that the dual embedding $\GL_2(\C)\to\PGL_3(\C)$ is
$A\mapsto[\operatorname{diag}(A,1)]$ or
$A\mapsto[\operatorname{diag}(1,A)]$. The restriction of $r$ to
$\GL_2(\C)$ is the sum of the trivial representation, the adjoint
representation on $\mathfrak{sl}_2(\C)$, the standard representation
and its dual; the last two are the off-diagonal blocks of
$\mathfrak{sl}_3(\C)$. Write $\sigma'=\sigma\otimes\chi(\det)$ with
$\sigma$ unitary. By \cite[Theorem (9.3) and Remark (9.9)]{GJ} there is
an isobaric automorphic representation $\Ad(\sigma)$ of $\GL_3(\A)$
whose unramified components are the adjoint lifts of those of
$\sigma$: it is cuspidal unless $\sigma$ is induced from a unitary
character $\mu$ of $K^\times\backslash\A_K^\times$ for a quadratic
extension $K/F$, with quadratic character $\epsilon_K$ and nontrivial
automorphism $\iota$, in which case
$\Ad(\sigma)=\epsilon_K\boxplus\AI_{K/F}(\mu/\mu^\iota)$. Here
$\AI_{K/F}$ denotes automorphic induction to $\GL_2(\A)$, whose values
are cuspidal or sums of two characters
\cite[Chapter~3, Theorem 6.2]{AC}; in the induced case the unramified
components are computed from $\Ad(\operatorname{Ind}\mu)=
\epsilon_K\oplus\operatorname{Ind}(\mu/\mu^\iota)$. The
representations
\begin{equation}\label{lev:m}
 \mathbf 1,\ \text{the cuspidal data of }\Ad(\sigma),\ \sigma',\
 \sigma'^\vee
\end{equation}
have the required property.

Suppose finally that $E$ is a field, so that $\sigma'=\omega$ is a
character of $E^\times\backslash\A_E^\times$; write
$\omega=\omega_0|\cdot|_{\A_E}^{y}$ with $\omega_0$ unitary and
$y\in\R$, let $\omega_F$ be the restriction of $\omega$ to
$\A^\times$, and put
$\AI(\omega)=\AI_{E/F}(\omega_0)\otimes|\det|^{y}$. At a place $v$
that splits into $w,\bar w$ the group $H(F_v)$ is $\SL_3(F_v)$, the
element $a=(a_w,a_{\bar w})$ of $T_H(F_v)$ is
$\operatorname{diag}(a_w,a_{\bar w}/a_w,a_{\bar w}^{-1})$, and the
simple roots take the values $\omega_w(\varpi_v)$,
$\omega_{\bar w}(\varpi_v)$ on $s_v$. At an inert place $s_v$ is the
class of $t(x)\theta$ with $x^2=\omega_v(\varpi_v)$. Comparing
\eqref{cube:split} and \eqref{cube:inert} with the Satake classes of
the representations
\begin{equation}\label{lev:u}
 \mathbf 1,\ \eta,\ \text{the cuspidal data of }\AI(\omega)\text{ and
 of }\AI(\omega^{-1}),\ \eta\omega_F,\ \eta\omega_F^{-1},
\end{equation}
we see that they have the required property: at an inert place the
Satake class of $\AI(\omega)_v$ is $\{x,-x\}$, and
$(\eta\omega_F)_v(\varpi_v)=-x^2$.
\end{proof}

\subsection{Cuspidality}
\begin{proposition}\label{glob:ct}
Let $\Pi$ be a unitary isobaric automorphic representation of
$\GL_8(\A)$ with $m_{\mathbf 1}(\Pi)=0$, and let $\mathcal Y$ be a space of
functions on $H(F)\backslash H(\A)$ with the properties {\rm(Y1)} and
{\rm(Y2)}. Then every $D\in\mathcal Y$ is cuspidal:
$\int_{[V']}D(vh)\,dv=0$ for every proper parabolic subgroup $R'=L'V'$
of $H$ over $F$ and every $h\in H(\A)$. Consequently the elements of
$\mathcal Y$ are rapidly decreasing, and $\mathcal Y$ is contained in the space
$L^2_{\rm cusp}(H(F)\backslash H(\A))$ together with all its derivatives
under the Lie algebra of $H(F\otimes\R)$.
\end{proposition}

\begin{proof}
Every proper parabolic subgroup over $F$ is conjugate under $H(F)$ to
a standard one, and the elements of $\mathcal Y$ are left invariant under
$H(F)$; it suffices to consider standard parabolic subgroups. Suppose
that some constant term of some element of $\mathcal Y$ is not identically
zero, and let $R'=L'V'$ be minimal among the standard parabolic
subgroups for which this happens. For $D\in\mathcal Y$ put
\[
 C_D(m)=\delta_{R'}^{-1/2}(m)\int_{[V']}D(vm)\,dv\qquad(m\in L'(\A)).
\]
By (Y1) there is $D$ with $C_D\ne0$. The function $C_D$ is left
invariant under $L'(F)$, smooth, of uniform moderate growth, and right
invariant under an open subgroup of $L'(\A_f)$. It is cuspidal: its
constant term along a proper standard parabolic subgroup of $L'$ is a
constant term of $D$ along a smaller standard parabolic subgroup of
$H$, which vanishes by the choice of $R'$. For almost all $v$ and
$T\in\mathcal H_v$, integration in the coordinates $h=mvk$ gives
\begin{equation}\label{glob:hecke}
 C_{R(T)D}=R(T^{L'})\,C_D ,
\end{equation}
so that $R(T^{L'})C_D=0$ for $T\in I_v$, by (Y2).

Let $Z'$ be the centre of $L'$, and choose a finite place $v_0$,
split in $E$, at which (Y2) holds for $D$ and for which the
decompositions fixed at the beginning of this section and
\eqref{glob:hecke} are valid. Then $H$ and $L'$ are split
over $F_{v_0}$, and the Satake transform identifies
$\mathcal H_{v_0}$ and $\mathcal H_{L',v_0}$ with the invariants of
the Weyl groups of $H$ and of $L'$ in the group algebra of the
cocharacter lattice of $T_H$ \cite{HKP}; the two
identifications are compatible with $T\mapsto T^{L'}$, by the
transitivity of the integrals over unipotent radicals. Thus
$\mathcal H_{L',v_0}$ is a finitely generated
module over the image of $\mathcal H_{v_0}$. Since $I_{v_0}$ has finite
codimension in $\mathcal H_{v_0}$, the functions $R(T')C_D$,
$T'\in\mathcal H_{L',v_0}$, span a finite-dimensional space, which
contains the translates of $C_D$ by $Z'(F_{v_0})$. Let
$\Lambda\subset Z'(F_{v_0})$ be the subgroup generated by the values
at $\varpi_{v_0}$ of the cocharacters of $Z'$ if $E=F\times F$, and by
the element
$(\varpi_{v_0},1)$ of $T_H(F_{v_0})=F_{v_0}^\times\times F_{v_0}^\times$
if $E$ is a field. In each case the image of $\Lambda$ in
$Z'(\A)/Z'(\A)^1$ is a lattice, and
$\mathsf A=Z'(F)\Lambda\backslash Z'(\A)$ is a compact abelian group.
The translates of $C_D$ by $\Lambda$ span a finite-dimensional space
of functions of the form $C_{D_1}$, $D_1\in\mathcal Y$, and $\Lambda$ acts on
it by commuting operators. Replacing $D$ by a suitable $D_1$ we may
assume that $C_D(m\lambda)=\nu(\lambda)C_D(m)$ for a character $\nu$
of $\Lambda$; the new function need not be right invariant under
$K_{H,v_0}$, and from now on (Y2) is used only at almost all places.
The image of $\Lambda$ in the real vector group
$L'(\A)/L'(\A)^1$ is also a lattice; let $\chi_\nu$ be a continuous
homomorphism $L'(\A)/L'(\A)^1\to\C^\times$ extending $\nu$. It is
trivial on $L'(F)$. The
function $C'=C_D\chi_\nu^{-1}$ is invariant under $\Lambda$, and for
a suitable unitary character $\xi$ of $\mathsf A$ the function
\[
 C'_\xi(m)=\int_{\mathsf A}C'(zm)\,\xi(z)^{-1}\,dz
\]
is not identically zero. It is smooth, cuspidal, of uniform moderate
growth, and $C'_\xi(zm)=\xi(z)C'_\xi(m)$ for $z\in Z'(\A)$.

If $L'=T_H$ this means that $C'_\xi$ is a nonzero multiple of $\xi$,
and we put $\sigma=\xi$. If $L'\simeq\GL_2$, the cuspidal function
$C'_\xi$ is rapidly decreasing modulo the centre
\cite[I.2.10--I.2.11]{MW} and belongs to the space of cusp forms with
central character $\xi$, which is a Hilbert direct sum of irreducible
representations; let $\sigma$ be one of them on which $C'_\xi$ has a
nonzero projection. In both cases let $\sigma'=\sigma\otimes\chi_\nu$.
The operations $C_D\mapsto C'\mapsto C'_\xi$ and the projection to
$\sigma$ commute with right translation by $L'(\A)$, up to the twist
by $\chi_\nu$. For almost all $v$ it follows that $\sigma_v$ has a
nonzero vector fixed by $K_{L',v}$, and that
$\chi_{\sigma'_v}(T^{L'})=0$ for $T\in I_v$. By \eqref{glob:sat} the
Satake class $s_v$ of the unramified subquotient of the representation
induced from $\sigma'_v$ satisfies $\chi_{s_v}(I_v)=0$, that is,
$s_v\in X_v$ and $r(s_v)=c(\Pi_v)$.

Let $\rho_1=\mathbf 1,\rho_2,\ldots,\rho_k$ be the representations
attached to $\sigma'$ by Lemma~\ref{glob:lists}. For almost all $v$
the Satake class of $\Pi_v$ is the union of those of the
$\rho_{i,v}$. By the strong multiplicity one theorem
\cite[Theorem (4.4)]{JS}, which does not require the cuspidal data to
be unitary, the $\rho_i$ are the cuspidal summands of $\Pi$, with
multiplicities. Hence $m_{\mathbf 1}(\Pi)\ge1$, contrary to the
hypothesis.

Thus all elements of $\mathcal Y$ are cuspidal. A smooth cuspidal function of
uniform moderate growth is rapidly decreasing on Siegel sets
\cite[I.2.10--I.2.11]{MW}. The derivatives of an element of $\mathcal Y$ are
again smooth, cuspidal and of uniform moderate growth, and
$H(F)\backslash H(\A)$ has finite volume.
\end{proof}

\subsection{Spectral decomposition of the descent}
\begin{proposition}\label{glob:spec}
Let $\Pi$ and $\mathcal Y$ be as in Proposition~\ref{glob:ct}, and let
$\overline{\mathcal Y}$ be the closure of $\mathcal Y$ in
$L^2_{\rm cusp}(H(F)\backslash H(\A))$.
\begin{enumerate}
\item $\overline{\mathcal Y}$ is a Hilbert direct sum of irreducible
representations of $H(\A)$, and every irreducible subrepresentation
$\pi$ of $\overline{\mathcal Y}$ is a weak preimage of $\Pi$.
\item Let $\psi_H$ be a generic character of $[N_H]$. If
$\int_{[N_H]}D(n)\psi_H(n)^{-1}\,dn\ne0$ for some $D\in\mathcal Y$, then
$\overline{\mathcal Y}$ has an irreducible subrepresentation that is globally
generic with respect to $\psi_H$.
\end{enumerate}
\end{proposition}

\begin{proof}
The space of cusp forms is a Hilbert direct sum of irreducible
representations with finite multiplicities, and so is its closed
invariant subspace $\overline{\mathcal Y}$. Let $\pi\subset\overline{\mathcal Y}$ be
irreducible and $P_\pi$ the orthogonal projection onto $\pi$. Since
$\mathcal Y$ is dense, $P_\pi D\ne0$ for some $D\in\mathcal Y$. The projection
commutes with right translation. For almost all $v$ the vector
$P_\pi D$ is therefore fixed by $K_{H,v}$ and annihilated by $I_v$.
Hence $\pi_v$ is unramified, the character of $\mathcal H_v$ on its
$K_{H,v}$-fixed line vanishes on $I_v$, and $c(\pi_v)\in X_v$. This is
(1).

For (2), let $\mathcal W_H$ denote the Whittaker integral. Choose
$D\in\mathcal Y$ with $\mathcal W_H(D)\ne0$ and an open subgroup
$K'\subset H(\A_f)$ fixing $D$. Convolution with a function in
$C_c^\infty(H(F\otimes\R))$ sufficiently concentrated near $1$
gives a smooth vector $D'\in\overline{\mathcal Y}$, still fixed by
$K'$ and with $\mathcal W_H(D')\ne0$. Write
$\overline{\mathcal Y}=\widehat\bigoplus_j\pi_j$ and let $P_j$ be the
orthogonal projections. Since they commute with right translation
and hence with differentiation, for every $X$ in the enveloping
algebra of $\Lie H(F\otimes\R)$,
\[
 \Bigl\|XD'-\sum_{j\in J}XP_jD'\Bigr\|^2
 =\sum_{j\notin J}\|P_jXD'\|^2\longrightarrow0
\]
as $J$ increases over the finite subsets of the index set.
At level $K'$ the local Sobolev inequality on
$H(F)\backslash H(\A)/K'$ bounds the uniform norm on compact
subsets by finitely many of these Sobolev norms. The image of $[N_H]$
is compact, so $\mathcal W_H$ is continuous in the resulting smooth
topology. It follows that $\mathcal W_H(D')$ is the limit of
$\sum_{j\in J}\mathcal W_H(P_jD')$; at least one summand is nonzero.
\end{proof}

If $E=F\times F$, every cuspidal automorphic representation of
$\SL_3(\A)$ is globally generic for some Whittaker datum
\cite{GS}. Thus every irreducible summand in
Proposition~\ref{glob:spec}(1) is globally generic in the split case.

\subsection{Proofs of Theorems~\ref{main} and \ref{main:des}}
\begin{proposition}\label{glob:unit}
Let $\Pi$ be a unitary isobaric automorphic representation of
$\GL_8(\A)$ with $\Pi^\vee\simeq\Pi$ and $\omega_\Pi=\eta$, and let
$S$ be an admissible set with $p_3^S(\Pi)\ge N(\Pi)$. Then
$c(\Pi_v)\in r(\cC_v)$ for every finite place $v\notin S$,
$m_{\mathbf 1}(\Pi)=0$, and $p_3^S(\Pi)=N(\Pi)$.
\end{proposition}

\begin{proof}
By Proposition~\ref{sym:bound}(2), $p_3^S(\Pi)=|R_1|=N(\Pi)$. By
Proposition~\ref{fou:ct}, Lemma~\ref{sym:equiv} and
Theorem~\ref{sym:l2} there is $\varphi\in\mathcal A_Q(\tau_L)$,
unramified outside $S$, such that $u_\varphi$ is a nonzero
square-integrable automorphic form which, for every finite
$v\notin S$, is right invariant under $K_v$ and an eigenfunction of
the spherical Hecke algebra with Satake parameter
$q_v^{-\varpi}[c(\Pi_v)]$. Let $v\notin S$ be finite and
$\mathsf t$ a diagonal matrix in the class $c(\Pi_v)$. As in the proof
of Theorem~\ref{fou:des}, the multiset of the entries of $\mathsf t$
is stable under inversion, $q_v^{-1/2}<|\mathsf t_i|<q_v^{1/2}$, and
$\det\mathsf t=\eta_v(\varpi_v)$; by Lemma~\ref{fou:unit} the
spherical representation $J_1(\mathsf t)$ of $G(F_v)$ is unitarizable.
If $\eta_v(\varpi_v)=1$ the entries of $\mathsf t$ have the form
\eqref{cube:split} by Theorem~\ref{thm:split-restriction}, and if
$\eta_v(\varpi_v)=-1$ they have the form \eqref{cube:inert} by
Theorem~\ref{thm:restriction}; these two theorems hold for every
nonarchimedean local field of characteristic zero. The first case
occurs exactly when $\cC_v=\PGL_3(\C)$. Hence $c(\Pi_v)\in r(\cC_v)$.
Proposition~\ref{analytic:nec} now gives
$p_3^S(\Pi)=N(\Pi)-m_{\mathbf 1}(\Pi)$, so that
$m_{\mathbf 1}(\Pi)=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:des}]
We have $p_3^S(\Pi)=N(\Pi)$ by Proposition~\ref{sym:bound}(2).
Assertion (1) is the combination of Lemma~\ref{sym:sign}(2),
Lemma~\ref{sym:equiv}, Theorem~\ref{sym:l2} and
Proposition~\ref{fou:ct}; the linear forms composing $P_1$ are the
roots of degree one of Lemma~\ref{sym:root}, in number $N(\Pi)$. Let
$\varphi$ be as in Proposition~\ref{fou:ct}. Then $u=u_\varphi$
satisfies the hypotheses of Theorem~\ref{fou:des}, which provides the
triple $(e,h,f)$, an isomorphism $H_f\simeq H$, and an element of
$\cD_f(u_\varphi)$ with a nonzero Whittaker integral. The unipotent
group of Theorem~\ref{fou:des}(1) is the unipotent radical of a Borel
subgroup of $H_f$ defined over $F$, since $h_H$ is regular; all such
subgroups of $H$ are conjugate under $H(F)$, and we choose the
isomorphism $H_f\simeq H$ so that this group corresponds to $N_H$. The space
$\cD_f(u_\varphi)$ has the properties (Y1) and (Y2), and
$m_{\mathbf 1}(\Pi)=0$ by Proposition~\ref{glob:unit}. Assertion (2)
follows from Proposition~\ref{glob:ct}. Assertion (3) follows from
Proposition~\ref{glob:spec} and, in the split case,
\cite{GS}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Condition (1) implies (2) by Proposition~\ref{glob:unit}, and (2)
implies (1) by Corollary~\ref{cube:cor}, applied to an admissible set
containing the finitely many exceptional places.

Suppose (1) holds. Theorem~\ref{main:des}(3) supplies a cuspidal weak
preimage $\pi$ generic for some global Whittaker datum. Conjugating the
data under $H(F)$, we may take their unipotent groups to be the radical
$N_H$ of a common $F$-Borel $B_H=T_HN_H$. Fix a nontrivial additive
character of $F\backslash\A$. The generic characters of
$N_H(F)\backslash N_H(\A)$ then correspond to the $F$-linear forms on
$\Lie N_H/[\Lie N_H,\Lie N_H]$ which are nonzero on every absolute
simple root space. Let $T_{\rm ad}$ be the image of $T_H$ in the adjoint
group of $H$. Since the absolute simple roots form a basis of the
character lattice of $T_{\rm ad}$ over $\overline F$, this torus acts
simply transitively on the open set of such forms over $\overline F$.
The unique element carrying one $F$-rational form to another is therefore
$F$-rational. Thus if $\pi$ is generic for $\psi_1$ and the prescribed
character is $\psi_2$, there is $t\in T_{\rm ad}(F)$ with
$\psi_2(n)=\psi_1(t^{-1}nt)$. Conjugation by $t$ transports cusp forms
$f(h)$ to cusp forms $f(t^{-1}ht)$, and the corresponding Whittaker
integrals are equal by change of variables (with quotient measures of
total mass one). The resulting cuspidal representation $\pi^t$ is
therefore generic for $\psi_2$. At almost all finite places $v$, $t$ is
integral in the adjoint group scheme associated with a hyperspecial
subgroup compatible with $B_H,T_H$. Its conjugation action normalizes
that subgroup and fixes the representatives in $T_H(F_v)$ of its
spherical double cosets. Hence $c(\pi^t_v)=c(\pi_v)$ for almost all $v$,
so $\pi^t$ is a weak preimage of $\Pi$. This proves (4), which implies
(3).
If (3) holds, then $c(\Pi_v)=r(c(\pi_v))\in r(\cC_v)$
for almost all $v$, and $m_{\mathbf 1}(\Pi)=0$ by
Proposition~\ref{main:src}; this is (2).

Suppose now that the conditions hold, and let $S$ be an admissible set
as in (1). Since $S_0\subset S$,
\[
 L^{S_0}(s,\Pi,\wedge^3)=L^S(s,\Pi,\wedge^3)
 \prod_{v\in S\smallsetminus S_0}
 \det\bigl(1-q_v^{-s}\wedge^3c(\Pi_v)\bigr)^{-1},
\]
and the finitely many local factors on the right have no zeros. Hence
$p_3^{S_0}(\Pi)\ge p_3^S(\Pi)\ge N(\Pi)$. By
Proposition~\ref{glob:unit}, applied to $S_0$, we have
$c(\Pi_v)\in r(\cC_v)$ for every finite $v\notin S_0$ and
$m_{\mathbf 1}(\Pi)=0$. Corollary~\ref{cube:cor} then gives
$p_3^{S'}(\Pi)=N(\Pi)$ for every admissible set $S'$.
\end{proof}

\begin{remark}\label{glob:rem}
The order $p_3^S(\Pi)$ can depend on $S$ when $\Pi$ is not in the
image: enlarging $S$ removes local factors, which may have poles at
$s=1$. The proof shows that this does not happen once
$p_3^S(\Pi)\ge N(\Pi)$ for a single admissible $S$. In particular,
Proposition~\ref{glob:unit} obtains the Satake image condition already
from the square-integrability of $u_\varphi$ and the spherical unitarity
theorems, before taking the descent coefficient.
\end{remark}

\section{Cuspidal preimages and the trivial character}\label{sec:sources}

To exclude the trivial character from a cuspidal weak lift, we pass to a group with derived
group $H$. Let
$\widetilde H=\GL_3$ if $E=F\times F$, and let $\widetilde H$ be the
quasi-split unitary group $\U_3$ associated to $E/F$ if $E$ is a field, so that
$H$ is the derived group of $\widetilde H$. The $L$-group of
$\widetilde H$ is $\GL_3(\C)$, respectively
$\GL_3(\C)\rtimes\operatorname{Gal}(E/F)$ with the nontrivial element
acting by $g\mapsto J\,{}^{\mathsf t}g^{-1}J^{-1}$, and the projection
$\GL_3(\C)\to\PGL_3(\C)$ extends to a homomorphism
${}^L\widetilde H\to\LH$. We keep the hyperspecial subgroups $K_{H,v}$
of Section~\ref{sec:global}, and we fix a Borel subgroup
$\widetilde B=\widetilde TN_H$ of $\widetilde H$ with
$\widetilde B\cap H=B_H$, and hyperspecial subgroups
$\widetilde K_v\supset K_{H,v}$ of $\widetilde H(F_v)$ for almost all
$v$.

\subsection{Restriction to the derived group}
\begin{lemma}\label{src:res}
Let $v$ be a finite place unramified in $E$ with
$\widetilde H(F_v)=\widetilde B(F_v)\widetilde K_v$ and
$H(F_v)=B_H(F_v)K_{H,v}$. Let $\widetilde\pi_v$ be an irreducible
unramified representation of $\widetilde H(F_v)$, and let $\pi_v$ be an
irreducible subquotient of the restriction of $\widetilde\pi_v$ to
$H(F_v)$ with a nonzero vector fixed by $K_{H,v}$. Then $c(\pi_v)$ is
the image of $c(\widetilde\pi_v)$ in $\cC_v$.
\end{lemma}

\begin{proof}
The representation $\widetilde\pi_v$ is a subquotient of the principal
series induced from an unramified character $\widetilde\chi$ of
$\widetilde T(F_v)$. Since
$\widetilde H(F_v)=\widetilde B(F_v)H(F_v)$ and the two Borel
subgroups have the same unipotent radical, restriction of functions is
an isomorphism of this principal series, as a representation of
$H(F_v)$, onto the principal series of $H(F_v)$ induced from the
restriction $\chi$ of $\widetilde\chi$ to $T_H(F_v)$. Thus $\pi_v$ is
the subquotient of the latter with a $K_{H,v}$-fixed vector, and its
Satake class is that of $\chi$, the image of the class of
$\widetilde\chi$.
\end{proof}

\begin{lemma}\label{src:ext}
Let $E$ be a field and $\pi$ a globally generic cuspidal automorphic
representation of $H(\A)$. Then there is a globally generic cuspidal
automorphic representation $\widetilde\pi$ of $\widetilde H(\A)$ such
that $c(\pi_v)$ is the image of $c(\widetilde\pi_v)$ for almost all
$v$.
\end{lemma}

\begin{proof}
Let $\mathsf T$ be the unitary group in one variable, so that
$\det:\widetilde H\to \mathsf T$ has kernel $H$, and let
$\mathsf s(t)=\operatorname{diag}(1,t,1)$ in a Witt basis; then
$\widetilde H=H\rtimes\mathsf s(\mathsf T)$, and $\mathsf s(\mathsf T)$ commutes with
$T_H$. The group $\mathsf T(F)$ is discrete in $\mathsf T(\A)$. Choose a relatively
compact open neighbourhood $\Omega=\prod_v\Omega_v$ of $1$ in $\mathsf T(\A)$ with
$\tau \Omega\cap \Omega=\emptyset$ for $\tau\in \mathsf T(F)$, $\tau\ne1$, and with
$\Omega_v$ the maximal compact subgroup $\mathsf T(\mathfrak o_v)$ for almost all
$v$; and choose $\phi=\otimes_v\phi_v\in C_c^\infty(\Omega)$ with
$\phi(1)=1$ and $\phi_v$ the characteristic function of $\Omega_v$ for
almost all $v$.

The maximal unipotent subgroups of $H$ defined over $F$ are conjugate
under $H(F)$, and the elements of $\pi$ are left invariant under
$H(F)$. Hence there are a generic character $\psi_H$ of $[N_H]$ and a
smooth vector $f$ of $\pi$ with
$\int_{[N_H]}f(n)\psi_H(n)^{-1}dn\ne0$. If $\gamma,\gamma'\in
\widetilde H(F)$, $h,h'\in H(\A)$ and $t,t'\in \Omega$ satisfy
$\gamma h\mathsf s(t)=\gamma'h'\mathsf s(t')$, then taking determinants
we find $t=t'$ and $\gamma'^{-1}\gamma\in H(F)$. Hence
\[
 \widetilde f(\gamma h\,\mathsf s(t))=f(h)\phi(t)\qquad
 (\gamma\in\widetilde H(F),\ h\in H(\A),\ t\in \Omega),
\]
extended by zero, is a well defined function on
$\widetilde H(F)\backslash\widetilde H(\A)$. It is smooth, right
invariant under an open subgroup of $\widetilde H(\A_f)$, and
square-integrable together with its derivatives, since the same holds
for $f$ and $\Omega$ is relatively compact. The unipotent radicals of the
parabolic subgroups of $\widetilde H$ lie in $H$, so that
$\widetilde f$ is cuspidal, and its Whittaker integral is that of $f$.
Apply the spectral projection argument of
Proposition~\ref{glob:spec}(2) to the closed invariant subspace of
$L^2_{\rm cusp}(\widetilde H(F)\backslash\widetilde H(\A))$ generated by
$\widetilde f$. Some irreducible summand $\widetilde\pi$ admits a
smooth vector $\widetilde f_1$ with nonzero Whittaker integral,
obtained by projecting an archimedean convolution of $\widetilde f$.

For almost all $v$ the function $f$ is right invariant under $K_{H,v}$
and the Hecke algebra $\mathcal H_v$ acts on it by the character
$\chi_{c(\pi_v)}$; moreover $\mathsf s(\Omega_v)\subset\widetilde K_v$
normalizes $K_{H,v}$. For such $v$ the function $\widetilde f$ is right
invariant under $\widetilde K_v=K_{H,v}\mathsf s(\mathsf T(\mathfrak o_v))$,
and for $T\in\mathcal H_v$,
\[
 \int_{H(F_v)}T(x)\widetilde f(\gamma h\mathsf s(t)x)\,dx
 =\phi(t)\int_{H(F_v)}T\bigl(\mathsf s(t_v)^{-1}x\,\mathsf s(t_v)\bigr)
   f(hx)\,dx .
\]
Conjugation by $\mathsf s(t_v)$ preserves $K_{H,v}$ and fixes the
elements of $T_H(F_v)$, which represent all double cosets of
$K_{H,v}$ (Section~\ref{sec:global}); hence it fixes $T$. Thus
$\mathcal H_v$, acting through
$H(F_v)\subset\widetilde H(F_v)$, acts on $\widetilde f$ and on
$\widetilde f_1$ by $\chi_{c(\pi_v)}$. The vector $\widetilde f_1$ is
fixed by $\widetilde K_v$, so that $\widetilde\pi_v$ is unramified, and
the representation of $H(F_v)$ generated by $\widetilde f_1$ has a
subquotient with a $K_{H,v}$-fixed vector and Hecke character
$\chi_{c(\pi_v)}$. By Lemma~\ref{src:res} this character is attached to
the image of $c(\widetilde\pi_v)$.
\end{proof}

\subsection{Exclusion of the trivial character}
\begin{proposition}\label{main:src}
Let $\pi$ be a cuspidal automorphic representation of $H(\A)$ and let
$\Pi$ be a unitary isobaric automorphic representation of $\GL_8(\A)$
such that $r(c(\pi_v))=c(\Pi_v)$ for almost all $v$. Then
$m_{\mathbf 1}(\Pi)=0$.
\end{proposition}

\begin{proof}
(a) Let $E=F\times F$. By \cite[Theorem 5.2.2]{LS}, applied to the
inclusion of $\SL_3$ in $\GL_3$, there is a unitary cuspidal
automorphic representation $\widetilde\pi$ of $\GL_3(\A)$ whose
restriction to $\SL_3(\A)$ contains $\pi$; in particular $\pi_v$ is a
constituent of the restriction of $\widetilde\pi_v$ for every $v$. By
Lemma~\ref{src:res}, $c(\pi_v)$ is the image of
$\widetilde c=c(\widetilde\pi_v)$ for almost all $v$, and the
eigenvalues of $\widetilde c\otimes\widetilde c^{-1}$ are those of
$r(c(\pi_v))=c(\Pi_v)$ together with $1$. Hence, for a sufficiently
large admissible set $S$,
\begin{equation}\label{src:pair}
 L^S(s,\widetilde\pi\times\widetilde\pi^\vee)=\zeta_F^S(s)\,L^S(s,\Pi).
\end{equation}
The left side and $\zeta_F^S$ have simple poles at $s=1$, and
$-\ord_{s=1}L^S(s,\Pi)=m_{\mathbf 1}(\Pi)$, by Lemma~\ref{cube:rs}.
Therefore $m_{\mathbf 1}(\Pi)=0$.

(b) Let $E$ be a field. By \cite[Theorem 5.2.2]{LS} there is a
cuspidal automorphic representation $\widetilde\pi$ of
$\widetilde H(\A)$ whose restriction to $H(\A)$ contains $\pi$.
Lemma~\ref{src:res} identifies $c(\pi_v)$ with the image of
$c(\widetilde\pi_v)$ for almost all $v$.

By \cite[Theorems 13.3.2--13.3.5]{Rog}, the discrete packets of
$\widetilde H$ are stable packets, endoscopic packets, and the
$A$-packets attached to one-dimensional automorphic
representations $\xi$ of $\U(2)\times\U(1)$. Suppose that
$\widetilde\pi$ belongs to the $A$-packet attached to $\xi$. Choose an inert
finite place $v$ outside the finitely many places of ramification
and exceptions to the matching of Satake classes. The spherical
member of the local $A$-packet is $\pi^n(\xi_v)$, since the other
member is supercuspidal \cite[\S12.2 and \S13.1]{Rog}. In normalized
induction, its inducing character restricted to
$\operatorname{diag}(a,1,\bar a^{-1})$ has the form
\[
 \chi_1(a)=\nu(a)|a|_{E_v}^{\pm 1/2},
 \qquad \nu|_{F_v^\times}=\eta_v
\]
(\cite[\S12.2, pp.~173--174]{Rog}). Since $q_{E_v}=q_v^2$ and
$\varpi_v$ is also a uniformizer of $E_v$, we have
$|\chi_1(\varpi_v)|=q_v^{\pm1}$. By Lemma~\ref{src:res} and the
inert parameter computation in \eqref{outer}, the adjoint class
$r(c(\pi_v))=c(\Pi_v)$ has an eigenvalue of absolute value $q_v$:
two of its eigenvalues are $-x^2,-x^{-2}$ with
$x^2=\chi_1(\varpi_v)$ up to inversion. This contradicts
\eqref{res:kappa}.

Consequently $\widetilde\pi$ belongs either to a stable cuspidal
packet or to an endoscopic cuspidal packet. In the stable case its
base change to $\GL_3(\A_E)$ is cuspidal
\cite[Theorem 13.3.3(b)]{Rog}; this is the stable tempered case of
\cite[pp.~176 and 181]{GJR}. The endoscopic packets in question are
cuspidal by \cite[Theorem 13.3.2]{Rog}. By \cite[Theorem 2 and the
paragraph following it, pp.~233--234]{GJR}, each of these two types
of packet contains a globally generic cuspidal representation
$\widetilde\pi'$. Its unramified Satake classes agree with those
of $\widetilde\pi$ at almost all places. Pulling $r$ back under
the natural projection from the $L$-group of $\widetilde H$ to
that of $H$ gives the adjoint representation
on $\mathfrak{sl}_3(\C)$ denoted $\operatorname{Ad}$ in
\cite[\S6.2]{HZ}. Thus for $S$ sufficiently large,
\[
 L^S(s,\widetilde\pi',\operatorname{Ad})=L^S(s,\Pi).
\]
The left side is holomorphic and nonzero at $s=1$ by
\cite[Theorem 6.8]{HZ}, and Lemma~\ref{cube:rs} implies
$m_{\mathbf 1}(\Pi)=0$.
\end{proof}

\begin{remark}\label{src:rem}
The map $r$ need not be injective on semisimple conjugacy classes.
In the split case the classes of $[\operatorname{diag}(t_1,t_2,t_3)]$
and its inverse have conjugate images under $r$, but need not be
conjugate in $\PGL_3(\C)$. Thus one adjoint class can have more
than one unramified parameter above it.
\end{remark}

\section{Further consequences of the main theorem}\label{sec:sign}

\subsection{The symmetric square \texorpdfstring{$L$}{L}-function}

For cuspidal $\Pi$, we relate the self-duality assumption in
Corollary~\ref{ex:cusp} to the pole of the symmetric square $L$-function. For
$\omega_\Pi=\eta$ the partial symmetric and exterior square
$L$-functions are meromorphic and neither has a zero at $s=1$.
We first consider the case in which $E$ is a field.

\begin{lemma}\label{res:orthogonal}
For a unitary cuspidal \(\Pi\) with \(\omega_\Pi=\eta\ne1\),
self-duality is equivalent to a pole of
\(L^S(s,\Pi,\operatorname{Sym}^2)\) at \(1\). This pole is simple.
\end{lemma}
\begin{proof}
For the two Siegel parabolics with Levi \(\GL_8\) in split
\(\mathrm{SO}_{16}\) and \(\mathrm{SO}_{17}\), the actions of the
dual Levi on the dual radicals are respectively the alternating
and symmetric squares, as is seen from the skew and symmetric
upper-right blocks. Each is irreducible.
By Shahidi \cite[Theorems 9.4 and 9.5(a)]{ShK}, both partial
products are meromorphic and have no zero at one. Here the cusp
form is globally generic, the Whittaker character on the chain
extends to the ambient maximal unipotent and we first omit its
ramification. Replacing \(\Pi\) by \(\Pi^\vee\) if required
accommodates either choice of dual Levi coordinates. Restoring
or removing good places preserves the orders by the bound
\(2\kappa<1\) in \eqref{res:kappa}.
An exterior-square pole at one would force trivial central
character \cite[p.~195, after Theorem 7.1]{CKPSS}.
Thus the alternating square is regular and nonzero there. In
\[
 L^S(s,\Pi\times\Pi)
   = L^S(s,\Pi,\wedge^2)\, L^S(s,\Pi,\operatorname{Sym}^2)
\]
the left side has a pole at one exactly for self-dual \(\Pi\),
and then a simple pole \cite[Proposition 3.6]{JS},
\cite[\S1.5]{Cog}. This proves the lemma.
\end{proof}

\begin{corollary}\label{sign:split}
In condition {\rm(1)} of Corollary~\ref{ex:cusp} one may replace
self-duality by a pole of $L^S(s,\Pi,\operatorname{Sym}^2)$ at
one. In the split case this assertion assumes the triality transfer
of \cite[Theorem~3.8 and Proposition~3.9]{GST} and the discrete
classification for split $\mathrm{SO}_8$ as stated in
\cite[Theorem~2.6.1]{GT}.
\end{corollary}

\begin{proof}
The field case follows from Lemma~\ref{res:orthogonal}.
For trivial central character a symmetric-square pole still
implies self-duality by the product formula in that proof,
since the alternating square has no zero at one. Conversely,
assume {\rm(1)} of Corollary~\ref{ex:cusp} with $E=F\times F$, and choose a globally generic
constituent $\tau$ of the descent in Theorem~\ref{main:des}. Apply \cite[Definition~3.1,
Theorem~3.8]{GST} to the discrete representation $\tau$ of
$\SL_3$. Under the elliptic endoscopic embedding
$\PGL_3(\C)\to\mathrm{Spin}_8(\C)$, the vector representation
restricts to $\Ad$ \cite[\S3.3]{GST}. The theorem furnishes an automorphic representation $X$ of a form
$G_z$ of $\mathrm{PGSO}_8$ in their family. Under the vector
representation of the dual group the resulting parameters agree
with those of $\Pi$ at almost all places. The transfer from
$\tau$ to $X$ also matches infinitesimal characters at infinity.

The forms in question are split at finite places, and a nonsplit
one must be compact at some real place
\cite[Lemma~2.15 and \S3.1]{GST}. We use the infinitesimal character argument of
\cite[proof of Lemma~18.5]{Takv1} directly on $\tau$.
The matching of infinitesimal characters is part of
\cite[Definition~3.1]{GST}.
Write
$(\lambda_1,\lambda_2,\lambda_3)$, of sum zero, for the infinitesimal
character of $\tau$ there. At a compact place the infinitesimal
character of $X$ is real and regular. In orthogonal coordinates
it is, up to Weyl and diagram actions,
\[
       (\lambda_1-\lambda_2,\ \lambda_2-\lambda_3,\
                     \lambda_1-\lambda_3,\ 0).
\]
Indeed these are the four opposite pairs of weights of $\Ad$.
The differences being real, all $\lambda_i$ are real. Unitarity
of $\tau$ identifies their multiset with that of
$-\overline{\lambda_i}$ by Hermitian duality. After reordering
they are $(a,0,-a)$. Two of the displayed coordinates then
coincide, contradicting regularity in type $D_4$. It follows that all the local octonion algebras
are split. The norm form is then hyperbolic by Hasse--Minkowski,
so $G_z$ is split over $F$.

If $X$ had proper cuspidal support, \cite[Proposition~3.9,
(3.11)]{GST} would give the good parameters of $\Pi$ as a union
of parameters of smaller cuspidal degrees, allowing twists. This
is impossible by \cite[Theorem~4.4]{JS}. Hence $X$ is cuspidal.
As in the discrete case of the proof of \cite[Proposition~3.9]{GST},
pull back through $\mathrm{GSO}_8$ and restrict to $\mathrm{SO}_8$.
The first kernel is a split scalar torus. The restriction after a
suitable translate is nonzero and square-integrable, with the
same unipotent radicals for cuspidality. A discrete constituent
has standard parameters given almost everywhere by projection
$\mathrm{Spin}_8(\C)\to\mathrm{SO}_8(\C)$.

By the discrete classification for split $\mathrm{SO}_8$
\cite{Art}, \cite[Definition~2.5.2, Theorem~2.6.1 with trivial
similitude character]{GT}, the standard parameters of this
constituent come from a sum of blocks $D_j[d_j]$. Each contributes
the parameters of the self-dual cuspidal $D_j$ twisted by the
powers $(d_j-1)/2,(d_j-3)/2,\ldots,-(d_j-1)/2$ of the absolute
determinant. The same cuspidal support argument leaves one block,
$d_1=1$ and $D_1=\Pi$. The parity rule for an even orthogonal
group is $\operatorname{sign}(D_j)=(-1)^{d_j-1}$. Thus $\Pi$ is
of orthogonal type, so $L^S(s,\Pi,\operatorname{Sym}^2)$ has a pole at one.
The pole is simple by the product formula, and its order is unchanged
by the admissible choice of $S$.
\end{proof}

\subsection{The signed adjoint lifting}

\begin{corollary}\label{signed}
For unitary cuspidal $\Pi^\prime$ on $\GL_8(\A)$, the three conditions of
Corollary~\ref{ex:cusp} are also equivalent for
the signed extension $r'$, with $\Pi'$ in place of $\Pi$, the pole of
$L^S(s,\Pi',\wedge^3\otimes\eta)$ in {\rm(1)}, and $r'$ in place
of $r$ in {\rm(2)} and \eqref{match}. The central character
condition is $\omega_{\Pi'}=\eta$. When these conditions hold, the
descent from the Eisenstein residue for $\Pi'\otimes\eta$ is nonzero
and cuspidal. Every irreducible summand $\tau$ of its Hilbert closure
satisfies $r'(c(\tau_v))=c(\Pi'_v)$ at almost all finite places,
and at least one summand is globally generic.
\end{corollary}
\begin{proof}
Since $\eta^8=1$, twisting does not change the central character.
Apply Theorem~\ref{main} to $\Pi'\otimes\eta$ (twisting through the
determinant). Its descent is nonzero and cuspidal with a globally
generic summand. Since $r'=r\otimes\eta$, twisting back gives
$r'(c(\tau_v))=c(\Pi'_v)$ almost everywhere for every irreducible
summand $\tau$ of its Hilbert closure.
The pole in Proposition~\ref{analytic:nec} is now that of
$L^S(s,\Pi',\wedge^3\otimes\eta)$ since each exterior cube
weight acquires the factor $\eta^3=\eta$. The representation identity
for $r'$ has right side $\eta\otimes(r'\oplus\bigwedge^3 r')$.
\end{proof}

\section{Examples}\label{sec:examples}

In the examples all representations are unramified outside the set $S$,
and the orders of the poles are computed from Lemma~\ref{cube:rs}: for
unitary cuspidal $\sigma,\sigma'$ the function
$L^S(s,\sigma\times\sigma'^\vee)$ has a simple pole at $s=1$ if
$\sigma\simeq\sigma'$ and is holomorphic and nonzero there otherwise.
For unitary isobaric representations $X,Y$ of general linear groups we
write $[X,Y]=\sum_\sigma m_\sigma(X)m_\sigma(Y)$, the sum over the
unitary cuspidal representations $\sigma$, where $m_\sigma$ is the
multiplicity; thus $[X,Y]=-\ord_{s=1}L^S(s,X\times Y^\vee)$ and
$N(\Pi)=[\Pi,\Pi]$.

\subsection{Cuspidal representations}
\begin{corollary}\label{ex:cusp}
Let $\Pi$ be a unitary cuspidal automorphic representation of
$\GL_8(\A)$. The following conditions are equivalent.
\begin{enumerate}
\item $\Pi^\vee\simeq\Pi$, $\omega_\Pi=\eta$, and
$L^S(s,\Pi,\wedge^3)$ has a pole at $s=1$ for some admissible $S$.
\item $c(\Pi_v)\in r(\cC_v)$ for almost all $v$.
\item $\Pi$ has a cuspidal weak preimage on $H$.
\end{enumerate}
The pole in {\rm(1)} is then simple for every admissible $S$,
and $L^S(2,\Pi,\wedge^3)$ is finite and nonzero.
When (3) holds, a globally generic cuspidal weak preimage exists.
\end{corollary}

\begin{proof}
Here $N(\Pi)=1$ and $m_{\mathbf 1}(\Pi)=0$. The assertion follows from
Theorem~\ref{main} and Lemma~\ref{res:shift}(2).
\end{proof}

For $H=\SL_3$ the implication from (2) to (3) is the weak-preimage
statement of \cite[Conjecture 5.11]{Tak}, treated by Jaswal
\cite[Theorem~1.2]{Jas}.

\subsection{Summands of degree one in the split case}
Let $E=F\times F$. By \cite[Theorem 8.2]{Gan} the adjoint lift of a
cuspidal representation of $\GL_3(\A)$ induced from a cyclic cubic
extension is the sum of two characters and two representations of
$\GL_3(\A)$ dual to each other, or the sum of eight cubic characters.
The next two statements describe the representations of these shapes
that satisfy the conditions of Theorem~\ref{main}.

\begin{example}\label{ex:cubic}
Let $\chi$ be a character of $F^\times\backslash\A^\times$ of order
three, and let $C$ be a unitary cuspidal automorphic representation of
$\GL_3(\A)$ with trivial central character and $C\otimes\chi\simeq C$.
Put
\[
 \Pi=\chi\boxplus\chi^{-1}\boxplus C\boxplus C^\vee .
\]
Then $\Pi^\vee\simeq\Pi$ and $\omega_\Pi=\mathbf 1$. If
$C\not\simeq C^\vee$ the four summands are distinct and $N(\Pi)=4$; if
$C\simeq C^\vee$, then $\Pi=\chi\boxplus\chi^{-1}\boxplus 2C$ and
$N(\Pi)=6$. Let $c$ be the Satake class of $C_v$ and
$x=\chi_v(\varpi_v)$. Since $\det c=1$ we have $\wedge^2c=c^{-1}$, and
the exterior cube of
$x\oplus x^{-1}\oplus c\oplus c^{-1}$ is
\[
 2\cdot1\ \oplus\ (c\otimes c)\ \oplus\ (c^{-1}\otimes c^{-1})\ \oplus\
 (x\oplus x^{-1})\otimes(c\oplus c^{-1}\oplus c\otimes c^{-1})\
 \oplus\ c\oplus c^{-1}.
\]
Hence
\[
 p_3^S(\Pi)=2+2[C,C^\vee]+[C\otimes\chi,C]+[C\otimes\chi^{-1},C]
          =4+2[C,C^\vee]=N(\Pi)
\]
in both cases, and $\Pi$ has a globally generic cuspidal weak preimage
on $\SL_3$ by Theorem~\ref{main}. When $C\simeq C^\vee$ the summand $C$
is repeated; this is a case in which the Eisenstein series of
Section~\ref{sec:residues} vanishes along the hyperplane of the two
equal blocks and the division by $\Delta_0$ is needed.
\end{example}

\begin{proposition}\label{ex:chars}
Let $X$ be a set of eight nontrivial unitary characters of
$F^\times\backslash\A^\times$, and let $\Pi$ be the isobaric sum of the
elements of $X$. Suppose that $\Pi^\vee\simeq\Pi$ and
$\omega_\Pi=\eta$. Then $p_3^S(\Pi)\le8=N(\Pi)$, and equality holds if
and only if $X\cup\{\mathbf 1\}$ is a group isomorphic to
$(\Z/3\Z)^2$. In that case $\eta=\mathbf 1$.
\end{proposition}

\begin{proof}
The function $L^S(s,\Pi,\wedge^3)$ is the product of the Hecke
$L$-functions $L^S(s,xyz)$ over the subsets $\{x,y,z\}$ of $X$ with
three elements, so that $p_3^S(\Pi)$ is the number of such subsets with
$xyz=\mathbf 1$; we call them triples. For $x\in X$ the triples
containing $x$ define a pairing $y\leftrightarrow(xy)^{-1}$ without
fixed points on a subset of $X\smallsetminus\{x\}$. This set has seven
elements, so that $x$ lies in at most three triples, and
$3p_3^S(\Pi)\le24$.

Suppose that $p_3^S(\Pi)=8$. Then every $x\in X$ lies in exactly three
triples, and exactly one element $y(x)\ne x$ of $X$ lies in no triple
with $x$. The product of the elements of $X$ is
$x\cdot x^{-3}\cdot y(x)$, whence $y(x)=\eta x^2$. Since
$\Pi^\vee\simeq\Pi$ we have $x^{-1}\in X$, and $x^{-1}$ lies in no
triple with $x$, the third element being $\mathbf 1$. If
$x^{-1}=x$, then $y(x)=\eta$ belongs to $X$ and
$y(\eta)=\eta^3=\eta$, which is impossible. Hence $x^{-1}=y(x)$ and
$x^3=\eta$ for every $x\in X$. Cubing the relation $xyz=\mathbf 1$ of a
triple gives $\eta^3=\mathbf 1$, so that $\eta=\mathbf 1$ and
$x^3=\mathbf 1$ for all $x$. If $x,y\in X$ and $y\ne x^{\pm1}$, then
$y$ lies in a triple with $x$, and $xy=((xy)^{-1})^{-1}\in X$; moreover
$x^2=x^{-1}\in X$. Thus $X\cup\{\mathbf 1\}$ is a group of order nine
and exponent three.

Conversely, let $X\cup\{\mathbf 1\}$ be such a group. For $x\in X$ and
each of the six elements $y\in X$ different from $x^{\pm1}$, the
element $z=(xy)^{-1}$ lies in $X$ and is different from $x$ and $y$.
Hence $x$ lies in three triples, and there are eight triples.
\end{proof}

\subsection{Three characters of a quadratic extension}
Let $E$ be a field with nontrivial automorphism $c$. For a unitary
character $\xi$ of $E^\times\backslash\A_E^\times$ let $\AI(\xi)$ be
the automorphic representation of $\GL_2(\A)$ induced from $\xi$
\cite[Chapter~3, Theorem 6.2]{AC}: it is cuspidal if $\xi^c\ne\xi$, and
it is $\nu\boxplus\nu\eta$ if $\xi=\nu\circ N_{E/F}$. Its Satake class
at a place $v$ where $\xi$ and $E$ are unramified is
$\{\xi_w(\varpi_v),\xi_{\bar w}(\varpi_v)\}$ if $v$ splits into
$w,\bar w$, and $\{y,-y\}$ with $y^2=\xi_v(\varpi_v)$ if $v$ is inert.
Thus $\AI(\xi)\otimes\eta\simeq\AI(\xi)$,
$\AI(\xi)^\vee\simeq\AI(\xi^{-1})$, $\AI(\xi^c)\simeq\AI(\xi)$, the
central character of $\AI(\xi)$ is $\eta\cdot\xi|_{\A^\times}$, and
for unitary characters $\xi,\xi'$
\begin{equation}\label{ex:ind}
 L^S(s,\AI(\xi)\times\AI(\xi'))
  =L^S(s,\AI(\xi\xi'))\,L^S(s,\AI(\xi\xi'^c)),\qquad
 L^S(s,\AI(\xi))=L^{S_E}(s,\xi),
\end{equation}
where $S_E$ is the set of places of $E$ above $S$.

\begin{proposition}\label{ex:unitary}
Let $\xi_1,\xi_2,\xi_3$ be nontrivial unitary characters of
$E^\times\backslash\A_E^\times$ that are trivial on $\A^\times$, and
put
\[
 \Pi=\eta\boxplus\eta\boxplus\AI(\xi_1)\boxplus\AI(\xi_2)\boxplus
 \AI(\xi_3).
\]
Let $\beta$ be the number of indices $i$ with $\xi_i^2=\mathbf 1$ and
$\rho$ the number of pairs of signs $(\epsilon,\epsilon')$ with
$\xi_1\xi_2^{\epsilon}\xi_3^{\epsilon'}=\mathbf 1$. Then
$\Pi^\vee\simeq\Pi$, $\omega_\Pi=\eta$, $m_{\mathbf 1}(\Pi)=0$, and for
every admissible $S$
\[
 N(\Pi)-p_3^S(\Pi)=1+\beta-\rho .
\]
Moreover $\rho=1+\beta$ if $\rho\ne0$. Consequently $\Pi$ has a
cuspidal weak preimage on $\SU_3$ if and only if
$\xi_1\xi_2^{\epsilon}\xi_3^{\epsilon'}=\mathbf 1$ for some choice
of signs. When it exists, a globally generic cuspidal weak preimage
also exists.
\end{proposition}

\begin{proof}
Put $C_i=\AI(\xi_i)$. Since $\xi_i$ is trivial on the norms,
$\xi_i^c=\xi_i^{-1}$. Thus $C_i^\vee\simeq C_i$,
$\omega_{C_i}=\eta$, and $C_i$ is cuspidal unless $\xi_i^2=\mathbf 1$,
in which case $\xi_i=\nu_i\circ N_{E/F}$ and
$C_i=\nu_i\boxplus\nu_i\eta$ with a quadratic character
$\nu_i\notin\{\mathbf 1,\eta\}$, because $\xi_i\ne\mathbf 1$. Hence
$\Pi^\vee\simeq\Pi$, $\omega_\Pi=\eta^5=\eta$, neither $\mathbf 1$ nor
$\eta$ is a summand of any $C_i$, and
\[
 N(\Pi)=4+\sum_{i,j}[C_i,C_j]=7+\beta+2\sum_{i<j}[C_i,C_j].
\]
Let $c_i$ be the Satake class of $C_{i,v}$ and $e=\eta_v(\varpi_v)$, so
that $\wedge^2c_i=e$ and $e\,c_i=c_i$. The exterior cube of
$e\oplus e\oplus c_1\oplus c_2\oplus c_3$ is the sum of the following
terms: $\wedge^2(e\oplus e)\otimes c_i=c_i$; the six terms
$e\otimes\wedge^2c_i=1$; the terms $e\otimes c_i\otimes c_j=
c_i\otimes c_j$, $i<j$, each twice; the terms
$\wedge^2c_i\otimes c_j=c_j$, $i\ne j$; and
$c_1\otimes c_2\otimes c_3$. Applying \eqref{ex:ind} twice we find
\[
 L^S(s,C_1\times C_2\times C_3)
 =\prod_{\epsilon,\epsilon'=\pm1}
 L^{S_E}(s,\xi_1\xi_2^{\epsilon}\xi_3^{\epsilon'}),
\]
and each factor has a simple pole at $s=1$ if the character is trivial
and is holomorphic and nonzero there otherwise. The functions
$L^S(s,C_i)$ are holomorphic and nonzero at $s=1$. Therefore
\[
 p_3^S(\Pi)=6+2\sum_{i<j}[C_i,C_j]+\rho .
\]
If $\xi_1\xi_2^{\epsilon}\xi_3^{\epsilon'}=\mathbf 1$, we may replace
$\xi_2$ and $\xi_3$ by their inverses, which changes neither $C_i$ nor
$\beta$ nor $\rho$, and assume that $\xi_1\xi_2\xi_3=\mathbf 1$. The
three other relations are then equivalent to $\xi_3^2=\mathbf 1$,
$\xi_2^2=\mathbf 1$ and $\xi_1^2=\mathbf 1$ respectively, so that
$\rho=1+\beta$. The last assertion follows from Theorem~\ref{main}.
\end{proof}

In Proposition~\ref{ex:unitary} the character $\eta$ is repeated, and
the $C_i$ may coincide: if $\xi_1=\xi_2=\xi_3=\xi$ has order three,
then $\Pi=2\eta\boxplus3\AI(\xi)$ with $\AI(\xi)$ cuspidal, and
$p_3^S(\Pi)=N(\Pi)=13$.

\begin{remark}\label{ex:endo}
Let $E$ be a field and let $\Pi$ satisfy the conditions of
Theorem~\ref{main}. Let $\pi$ be a globally generic cuspidal weak
preimage and $\widetilde\pi$ the representation of
$\U_3(\A)$ attached to it in Lemma~\ref{src:ext}. Then
$L^S(s,\Pi\otimes\eta)$ is the $L$-function
$L^S(s,\widetilde\pi,\operatorname{Ad}')$ of \cite[\S6.2]{HZ}, and by
\cite[Theorem 6.8]{HZ} the multiplicity $m_\eta(\Pi)$ is $0$, $1$ or
$2$ according as the stable base change of $\widetilde\pi$ to
$\GL_3(\A_E)$ is cuspidal, the sum of a character and a cuspidal
representation of $\GL_2(\A_E)$, or the sum of three characters. The
representations of Proposition~\ref{ex:unitary} have $m_\eta(\Pi)=2$.
\end{remark}

\subsection{Two examples outside the image}
\begin{example}\label{ex:triquad}
Let $E=F\times F$, let $K/F$ be a Galois extension with group
$A\simeq(\Z/2\Z)^3$, and let $\Pi$ be the isobaric sum of the eight
characters of $A$, regarded as characters of
$F^\times\backslash\A^\times$. Then $\Pi^\vee\simeq\Pi$,
$\omega_\Pi=\mathbf 1$, $N(\Pi)=8$ and $m_{\mathbf 1}(\Pi)=1$. At a
finite place $v$ unramified in $K$ with Frobenius element $g\in A$ the
class $c(\Pi_v)$ has the eigenvalues $\chi(g)$: all equal to $1$ if
$g=1$, and four equal to $1$ and four to $-1$ otherwise. By
\eqref{cube:split} these are the eigenvalues of $r(1)$ and of
$r([\operatorname{diag}(-1,1,1)])$. Thus $c(\Pi_v)\in r(\PGL_3(\C))$ for
all such $v$, and $p_3^S(\Pi)=N(\Pi)-m_{\mathbf 1}(\Pi)=7$ by
Proposition~\ref{analytic:nec}; the seven triples of characters with
trivial product are the lines of the projective plane over the field
with two elements formed by the nontrivial characters. By
Proposition~\ref{main:src}, $\Pi$ has no cuspidal weak preimage on $\SL_3$.
\end{example}

\begin{example}\label{ex:coset}
Let $E=F\times F$, let $K/F$ be a Galois extension with group
$A\simeq(\Z/2\Z)^4$, let $B$ be a subgroup of index two of the group of
characters of $A$, and let $\Pi$ be the isobaric sum of the eight
characters of $A$ outside $B$. They are quadratic and nontrivial, and
their product is trivial. Thus $\Pi^\vee\simeq\Pi$,
$\omega_\Pi=\mathbf 1$, $m_{\mathbf 1}(\Pi)=0$ and $N(\Pi)=8$. The
product of three characters outside $B$ lies outside $B$, so that
$L^S(s,\Pi,\wedge^3)$ is a product of $L$-functions of nontrivial
characters and $p_3^S(\Pi)=0$. Accordingly $\Pi$ is not in the image:
if $g\in A$ is the nontrivial element in the common kernel of the
characters in $B$ and $v$ is a place with Frobenius element $g$, then
$c(\Pi_v)=-1$, which is not of the form \eqref{cube:split}.
\end{example}

\begin{remark}\label{ex:gan}
For a unitary cuspidal automorphic representation of $\GL_3(\A)$ whose
adjoint lift is constructed as in \cite{Gan}, the possible degrees of
the summands of the lift are determined in \cite[Theorem 1.3]{Gan}:
$8$, $4+4$, $3+5$, $2+6$, $2+3+3$, $2+2+2+2$, $1+1+3+3$, and eight
characters. Theorem~\ref{main} applies to all unitary isobaric
inputs, with arbitrary degrees of the cuspidal summands.
\end{remark}

\part{Local descent}

\section{Induced representations at an inert place}\label{mod:sec}

Let $k$ be a nonarchimedean local field of characteristic zero
and odd residue characteristic, with uniformizer $\varpi$ and
residue cardinality $q$. We identify an algebraic group with its
group of $k$-points when there is no ambiguity. All inductions $i$
from parabolic subgroups are normalized. Suppose that the quadratic
algebra at this place is the unramified quadratic field. Write
$\eta$ for its character, $\xi$ for an unramified character of
$k^\times$, and $x=\xi(\varpi)$. We allow arbitrary $x\in\mathbb C^\times$.
Let $S_\eta(x)$ be the irreducible spherical representation of $G$
with parameter obtained by mapping
\[
 (1,-1,x,x^{-1},-x,-x^{-1},-x^2,-x^{-2})
\]
to $\widehat M$ and twisting by $|\omega_2|$ as in
Proposition~\ref{res:good}. To calculate its $E_6(a_1)$ coefficients we realize $S_\eta(x)$ as
a constituent of two inductions from characters. The passage
between them takes place inside a Levi of type $D_5+A_2$.

The maximal parabolic $Q_6$ omits node $6$. Its standard
Levi $M_6$ has derived group $\operatorname{Spin}_{10}\times
\mathrm{SL}_3$. Let $D=Q_{3,6}\subset Q_6$ omit nodes $3,6$.
On the Levi of $D$ put
\[
 \chi_\xi =
 \big((\eta|\cdot|^{-1/2})\circ\omega_3\big)
 \big((\xi|\cdot|^{1/2})\circ\omega_6\big),\qquad
 I(\xi)=i_D^G(\chi_\xi).
\]
Let $\sigma$ be the irreducible spherical constituent of
$i_{D\cap M_6}^{M_6}(\chi_1)$, and set
\[
 J(\xi)=i_{Q_6}^G\bigl(\sigma\otimes(\xi\circ\omega_6)\bigr).
\]
We shall test vanishing on $J(\xi)$ by specializing to $\xi=1$.
This specialization will take place before passing to its spherical
constituent.

\begin{proposition}\label{mod:two}
We have $\sigma\simeq\sigma\otimes(\eta\circ\omega_6)$.
The representation $J(\xi)$ is a subquotient of both $I(\xi)$
and $I(\eta\xi)$. Its unique spherical constituent is $S_\eta(x)$.
\end{proposition}

\begin{proof}
For three label vectors $(b,c,e)$ we write the values on the simple
coroots at $\varpi$ as $q^{-b_i}x^{c_i}(-1)^{e_i}$. We use $e$
modulo two. By the node $2$ formula of Proposition~\ref{res:good},
the initial labels are
\[
 b=\omega_2,\quad c=(0,-1,-1,2,-2,2,-3,4),\quad
 e=(1,1,1,0,1,0,0,0).
\]
If $d_x=|\log_q |x||<1/4$, ordering the eight
real exponents in decreasing order gives the dominant real labels
\[
 (d_x,1-4d_x,0,d_x,0,d_x,0,d_x).
\]
The bound holds at the good places of the residue, including
$d_x=0$. We keep the phases in the following calculation.

Apply the reflections from left to right in the word
\begin{equation}\label{eq:weyl-51}
 \mathtt{231542314565427654231435426543176542345687654231456}.
\end{equation}
With $C$ the Cartan matrix, the update on any
of the three rows is $v_j\mapsto v_j-v_iC_{ij}$ at letter $i$.
The resulting rows are
\[
 b'=(-2,1,1,0,1,-3,1,1),\qquad
 c'=\omega_6,\qquad e'=\omega_4 .
\]
In particular the sign on the branching node of the $D_4$ on
$2,3,4,5$ is nontrivial. A character through $\omega_1$ and $\omega_6$, as in the
split calculation of Section~\ref{sec:splitcalc}, is trivial on
that coroot.

Two further words, now in the Weyl group of $M_6$, fix $c'$ and
act as follows.
\[
 \begin{array}{c|c|c}
    & b'' & e''\\ \hline
  \mathtt{135423143}&(1,1,-3,1,1,-2,1,1)&\omega_3\\
  \mathtt{123431543}&(1,1,-3,1,1,-2,1,1)&\omega_3+\omega_6
 \end{array}
\]
The Levi of $D$ has diagram $A_1+A_3+A_2$, and the half sum of
its positive roots has labels
\[
 \rho_{M_D}=(1,1,-5/2,1,1,-5/2,1,1).
\]
Thus $b''=\rho_{M_D}-(\omega_3-\omega_6)/2$.
Here the positive half sum may be used for the trivial representation
since the two signs of this half sum are Levi-Weyl conjugate.

All rows refer to the full torus of $G$. The simple coroots form
a basis of its cocharacter lattice. The indicated fundamental
weights are integral characters of the respective Levis since
they annihilate the derived coroots. The equality of the two
Satake classes therefore holds in $\widehat M_6$. At $\xi=1$ it proves the asserted
self-twist by the spherical classification.

A spherical induction here has a one-dimensional hyperspecial
fixed space by Iwasawa decomposition. These inductions have finite
length by \cite[Theorem~2.8]{BZ} applied to the principal
series containing them as subquotients. Taking compact fixed
vectors is exact. Induction in stages and exactness of
normalized induction now prove both subquotient assertions. The
common image of the two $M_6$-parameters in $\widehat G$ is the
class of the original parameter by \eqref{eq:weyl-51}.
The torus parameter identities hold for every $x\in\mathbb C^\times$.
\end{proof}

\section{Local descent at an inert place}\label{sec:geometry}
We work over the field $k$ of Section~\ref{mod:sec} and compute
the twisted Jacquet modules of the two scalar inductions in that
section. The Bruhat filtration will also be used for the nonscalar
inducing representation in the split case.

We retain the grading $d$, character $\psi_f$ and ordinary twisted
Jacquet module of Section~\ref{loc:both}, and put $H=H_f$. In the coordinates
$X=X_8$, $Y=Y_8$, $E_2$ of Proposition~\ref{prop:rrorbits}, we
denote the spinor coordinate of $f$ by $x_0$, reserving $x$ for
the inducing parameter.

\subsection{The Bruhat filtration}
Let $Q$ be a standard parabolic defined by a dominant grading
$q_Q$, let $M_Q$ be its Levi subgroup, and let $\sigma$ be a
smooth representation of $M_Q$. Given a character $\nu$ of $M_Q$
trivial on unipotents, inflate $\nu\sigma$ to $Q$. Put $I_Q=i_Q^G(\nu\sigma)$.
Consider the filtration of $I_Q$ by supports on open unions of
$LU$-orbits in $Q\backslash G$, as in \cite[\S\S5.1, 5.3--5.4]{BZ}.
Order the strata compatibly with reverse Bruhat order.
Since the stabilizer of $\psi_f$ is a proper subgroup of $L$,
we study the twisted quotients of the individual strata (compare
the hypothesis of Theorem~5.2 in \cite[\S5.1(1)]{BZ}).
For scalar inducing data compare \cite[\S3.2]{HL}; we allow an
arbitrary smooth inducing representation $\sigma$.

For the minimal representative $w$ of a double coset put
\[
 z=w^{-1}q_Q,\qquad P_z=L\cap w^{-1}Qw,\qquad V_z=U\cap w^{-1}Qw.
\]
We use $w$ also for its pinned representative. The limit under $d$
projects $LU\cap w^{-1}Qw$ onto $P_z$, whence
\[
 LU\cap w^{-1}Qw=P_zV_z,\qquad
 \Lie V_z=\bigoplus_{r(d)>0,\ r(z)\ge0}\GG_r .
\]
On this subgroup write $\tau(g)=(\delta_Q^{1/2}\nu\sigma)(wgw^{-1})$
and let $E_0$ be its space. The stratum contributes the compact induction
$\mathcal I_w=\operatorname{c-Ind}_{P_zV_z}^{LU}\tau$, in the
unnormalized left transformation convention. Restriction onto a
relatively closed stratum is surjective by
extension over compact open sets in local trivializations. Its kernel
consists of sections compactly supported in the complement.
Twisted coinvariants are exact by \cite[Proposition~1.9(a)]{BZ},
since $U$ is a union of compact open subgroups and the corresponding
character quotients are exact by averaging.

View $\mathcal I_w$ as a module over the locally constant
functions on $P_z\backslash L$ by multiplication, using the projection
$P_zV_z ul\mapsto P_zl$. The action of these functions commutes with
$U$ and hence passes to twisted coinvariants. By the germ at a point
we mean the direct limit of the restrictions to its compact open
neighborhoods.

\newpage
\begin{lemma}\label{geo:germ}\label{lem:cell-fiber}
At $P_zl\in P_z\backslash L$ put
$\chi_l(u)=\psi_f(l^{-1}ul)=\psi_{\Ad(l)f}(u)$, and let
$p_l:E_0\to(E_0)_{V_z,\chi_l}$ be the projection. The germ of
$J_{U,\psi_f}(\mathcal I_w)$ at $P_zl$ identifies with
$(E_0)_{V_z,\chi_l}$ by
\begin{equation}\label{eq:cellintegral}
 F\longmapsto\int_{V_z\backslash U}
     p_l(F(ul))\chi_l(u)^{-1}\,d\dot u .
\end{equation}
If all germs vanish off a closed $H$-stable subset, restriction to
that subset induces an isomorphism on twisted coinvariants. On a
closed $H$-orbit the resulting module is the space of smooth sections
of the homogeneous bundle with the indicated fiber.
\end{lemma}

\begin{proof}
The $U$-stabilizer at $Qwl$ is $l^{-1}V_zl$. In a local section of
$L\to P_z\backslash L$ the function $l\mapsto F(\,\cdot\,l)$ takes
values in $\operatorname{c-Ind}_{V_z}^U(\tau|_{V_z})$ and is locally
constant. On each compact open chart the support projects to a compact
subset of $V_z\backslash U$, so this follows by a finite refinement
in product charts even for infinite-dimensional $E_0$. Multiplication
by indicators of clopen subsets of the base commutes with $U$.
Consequently taking the germ, a filtered colimit, commutes with
twisted coinvariants. On the germ before taking coinvariants, $u_0\in U$
acts by right translation by $lu_0l^{-1}$.

It remains to compute this character quotient of compact induction.
Both $V_z$ and $U$ are unimodular. We fix Haar measures and the
corresponding quotient measure. Consider the surjection
\[
 C_c^\infty(U)\otimes E_0\longrightarrow
 \operatorname{c-Ind}_{V_z}^U(\tau|_{V_z}),\quad
 \phi\otimes a\longmapsto
 \left[u\mapsto\int_{V_z}\phi(v^{-1}u)\tau(v)a\,dv\right].
\]
Its kernel is spanned by
\[
 (L_v\phi)\otimes\tau(v)a-\phi\otimes a,\qquad
 L_v\phi(u)=\phi(v^{-1}u),\qquad v\in V_z.
\]
In fact on a product chart $u=vs$ for $U\to V_z\backslash U$,
the change $A(vs)\mapsto \tau(v)^{-1}A(vs)$ in the source turns
the diagonal action into left translation. At the section $s$,
the map integrates this new function over $v$. The assertions now
follow by writing functions of $v$ as sums of indicators of cosets
of a common compact open subgroup. The commuting right character
quotient on $C_c^\infty(U)$ is integration against $\chi_l^{-1}$.
The remaining relations on the values are
$\tau(v)a=\chi_l(v)a$. This proves \eqref{eq:cellintegral}.
The projected integrand is left $V_z$-invariant and compactly
supported modulo $V_z$. Right translation by $u_0$ acts on the
integral by $\chi_l(lu_0l^{-1})=\psi_f(u_0)$.

A class with zero germ at a point is annihilated by the
indicator of a neighborhood of that point. A finite disjoint
refinement on the compact support of a representative shows that
a class with all germs zero vanishes. Conversely any germ lifts
to a section by extension from a compact open chart.
For a closed locus $C$ of the base, restriction is surjective
before taking coinvariants by local extension in product charts.
The kernel consists of sections compactly supported over the
complement of $C$. If all germs vanish there, the twisted
coinvariants of this kernel vanish by the same argument.
Exactness proves the assertion about restriction.
On a closed homogeneous locus the orbit map of $H$ admits local
sections by smoothness in characteristic zero. In representatives
$l=l_0h$ the quotient in \eqref{eq:cellintegral} is constant on
such a chart since $H$ fixes $\psi_f$. Local lifts glue by clopen
partitions, and changes of the representative act through the
stabilizer on the fiber.
\end{proof}

The Bruhat stratification and the character of the positive group
of an integral grading suffice for Lemma~\ref{geo:germ} in any
split reductive group. We will apply it to the adjoint group of
type $D_4$.

The twisted quotients of the $\mathcal I_w$ are the successive
quotients of a finite filtration of $J_{U,\psi_f}(I_Q)$ by
exactness. Consequently vanishing of this last space is equivalent
to vanishing of every germ in every stratum. Since $V_z$ maps to a
unipotent subgroup of the inducing Levi, this test is independent
of $\nu$. For a scalar induction the germ is one-dimensional if
$\operatorname{Ad}(l)f$ has support in
$S=\{r:r(d)=1,\ r(z)<0\}$, indexing negative root spaces by their
opposites, and zero otherwise. This follows from the triviality
of the inducing character on $V_z$.
For $p\in P_z$ the change $l\mapsto pl$ identifies the
character quotients by $\tau(p)$, with a measure factor
$|\det(\Ad(p)\mid\Lie U/\Lie V_z)|$. In fact one substitutes
$u=pu'p^{-1}$ in \eqref{eq:cellintegral}. At the standard flag
and for $t\in H\cap P_z$ in the chosen split torus, the action
on the fiber is therefore
\begin{equation}\label{geo:factor}
 |j_z(t)|\,\delta_Q^{1/2}(wtw^{-1})(\nu\sigma)(wtw^{-1}),\qquad
 j_z=\sum_{r(d)>0,\ r(z)<0}r ,
\end{equation}
where the last action is taken on the character quotient.
Here $|j_z(t)|$ denotes the absolute value of the character
with the displayed weight, since the root spaces of the tangent
quotient have exactly these indices.

\subsection{The scalar induction}
We index the root spaces $\GG_{-r}$ of degree $-1$ by their
positive roots $r$, written as strings of simple root coefficients.
The two rows for $Y\otimes E_2$ have indices $Y_j$ and
$Y_j+\alpha_7$. Those for the last summand are
$Z_i=\alpha_8+i\alpha_7$ for $i=0,1$. The first two lists are
\[
\begin{array}{c|cccc}
 j&0&1&2&3\\ \hline
 X_j&10000000&10100000&10110000&10111000\\
 Y_j&00000100&00001100&00011100&00111100\\ \hline
 j&4&5&6&7\\ \hline
 X_j&11110000&11111000&11121000&11221000\\
 Y_j&01011100&01111100&01121100&01122100
\end{array}
\]
On $X$ and $Y$ the invariant forms pair the lines $j$ and $7-j$.

More precisely, in the root basis of Appendix~\ref{app:matrices} the two
forms can both be taken to have anti-diagonal
$(1,1,1,-1,-1,1,1,1)$ by infinitesimal invariance under
the simple root operators. For example, if the lowering operator
$X_{-\alpha_i}$ takes entry $j$ to entry $k$ in the $X$-row, the
two anti-diagonal coefficients must satisfy
\[
 \epsilon(\alpha_i,X_j)b_k+
 \epsilon(\alpha_i,X_{7-k})b_j=0.
\]
The same rule holds in the $Y$-row. The action of $X_{-\alpha_7}$
from the first tensor row to the second has coefficients one. For any
proposed support $S$ we test the three conditions of
Proposition~\ref{prop:rrorbits}.
For $i=0,1$ let $J_i=\{j:Y_j+i\alpha_7\in S\}$ and let $p_{ij}$
mean $J_i\cap(7-J_j)\ne\varnothing$. In the order of the three
relative invariants above, the necessary conditions
are
\begin{equation}\label{geo:test}
\begin{gathered}
 X_j,X_{7-j}\in S\ \text{for some }j,\\
 (p_{00}\land p_{11})\lor p_{01},\\
 (Z_0\in S\land p_{11})\lor (Z_1\in S\land p_{00})
 \lor (Z_0,Z_1\in S\land p_{01}).
\end{gathered}
\end{equation}
Here we retain monomials before cancellation. For instance the terms
$(y_0,y_0)(y_1,y_1)$ and $(y_0,y_1)^2$ of the Gram determinant may
have monomials in common. Nonvanishing still requires a monomial
supported in $S$ in at least one of the two terms.

\begin{proposition}\label{geo:scalar}
The twisted quotient of $I(\xi)$ is a single normalized Borel
induction on $H$. If $H$ is split, its two simple coroot
characters are $(\eta\xi,\eta\xi)$. If $H$ corresponds to
a quadratic field $K/k$, the character of the torus $K^\times$
is $(\eta\xi)\circ N_{K/k}$.
\end{proposition}

\begin{proof}
For $D$ put $q_0=\omega_3^\vee+\omega_6^\vee$.
Start with $q_0$ in simple evaluations. From each new $v$, for every
$i$ with $v_i>0$, adjoin $v-v_i C_{i,*}$ if absent, with $C$ the
Cartan matrix. This exhausts $W_G q_0$, since reflection at a
negative entry strictly increases pairing with the sum of fundamental
weights and leads to the unique dominant point. Keep the points
nonnegative on nodes $2,3,4,5,7$, one per $W_L$-orbit.
Take the dot products of the listed indices with each retained
point $z$ and apply \eqref{geo:test} to $S=\{r:r(d)=1,\ r(z)<0\}$.
The three middle counts below record first failure.
\[
\begin{array}{r|r|rrr|r}
 |W_Gq_0|&\#\text{ cells}&X&\text{Gram}&\text{contraction}&
 \text{remaining}\\ \hline
 2419200&15868&10347&5164&356&1
\end{array}
\]
The remaining point and its rows are
\[
\begin{split}
 z&=(-3,0,0,2,0,-3,0,-1),\\
 X,\ Y,\ Y+\alpha_7&:\quad(-3,-3,-1,-1,-1,-1,1,1),\qquad
 Z:\quad(-1,-1).
\end{split}
\]
A minimal $w$ carrying $z$ to $q_0$ is obtained by reflecting
at the most negative entry, breaking ties by smallest index,
until dominant. Its length is $95$. Indeed each reflection
removes one negative root evaluation among the positive roots.
Every transporter must remove all of them, and a simple reflection
can change this count by at most one. Since $z$ is $L$-dominant,
this transporter also takes the positive roots of $L$ to positive
roots.

One may check the count in orthogonal coordinates by using the
subgroup $W(D_8)$ of even signed permutations. In the realization
of Section~\ref{sec:geo}, one has
$2q_0=(-1,1,1,1,3,3,3,13)$. Starting with its signed permutation
orbit, adjoin the orbits obtained by reflections in the $128$
half-integral roots, repeating until stable. There are $14$ such
$W(D_8)$-orbits. Comparing absolute coordinate multisets and the
sign of the product separates them, including those with a zero
coordinate. In each orbit list the vectors satisfying
$|u_1|\le u_2\le u_3\le u_4$ and $u_5\le u_6$.
These inequalities are precisely $L$-dominance. Applying
\eqref{geo:test} to this list reproduces the table. The computation
is included in \texttt{inert\_cells.py}.

In $Y$ the $D_4$-weights of this grading are $2,0,-2$ with
multiplicities $2,4,2$ after removing the scalar part.
The parabolic $P_z$ fixes the top isotropic two-plane $W$ and
contains the $\mathrm{SL}_2$ factor. The first two entries span the highest weight space for this grading,
and the roots of $L$ with zero evaluation on $z$ generate the
Levi of their plane stabilizer. The flag variety is the variety of
isotropic two-planes in $Y$. Its rational points are all represented
by $L(k)$, by the split Bruhat decomposition.
At the flag transported by $l^{-1}$, the restrictions are exactly
\begin{equation}\label{geo:plane}
 W\subset A^\perp,\qquad \gamma(\textstyle\bigwedge^2 W)x_0=0 .
\end{equation}
Vanishing of the last two entries in both tensor rows is
orthogonality to the top plane. A generator of $\bigwedge^2 W$ at
the standard flag belongs to the root space $01121000$ in $\Lie L$.
On $X$ its only nonzero arrows are $6\to0$, $7\to1$ with
coefficients $-1,1$, respectively, by the root bracket. These
are precisely the remaining exclusions. The conditions transport
under projective similitudes since they are homogeneous.

Over the splitting field write $A^\perp=V\oplus V^*$,
$\dim V=3$. By the Clifford calculation of Section~\ref{sec:forms},
the solutions are precisely $W=\ell\oplus m$ with lines
$\ell\subset V$, $m\subset V^*$ and $m(\ell)=0$.
For split $H$ this is its full flag variety. For nonsplit $H$
the two lines are paired by conjugation and the hermitian form,
so this is the variety of isotropic hermitian lines. These
identifications are algebraic, with inverse by projection after
scalar extension. The locus is closed, and its rational points
are a single orbit $B_H(k)\backslash H(k)$ by rational
conjugacy of Borels. At every such flag the fiber is a line by
Lemma~\ref{geo:germ}.

All incidence pairs $(f,W)$ are geometrically conjugate under $L$,
since $L$ is transitive on open vectors and $H$ on the indicated
flags. At the standard flag choose $f$ with nonzero entries exactly
at
\[
 X_2,\ X_5,\ Y_3,\ Y_4+\alpha_7,\ Z_0,\ Z_1 .
\]
The two pairs $X_2,X_5$ and $Y_3,Y_4$ have opposite
$D_4$-weights. The Gram matrix on $A$ has zero diagonal and nonzero
off-diagonal, so the contraction has nonzero norm as well.
The roots of $L$ perpendicular to these indices form an $A_2$
with positive simple roots
$\beta=00011000$, $\beta'=01110000$ for $P_z$.
The six roots are
$\pm\beta,\pm\beta',\pm(\beta+\beta')$, and
$\beta(z)=\beta'(z)=2$. Their root groups fix $f$ by the root
string rule, and the dimension of $H$ is eight. Hence they generate
$H$ and its intersection with $P_z$ is the indicated Borel.
By \eqref{geo:factor}, writing $\rho_D$ here for the half sum of
radical roots of $D$, the data on the two coroots are
\[
\begin{array}{c|c|cc|rr}
 b&wb&\omega_3(wb)&\omega_6(wb)&\rho_D(wb)& j_z(b)\\ \hline
 \beta &01121111&1&1&7&-6\\
 \beta'&11122110&1&1&7&-6 .
\end{array}
\]
The last columns are obtained by summing over the positive roots
with $r(q_0)>0$ and $r(d)>0>r(z)$, respectively, using the Cartan
matrix. Thus the two half powers in $\chi_\xi$ cancel, and the
remaining absolute value is the Borel half modulus on each coroot.

For descent of the calculation, the two weights in the table
are restrictions of algebraic characters, and twice the modulus
exponent is a sum of determinant characters. They are transported
with an incidence pair, since changes of representative conjugate
the stabilizer actions on the inducing line and the tangent
quotient. Their values on the absolute simple coroots therefore
hold also after base change at a nonsplit rational point. These
coroots form a lattice basis and the common pair $(1,1)$ is the norm
character on the torus with coordinates
$\operatorname{diag}(a,\bar a/a,\bar a^{-1})$. Equality of
algebraic characters can be checked over the algebraic closure,
then evaluated over $k$. In particular the absolute factor is
$|N_{K/k}a|_k$. The Borel radical acts trivially. The section
description in Lemma~\ref{geo:germ} proves the assertion.
\end{proof}

\subsection{The spherical Hecke algebra}

To identify the spherical Hecke characters of the descent, we
compute the pullback on spherical Hecke algebras induced by $r$.
We use the unramified parametrization of Section~\ref{sec:param},
with $t=x^2$ at an inert place.

\begin{lemma}\label{mod:tree}
Let $K/k$ be unramified quadratic, of odd residue characteristic,
with $q$ the residue cardinality of $k$. For $H=\mathrm{SU}(2,1)_{K/k}$
in a Witt basis, give $K_H=H(\mathcal O_k)$ volume one. Put
\[
 h_1=\mathbf 1_{K_H\operatorname{diag}(\varpi,1,\varpi^{-1})K_H}.
\]
If $t$ is the normalized inducing character on $K^\times$ evaluated
at $\varpi$, the spherical eigenvalue of $h_1$ is
$q^2(t+t^{-1})+q-1$. In particular
$q^{-2}(h_1-(q-1)\mathbf 1_{K_H})$ corresponds to the generator
$t+t^{-1}$ of the invariant Laurent polynomials.
\end{lemma}

\begin{proof}
Write $\Lambda$ for the self-dual basis lattice with
$h(e_1,e_3)=1$ and $h(e_2,e_2)$ a unit. For any isotropic line
$\ell$ modulo $\varpi$, let $C$ be the inverse image of
$\ell^\perp$ in $\Lambda$. The plane $C^\vee/C$, with form
$\varpi h$ modulo $\varpi$, is hyperbolic. Its $q+1$ null lines
parametrize self-dual lattices between $C$ and $C^\vee$. Apart
from $\Lambda$, the $q$ choices for $\ell=\langle e_1\rangle$ are
\[
 \langle\varpi^{-1}e_1+c e_3,e_2,\varpi e_3\rangle_{\mathcal O_K},
 \qquad \operatorname{Tr}(c)=0\bmod\varpi.
\]
The long root group in $K_H$ acts transitively on these choices by
adding $\varpi c e_3$ to $e_1$ for trace-zero lifts $c$.
There are $q^3$ further lines, represented by $(z,y,1)$ with
$\operatorname{Tr}(z)=-h(e_2,e_2)y\bar y$ modulo $\varpi$.
Such vectors lift to last columns of upper unipotent elements of
$K_H$, and a Weyl representative exchanges the two extreme lines.
For the lift, choose $y$ first and solve the trace equation for $z$.
This is possible since the trace on integral elements is surjective.
With $b=h(e_2,e_2)$, the other two columns can be taken to be
$e_1$ and $e_2-b\bar y e_1$.
Thus the listed lattices for all $\ell$ form exactly the cosets
$gK_H$ in the displayed double coset, without repetitions since
$\varpi L\bmod\varpi\Lambda$ recovers $\ell$ from a neighbor $L$.

For $g=bk_0$ with $b$ upper triangular and $k_0\in K_H$, the last
coordinate ideal of $g\Lambda$ is $\varpi^{-j}\mathcal O_K$,
$j=v_K(b_{11})$. In the list above $j=-1$ for $c=0$ and $j=0$
for the other $q-1$ choices. For each of the $q^4$ neighbors from
the other lines, $j=1$. Since the relative root multiplicities
are $2,1$, the normalized section has value $q^{-2j}t^j$.
The sum is
\[
 q^2t^{-1}+(q-1)+q^4q^{-2}t=q^2(t+t^{-1})+q-1.
\]
\end{proof}

The pullback from the normalized spherical algebra of
$\GL_8(k)$ to that of $H(k)$ is explicit. Write
$T=q^{-2}(h_1-(q-1)\mathbf 1_{K_H})$. On the elementary symmetric
generators $e_j$ the map is specified by
\[
 \sum_{j=0}^8(-z)^j e_j\longmapsto
 (1-z^2)(1+Tz+z^2)(1-Tz^2+z^4).
\]
In particular $e_1$ goes to $-T$ and $e_8$ to $-1$, so the formula
also specifies the map after inverting the determinant.

\subsection{Vanishing and the inducing character}

\begin{theorem}\label{mod:van}
Let $U,\psi_f$ be attached to a rational open vector of the
$E_6(a_1)$ grading, with any nontrivial additive character of $k$.
For $H_f$ split or quasi-split unitary for a ramified quadratic
extension one has
\[
 J_{U,\psi_f}(J(\xi))=J_{U,\psi_f}(S_\eta(x))=0 .
\]
If $H_f$ is quasi-split unitary for the unramified extension $K/k$,
both modules are subquotients of
\[
 i_{B_{H_f}}^{H_f}(\xi\circ N_{K/k}),
\]
where $B_{H_f}$ stabilizes an isotropic line and its torus is
identified with $K^\times$ by the action on that line.
In particular the hyperspecial fixed space of each module has
dimension at most one. Every spherical irreducible subquotient has
natural adjoint parameter
\[
 \{1,-1,x,-x,x^{-1},-x^{-1},-x^2,-x^{-2}\}
\]
with multiplicities.
\end{theorem}

\begin{proof}
By Proposition~\ref{mod:two} and exactness of twisted coinvariants,
$J_{U,\psi_f}(J(\xi))$ is a subquotient of the two modules
in Proposition~\ref{geo:scalar}, at $\xi$ and $\eta\xi$.

Suppose first that $H_f$ is split or ramified quasi-split unitary.
Take $\xi=1$. One of the two normalized principal series is induced
from the trivial character. The other character is $\eta$ on both
simple coroots in the split case and $\eta\circ N_{K/k}$ on
$K^\times$ in the ramified case. The latter is nontrivial since
$v_k(N_{K/k}a)=v_K(a)$ in a ramified quadratic field. The trivial
character is fixed by the Weyl group, so the two inducing characters
are not associated. Both are cuspidal representations of the torus.
By Bernstein--Zelevinsky \cite[Theorems~2.8 and~2.9(a),
(iv)$\Rightarrow$(i)]{BZ}, the two principal series have finite
length and no common irreducible subquotient. Consequently $J_{U,\psi_f}(J(1))=0$.

Apply Lemma~\ref{geo:germ} to $Q_6$.
In every Bruhat stratum the stabilizer in $U$ acts on the inducing
space through a unipotent subgroup of $M_6$. Its action on $\sigma$
is unchanged on twisting by $\xi\circ\omega_6$. In particular
the vanishing of each fiber is independent of $\xi$. Exactness
first forces every stratum and hence every fiber to vanish at
$\xi=1$, and then forces the whole quotient to vanish for every
$\xi$. Passing to the spherical constituent proves the assertion for
$S_\eta(x)$. The specialization is important. For instance, on the split
form at $x=i$, the two characters with simple coroot values
$(i,i)$ and $(-i,-i)$ are conjugate by the long Weyl element.

If $K/k$ is unramified, $v_k(N_{K/k}a)=2v_K(a)$ and hence
$\eta\circ N_{K/k}=1$. The scalar
calculation therefore places the two modules in the indicated
principal series as subquotients. Its spherical line has normalized
torus value $\xi(\varpi^2)=x^2$, up to inversion. In the twisted
torus this is the class of $t(x)\theta$, independent of the choice
of square root. By \eqref{outer} the natural adjoint action has the asserted
eigenvalues. Explicitly the operator $h_1$ of Lemma~\ref{mod:tree}
acts on the spherical line by $q^2(x^2+x^{-2})+q-1$, so the trace
of the adjoint parameter is $-(x^2+x^{-2})$. Exactness of hyperspecial invariants places the fixed
spaces, as modules for the spherical Hecke algebra, in subquotients
of this single eigenline. Its maximal ideal annihilates them even
at $x=\pm1,\pm i$ and at reducibility points.
\end{proof}

\begin{corollary}\label{mod:keys}
For unramified $K/k$, if $x^2\notin\{q^{\pm2},-q^{\pm1}\}$,
either module of Theorem~\ref{mod:van} for this form, when nonzero,
is isomorphic to $i_{B_{H_f}}^{H_f}(\xi\circ N_{K/k})$.
This applies in particular to every good inert parameter of
the residue in the odd residue characteristic setting of this section.
\end{corollary}

\begin{proof}
Apply the theorem of Keys \cite[\S7, p.~126]{Keys}, parts
(1) and (2)(a), to the character $\lambda=\xi\circ N_{K/k}$.
For unitary $\lambda$, reducibility would require $\lambda\ne1$
and $\lambda|_{k^\times}=1$. This is impossible for an unramified
character since the two fields share a uniformizer. In the
nonunitary case write $\lambda=|\cdot|_K^s$, replacing $\lambda$
by its inverse if necessary by contragredient duality. The listed
reducibilities for $\Re s>0$ occur for
$s=1$ or $s=\tfrac12+\pi i/(2\log q)$ modulo the period
$\pi i/\log q$, that is, $q^{-2s}=q^{-2},-q^{-1}$. Since $\lambda(\varpi)=x^2$, this proves
irreducibility in the stated range. At a good inert place we have
$|\log_q |x^2||<1/2$ by the bound on $\Pi_v$.
\end{proof}

\section{Local descent at a split place}\label{sec:splitcalc}

Suppose now that the local quadratic algebra is $k\times k$.
We retain the grading $d$, the open vector $f$ and its connected
stabilizer $H=H_f$ of Section~\ref{sec:geometry}, allowing all
rational forms of $H$. In the coordinates of
Proposition~\ref{prop:rrorbits}, $X,Y$ denote the two
eight-dimensional spaces, $E_2$ the two-dimensional space, and $x$
the spinor component. The plane spanned by
the tensor rows is $A$. Recall that $H$ is split precisely when
$A$ is hyperbolic.

Let $a,b$ be arbitrary unramified characters of $k^\times$.
In Satake parameters we write $a,b$ for $a(\varpi),b(\varpi)$.
Denote by $S(a,b)$ the spherical constituent of the induction
from $P$ at $s=1$ with $\GL_8$ parameter
\begin{equation}\label{eq:locsat}
 (1,1,a,a^{-1},b,b^{-1},ab,(ab)^{-1}).
\end{equation}
Here the parameter on $\widehat M$ is the image of the diagonal
class as in Section~\ref{res:section}. We realize $S(a,b)$ as a
constituent of a second induction, from the parabolic $Q$ defined by
$q=(1,0,0,0,0,1,0,0)$. The derived group of its Levi $M_Q$ has type
$D_4+A_2$ on nodes $2,3,4,5$ and $7,8$, respectively. Write
$\rho_D,\rho_A$ for the corresponding half sums of positive roots.
Let
\[
 \theta=\alpha_2+\alpha_3+2\alpha_4+\alpha_5,\qquad
 \lambda=\rho_D-\theta .
\]
Thus $\theta$ is the highest root of this $D_4$. On the split
adjoint group $D_{\rm ad}$ of type $D_4$ let $\sigma$ be the
irreducible spherical representation with Borel parameter $|\lambda|$.
We pull $\sigma$ back by $M_Q\to D_{\rm ad}$, so the $A_2$ factor
acts trivially. With $\omega_i$ the fundamental weights of $G$
($\omega_2=\varpi_2$), put
\[
 \nu=((a/b)\circ\omega_1)(b\circ\omega_6),\qquad
 I_Q=\Ind_Q^G(\nu\otimes\sigma).
\]

In the calculation of Hundley and Liu \cite[\S7.5]{HL} the
inducing representation is a character. Here the unipotent
stabilizer of a point in a Bruhat cell acts on the space of
$\sigma$. This action imposes a rank condition on the projection to
$D_{\rm ad}$ and contributes to the characters in the split case.
We compute explicitly the twisted quotient of $I_Q$ as a direct sum.

\begin{theorem}\label{thm:localdes}
Let $f,a,b$ be as above. If $H$ is nonsplit, then
\[
 J_{U,\psi_f}(I_Q)=J_{U,\psi_f}(S(a,b))=0.
\]
If $H$ is split, fix a $k$-isomorphism $H\simeq\SL_3$. Denote by
$i_{B_H}^H(c_1,c_2)$ the normalized induction from the upper Borel
with characters $c_1,c_2$ on the two simple coroots in order.
There is an isomorphism of smooth $H$-modules
\begin{equation}\label{eq:splitjacquet}
 J_{U,\psi_f}(I_Q)\simeq
 i_{B_H}^H(b,a)\oplus i_{B_H}^H(a,b).
\end{equation}
The module $J_{U,\psi_f}(S(a,b))$ is a subquotient of this sum.
Its $\SL_3(\mathcal O_k)$-fixed space has dimension at most two
and is annihilated by $\mathfrak m_+\cap\mathfrak m_-$, where
$\mathfrak m_\pm$ are the maximal spherical Hecke ideals of the two
indicated classes. Every spherical irreducible subquotient has adjoint
parameter \eqref{eq:locsat}, including when the classes coincide.
\end{theorem}

\subsection{The spherical constituent}
In orthogonal coordinates the simple roots of $D_{\rm ad}$ in the
order $3,4,2,5$ are $e_1-e_2,e_2-e_3,e_3-e_4,e_3+e_4$. Thus
\[
 \rho_D=(3,2,1,0),\qquad \theta=e_1+e_2,\qquad
 \lambda=(2,1,1,0).
\]
The weight $\lambda$ belongs to the adjoint character lattice
$\{x\in\mathbb Z^4:\sum x_i\in2\mathbb Z\}$. The projection
$M_Q(k)\to D_{\rm ad}(k)$ is onto. It maps the corresponding root
groups isomorphically, and the torus projection splits since the four
simple roots extend to a basis of $X^*(T)$. The weights
$\omega_1,\omega_6$ are characters of $M_Q$ since they vanish on
its simple coroots.

The two exponent vectors for $a,b$ in \eqref{eq:locsat}, expressed
on the simple coroots of $G$, are
\[
 (0,-1,-1,2,-1,0,-1,2),\qquad (0,0,0,0,-1,2,-2,2).
\]
For instance the $\alpha_2^\vee$ entry of a sum-zero exponent vector
$x$ in the eight diagonal coordinates is $-x_1-x_2-x_3$.
Applying the word \eqref{eq:weyl-51} from left to right carries the two vectors to $\omega_1,\omega_6-\omega_1$ and the
shift $\omega_2$ to
\[
 (-2,1,1,0,1,-3,1,1)=\rho_D-\theta+\rho_A .
\]
The first two images account for $\nu$. The last is the sum of
the exponent of $\sigma$ and that of the trivial $A_2$ representation.
Since $\rho_D-\theta$ is in the $D_4$ root lattice, its pullback
through the adjoint projection has precisely this exponent on $T$.
The Satake isomorphism now identifies the spherical constituent of
$I_Q$ with $S(a,b)$.

\subsection{Character restrictions on Bruhat cells}
We apply Lemma~\ref{geo:germ} with the present $Q,\nu,\sigma$.
The roots in $V_z$ with $r(z)>0$ act trivially on $E_0$. Those with
$r(z)=0$ map under $w$ onto the entire positive part of $M_Q$ for
$wd$, since every root $\gamma$ of $M_Q$ with $\gamma(wd)>0$ has
$w^{-1}\gamma$ in $V_z$. Hence a nonzero germ requires
\[
 (\Ad(l)f)_{-r}=0\quad (r(d)=1,\ r(z)>0).
\]
Of the projection at $r(z)=0$, transported by $w$, the $A_2$ part
must vanish and the $D_4$ part has degree $-1$ for $wd$.
The next assertion restricts this last part.

The support restriction needed here follows directly from the three
outer parabolic inductions.

\begin{lemma}\label{lem:d4-support}
Let $s$ be a grading with integral root values on $D_{\rm ad}$,
$N_s$ its positive subgroup, and $y$ a vector of degree $-1$ defining
a character $\psi_y$ by the invariant pairing. If
$J_{N_s,\psi_y}(\sigma)\ne0$, then in the vector realization
\[
 \rk y\le2,\qquad y^2=0.
\]
In particular $y$ is zero or belongs to the minimal geometric orbit.
\end{lemma}

\begin{proof}
Conjugate $s$ to be dominant. For each outer node $i=3,2,5$ with
maximal parabolic $P_i^D$ and fundamental weight $\omega_i^D$,
$\sigma$ is a subquotient of
\[
 \Ind_{P_i^D}^{D_{\rm ad}}\bigl(|2\omega_i^D|^{-1/2}\bigr).
\]
For $i=3$ the weight $\omega_3^D=e_1$ lies outside the adjoint
character lattice. The displayed character pulls back to
$|\omega_3^D|^{-1}$ on the simply connected cover. Using the
negative half sum in the Levi, the Borel parameter of the induction
is $(-1,-2,-1,0)$, conjugate to $-\lambda$ and hence to $\lambda$
since $-1\in W(D_4)$. Pinned triality fixes $\lambda$ and permutes
the outer nodes.

By exactness, each of the three inductions has a nonzero twisted
quotient. Apply Lemma~\ref{geo:germ} inside $D_4$ with grading
$s$. For some cell with transported outer grading $z'$ and some
representative in the centralizer of $s$, the conjugated character
is trivial on all positive-degree roots $r$ with $r(z')\ge0$.
This includes the Levi roots since the inducing space is a character.
By homogeneity the conjugate of $y$ therefore belongs to the
strictly positive part for $z'$. It follows that $y$ belongs to a
conjugate of the radical Lie algebra of each outer parabolic.

For the stabilizer of an isotropic line $kv$ this radical is
$v\wedge v^\perp\subset\mathfrak{so}_8$, which forces $\rk y\le2$.
For the stabilizer of a maximal isotropic four-space the radical maps
into that space and kills it, whence $y^2=0$. A nonzero skew operator
with these properties is a decomposable bivector on a totally
isotropic plane, as asserted.
\end{proof}

\subsection{The contributing double coset}
We use the indices $X_j,Y_j,Y_j+\alpha_7,Z_i$ of
Section~\ref{sec:geometry}. For the moment work over $\bar k$. A nonzero minimal projection in
Lemma~\ref{lem:d4-support} can be conjugated into one root space by
$Z_{M_Q}(wd)$. In fact its line corresponds to a totally isotropic
plane stable under the grading torus. The parabolic stabilizing that
plane contains a maximal torus containing the grading torus. Conjugacy
of maximal tori in the grading centralizer takes this line to a
torus-fixed point of the adjoint variety, hence to a root line.
Since
\[
 w^{-1}Z_{M_Q}(wd)w=Z_G(d)\cap Z_G(z),
\]
this operation on $\Ad(l)f$ preserves the open orbit and all
$z$-weight spaces.

Consequently a nonzero germ requires a support contained in
\[
 S=\{r:r(d)=1,\ r(z)<0\}\cup S_0 ,
\]
where $S_0$ is empty or consists of one index $r$ with $r(d)=1$,
$r(z)=0$ and $wr\in\Phi(D_4)$ for the $D_4$ of $M_Q$.
We test \eqref{geo:test} on this enlarged support. The
$D_4$ component is detected among the positive roots
orthogonal to $z$. Within this set the number of other roots with
absolute pairing one with a given root is eight on $D_4$ and two
on $A_2$. This follows at once from the descriptions by
$\pm e_i\pm e_j$ and $e_i-e_j$ in the two factors.
The possible $z$ are the $L$-dominant points of the orbit $Wq$.
Starting with $q$ we adjoin $s_i z$ whenever $\alpha_i(z)>0$,
retaining each point once. This exhausts the orbit, since reflection
at a negative simple evaluation strictly increases the pairing with
the sum of the fundamental weights. Such a chain must terminate at
$q$ and can then be reversed. We obtain
\[
 |Wq|=604800,\qquad |W_L\backslash Wq|=5973 .
\]
For each $z$ we test the empty choice of $S_0$ and each allowed
singleton separately. The counts according to the first failed
condition are
\[
\begin{array}{c|rrr|r}
 |S_0|&X&\text{Gram}&\text{contraction}&\text{all three hold}\\ \hline
 0&4029&1860&84&0\\
 1&9042&4400&618&4
\end{array}
\]
The four choices are $Y_3,Y_5$ and their translates by $\alpha_7$,
all at
\[
 z=(-3,0,1,1,0,-2,0,-1).
\]
A word for $w^{-1}$, applied from left to right in successive rows, is
\[
\begin{gathered}
\mathtt{134254654231435426543176542314354265431765876}\\
\mathtt{542314354265431765423456787654231435426543176}.
\end{gathered}
\]
Reflection on the simple roots verifies
$w^{-1}q=z$, $w\Phi_L^+\subset\Phi^+$ and
$w^{-1}\Phi_{M_Q}^+\subset\Phi^+$, with $\ell(w)=90$.

For a second enumeration of both tables, take the parent of
every nondominant point the reflection at its first negative label.
Starting from the dominant grading, visit only reflections at positive
labels whose first negative label after reflection is the chosen
index. This visits each point once by the preceding termination
argument. In the order $X,Y,Y+\alpha_7,Z$, with indices starting
at zero, the only extra indices retained in the split calculation
are $11,13,19,21$. The program \texttt{cells.cpp} computes the
evaluations and records the first failed test for each choice.
We return to the rational flag variety.

\subsection{The two flag varieties}
For the remaining $z$, the evaluations on the index rows are
\[
\begin{array}{c|rrrrrrrr}
 X_j&-3&-2&-1&-1&-1&-1&0&1\\
 Y_j,\ Y_j+\alpha_7&-2&-2&-1&0&-1&0&1&1\\
 Z_i&-1&-1&&&&&&
\end{array}
\]
The labels on the $D_4$ of $L$ are $(0,1,1,0)$. In its vector
realization $Y$ the $D_4$ part of $z$ has weights
$3/2,1/2,-1/2,-3/2$, each with multiplicity two. The highest weight
space $W$ and the sum $C$ of the two highest weight spaces form
an isotropic flag of dimensions $2,4$. The parabolic $P_z$ stabilizes
this flag and contains the $\SL_2$ factor. The flag of $P_zl$ is its
translate by $l^{-1}$ under the projective similitude action.
The maximal
isotropic space $C$ ranges in one fixed component. By the split
Bruhat decomposition the rational flag space is
$P_z(k)\backslash L(k)$.

\begin{lemma}\label{lem:flag-orbits}
At any flag with nonzero germ one has
\begin{equation}\label{eq:flag}
 W\subset A^\perp,\qquad \dim(A\cap C)=1,\qquad
 \gamma(\wedge^2 W)x=0 ,
\end{equation}
where $\gamma$ denotes Clifford multiplication. If $H$ is nonsplit
there is no rational flag satisfying \eqref{eq:flag}. If $H$ is
split the locus is a disjoint union of two closed copies of $H/B_H$.
\end{lemma}

\begin{proof}
At the standard flag the five zero indices have images
\[
 wX_6=\alpha_3,\qquad
 w(Y_{3+2i}+j\alpha_7)=\alpha_4+i\alpha_2+j\alpha_5
 \quad(i,j=0,1).
\]
In the $D_4$ of $M_Q$ the derived grading centralizer on nodes
$2,5$ therefore fixes the first negative root line pointwise and
acts on the remaining $2\times2$ block by row and column operations.
The torus preserves these two summands. Conjugation to one root
line and the exclusion of both the empty choice and $X_6$ force
the first coordinate to vanish and the block to have rank one.
Conversely the two split $\SL_2$'s carry such a block over $k$ to
a nonzero coordinate at $\alpha_4$.

In each tensor row an index of value $v$ corresponds, after removing
the scalar part, to the weight $-v-1/2$ on $Y$. Vanishing at positive
indices excludes the weight $-3/2$, so $A\subset W^\perp$.
The block above represents the projection
$A\to W^\perp/C$ in the basis $y_0,y_1$. In fact the matrix entries
in both descriptions transform under the same two rank-one factors
as the tensor product of their standards. Thus, in compatible
weight bases, the identifications differ only by a common scalar.
Rank one is precisely $\dim(A\cap C)=1$.

On $X$ the weights $2,1,0,-1,-2$ have multiplicities $1,1,4,1,1$.
The excluded coordinates $X_6,X_7$ are the last two weights.
A generator of $\wedge^2 W$ is a root vector at $01121000$ of
weight three. The minuscule root strings send $X_6$ to $X_0$
and $X_7$ to $X_1$ isomorphically and kill all other lines.
This proves the Clifford condition. Transport by $l^{-1}$ proves
\eqref{eq:flag} at any flag. The argument also shows that these
conditions put the projected character in the stated rank-one form.

The line $A\cap C$ is null. A nonsplit $H$ has anisotropic $A$,
proving the vanishing assertion. When $H$ is split, the first and last conditions of
\eqref{eq:flag} describe the planes of \eqref{geo:plane}.
Thus in $A^\perp=V\oplus V^*$ one has
$W=\ell\oplus m$ with $m(\ell)=0$, parametrized by the complete
flags $\ell\subset\ker m$ in $V$.

For either null line of $A$, its sum with $W$ is a totally isotropic
three-space in $Y$. The residual plane is hyperbolic, and its two
null lines correspond to extensions in opposite components. Thus
there is exactly one extension $C$ in the prescribed component.
These extensions vary algebraically since the components separate
the two points in the relative orthogonal Grassmannian of lines of
the residual plane. The two images of $H/B_H$ are closed by
properness and disjoint by nondegeneracy of $A$.
\end{proof}

Lemmas~\ref{geo:germ} and~\ref{lem:flag-orbits} prove vanishing
for $I_Q$ when $H$ is nonsplit, and exactness proves it for $S(a,b)$.
For split $H$ we still have to determine the fiber on each flag
variety and the action of the stabilizer.

\subsection{The fiber character}
Let $N_i^D$ be the unipotent radical at node $i$ in the $D_4$ of
$M_Q$. The labels of $wd$ on nodes $2,3,4,5$ are $(0,1,1,0)$,
so $wV_z w^{-1}$ projects to $N_3^D N_4^D$ in this factor.
The two remaining roots in its projection to $M_Q$ are $\alpha_7$
and $\alpha_7+\alpha_8$, both of $wd$-degree two. They act trivially.
After the rank-one reduction in Lemma~\ref{lem:flag-orbits} the
character $\psi_D$ is supported at $\alpha_4$ alone.

\begin{lemma}\label{lem:d4-fiber}
For any nonzero coefficient at $\alpha_4$, the twisted quotient and
the action of the adjoint torus stabilizing $\psi_D$ satisfy
\begin{equation}\label{eq:fiberchar}
 \dim J_{N_3^D N_4^D,\psi_D}(\sigma)=1,\qquad
 t\cdot v=|\theta(t)|v\quad(\alpha_4(t)=1).
\end{equation}
\end{lemma}

\begin{proof}
We first prove nonvanishing. We use the fact that a nontrivial smooth
action of $k^n$ on a complex vector space has a nonzero quotient for
some nontrivial character. Choose a vector with nonzero projection
to a nontrivial character of a compact open subgroup. Along a compact
open exhaustion, successively extend the character so that the
projection remains nonzero. This is possible by the finite character
decomposition of the orbit span of the vector at each stage.
The vector survives in the resulting character quotient since any
finite relation would already hold at a compact stage.

First work on the simply connected cover, with hyperbolic vectors
$p_j,q_j$ of weights $e_j,-e_j$ in the vector model. The abelian
group $N_3^D$ acts nontrivially on $\sigma$. Otherwise its conjugates
would make every root group and hence the entire simply connected
group act trivially. The trivial representation would then occur
as a subquotient of the Borel series of exponent $\lambda$ on that
group. In fact the adjoint series pulls back to this series since
the flag varieties agree on $k$-points by the split Bruhat cells,
and the inducing characters and moduli pull back. This contradicts
the Satake isomorphism since
$\|\lambda\|^2=6$ and $\|\rho_D\|^2=14$.

A nonzero character of $N_3^D$ therefore occurs. Its negative vector
has the form $q_1\wedge v$ in the line parabolic, with $v$ in the
residual six-space. Lemma~\ref{lem:d4-support} forces $v$ to be null,
since
\[
 (q_1\wedge v)^2=-(v,v)(q_1,\cdot)\,q_1 .
\]
The derived Levi $\operatorname{Spin}_6=\SL_4$ acts transitively on
nonzero null vectors. In $\wedge^2 k^4$ these are the nonzero
decomposable bivectors, and the determinant of a basis change can
be adjusted on the complement. Thus we may take the character to be
supported at $\alpha_3+\alpha_4$.

The center $Z=[N_4^D,N_4^D]$ is the highest root group and lies in
$N_3^D$. The preceding character kills $Z$ but is nontrivial on
$N_3^D\cap N_4^D$. It follows that $N_4^D/Z$ acts nontrivially on
$\sigma_Z$. A nonzero character occurs, now with negative vector in
\[
 \langle q_1,q_2\rangle\wedge\langle p_3,p_4,q_3,q_4\rangle .
\]
The skew operator has twice the rank of the corresponding
$2\times4$ matrix. By Lemma~\ref{lem:d4-support} the bivector is
$u\wedge v$ with $u,v$ in the indicated spaces, and $v$ is null.
The split four-space is the matrix space with determinant form.
Hence the derived Levi $\SL_2^3$ acts transitively on these nonzero
pure tensors. This proves occurrence of the character at $\alpha_4$
with any prescribed nonzero coefficient.

Let $N_B^D$ be the full maximal unipotent. Its three commuting
outer simple root groups preserve $\psi_D$ on $N_4^D$. A nontrivial
action of their product on the quotient would produce a character
of $N_B^D$ with negative vector
\[
 y=cF_4+c_2F_2+c_3F_3+c_5F_5,\qquad
 c\ne0,\quad(c_2,c_3,c_5)\ne(0,0,0).
\]
For $c_3\ne0$ the $p_3$ component of $y^2p_1$ is nonzero. For
$c_3=0$ the projection of $y^2p_2$ to $\langle p_4,q_4\rangle$
is nonzero. Both contradict Lemma~\ref{lem:d4-support} for the
regular grading. Extending $\psi_D$ trivially at the outer roots, the
natural maps are therefore isomorphisms
\[
 J_{N_4^D,\psi_D}(\sigma)\simeq J_{N_3^DN_4^D,\psi_D}(\sigma)
                  \simeq J_{N_B^D,\psi_D}(\sigma)\ne0
\]
equivariant for $\ker\alpha_4$ in the adjoint torus.
We may now use triality on the last quotient, since it preserves
$N_B^D$ and $\psi_D$ although it permutes the groups $N_i^D N_4^D$.

Return to the adjoint induction at node $3$ with character
$|2\omega_3^D|^{-1/2}$. The Bruhat cells for $N_B^D$ are indexed
by $w^{-1}e_1=\pm e_i$ with $w$ minimal on the left. The character
survives precisely when $w\alpha_4$ is in the opposite radical,
equivalently $w^{-1}e_1=-e_2$ or $e_3$. Each such cell contributes
one line by \eqref{eq:cellintegral} with scalar inducing space and
base a point. The half modulus has exponent $3e_1$, so the exponent
on that line is
\[
 E_w=w^{-1}(2e_1)+\sum_{\gamma>0,\ w\gamma<0}\gamma
     =\rho_D+w^{-1}(2e_1-\rho_D).
\]
Minimality places all inverted roots in the inverse image of the
opposite radical, and $u=tu't^{-1}$ contributes their sum with
positive sign. In simple root order $3,4,2,5$ we obtain
\[
 \begin{array}{c|c|c|c}
 w^{-1}e_1&(we_1,we_2,we_3,we_4)&E_w&E_w|_{\ker\alpha_4}\\ \hline
 -e_2&(e_2,-e_1,e_3,-e_4)&(1,4,2,2)&(1,2,2)\\
 e_3&(e_2,e_3,e_1,e_4)&(1,2,1,1)&(1,1,1)
 \end{array}
\]
Both rows restrict to $|u|^2$ on $2(\omega_3^D)^\vee(u)$.
On the full adjoint torus kernel the three outer simple roots are
independent coordinates, so the last column distinguishes the rows.

Pinned triality preserves the spherical parameter and the full
unipotent character. The multiset of torus characters for the
nonzero quotient of $\sigma$ is therefore triality invariant.
By exactness it is contained, with multiplicities, in the two rows
of the table. The orbit of $(1,2,2)$ is missing
two permutations, whereas $(1,1,1)$ is fixed and occurs once. This proves \eqref{eq:fiberchar}.
\end{proof}

\subsection{The two inducing characters}

\begin{proof}[Proof of Theorem~\ref{thm:localdes} in the split case]
We first show that the two flag varieties are interchanged by an
element of $L_f(k)$. Over $\bar k$ consider the incidence variety of
pairs $(f,\text{flag})$ satisfying \eqref{eq:openform} and
\eqref{eq:flag}. Its fiber over the standard flag is a nonempty
open subset of the product of the $16$ coordinates of strictly
negative index value with the variety of rank-one $2\times2$
matrices. It is irreducible of dimension $16+3=19$. Since $L$
acts transitively on the flags, the total space is irreducible of
dimension $19+10=29$. By Lemma~\ref{lem:flag-orbits} each stabilizer
has dimension $\dim B_H=5$. Hence all orbits are open, of dimension
$34-5=29$, and there is just one.

The open geometric orbit contains the negative member of the triple
of Section~\ref{sec:geo} after conjugation to the dominant chamber,
by surjectivity of $\operatorname{ad} f$ from degree zero to degree
$-1$ for $d$. Thus $L_f$ is the full triple centralizer, since $h,f$
determine the positive element completing the triple uniquely. The calculation in Proposition~\ref{prop:rrorbits} identifies
its geometric component group with $S_2$, acting on $H$ by the
nontrivial diagram symmetry modulo inner automorphisms. Compare
\cite{CDT}. The transitivity just proved
implies that $L_f$ acts transitively on the flags over $f$. Its other
component must therefore interchange the two $H$-orbits. In particular
the full stabilizer of an incidence pair is the Borel in $H$.

For a rational base point take the standard flag and a vector with
nonzero coordinates precisely at
\[
 X_2,\quad X_5,\quad Y_3,\quad Y_4+\alpha_7,\quad Z_0,\quad Z_1 .
\]
The two $X$ indices pair, the two $Y$ coordinates span a hyperbolic
plane, and the contraction has both components nonzero. The block
at zero index value has only the $Y_3$ entry. Thus
\eqref{eq:openform} and \eqref{eq:flag} hold. Its stabilizer $B_H$
is split and $H^1(k,B_H)=1$ by Hilbert 90 and the split unipotent
filtration. All rational incidence pairs are consequently
$L(k)$-conjugate. In particular an element of $L_f(k)$ interchanges
the two orbits at fixed split $f$. Right translation on the Bruhat
piece transports the twisted quotients and their stabilizer actions
under this conjugacy.

At the base point the roots of the $D_4$ of $L$ perpendicular to
$X_2,Y_3$ form an $A_2$ subsystem perpendicular to all six indices.
The root string rule shows that their root groups fix $f$.
The subgroup they generate is $H$ by dimension. Its positive roots
for $P_z\cap H$ have $z$-values $1,2,3$ and its simple roots are
\[
 \beta=00011000,\qquad \beta'=01110000 .
\]
Put
\[
 j=\sum_{r(d)>0,\ r(z)<0} r,\qquad
 \rho_Q=\tfrac12\sum_{r(q)>0}r .
\]
Let $I$ denote \eqref{eq:cellintegral} at $l=1$.
For $t\in T_H=T\cap H$ write $t_w=wtw^{-1}$. The pairings of
$\alpha_4$ with $w\beta^\vee,w(\beta')^\vee$ vanish, so
Lemma~\ref{lem:d4-fiber} applies to the adjoint projection of $t_w$.
The substitution $u=tu't^{-1}$ and the left transformation of
sections imply
\[
 I(R(t)F)=\delta_Q^{1/2}(t_w)\nu(t_w)
           |\theta(t_w)|\,|j(t)|\,I(F).
\]
In fact the successive $d$-graded coordinates of $V_z\backslash U$
have precisely the weights occurring in $j$, so the Jacobian is
$|j(t)|$. Identifying roots and coroots in the table, we find
\[
 \setlength{\arraycolsep}{4pt}
 \begin{array}{c|c|cc|rrr}
 \xi&w\xi&\omega_1(w\xi)&\omega_6(w\xi)&\rho_Q(w\xi)&j(\xi)&\theta(w\xi)\\ \hline
 \beta &00111111&0&1&5&-4&0\\
 \beta'&12232110&1&1&9&-9&1
 \end{array}
\]
The last three columns sum to $5-4+0=1$ and $9-9+1=1$.
Since the two simple coroots form a basis of $X_*(T_H)$, the
absolute-value factor is exactly $\delta_{B_H}^{1/2}$. The two
weight columns restrict $\nu$ to $(b,a)$. The unipotent radical is
in the commutator of the Borel, so it acts trivially on the line.
By Lemma~\ref{geo:germ} the sections on this orbit realize
$i_{B_H}^H(b,a)$.

The element interchanging the two orbits acts by the nontrivial
diagram automorphism up to an inner automorphism from $\PGL_3(k)$.
After conjugation by $\SL_3(k)$ the inner automorphism preserves the
Borel and has trivial action on its torus quotient. The second orbit
therefore contributes $i_{B_H}^H(a,b)$, and changing the identification
of $H$ with $\SL_3$ can at most exchange the two terms. These orbits
are closed and disjoint in a single stratum. Restriction to their union
is an isomorphism on twisted coinvariants by Lemma~\ref{geo:germ},
and the spaces of sections on the two components form a direct sum.
Since every other stratum has zero quotient, this proves
\eqref{eq:splitjacquet}.

Exactness makes $J_{U,\psi_f}(S(a,b))$ a subquotient of that sum.
Write $s_+,s_-$ for the classes attached to $(b,a),(a,b)$.
For $K_H=\SL_3(\mathcal O_k)$ each principal series has a
one-dimensional $K_H$-fixed space by Iwasawa decomposition. Averaging
over $K_H$ is exact, so
\[
 J_{U,\psi_f}(S(a,b))^{K_H}\ \text{is a subquotient of}\
       \mathbb C_{s_+}\oplus\mathbb C_{s_-}
\]
as a Hecke module. It is killed by $\mathfrak m_+\cap\mathfrak m_-$,
even by the single maximal ideal if $s_+=s_-$. For successive
diagonal ratios $c_1,c_2$ the adjoint eigenvalues are
$1,1,c_1^{\pm1},c_2^{\pm1},(c_1c_2)^{\pm1}$. Both classes thus have
adjoint parameter \eqref{eq:locsat}.
\end{proof}

\subsection{Proof of the local descent theorem}

\begin{proof}[Proof of Theorem~\ref{thm:local-both}]
Theorems~\ref{thm:split-restriction} and~\ref{thm:restriction}
supply the two indicated forms of $t$. By inversion and permutation
of its entries the parameter $q^{\omega_2}[t]$ is conjugate to
$q^{-\omega_2}[t]$. Thus the local representation in the theorem
is precisely the spherical constituent of the two local calculations. The two cases
follow from Theorems~\ref{mod:van} and~\ref{thm:localdes},
respectively for the field and split algebra. In particular the
intersection of the indicated maximal ideals annihilates the fixed
space, even when the two split characters agree.
\end{proof}

\section{Local nonvanishing}\label{sec:survival}

For spherical representations in the range of the residue,
we establish local nonvanishing and identify the entire twisted
Jacquet module at an inert place.

\begin{lemma}\label{loc:raise}
Let $k$ have characteristic zero and odd residue characteristic.
Suppose a smooth representation $V$ of $G(k)$ has a nonzero
maximal unipotent character quotient for a character generic on
the chain $A_7$ and trivial on $N(k)$. Then for some rational
open $f$ of the grading $d$, the module $J_{U,\psi_f}(V)$ has
a nonzero generic Whittaker quotient for $H_f(k)$.
\end{lemma}

\begin{proof}
Use the notation of Section~\ref{sec:rr} over $k$. Conjugation
by the split torus normalizes the seven coefficients as there.
For each of the root exchanges, pass to the common character
quotient by $C$. If this quotient is nonzero, each of the two
added vector groups has a nonzero character quotient on it.
Indeed, exhaust a vector group by compact open subgroups $A_j$.
For a nonzero vector $v$ choose characters $\lambda_j$ of $A_j$
with nonzero projections
\[
 \frac{1}{\operatorname{vol}(A_j)}\int_{A_j}
          \lambda_j(a)^{-1} a v\,da .
\]
They can be chosen compatibly, since the orbit span of $v$ at
each stage factors through a finite abelian group. The image of $v$
in the quotient for the resulting character $\lambda$ is nonzero.
A finite relation killing this image would already hold at some
compact stage. By the perfect commutator pairing, translation by
the other vector group takes this character to the trivial one.
The same argument applies with an intersection on which the common
character is trivial. Nonvanishing is therefore equivalent for the
two extended quotients and for the common quotient.

For this proof set $D=\exp\mathfrak g^{h_A}_{\ge2}$ as in
Section~\ref{sec:rr}. Deforming the grading $h_A+sZ$ from $s=17$
to $s=0$, at each wall we first forget the extra radical relations
and then exchange the two complements. Hence
$\mathcal V=J_{D,\psi\circ\ell\circ\log}(V)$ is nonzero.
For admissible $V$ compare also the equal nilpotent case of
Gomez--Gourevitch--Sahi \cite[Theorem~A]{GGS}.

The Heisenberg group acts on $\mathcal V$ with central character
$\psi$. Let $M_0=\mathcal V_X$ and write $p$ for projection.
The map
\[
 v\longmapsto \Phi_v(y)=p(\exp(y)v)
\]
identifies $\mathcal V$ with $\mathcal S(Y(k))\otimes M_0$.
Indeed an open stabilizer in $X$ bounds the support by its annihilator,
and invariance by a lattice in $Y$ implies local constancy. The action is
$\rho_\psi\otimes1$ by the commutator formula. To see injectivity, all
images of a vector in the kernel in the character quotients
by $X$ vanish, by the perfect pairing. The exhaustion argument above applies to
the vector itself. To see surjectivity, lift any $m\in M_0$ at zero
and average over a sufficiently large compact subgroup of $X$.
The result is $m$ times the indicator of a small lattice. Translation
and subdivision give all elementary tensors.

The group $N_Z(k)$ acts on $M_0$, since it normalizes $X$.
Suppose this action were trivial. Then, by
\eqref{eq:raise-covariance} and preservation of evaluation at
zero by $U_s^{-1}$, we would have
\[
 \begin{aligned}
 \Phi_{n(s)v}(y)
 &=p\big((n(s)^{-1}\exp(y)n(s))v\big)\\
 &=\big((U_s^{-1}\rho_\psi(\exp y)U_s\otimes1)\Phi_v\big)(0)
   =\big((U_s\otimes1)\Phi_v\big)(y).
 \end{aligned}
\]
On the other hand $w$ acts by $\mathcal F\otimes A_0$
for some invertible $A_0$ on $M_0$. In fact after dividing out
$\mathcal F$ it commutes with the Heisenberg group, so it acts
pointwise by its action on $X$-coinvariants, using translation.
Consequently
\[
 w(r)=n(r)w n(1/r)w^{-1}n(r)
 \quad\text{acts by}\quad T_r\otimes1,
 \qquad T_r=U_r\mathcal F U_{1/r}\mathcal F^{-1} U_r .
\]

We check the sign for arbitrary conductor, allowing $3$ to be a
nonunit. Formula~\eqref{eq:raise-stable} holds
with a fixed nonzero measure constant. Use a conductor-zero character
and absorb its scaling into the seven coefficients. If $m(r)$
is the number of odd valuations in
\[
 b_1/r,\ldots,b_5/r,\ a/r,\ 3a/(4r^3),
\]
with that common scaling, the one-dimensional Gauss calculation
after scaling by squares gives
$C(ur)/C(r)=(-1)^{m(r)}$ for a nonsquare residue unit $u$,
and $C(r)\ne0$. Since $m(1)+m(\varpi)=7$,
\[
 \frac{C(u\varpi)}{C(\varpi)}=-\frac{C(u)}{C(1)} .
\]
On the other hand $\mathrm{ev}_0T_uT_1^{-1}
=(C(u)/C(1))\mathrm{ev}_0$ by \eqref{eq:raise-stable}.
The relation $w(u\varpi)=w(u)w(1)^{-1}w(\varpi)$ forces the two
ratios to agree, a contradiction. Hence $N_Z(k)$
acts nontrivially on $M_0$. Starting the exhaustion at a nontrivial
compact character produces a nonzero frequency $c\in k^\times$.

Use the first exchange of Section~\ref{sec:rr} at $t=c/4$.
By Proposition~\ref{prop:decompose} the resulting triple splits
over $k$ as a sum of two commuting triples. The second exchange
of Lemma~\ref{lem:raise-H} applies by the same bracket computations. The quotient
for $UN_H$ with its product character is the successive quotient
by $U$ and $N_H$, proving the lemma.
\end{proof}

\begin{theorem}\label{loc:actual}
Over a nonarchimedean local field of characteristic zero and odd
residue characteristic, for the inert parameter with $|\log_q|x||<1/4$ and every
nontrivial $\psi$, the spherical representation satisfies
\[
 J_{U,\psi_f}(S_\eta(x))\simeq
 \begin{cases}
 i_{B_H}^{H}(\xi\circ N_{K/k}),&
    H=\mathrm{SU}(2,1)_{K/k},\ K/k\text{ unramified},\\
 0,&\text{otherwise}.
 \end{cases}
\]
The nonzero module is irreducible. At a split parameter as in
\eqref{eq:locsat} with maximum absolute base-$q$ logarithm less than $1/2$,
the twisted module of $S(a,b)$ is nonzero for split $H$.
\end{theorem}

\begin{proof}
The proof of Proposition~\ref{res:good} applies over $k$ once
the maximum absolute logarithm is less than $1/2$. In either list the three
largest exponents sum to twice that maximum, and the spread is less than one. Thus
the inducing $\mathrm{GL}_8$ principal series is irreducible
by \cite[Theorem~4.2]{BZ}. It is generic since its open Bruhat cell
contains the regular representation of the maximal unipotent on
compactly supported functions and twisted coinvariants are exact.
Both assertions persist on pullback to $M$ by the scalar
factorization in Proposition~\ref{res:levi}. The spherical
image embeds in the induction with transported Levi datum at
$-1$. Restriction to evaluation at the identity and Frobenius
reciprocity give a nonzero map of its normalized $N$-Jacquet module
onto that irreducible Levi representation. Its generic Whittaker
quotient is therefore nonzero. The modulus is trivial on the
unipotent groups, so this is precisely the character quotient
for the chain extended trivially over $N$. Apply Lemma~\ref{loc:raise}.

In the inert case Theorem~\ref{mod:van} forces the unramified
unitary group, and in the split case Theorem~\ref{thm:localdes}
forces the split form. Proposition~\ref{prop:rrorbits} transports
nonvanishing to every representative of that class. In the former
case Corollary~\ref{mod:keys} now identifies the whole module.
\end{proof}

\subsection{The fiber for the intermediate Levi}
We return to the parabolics $D\subset Q_6$ of
Section~\ref{mod:sec}. In the $Q_6$ filtration the only possible
cell for $J(\xi)$ is
\[
 z_6=(-2,0,0,1,0,-1,0,-1).
\]
In fact induction in stages groups the $D$-cells by their image
under $D\backslash G\to Q_6\backslash G$. Restrict first to any
one $Q_6$-cell, then filter its inverse image by the $D$-cells.
The two descriptions agree by evaluating sections in stages,
since the fiber of this projection is compact. Forming a given
$Q_6$-piece is exact on the inducing module by compact induction
on the orbit, and stays exact after taking twisted coinvariants.
Consequently a piece with zero quotient for $I(\xi)$ contributes
nothing for $J(\xi)$. The surviving $w$ of
Proposition~\ref{geo:scalar} has $w^{-1}\omega_6^\vee=z_6$.
Moreover $P_z=P_{z_6}$ since the zero labels on the simple
roots of $L$ are the same. On the surviving $D$-cell the projection
to the base of the $Q_6$-cell is therefore $P_zl\mapsto P_{z_6}l$.
All maps in the filtration of the inverse image commute with
multiplication by functions of this base variable, including
restriction and the extension by zero on open unions of cells.
Exactness on germs places each fiber for $J(\xi)$ in a subquotient
of the corresponding scalar fiber, with its stabilizer action.

The sole possible locus is therefore \eqref{geo:plane}.
It is useful to determine the rank of the resulting character
on the $D_5$ factor. Use simple nodes in the order $1,3,4,2,5$
corresponding to $e_1-e_2,e_2-e_3,e_3-e_4,e_4-e_5,e_4+e_5$.
Applying $\mathtt{31423454234}$ after $w$ takes $d$ to
$(2,1,1,0,0)$ in these orthogonal coordinates.
The positive entries of $z_6$ on the root indices exclude
the last two coordinates of both $Y$ rows. Among the indices of
value zero the two $X$ entries vanish by \eqref{geo:plane}.
The other eight indices have the following images.
\[
 \begin{array}{c|cccc}
 j & 2 & 3 & 4 & 5\\ \hline
 Y_j & e_3-e_4 & e_2-e_4 & e_3+e_5 & e_2+e_5\\
 Y_j+\alpha_7 &e_3-e_5 & e_2-e_5 & e_3+e_4 & e_2+e_4
 \end{array}
\]
In the original two rows the four columns describe the images of
$y_0,y_1$ in the split four-space $W^\perp/W$. The induced form
restricts to the form on $A$ since $W\subset A^\perp$ and $A$ is
nondegenerate. In the new coordinates, the rows indexed by $e_2,e_3$
still span a nondegenerate plane with the same signed discriminant.
To see this, the three roots $\alpha_2,\alpha_3,\alpha_7$ act on
the eight entries by a tensor product of three standard
two-dimensional modules. Their images are $e_4+e_5,e_2-e_3,e_4-e_5$.
Hence transport interchanges the row factor with one of the two
factors of the four-space. Apart from the permutation, the map is a
tensor product of basis changes up to a scalar, by irreducibility.

Identify the split four-space with two-by-two matrices with norm
proportional to the determinant. For rows $R_0,R_1$ with entries
$a_{ijk}$, the signed Gram determinant, up to squares, is the
discriminant of $\det(uR_0+vR_1)$. This discriminant is independent
of the choice of the row index. In fact, if $p_1,\ldots,p_4$ are the
four products $a_{ijk}a_{1-i,1-j,1-k}$ counted once each, expansion
gives
\[
 \sum_s p_s^2-2\sum_{s<t}p_sp_t+
 4\left(\prod_{i+j+k\ \mathrm{even}}a_{ijk}
       +\prod_{i+j+k\ \mathrm{odd}}a_{ijk}\right).
\]
Each basis change multiplies the discriminant by the square of
its determinant. This proves the rank and discriminant assertions.

For unramified unitary $H$ the fiber for $J(1)$ must be nonzero
somewhere by Theorem~\ref{loc:actual} at $x=1$ and exactness. Transitivity
makes it a line at every point of \eqref{geo:plane}.
Lemma~\ref{geo:germ} keeps the same vector spaces for all $\xi$.
The stabilizer character is that of the scalar fiber by the
preceding exactness argument. Lemma~\ref{geo:germ} on this closed
orbit then identifies the entire intermediate quotient with the
principal series of Theorem~\ref{mod:van} for all $x$, including
its reducibility points. At these points Theorem~\ref{mod:van}
gives the subquotient bound for $S_\eta(x)$; the residue lies in
the range of Theorem~\ref{loc:actual}.

\appendix

\section{Root exchange and commutator pairings}\label{app:matrices}

We record root vectors for the pairings in Theorem~\ref{thm:raise-A}
and Lemma~\ref{lem:raise-H}. Orient the edges $\mathcal E$ of the
Dynkin diagram from the nodes $1,4,6,8$ to their neighbors. For
roots $r,s$ written in the simple basis set
\[
 \epsilon(r,s)=(-1)^{\sum_i r_i s_i+
                       \sum_{(i,j)\in\mathcal E} r_i s_j}.
\]
Use the lattice basis with $E_i=X_{\alpha_i}$, $F_i=-X_{-\alpha_i}$
and
\[
 \begin{aligned}
 [X_r,X_s]&=\epsilon(r,s)X_{r+s} &&(r+s\text{ a root}),\\
 [X_r,X_{-r}]&=-H_r,\qquad B(X_r,X_{-r})=-1 .
 \end{aligned}
\]
A string of eight digits denotes a positive root. The entry for row
$X_r$ and column $X_s$ when $r+s$ is a root is
\[
 B(f_0,[X_r,X_s])=-\epsilon(r,s)(f_0)_{-r-s},
\]
where $(f_0)_u$ denotes the coefficient of $X_u$ in $f_0$.
The two choices of $f_0$ below suffice by the bidegrees in
Section~\ref{sec:raise-A}.

\subsection{The first exchange}
Write
\[
 (\rho_1,\rho_2,\rho_3,\rho_4)
   =(12233321,12243221,12343211,22343210).
\]
The vectors
\[
 E_Z=\sum_{i=1}^4 X_{\rho_i},\qquad
 F_Z=-\sum_{i=1}^4 X_{-\rho_i}
\]
centralize the principal triple of the Levi. Indeed the four roots
have bidegree $(0,2)$, and the bracket rule gives
$[f_A,E_Z]=[e_A,F_Z]=0$. Lowering or raising from weight zero then
shows that both vectors are invariant. The roots are pairwise
orthogonal and $\sum_i H_{\rho_i}=Z$, so
$[E_Z,F_Z]=Z$ and $B(E_Z,F_Z)=4$.

Take for the rows $X_{-r}$ in the order
\[
 r=23454321,\quad12343210,\quad12243211,\quad12233221 .
\]
Take for the columns $X_{\rho_i}-X_{\rho_1}$ for $i=2,3,4$, followed
by $X_{23464321}$. With $f_0=f_A$ the matrix is
\[
 M_A=\begin{pmatrix}
 0&0&0&1\\
 0&-1&1&0\\
 -1&1&0&0\\
 2&1&1&0
 \end{pmatrix},
 \qquad \det M_A=4.
\]
For example, the last column root minus the first row index is
$\alpha_4$. The bracket has sign $+1$, and $B(f_A,E_4)=1$.

\subsection{The second exchange}
Use the split pair of Section~\ref{sec:geo}. In the following array
the first column lists the indices of the row vectors $X_{-r}$
and the second those of the column vectors $X_s$, both from top
to bottom. With $f_0=f$ the matrix is
\[
 \begin{array}{cc}
 r&s\\ \midrule
 12343221&01122211\\
 12243321&11122111\\
 12233321&11221111\\
 11121111&12244321\\
 11111111&12343321\\
 01122111&22343221
 \end{array}
 \qquad
 \setlength{\arraycolsep}{3pt}
 M_H=\begin{pmatrix}
  0&0&0&0&-12&12\\
  0&0&0&-7&7&0\\
  0&0&0&-15&-15&0\\
  0&-7&-7&0&0&0\\
  0&-15&15&0&0&0\\
  12&-12&0&0&0&0
 \end{pmatrix}.
\]
Its determinant is $6350400$. Among the six column vectors, the
only nonzero brackets, up to skew symmetry, are at pairs
$(1,6),(2,5),(3,4)$. Their coefficients on $X_{23465432}$ are
$1,1,-1$, respectively. This root spans the extra line
$\GG_{0,4}$ of Lemma~\ref{lem:raise-H}. In particular it disappears
in the quotient by the common subgroup.

A different choice of root vectors can change the signs of these
determinants. Both pairings are nondegenerate in characteristic zero.

\end{document}